\documentclass[11pt,twoside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{textonly}{encoding={T1}}
\UseMicrotypeSet[expansion]{textonly}
\usepackage{geometry,enumitem,booktabs,xcolor,array}
\IfFileExists{needspace.sty}{\usepackage{needspace}}{}
  \providecommand{\Needspace}[1]{%
    \par\begingroup
    \skip0=\lastskip\relax
    \vskip-\skip0\penalty-100
    \ifdim\dimexpr\pagegoal-\pagetotal-\skip0\relax<#1\relax
      \ifdim\pagetotal<\pagegoal \vfil\fi
      \penalty-10000
    \else
      \vskip\skip0
    \fi
    \endgroup}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{RGB}{21,73,92}
\definecolor{wash}{RGB}{226,237,240}
\tikzset{paper/.style={font=\small,>=Stealth,line cap=round,line join=round},
         trace/.style={draw=ink,very thick}}
\tikzset{waypoint/.style={font=\small,align=center,inner xsep=4pt,inner ysep=5pt},
  result/.style={waypoint,fill=wash}, route/.style={->,draw=ink,line width=.65pt}}

\newcommand{\stage}[1]{\par\addvspace{.48\baselineskip}%
  \Needspace{3.25\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries\@title\end{center}}
\renewcommand{\@setauthors}{%
  \par\begingroup\centering\normalsize\scshape
  \author@andify\authors\authors\par\endgroup}
\makeatother
\newcommand{\contentsgroup}[1]{\par\addvspace{.22\baselineskip}\noindent
  {\color{ink}\textsc{#1}}\par\nobreak}
\newcommand{\topic}[1]{\addtocontents{toc}{\protect\contentsgroup{#1}}}
\newcommand{\running}[1]{\markboth{Z. YE, Z. CHEN, AND X. ZHAO\qquad PART I. EXPONENTIAL MAPS}{#1}}
\newcommand{\figref}[1]{Figure~\ref{fig:#1}}

\definecolor{links}{RGB}{13,72,97}
\usepackage[unicode,hypertexnames=false,bookmarksnumbered=true,colorlinks=true,allcolors=links,pdfdisplaydoctitle=true]{hyperref}
\IfFileExists{bookmark.sty}{\usepackage{bookmark}\bookmarksetup{depth=2}}%
  {\hypersetup{bookmarksdepth=2}}
\hypersetup{pdfauthor={Zihao Ye, Zhangchi Chen, and Xuanxuan Zhao},pdftitle={No Invariant Line Fields. Part I. Exponential Maps},pdfsubject={Complex dynamics of exponential maps}}
\newcommand{\headingroom}{\par\Needspace{6\baselineskip}}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=1pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\id}{\mathrm{id}}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\rad}{cr}
\DeclareMathOperator{\area}{area}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Jac}{Jac}

\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\arctanh}{artanh}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\newcommand{\HH}{\mathbb H}

\newcommand{\CR}{\operatorname{cr}}

\newcommand{\ov}[1]{\overline{#1}}

\definecolor{rust}{RGB}{155,65,28}

\title[No Invariant Line Fields, Part I]{No Invariant Line Fields\\[3pt]
{\large\color{ink}Part I. Exponential Maps}}
\author{Zihao Ye}
\author{Zhangchi Chen}
\author{Xuanxuan Zhao}
\address[Zihao Ye and Zhangchi Chen]{School of Mathematical Sciences, East China Normal University}
\email[Zihao Ye]{\href{mailto:yezihao983@gmail.com}{yezihao983@gmail.com}}
\email[Zhangchi Chen]{\href{mailto:zcchen@math.ecnu.edu.cn}{zcchen@math.ecnu.edu.cn}}
\address[Xuanxuan Zhao]{School of Mathematical Sciences, Fudan University,\newline 220 Handan Road, Shanghai 200433, China}
\email[Xuanxuan Zhao]{\href{mailto:xuanxuanzhao455@gmail.com}{xuanxuanzhao455@gmail.com}}
\date{}
\subjclass[2020]{Primary 37F10, 37F15. Secondary 37F31, 37F46, 30C62}
\keywords{Invariant line fields, density of hyperbolicity, exponential maps,
first entry, Green function}
\begin{document}
\begin{abstract}
We propose a proof that, for every $\lambda\ne0$, the map
$f_\lambda(z)=\lambda e^z$ supports no invariant line field on its Julia set.
We deduce Fatou's conjecture on the density of hyperbolicity for this family. An energy estimate detects repeated inverse branches.
Two returns determine an annulus from which we lift a radial stretch
to obtain an area contradiction.
\end{abstract}
\maketitle
\topic{Energy, returns and area}

\section{The omitted value and its returns}\label{sec:intro}
\running{THE OMITTED VALUE AND ITS RETURNS}
Let $f=f_\lambda$, where $f_\lambda(z)=\lambda e^z$ and $\lambda\in\C^*$.
We call $\lambda$ hyperbolic if $f$ has an attracting cycle, or equivalently
if the orbit of the omitted value $0$ tends to such a cycle
\cite[Theorem~7]{ref2}.

\begin{theorem}[No invariant line fields]\label{thm:1.1}
For every $\lambda\in\C^*$, the exponential map $f_\lambda$ supports
no invariant line field on its Julia set.
\end{theorem}
A line field assigns unoriented tangent lines measurably on a set
$E\subseteq J(f)$ of positive planar Lebesgue measure. It is invariant if
$f^{-1}(E)=E$ modulo null sets and $Df$ preserves it a.e.\
(see \cite[\S4]{ref6} and \cite[\S1]{MayerRempe}). Equivalently, it is given by a measurable $\mu:\C\to\C$ with
$|\mu|=\mathbf{1}_E$ and $f^*\mu=(\mu\circ f)\overline{f'}/f'=\mu$
almost everywhere on $\C$.
\begin{theorem}[Density of hyperbolicity]\label{exp:density}
The hyperbolic parameters form an open dense subset of $\C^*$.
\end{theorem}

\stage{Two returns on a shrinking disk}
The difficult case occurs when $0$ returns arbitrarily close to itself.
Rescale the first entries into a small disk about $0$ and fix a limiting
entry point $w$. An inverse branch near $w$ may only be available on a
disk of shrinking radius $c_0e$, where $c_0>0$ is fixed. We find
two successive closest returns at times $p<T$. The first displacement
has size $s=o(e)$. With $w$ as origin and $s$ as unit, the forward
returns tend to translations by $i$ and $-i\beta$ in a suitable
orientation, with $0\le\beta\le1$.

\begin{figure}[!ht]\centering
\begin{tikzpicture}[paper,scale=1.12]
 \begin{scope}
  \filldraw[fill=wash!60,draw=ink,thick] (0,0) circle (1.61);
  \draw[thin,ink!60] (0,0)--(-.95,1.30);
  \node[ink,above left,inner sep=1pt] at (-.54,.63) {$c_0e$};
  \draw[rust,fill=white] (.045,.01) circle (.46);
  \draw[ink!60,densely dashed] (.045,-.46)--(.045,.47);
  \fill[ink] (.045,.01) circle (1.45pt);
  \fill[rust] (.045,.34) circle (1.45pt);
  \fill[rust] (.045,-.155) circle (1.45pt);
  \draw[thin,rust] (.045,.34)--(.68,.64) node[right,inner sep=1pt] {$s$};
  \draw[ink,thin] (.045,.01)--(-.69,-.42) node[left,inner sep=1pt] {$w$};
  \node[ink] at (0,-2.02) {inverse disk};
 \end{scope}
 \draw[ink!45,dashed] (.49,.12)--(5.52,1.21);
 \draw[ink!45,dashed] (.49,-.10)--(5.52,-1.20);
 \draw[->,ink,semithick] (2.56,0)--node[above=1.5pt,fill=white,inner sep=1pt] {$\times\,1/s$}(4.64,0);
 \begin{scope}[shift={(7.18,-.25)}]
  \draw[thin,black!35] (0,-1.12)--(0,1.94);
  \draw[thin,black!35] (-1.07,0)--(1.07,0);
  \draw[ink,very thick,->] (0,.07)--node[left=3pt] {$p$} (0,1.39);
  \draw[ink,densely dashed,thick,->] (0,-.055)--node[left=3pt] {$T$}(0,-.665);
  \draw[rust!60,thin,densely dashed] (0,1.45)--(1.33,1.45) (0,-.725)--(1.33,-.725);
  \draw[rust,very thick,->] (1.33,1.45)--node[right=3pt] {$T-p$}(1.33,-.725);
  \fill[ink] (0,0) circle(1.6pt) node[above right] {$0$};
  \fill[rust] (0,1.45) circle(1.65pt) node[above left=0pt] {$i$};
  \fill[rust] (0,-.725) circle(1.65pt) node[below left=0pt] {$-i\beta$};
  \node[ink] at (.14,-1.77) {limiting displacements};
 \end{scope}
\end{tikzpicture}
\caption{The step from $i$ to $-i\beta$ has length $1+\beta$ (here $\beta=1/2$).}
\label{fig:scales}
\end{figure}

To form an annulus we use the returns of lengths $p$ and $T-p$.
Their translations have opposite directions and neither vanishes,
even if $\beta=0$. Section~\ref{sec:19} uses this separation to
control the intersections of the intervening images.

\clearpage
\begingroup
\fontsize{10.6}{13.2}\selectfont
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage

\subsection{From recurrence to a choice of inverse branch}\label{com:strategy}
An exponential orbit returning to zero must first travel far to the
left. Indeed, for $a_j=f^j(0)$,
\[
          \Re a_{j-1}=\log|a_j/\lambda| .
\]
A small terminal disk can have many widely separated preimages.
A useful estimate must identify the branch that follows the
orbit and give a disk on which that branch is defined.

\stage{Width along the orbit}
At a step through a puncture the hyperbolic derivative loses a
factor $u/\sinh u$, where $u$ is the Green function of the target
domain evaluated at the marked point with pole at zero. Since
$-\log(u/\sinh u)\sim u^2/6$ as $u\to0$, we estimate the sum of
the squared heights. Corollary~\ref{thm:4.3} bounds this sum
independently of the number of steps under a local bound on the
number of comparable visits. When a definite loss persists,
many such visits occur. Lemma~\ref{thm:5.1} then gives an exact
identity along the inverse orbit.

\stage{The scale set by zero}
Let $b_n$ be the smallest modulus among $a_1,\ldots,a_n$.
Proposition~\ref{thm:9.1} compares $b_n$ with the radius of
univalence of $f^n$ at zero. This puts the singular orbit and
the first entries of points carrying the field in the same
Euclidean coordinate. The comparison lets us pass from
heights in moving domains to the two lengths in Figure~\ref{fig:scales}.

\stage{One return disk or several}
If an inverse extends to a fixed disk after rescaling, a limiting
group of returns supplies the annulus used in
Section~\ref{sec:17}. Otherwise we pass to the displacement scale
of Figure~\ref{fig:scales}. Several disks may then compete for the
same orbit. The lift in Proposition~\ref{thm:16.3} stays univalent
for one full return after entry. This extra time allows the output
to determine the chosen disk, giving the area contradiction in
Section~\ref{sec:20}.

\stage{Results common to the two papers}
The proofs in Sections~\ref{com:energy}--\ref{com:area} take place
in local charts for an entire map. Theorem~\ref{com:repeat} identifies
a repeated inverse branch, Lemma~\ref{thm:6.3} embeds the return
annulus, and Proposition~\ref{com:lift} measures the lifted area.
Part~II~\cite{Companion} adapts these arguments to rational maps with
several critical points. Here the exponential covering has a single
omitted value. We must locate the annulus relative to that value
before taking logarithms.

\stage{The area contradiction}
For a fixed $M>1$ we contract radii by $u\mapsto u|u|^{M-1}$.
The lift moves its starting point by $o(1)$ while its Jacobian tends
to $M$ (Figure~\ref{fig:lift}). If the output determines the input,
a set of initial points of area at least $b>0$ has image of area at
least $(M-o(1))b$. The image stays in a bounded disk independent of
$M$, so taking the limit first and then letting $M$ grow gives
a contradiction.

\clearpage

\section{Measuring inverse width by Green heights}\label{com:loss-sec}
\running{GREEN HEIGHTS AND INVERSE WIDTH}

Here $F$ denotes a nonconstant holomorphic map.
We use $\area$ for planar area, $dA$ for its element, $\Jac$ for
the real Jacobian determinant and $\T$ for the unit circle.

Write $D(x,r)=\{z:|z-x|<r\}$ and $\D=D(0,1)$. Put $\D_r=D(0,r)$. If $U$ is a proper simply connected plane domain and
$\psi:\D\to U$ is a Riemann map with $\psi(0)=x$, put
\[
 \CR(U,x)=|\psi'(0)|,\qquad G_U(x,y)=-\log|\psi^{-1}(y)|.
\]
Thus the hyperbolic metric of curvature $-1$ has density
$2/\CR(U,x)$. On an open set with simply connected components we use
the component of $x$, extend its Green function by zero, and assign
infinite hyperbolic distance to points in different components.
We write $a\lesssim b$ if $a\le Cb$ with $C$ independent of all
varying indices in the assertion, and $a\asymp b$ for two-sided
bounds. Adjacent maps are composed from right to left.

The lag of a point on an orbit segment is the number of steps still
to be taken. At lag $i$ write $x_i$ for the mark and $U_i$ for
its domain, with $F(x_i)=x_{i-1}$ and $F(U_i)\subset U_{i-1}$.
If $r_i=\rad(U_i,x_i)$, the width in the terminal coordinate is
$w_i=r_i|(F^i)'(x_i)|$. At regular marks the chain rule reads
\[
   \log\frac{w_0}{w_k}=\sum_{i=1}^k-\log F^\#(x_i),
   \qquad F^\#(x_i)=|F'(x_i)|\,r_i/r_{i-1}.
\]

\subsection{One step in the two models}
Write $\mathbb H_r=\{w:\Re w>0\}$. Consider the maps
\[
 p_m:\mathbb D\to\mathbb D,\quad z\mapsto z^m\quad (2\le m<\infty),
 \qquad
 p_\infty:\mathbb H_r\to\mathbb D,\quad w\mapsto e^{-w},
\]
where finite $m$ is an integer. The latter covers $\mathbb D\setminus\{0\}$.
We measure both derivatives using the hyperbolic metric of the
\emph{full} target disk. For a map $F:U\to V$ this means
$F^\#(x)=|F'(x)|\rho_V(F(x))/\rho_U(x)$, with both densities of curvature $-1$.

\begin{lemma}[One-step loss]\label{com:loss}
For $y=p_m(x)\ne0$ put $u=-\log|y|$ and $H_m(u)=-\log p_m^\#(x)$.
Then
\[
 H_\infty(u)=\log\frac{\sinh u}{u},\qquad
 H_m(u)=H_\infty(u)-H_\infty(u/m)\quad(m<\infty).
\]
For every $u>0$ and every $m\in\{2,3,\ldots,\infty\}$,
\[
 \tfrac12 H_\infty(u)\le H_2(u)=\log\cosh(u/2)
       \le H_m(u)\le H_\infty(u).
\]
As $u\to0$, uniformly in $m$ and with $1/\infty=0$,
\[
 H_m(u)=\frac{1-m^{-2}}{6}u^2+O(u^4).
\]
\end{lemma}

\begin{proof}
The densities $2/(1-|z|^2)$ and $1/\operatorname{Re} w$ give
$p_\infty^\#(w)=u/\sinh u$ for $u=\operatorname{Re}w$.
For finite $m$, the factorization
\[
 e^{-w}=p_m(e^{-w/m})
\]
and the fact that $w\mapsto w/m$ is a hyperbolic isometry give
$H_\infty(u)=H_m(u)+H_\infty(u/m)$. Every nonzero $x$ in the disk has
the form $e^{-w/m}$. Since $\sinh u/u$ increases for $u>0$, the losses
increase with $m$. The double-angle identity gives the formula for $H_2$.
The inequality $\sinh u/u\le\cosh^2(u/2)$ follows from
$\tanh(u/2)\le u/2$. The expansion follows by Taylor's theorem applied
at $u$ and $u/m$.
\end{proof}

\medskip
\noindent\emph{Consequence for a chain of maps.}
Suppose each step is conformally equivalent to one of these models,
with a consistent metric on each intermediate domain. If $u_j$ is the
target Green height at step $j$ and $0<u_j\le M$, the chain rule yields
\[
 -\log (F_n\circ\cdots\circ F_1)^\#(x)
   =\sum_{j=1}^n H_{m_j}(u_j)\asymp_M\sum_{j=1}^n u_j^2.
\]
The constants are independent of the number of steps and of the degrees.
Univalent maps onto the next domain contribute zero. A step with several
distinct critical points requires a separate estimate.

In the exponential covering it is the height at the target
that enters $H_\infty$. For comparison, if $s=-\log|x|$ at the source
of a power map, then $u=ms$. For the square map $H_2(2s)=\log\cosh s$.

\subsection{Limits of inverse histories}\label{com:limits}
To compare histories at the same scales we fix a free ultrafilter
$\U$ on $\N$. Unless an ordinary limit is specified, a property holds
eventually if its index set belongs to $\U$, and convergence means
eventual membership in each neighborhood of the limit. Limits in
compact Hausdorff spaces exist and are unique. A time may be a sequence
of integers. We identify sequences agreeing eventually.
For holomorphic maps we require locally uniform convergence and
eventual definition on each compact subset. We call the restriction
of a limit to a neighborhood of a given point a limit germ.
A uniform claim can be tested on arbitrary sequences of marks,
by choosing a violating mark whenever the claim fails.

Given $A_k\in\U$, let $j(n)$ be the largest $j\le n$ with
$n\in\bigcap_{k=1}^j A_k$, allowing $j=0$. Then $j(n)\to\infty$ along $\U$.
Choosing increasing indices in the successive finite intersections
gives an ordinary subsequence on which each condition eventually holds.

In a two-stage limit, $n$ is the inner index with ultrafilter $\mathcal U$, and $h$ is the
outer index with ultrafilter $\mathcal V$. We use the product in the order
\[
 A\in\mathcal V\otimes\mathcal U
 \quad\Longleftrightarrow\quad
 \{h:\{n:(h,n)\in A\}\in\mathcal U\}\in\mathcal V .
\]
For decreasing $A_k\in\V\otimes\U$ choose $h_k\ge k$ with
$B_k=\{n:(h_k,n)\in A_k\}\in\U$. Apply the preceding construction to
the $B_k$. Then $(h_{j(n)},n)\in A_k$ eventually along $\U$ for each
fixed $k$, with $h_0$ arbitrary. This diagonal choice preserves
convergence on a compact exhaustion. When a disk must retain a
positive radius in the inner limit, we first impose finitely many
bounds and fix one outer index. The radius may depend on this index.
We estimate integrals before passing to the limit.

\subsection{Change of coordinates}
Let $G_n\to G$ locally uniformly on a domain, with $G_n$ holomorphic
and $G$ nonconstant. Suppose $|\nu_n|\le1$ and $\nu_n\to\nu$
locally in $L^1$ on a neighborhood of the image of $G$. Then

\begin{equation}\label{eq:6.12}
 \nu_n(G_n)\frac{\overline{G_n'}}{G_n'}
 \longrightarrow \nu(G)\frac{\overline{G'}}{G'}
 \quad\text{in }L^1_{\mathrm{loc}} .
\end{equation}

Away from the zeros of $G'$ take small closed disks on which
$G_n$ is eventually univalent with derivative bounded away from zero.
Change variables for the difference $\nu_n-\nu$ and approximate $\nu$
in $L^1$ on a common compact neighborhood of the images by continuous
functions. The omitted disks about the zeros of $G'$ can have
arbitrarily small total area on each compact set. This argument
applies also to converging local inverse branches, obtained by the
argument principle. If the limiting map is locally univalent and
$\nu$ continuous, the same conclusion holds for locally integrable
$\nu_n$ without the uniform bound.

Since locally conformal maps preserve null sets in both directions,
invariance still holds almost everywhere in the new coordinates. If we have weak-star
convergence with $|\nu|=1$ and $|\nu_n|\le1$, the inequality
$|\nu_n-\nu|^2\le2(1-\Re(\nu_n\bar\nu))$ gives the same strong convergence.

In particular, suppose a compact set $E$ of positive area satisfies
$|\mu|=1$ there, $|\mu|\le1$ everywhere and

\begin{equation}\label{base:diff}
  \sup_{x\in E}\frac{1}{\pi t^2}
       \int_{D(x,t)}|\mu(y)-\mu(x)|\,dA(y)\longrightarrow0
       \qquad(t\downarrow0).
\end{equation}
To obtain this estimate, apply Egorov's theorem to the suprema of the averages over rational
radii in $(0,1/j)$, then use inner regularity. Continuity of the
integral in the radius gives all radii.

Let $S_n(z)=x_n+a_nz$, where $a_n\ne0$, $a_n\to0$ and
$\dist(x_n,E)=O(|a_n|)$. Along $\U$, $S_n^*\mu$ converges in
$L^1_{\rm loc}(\C)$ to a constant of modulus one. Choose a nearest point of $E$
and apply \eqref{base:diff} on a disk of radius $C|a_n|$ about it.
Take the limit of the values there multiplied by $\ov{a_n}/a_n$.

Such a compact set may thus be chosen in any positive-area
measurable subset of $\{|\mu|=1\}$, using the differentiation theorem.

\section{From energy bounds to exact returns}\label{com:energy}
\running{FROM ENERGY BOUNDS TO EXACT RETURNS}
A long orbit can lose width by a fixed factor even when every
single step has small loss. Bounding the number
of comparable visits will prevent this. We show here how the
resulting visits give an exact return. The following comparison
of nested domains enters the proof of the energy estimate.

\begin{lemma}[The cost of restriction]\label{com:restrict}
For simply connected hyperbolic plane domains $Y\subset V$, $z\in Y$
and $p\ne z$, extend the Green functions by zero outside their domains.
With $X(t)=\sinh^2(t/2)$ we have
\[
  X(G_Y(z,p))\le\frac{\rad(Y,z)}{\rad(V,z)}X(G_V(z,p)).
\]
\end{lemma}
\begin{proof}
For $p\in Y$ let $h$ represent the inclusion in disk coordinates
centered at $z$, rotating the target to put $p$ on the positive radius.
Apply the growth theorem to $h/(1-h)^2$ at the coordinate of $p$,
using $X(-\log u)=(1-u)^2/(4u)$.  For $p\notin Y$ the claim follows
from the zero extension.
\end{proof}

\subsection{Counting on short intervals}
Fix a nonconstant entire map $F$ and use invertible affine coordinates $\tau$.
At each stage of a sequence we have a terminal disk $B=D(0,r)$ and
univalent branches $h_j:B\to\C$ through lag $L$ satisfying
\begin{equation}\label{com:coherence}
     h_0=\tau,\qquad F^{j-k}h_j=h_k
                  \quad(0\le k\le j\le L).
\end{equation}
The disk and the affine coordinate may vary. Write $y_j=h_j(0)$
and $H_j=\tau^{-1}h_j$. We count a specified set $S$ of lags
$A<j\le L$, where $A\ge0$ is an integer origin for the count.
Each counted mark has a positive scale $\rho_j$. We require
\[
                 r|h_j'(0)|\asymp\rho_j\qquad(j\in S).
\]
For $\eta>0$ let $m_\eta$ be the largest number of lags $j\in S$
satisfying
\[
 u\le j-A\le(1+\eta)u,\qquad
 |y_j-z|\le10s,\qquad s\le\rho_j\le2s
\]
for a common choice of $u\ge1$, $z\in\C$ and $s>0$. The same
point visited twice is counted twice.

\begin{theorem}[From loss to a repeated branch]\label{com:repeat}
Suppose $m_\eta\to\infty$ for every fixed $\eta>0$. In particular
this holds if a nonnegative energy stays bounded below by a positive constant
while a bounded $m_\eta$ for any fixed $\eta$ would force that
energy to tend to zero along the same indices.
Then there exist $I,I+D\in S$, $D>0$, such that
\begin{align}
 D/(I-A)&\longrightarrow0,\qquad
 H_D(rZ)/r\longrightarrow Z,\label{com:short}\\
 h_{j+D}(v)&=h_j(H_D(v))\qquad(0\le j\le I,\ |v|<cr).
 \label{com:exact}
\end{align}
The convergence holds on $|Z|\le c$ for an absolute $c>0$.
The forward maps $\tau^{-1}F^D\tau(rZ)/r$ also tend to $Z$ on a smaller disk.
\end{theorem}
\begin{proof}
Choose $\eta\downarrow0$ so slowly that $m_\eta\to\infty$.
In a maximizing cluster the maps
\[
                  Z\longmapsto (h_j(rZ)-z)/s
\]
are univalent in $\D$, have values bounded by $10$ at zero and
derivative moduli there bounded above and away from zero.
They form a precompact family on the closed disk of radius $3/4$,
with univalent limits in its interior. Choose two of them at
minimum uniform distance, indexed by $I<I+D$. This distance
tends to zero by total boundedness, and $D/(I-A)\le\eta$.

On $|Z|\le1/2$ the inverse of the first normalized map composed
with the second tends to the identity. Indeed, a violating sequence
would have a subsequence with the same univalent limit for both
maps, and the assertion follows by the argument principle.
In the original variable $v=rZ$ the composition is $h_I^{-1}h_{I+D}$.
Applying $F^I$ to the resulting identity shows by
\eqref{com:coherence} that this composition equals $H_D$.
Applying $F^{I-j}$ instead gives \eqref{com:exact}. We may take
$c=1/2$. Inverting once on a smaller disk gives the forward assertion.
\end{proof}

\subsection{Which inverse branch is used?}
Pass to the same affine coordinate in source and target, writing
$P=\tau^{-1}F\tau$ and $I_j=H_j$. We allow the common disk to
have any center $x_0$. Thus $P^{j-k}I_j=I_k$ and $I_0=\id$.
An identity for a second return can be propagated through many
steps without shrinking the disk at each step.

\begin{lemma}[Propagation of a second lag]\label{ene:propagation}
Suppose that $I_0,\ldots,I_{I+D}$ are defined on a disk $B=D(x_0,r)$
and that $I_{j+D}=I_j I_D$ for $0\le j\le I$ near $x_0$.
Let $1\le h\le I$.  If $|I_h-\id|,|I_D-\id|\le r/100$ on $B$,
then on the concentric half disk
\[
               I_{j+h}=I_j I_h\qquad(0\le j\le I+D-h).
\]
\end{lemma}
\begin{proof}
The maps $P^h,P^D$ are the inverses of the indicated branches on
the concentric disk of radius $7r/8$, where they differ from the
identity by at most $r/100$.  This follows by the inclusion of that
disk in both images.  Thus $P^{h+D}$ is univalent on the concentric
disk of radius $3r/4$.  Both $I_D I_h$ and $I_h I_D$ take the half
disk into this disk and invert the same iterate there.  They agree.
All given identities for lag $D$ hold on the disk of radius $7r/8$
by the identity theorem.

At $j=h$ the given identity gives $I_{h+D}=I_h I_D=I_D I_h$.
Apply $P^{D-j}$ for $0\le j\le D$.  For $D<j\le I+D-h$
use induction in the form
\[
 I_{j+h}=I_{j-D+h} I_D
        =I_{j-D} I_h I_D
        =I_{j-D} I_D I_h=I_j I_h .
\]
This computation can be made on the concentric disk of radius $r/4$
at every step.  Both ends are defined on the half disk, so the
identity theorem restores that disk before the next step.
\end{proof}
\begin{corollary}[Identification by a forward return]\label{com:forward}
Keep the lag-$D$ identity and suppose, after rescaling the disk
about $x_0$ to unit radius, that $I_D$ tends locally to the identity.
For $1\le h\le\min(D,I)$ suppose $P^h$ also tends to the identity
in this coordinate. Then $I_h$ is its near-identity inverse on
a fixed smaller disk and the preceding lemma applies there.
\end{corollary}
\begin{proof}
The inverse $J$ of $P^h$ close to the identity commutes with $I_D$
on a smaller disk by the same univalence argument. Thus
$P^h I_D J=P^h J I_D=I_D$. Applying $P^{D-h}$ gives
$J=P^{D-h}I_D=I_h$ there. The restriction $h\le D$ ensures that
the last projection follows the given history.
\end{proof}

Section~\ref{sec:5} takes $A=0$ and counts the lags at which
the corresponding domain contains the omitted value.

\section{From two returns to an embedded annulus}\label{com:cylinder}
\running{THE ANNULUS FROM TWO RETURNS}

In this section $f$ is any nonconstant entire map. The construction
uses only two returns and information about coincidences between
intermediate images. We first cut a thin cylinder into strips indexed
by times. The two returns make their heights positive even though
the times move in both directions. The test for coincidences then
becomes a test for adjacent edges.

Related gluing constructions occur in renormalization. Gorbovickis and Yampolsky
\cite[Section~4.1]{GorbovickisYampolsky} obtain a cylinder by taking the quotient of a fattened
fundamental crescent. In the sector pre-renormalization of Dudko, Lyubich and Selinger
\cite[Definition~3.5]{DudkoLyubichSelinger}, a commuting pair of iterates acts on two
adjacent sectors. Here we need to embed the annulus in the original dynamical plane
and estimate the Green function uniformly as the number
of slices tends to infinity.

Throughout this section we fix the limiting process, which may be given by a product
ultrafilter. Points in a prescribed compact set may vary with the index.

The coordinate $Z=X+iY$ describes a single slice. Adding the
slice heights gives the period $H$ of the annular coordinate.
In a Riemann map of the inner disk the angle has period $2\pi$.
We will see that the same factor $2\pi/H$ converts horizontal
distance to the value of the Green function.

\par\Needspace{8\baselineskip}
\subsection{Coordinates and the overlap condition}\label{sub:6.1}

\begin{definition}\label{thm:6.1}
Let $S=I+i\R$, where  $I$ is any open interval, possibly unbounded. Take a
sequence of charts $\Pi_n$ with values in the dynamical plane. For each prescribed compact rectangle in $S$, we assume that
$\Pi_n$ is eventually holomorphic and univalent on a neighborhood of that rectangle.
For positive integers $p,q$ and positive real numbers $a,b$, put
\[
 T=p+q,\qquad g=\gcd(p,T),\qquad L=T/g,\qquad H=(qa+pb)/g.
\]
The numbers $a,b$ are fixed, while $p,q$ and all subsequent integer times may vary with the
index. We write $M_u=\Pi_n^{-1}f^u\Pi_n$ wherever the composition is defined in the given charts.
We require that, locally uniformly on $S$,
\begin{equation}\label{eq:6.1}
 M_p(Z)\longrightarrow Z+ia,\qquad M_q(Z)\longrightarrow Z-ib.
\end{equation}
We also require the following \emph{overlap condition}. Whenever $0\le u,v<T$ and $Z,W$ in a
fixed compact subset of $S$ satisfy $f^u\Pi_n(Z)=f^v\Pi_n(W)$, there are bounded integers $m,l$
such that
\begin{equation}\label{eq:6.2}
 v-u=mp+lq,\qquad Z-W-i(ma-lb)\longrightarrow0.
\end{equation}
\end{definition}

The equality of times in \eqref{eq:6.2} will locate intersecting
slices. The displacement estimate will show that they can meet only
along their common edge.

Equation~\eqref{eq:6.1} implies $L\to\infty$. Otherwise $p/g$ and $q/g$ would be
fixed positive integers along the ultrafilter. Iterating $M_p$ exactly $q/g$ times and $M_q$
exactly $p/g$ times would give nonzero translations in opposite directions in the limit. Yet
both compositions represent $f^{pq/g}$, and their values at any fixed point of $S$ lie in a
common compact rectangle on which $\Pi_n$ is eventually univalent. This proves that $L\to\infty$,
and hence $H\asymp L\to\infty$. The bounded coefficients in \eqref{eq:6.2} are eventually
unique, since every nonzero solution of $mp+lq=0$ has $|m|+|l|\ge L$.

We shall also use the overlap condition for times up to $CT$, where $C>0$ is fixed. For any
fixed positive integer $K$, the maps $M_{KT}$ tend locally uniformly on $S$ to translation by
$iK(a-b)$. They are therefore eventually univalent on each prescribed compact rectangle.
Indeed, their derivatives tend uniformly to one on a slightly larger rectangle, and we can
integrate along straight segments. The same univalence holds for $f^{KT}\Pi_n=\Pi_nM_{KT}$. Taking
$K\ge C$, we see that every initial iterate $f^u\Pi_n$, $0\le u\le CT$, is univalent there. 

Now write $u=u_0+cT$ and $v=v_0+dT$, where $0\le u_0,v_0<T$ and $0\le u,v\le CT$. An
intersection at times $u,v$ gives an intersection at times $u_0,v_0$ with parameters
$M_{cT}(Z),M_{dT}(W)$ in a fixed compact set. Applying \eqref{eq:6.2} there and adding $d-c$
to both coefficients gives \eqref{eq:6.2} for $u,v$, since the two parameters have changed by
$ic(a-b)+o(1)$ and $id(a-b)+o(1)$, respectively.

\par\Needspace{4.5\baselineskip}
\subsection{An overlap test for consecutive records}\label{sub:6.2}
For successive records the first translation is normalized to have
length one. A record condition then rules out any intermediate
displacement shorter than one. The following test converts this
metric information into the exact time relation \eqref{eq:6.2}.

\begin{lemma}[Intersections between successive closest returns]\label{thm:6.2}
Let $\Pi_n$ be invertible affine charts. Suppose $0<p<T$ and, locally uniformly on $\C$,
\[
 M_p(Z)\to Z+i,\qquad M_T(Z)\to Z-i\beta,\qquad 0\le\beta\le1 .
\]
Assume that for $0<t<T$, whenever $Z$ and $M_t(Z)$ stay bounded,
\begin{equation}\label{eq:6.3}
 M_t\to (Z'\mapsto Z'+i\theta)\quad\text{locally uniformly on }\C,
 \qquad \theta\in\R,\quad |\theta|\ge1 .
\end{equation}
Then Definition~\ref{thm:6.1} holds with $q=T-p$, $a=1$ and $b=1+\beta$.
\end{lemma}

Subtract the two record translations until the residual time
lies between records. Any remaining intersection would improve
a record. Appendix~\ref{app:2562} gives the bounded integer representation.
\begin{lemma}[Testing an intermediate return]\label{com:intermediate}
Use affine charts $\Pi_n$ on the plane and assume
$M_p\to Z+i$, $M_T\to Z-i\beta$ as in Lemma~\ref{thm:6.2}.
For all sufficiently large fixed $R$, suppose that eventually
$M_k(\overline{\D_R})\not\subset\D_R$ for $1\le k\le T$.
Let $0<t<T$ and suppose $Z,M_t(Z)$ stay bounded. After passage to
a limit we have
\[
 M_t(W)\longrightarrow W+v,\qquad
 M_{T-t}(W)\longrightarrow W-i\beta-v
\]
locally uniformly in $\C$.

Suppose also that $Y_T=i\beta+o(1)$ is the mark $T$ steps before
entry, $Y_t=M_{T-t}(Y_T)$, and that for these intermediate times
\[
 |Y_t|\ge1-o(1),\qquad
 \epsilon\Re Y_t\ge-o(1),\qquad
 \epsilon\Re M_t(0)\ge-o(1)
\]
for the same $\epsilon\in\{-1,1\}$. Then $v$ is purely imaginary
and $|v|\ge1$. Hence \eqref{eq:6.3} holds if the tests hold at
every intermediate return.
\end{lemma}
\begin{proof}
The maps $M_t$ and $M_{T-t}$ are univalent on each fixed disk
eventually, since $M_T$ is. The marked triple
$Z,M_t(Z),M_T(Z)$ is bounded. If either derivative at its mark
tended to zero, distortion on a larger disk would trap a disk
containing the triple. Their product tends to one, so both derivative
moduli are bounded above as well. Normality gives nonconstant
univalent limits on the plane. They are affine, and commutation
with the limiting translation by $i$ makes their slopes one.
Composition determines the second vector. Now $Y_t\to-v$, whereas
$M_t(0)\to v$. The two real-part inequalities force tangency and
the record inequality supplies the length.
\end{proof}

In the applications, the real-part inequalities express the fact
that the past and the forward image lie outside the same circle to
first order. They are obtained by expanding a squared modulus at
the point of entry. This is the geometric input to the arithmetic
test of Lemma~\ref{thm:6.2}.

\subsection{Gluing and coverage}\label{sub:6.3}

Starting at time zero, add $p$ repeatedly modulo $T$. At each step the time either increases by
$p$ or decreases by $q$. In the chart both moves give an upward displacement in the limit. More
precisely, for $j\in\Z$ let $t_j$ be the least nonnegative residue of $jp$ modulo $T$, and put
\begin{equation}\label{eq:6.4}
 \Xi_j=f^{t_j}\Pi_n,\qquad
 (\ell_j,C_j)=
 \begin{cases}
 (a,M_p),&t_j<q,\\
 (b,M_q^{-1}),&t_j\ge q .
 \end{cases}
\end{equation}
Here $M_q^{-1}$ denotes the branch converging to translation by $ib$ on the prescribed compact
sets. The data in \eqref{eq:6.4} are $L$-periodic in $j$. In one period $t_j$ runs through the
multiples of $g$ in $[0,T)$ exactly once. The two cases thus occur $q/g$ and $p/g$ times,
respectively, and $\sum_{j=0}^{L-1}\ell_j=H$.

With $p=2$ and $q=3$ the times are $0,2,4,1,3,0$ (\figref{join}).
The height increases by $a$ at each forward step of length $p$
and by $b$ at each backward step of length $q$, for a total of $3a+2b$.
To see how the two edges fit when $t_j\ge q$, write
$f^{t_j}=f^{t_j-q}f^q$ and use $f^q\Pi_n M_q^{-1}=\Pi_n$.
The identity holds before passage to the limit.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[paper,x=1cm,y=.85cm]
  \foreach \i/\j/\lab/\y/\stripheight in {0/0/a/0/.5,1/2/a/.5/.5,2/4/b/1/.75,3/1/a/1.75/.5,4/3/b/2.25/.75}{
    \pgfmathsetmacro{\x}{1.31*\i}
    \draw[fill=wash,draw=ink] (\x,\y) rectangle ++(1.08,\stripheight);
    \node at (\x+.54,\y+.5*\stripheight) {$\lab$};
    \draw[ink,densely dotted] (\x+.54,\y)--(\x+.54,-.21);
    \node[below] at (\x+.54,-.23) {$\j$};
    \ifnum\i<4 \draw[ink,->] (\x+1.08,\y+\stripheight)--++(.23,0);\fi
  }
  \node[below left] at (-.04,-.23) {$t_j$};
  \draw[->,rust] (6.32,3.00)--++(.62,0) node[right] {$0$};
  \node[ink] at (3.1,-1.10) {times modulo $5$};
  \draw[->,thick] (7.6,1.25)--(8.35,1.25);
  \begin{scope}[shift={(10.8,1.25)}]
    \path[fill=wash,even odd rule] (0,0) circle (1.82) (0,0) circle (.90);
    \draw[ink,thick] (0,0) circle (1.82) (0,0) circle (.90);
    \foreach \ang/\j in {90/0,30/2,-30/4,-120/1,-180/3}
      \draw[ink] (\ang:.90)--(\ang:1.82);
    \foreach \ang/\j in {60/0,0/2,-75/4,-150/1,-225/3}
      \node at (\ang:1.36) {$\j$};
    \draw[rust,very thick] (90:.90)--(90:1.82);
    \fill[ink] (0,0) circle (1.5pt);
  \end{scope}
\end{tikzpicture}
\caption{Adding $2$ modulo $5$ joins three slices of height $a$ and two of height $b$.}
\label{fig:join}
\end{figure}

Fix $[\alpha,\gamma]\Subset I$. To form the $j$th slice, join $x$ to $C_j(x)$ by a straight
segment and take its image under $\Xi_j$. Thus we set
\begin{equation}\label{eq:6.5}
 \begin{aligned}
 Z_j(x,v)&=x+\frac{v}{\ell_j}\bigl(C_j(x)-x\bigr),\\
 \Phi_j(x,v)&=\Xi_j\bigl(Z_j(x,v)\bigr),
 \qquad \alpha\le x\le\gamma,\quad 0\le v\le\ell_j .
 \end{aligned}
\end{equation}
Put $B_0=0$ and $B_{j+1}-B_j=\ell_j$. On the $j$th slice take $y=B_j+v$ as vertical coordinate,
so $B_{j+L}=B_j+H$. The identity $\Xi_j C_j=\Xi_{j+1}$ holds exactly. Hence
$\Phi_j(x,\ell_j)=\Phi_{j+1}(x,0)$, and the slices fit together to give a continuous map
\[
 \Phi\colon [\alpha,\gamma]\times(\R/H\Z)\longrightarrow\C .
\]
For each $x$ write $\Gamma(x)=\Phi(\{x\}\times(\R/H\Z))$. Once we have proved that this curve
is simple, we write $D(x)$ for the bounded component of its complement and call it the inner
disk.

\begin{lemma}[The embedded annulus]\label{thm:6.3}
Under the assumptions of Definition~\ref{thm:6.1}, $\Phi$ is eventually an embedding and gives
a strictly nested family of Jordan curves. There is an inward sign $\sigma\in\{1,-1\}$ such
that
$\overline{D(x')}\subset D(x)$ whenever $\sigma(x'-x)>0$. The sign is unchanged on enlarging
the fixed interval. For any prescribed $C>0$ the following statements hold uniformly for
$0\le u\le CT$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $f^u\Phi$ is an embedding and $f^u$ is univalent on $\overline{D(x)}$.
\item In the chart $f^u\Xi_j$, the image of every rectangle with real parts in a compact
subinterval of $(\alpha,\gamma)$ and uniformly bounded imaginary parts lies in the annulus
parametrized by $f^u\Phi$. The annulus coordinates of $f^u\Xi_j(X+iY)$ are
\[
 (X+o(1),B_j+Y+o(1)),
\]
uniformly in $j$, with the second coordinate taken modulo $H$. For fixed $\alpha<x<\gamma$, the
curve $f^u\Gamma(x)$ in such a rectangle is a piecewise $C^1$ graph $X=x+o(1)$ of slope $o(1)$.
Points for which $\sigma(X-x)$ is bounded below by a positive constant lie in $f^u D(x)$.
\item For $g\mid u$ and $\alpha<x<\gamma$, the curve $f^u\Gamma(x)$
lies in the original annulus at horizontal coordinate $x+o(1)$.
In particular, for fixed $\sigma(x'-x)>0$ we have
\begin{equation}\label{eq:6.6}
 f^u\overline{D(x')}\subset D(x).
\end{equation}
\end{enumerate}
\end{lemma}

Inside a slice the charts converge to translations. At a seam
the two edge maps agree exactly. The overlap condition restricts
possible intersections to bounded changes of chart, where the
limiting strips determine the order. Appendix~\ref{app:2691} proves injectivity and
coverage also at the seams.

\par\Needspace{4.5\baselineskip}
\subsection{A common periodic center}\label{sub:6.4}
\begin{proposition}[A common periodic point]\label{thm:6.5}
For fixed $x\in I$, the map $f^p$ has exactly one fixed point $c$ in
$D(x)$. The same point works for any prescribed finite set of cross
sections, and $f^gc=c$.
\end{proposition}

\begin{proof}
Choose $\eps>0$ with $x+\sigma\eps\in I$.
Let $z=\Phi(x,y)$ on $\Gamma(x)$ and work in a wider
annulus. Since $f^p\Xi_j=\Xi_j M_p$, Lemma~\ref{thm:6.3}(ii) shows that the coordinates of
$f^pz$ are
\[
 (x+o(1),y+a+o(1)).
\]
Since $H\to\infty$ and $a>0$ is fixed, the change in the second coordinate has a unique lift
close to $a$ and is bounded away from zero. We may thus deform $f^pz$ to $\Phi(x,y+a)$ by
linear interpolation in these coordinates without meeting $z$. Next move to
$\Phi(x+\sigma\eps,y+a)$ and contract the resulting curve to a point of $D(x)$ within that
disk. As $z$ traverses $\Gamma(x)$ positively, $f^pz-z$ therefore winds once about zero. The
argument principle gives exactly one fixed point $c$, which is simple.

Nesting gives the same point in any fixed finite family of disks.
In particular $c\in D(x+\sigma\eps)$. By \eqref{eq:6.6}
we have $f^gc\in D(x)$. Since this point is also fixed by $f^p$,
it equals $c$.
\end{proof}

\par\Needspace{4.5\baselineskip}
\subsection{Scaling of the Green function}\label{sub:6.5}

Suppose henceforth that $I$ is unbounded in the inward direction. We use the periodic point $c$ to measure how far a
point lies inside $D(x)$. Let
\[
 h_x(z)=G_{D(x)}(c,z),\qquad
 \phi_x\colon D(x)\longrightarrow\D,\qquad \phi_x(c)=0
\]
denote the positive Green function and any conformal isomorphism normalized at the center, so
$h_x=-\log|\phi_x|$.

On a straight cylinder of circumference $H$ the
coordinate $t+iy$, with $t>0$ measured inwards, maps to the
punctured disk by $\exp(-2\pi(t+iy)/H)$. The negative logarithm
of the modulus is $2\pi t/H$. In our construction the number of
slices tends to infinity, so an estimate of order $o(1)$ at each
common edge would give no bound for the sum of the errors.
We recover the coefficient from the flux of the Green function
around a single cross section.
\begin{proposition}[Green function in the slice coordinates]\label{thm:6.6}
For fixed $x$, on the half-plane $\sigma(X-x)>0$, with $Z=X+iY$, we have
\begin{align}
 Hh_x(\Xi_j(Z))&\longrightarrow 2\pi\sigma(X-x),\label{eq:6.7}\\
 H\frac{(\phi_x\Xi_j)'(Z)}{(\phi_x\Xi_j)(Z)}
 &\longrightarrow -2\pi\sigma .\label{eq:6.8}
\end{align}
Both limits hold uniformly for $Z$ in compact subsets of the half-plane
and for all $j$. In \eqref{eq:6.7} the same holds for the first derivatives.
\end{proposition}

Normalize by the largest value one unit inside the boundary.
The maximum principle compares every slice directly with slice
zero, giving a common slope without summing errors over the slices.
The total flux fixes its size (Appendix~\ref{app:2839}).

\begin{corollary}[Rotations in the disk coordinate]\label{thm:6.7}
Under the assumptions of Proposition~\ref{thm:6.6}, fix $x'$ with $\sigma(x'-x)>0$. Write
$\beta_p=a$ and $\beta_q=-b$. For $u=p,q$ we have uniformly
\begin{equation}\label{eq:6.11}
 \phi_x(f^uz)=e^{-2\pi i\sigma\beta_u/H}\phi_x(z)+o(1/H),
 \qquad z\in\overline{D(x')}.
\end{equation}
For $z\in D(x)$ we have $Hh_x(z)\to\infty$ if and only if, for each such fixed $x'$, eventually
$z\in D(x')$.
\end{corollary}

\begin{proof}
For $z=\Xi_j(Z)$ on $\Gamma(x')$ we have $f^uz=\Xi_j(M_u(Z))$. Both parameters lie in a fixed
compact subset of the half-plane and $M_u(Z)-Z=i\beta_u+o(1)$. Integrating \eqref{eq:6.8} along the
segment between them gives \eqref{eq:6.11} on $\Gamma(x')$. By \eqref{eq:6.6},
$f^u\overline{D(x')}\subset D(x)$, so the maximum principle extends the estimate to the inner
disk.

On $\Gamma(x')$ we have $Hh_x=2\pi\sigma(x'-x)+o(1)$. This gives a lower bound in $D(x')$ by
the minimum principle and an upper bound in $D(x)\setminus D(x')$ by the maximum principle. The
equivalence follows since $\sigma(x'-x)$ can be arbitrarily large.
\end{proof}

\subsection{Deciding which side is bounded}
A return constructed in an affine coordinate about a first entry
has an additional orientation. The following test works even if
the nearest point of the boundary occurs many slices away from
the entry.

\begin{lemma}[The closest boundary point]\label{com:side}
Use Lemma~\ref{thm:6.3} in the plane. Let $c_*$ lie outside
$\overline{D(X)}$, and suppose each $\Xi_j$ omits $c_*$ on
every fixed disk eventually, uniformly in $j$. Choose a closest
point $\Xi_j(Z_*)$ of $\Gamma(X)$ to $c_*$, with bounded $Z_*$.
Write $L_j=|\Xi_j'(0)/(\Xi_j(0)-c_*)|$. Then
\begin{equation}\label{com:normal}
  \log\frac{|\Xi_j(Z_*)-c_*|}{|\Xi_j(0)-c_*|}
       =\sigma X L_j+o(L_j).
\end{equation}
Here $\sigma$ is the inward sign. The point $c_*$ and the slice
index may vary.
\end{lemma}
\begin{proof}
By the quarter theorem and distortion on expanding disks,
$L_j\to0$ and, with $c_j=\Xi_j'(0)/(\Xi_j(0)-c_*)$,
\[
 \log\frac{|\Xi_j(Z)-c_*|}{|\Xi_j(0)-c_*|}
       =\Re(c_j Z)+o(L_j)
\]
uniformly for bounded $Z$. Whenever $\sigma\Re V>0$ is fixed,
$\Xi_j(Z_*+V)$ is inside $D(X)$ by Lemma~\ref{thm:6.3}(ii).
The minimum modulus principle bounds its distance from $c_*$
below by that of the closest boundary point. Subtracting the two
expansions shows that every limit $b$ of $c_j/L_j$ satisfies
$\Re(bV)\ge0$ on this half-plane. Thus $b=\sigma$.
Since $\Re Z_*=X+o(1)$, the formula follows.
\end{proof}

\section{From rotations to an injective area expansion}\label{com:area}
\running{THE LIFTED AREA EXPANSION}

Take a Riemann map from an inner disk to $\D$, sending its periodic
point to zero. In this coordinate a small rotation moves along a level
of the Green function. The stretch we use moves across levels. Two
facts explain how this turns into an area estimate in the original plane.

\begin{lemma}[Vertical translations]\label{thm:6.8}
Let $Q$ be univalent on either vertical half-plane $\pm\Re V>0$.
If a dense subgroup of vertical translations preserves the field
$\omega\overline{Q'}/Q'$ with $|\omega|=1$, then $Q$ is affine.
\end{lemma}
\begin{proof}
For each such translation by $i\beta$, the holomorphic quotient
$Q'(V+i\beta)/Q'(V)$ is real almost everywhere and hence constant.
Logarithmic differentiation shows that $Q''/Q'$ is invariant under
the same translations. By density and holomorphy it is constant.
The second coefficient bound on a disk of radius $|\Re V|$
gives $|Q''/Q'|\le4/|\Re V|$. Letting $|\Re V|\to\infty$ shows
that the constant vanishes.
\end{proof}

\subsection{The half-plane seen from a marked point}\label{sub:6.6}
We give the normalization for an annulus of Section~\ref{com:cylinder}
whose inward end is unbounded. We shall also use the conclusion
for sequences of disks selected from different annuli. For this
reason we state the rotation estimates needed in the proof explicitly.

Fix a cross section $X$. Write $D=D(X)$, $\phi=\phi_X$ and
\[
 d_X(z)=\frac{H}{2\pi}h_X(z).
\]
We call $d_X$ the depth. It equals $\sigma(X'-X)+o(1)$ on any fixed
inner cross section $\Gamma(X')$, by \eqref{eq:6.7}. This gives
a lower bound inside that curve and an upper bound outside it in
$D$, by the minimum and maximum principles.

Normalize a Riemann map $\psi_n:\D\to D$ at $z\in D$ by
\[
 \psi_n(0)=z,\qquad
 \phi\psi_n(u)=e^{i\theta}\frac{\rho-u}{1-\rho u},
 \qquad \phi(z)=\rho e^{i\theta}.
\]
If $\rho=0$, take $\theta=0$. The choice of sign will identify the
inward radial direction with the positive real direction.
In what follows it is enough to have disks $D$, conformal coordinates
$\phi:D\to\D$, numbers $H\to\infty$ and the depth function
$d_X=-(H/2\pi)\log|\phi|$. Suppose that for each fixed $b_0>0$
\begin{equation}\label{com:rot}
 \phi(f^u y)=\exp(-2\pi i\sigma\beta_u/H)\phi(y)+o(H^{-1})
       \quad(d_X(y)\ge b_0),\qquad \beta_p=a,\quad \beta_q=-b .
\end{equation}
The error is uniform for $d_X(y)\ge b_0$. The images lie in $D$,
$f$ is entire, $p,q$ are positive times and $\sigma=\pm1$. The lengths $a,b$ can vary with
positive finite limits. For an annulus this follows from
\eqref{eq:6.11} by taking an inner cross section at depth less
than $b_0$ and using the upper bound outside it.

\begin{proposition}[The half-plane limit]\label{thm:6.9}
Suppose $\kappa_n=d_X(z)\to\kappa\in(0,\infty]$.
For finite $\kappa$ assume that the limiting ratio $a/b$ is
irrational. For infinite $\kappa$ it suffices to have the estimate
for $p$ alone in \eqref{com:rot}, on $d_X\ge b_0$ for one fixed
$b_0>0$. Suppose $\mu$ is invariant and $\psi_n^*\mu$ converges
in $L^1_{\rm loc}(\D)$ to a field $\nu$ continuous and of modulus
one except at a discrete set of points $s$ where
\[
 \nu(s+\zeta)=\omega_s\,\zeta/|\zeta|+o(1),
                \qquad |\omega_s|=1 .
\]
Then $\rho\to1$ and there are no such singularities. In the coordinate
$\mathcal C(V)=(V-1)/(V+1)$ from $\HH=\{\Re V>0\}$ to $\D$,
the field $\mathcal C^*\nu$ is invariant under a dense group of
vertical translations. If $\nu=\omega\,\overline{Q'}/Q'$ for a
univalent $Q$ and $|\omega|=1$, then $Q\circ\mathcal C$ is affine.
\end{proposition}

\begin{proof}
If $\rho$ stays away from one, $\phi\psi_n$ tends, after extraction,
to a disk automorphism. By \eqref{eq:6.12}, the limit of
$(\phi^{-1})^*\mu$ is regular at zero or has the angular asymptotic
in the statement there. Indeed a conformal change of coordinate at
a singularity changes only its phase to leading order.
On each compact subdisk take $\lfloor H/(4a)\rfloor$ steps of
length $p$. Until exit from a larger compact subdisk the errors
add to $o(1)$, since the rotations are isometries. This precludes
exit. The limiting rotation by $\alpha=-\sigma\pi/2$ preserves
the field by \eqref{eq:6.12}. Invariance multiplies its value under
rotation by $e^{2i\alpha}$, whereas the two possible leading terms
are multiplied by $1$ or $e^{i\alpha}$. Both are impossible.

\stage{Normalization at the marked point}
Thus $\rho\to1$. Put $\delta=-\log\rho$ and
\begin{equation}\label{eq:6.13}
 \Lambda(V)=\phi^{-1}\bigl(e^{i\theta-\delta V}\bigr),\qquad
 \mathcal C_n(V)=\psi_n^{-1}\Lambda(V)
 =\frac{\rho-e^{-\delta V}}{1-\rho e^{-\delta V}}
 \longrightarrow \mathcal C(V).
\end{equation}
The convergence is locally uniform on $\mathbb H$. Hence $\Lambda^*\mu$
converges in $L^1_{\rm loc}$ to the field $\mathcal C^*\nu$.
The depth in this coordinate is exactly
$d_X(\Lambda(V))=\kappa_n\Re V$. Thus on each compact subset of the
half-plane we may take a local logarithm in \eqref{com:rot}. For
each available step $u$ the resulting map is
\[
 V\longmapsto V+i\sigma\beta_u/\kappa_n+o(1/\kappa_n).
\]
The logarithm is chosen near the indicated translate. On any fixed
larger rectangle containing both sets of parameters the map
$V\mapsto e^{i\theta-\delta V}$ is eventually injective. In particular, for fixed nonnegative integers $m,l$ (take $l=0$ if only $p$ is available) and $\tau=mp+lq$ we have maps $L_\tau$ on compact subsets with
\begin{equation}\label{eq:6.14}
 f^\tau\Lambda=\Lambda L_\tau,\qquad
 L_\tau(V)\longrightarrow V+i\sigma(ma-lb)/\kappa ,
 \qquad 1/\infty=0 .
\end{equation}
In the finite case $a,b$ on the right denote their limiting values.

\stage{Finite and infinite limiting depth}
If $\kappa<\infty$, the irrationality of $a/b$ makes the
translations in \eqref{eq:6.14} dense in the group of vertical
translations. If $\kappa=\infty$, the vertical displacement for
one return of length $p$ tends to zero. In this case a single
return time suffices. Take $\lfloor u\kappa_n/a\rfloor$
steps of size $p$ for fixed $u>0$. Up to the first exit from a
compact rectangle containing the translated paths in its interior,
the errors sum to $o(1)$, so no exit occurs. The limit is translation
by $i\sigma u$. In both cases the limits preserve the limiting field in the $\Lambda$ coordinate by invariance and \eqref{eq:6.12}. Inverses also
preserve it. An arbitrarily small nonzero translation would carry
an isolated angular singularity to a regular point. This excludes
the singular set, and Lemma~\ref{thm:6.8} gives the last assertion
whenever $Q$ is available.

\end{proof}

\subsection{The Jacobian and the entry label}

\begin{proposition}[Area of a lifted stretch]\label{com:lift}
Let $M>1$. To each point $x$ of a measurable set $A$ assign
measurably a label from a countable set. A label specifies a
holomorphic map $G$ into $\D$ on an open set containing the points
with that label. Write $G(x)=\exp(i\theta-\delta)$ with $\delta>0$.
Suppose there is a univalent map $J_x$ on a neighborhood of $[1,M]$
such that
\[
  J_x(1)=x,\qquad G(J_x(V))=\exp(i\theta-\delta V).
\]
The endpoint $\Psi(x)=J_x(M)$ determines $x$ once the label is
known. On each label the map agrees locally with a smooth map and
\begin{equation}\label{com:jac}
 \Jac\Psi(x)=M\left|\frac{J_x'(M)}{J_x'(1)}\right|^2.
\end{equation}
If equal outputs always have the same label and $\Psi(A)\subset B$
for a measurable set $B$, then
\begin{equation}\label{com:measure}
 M\int_A\left|\frac{J_x'(M)}{J_x'(1)}\right|^2\,dA(x)
      \le \area(B).
\end{equation}
\end{proposition}
\begin{proof}
The path in the disk is the radial segment from $u=G(x)$ to
$u|u|^{M-1}$ (\figref{lift}). Its endpoint determines $u$ by the inverse stretch
of exponent $1/M$. The path lifts through regular points, so the
lift in either direction is unique once its starting point is fixed.
This also makes the endpoint independent of the chosen chart.

Fix the chart at $x$. For $X+iY$ near $1$ the segment from $X+iY$
to $MX+iY$ stays in its domain. Exponentiation maps this segment to
the required radial path at the neighboring point. The lift is thus
locally the conjugate of $(X,Y)\mapsto(MX,Y)$ by $J_x$. Taking real
Jacobians gives \eqref{com:jac}. Choose a countable subcover on
each label and refine to disjoint measurable pieces. Under the
last hypothesis the images are pairwise disjoint, so change of
variables gives \eqref{com:measure}.
\end{proof}

\begin{figure}[!htb]\centering
\begin{tikzpicture}[paper,x=1cm,y=1cm]
\begin{scope}[shift={(1.5,0)}]
  \filldraw[fill=wash!55,draw=ink,thick] (0,0) circle(1.06);
  \draw[ink!48,densely dashed] (0,0) circle(.84) (0,0) circle(.53);
  \draw[ink!50] (0,0)--(26:1.06);
  \fill[ink] (0,0) circle(1pt);
  \draw[rust,very thick,->] (26:.84)--(26:.527);
  \draw[ink,thin] (26:.84)--(1.11,.82)--(1.46,.82)node[right] {$u$};
  \draw[ink,thin] (26:.527)--(.97,-.68)--(1.46,-.68)node[right] {$u|u|^2$};
  \node[below,ink] at (0,-1.13) {entry disk};
\end{scope}
\draw[ink,thick,->] (4.55,.02)--node[above,align=center] {lift} (6.75,.02);
\begin{scope}[shift={(8.1,0)}]
  \filldraw[fill=wash,draw=ink,thick] (0,0) circle(.45);
  \draw[ink!55] (-.45,0)--(.45,0) (0,-.45)--(0,.45);
  \fill[ink] (0,0) circle(1.3pt) node[above right] {$x$};
  \draw[->,rust,thick] (.66,0)--node[above] {$M=3$}(2.19,0);
  \filldraw[fill=rust!9,draw=rust,thick] (3.8,0) ellipse(1.35 and .45);
  \draw[rust!65] (2.45,0)--(5.15,0) (3.8,-.45)--(3.8,.45);
  \fill[rust] (3.8,0) circle(1.3pt) node[above right,black] {$x'$};
  \node[ink,below] at (1.9,-1.13) {magnified source, limiting differential};
\end{scope}
\end{tikzpicture}
\caption{A radial contraction lifts to a threefold expansion of area at the source.}
\label{fig:lift}
\end{figure}

\stage{The order of the quantifiers}
Suppose $\area(A)$ stays bounded below and $\area(B)$ stays bounded
above by constants independent of $M$. For each fixed $M$ it suffices
to construct the lifts eventually, with $|J_x'(M)/J_x'(1)|\to1$
uniformly. Passing to the limit in \eqref{com:measure} first and
then increasing $M$ gives a contradiction. An affine limit of the
normalized charts supplies the derivative ratio. The harder condition
is recovery of the label. Here the label records the
entry time and the disk, with $G$ the corresponding iterate followed
by the disk coordinate. The comparisons in Section~\ref{sec:20} show why ordering by the end of a return works.

\begin{lemma}[Recovering the entry from the output]\label{com:order}
Let $f$ be entire. At each stage of a sequence consider a finite
family of disks $D_i$ with positive
integer return times $T_i$ and functions $d_i:D_i\to[0,\infty]$.
Extend each $d_i$ by zero off $D_i$. For each $x\in A$ choose
an admissible pair $(k,i)$, meaning $k\in\Z_{\ge0}$ and $f^kx\in D_i$,
which minimizes $(k+T_i,i)$ lexicographically. Assume the label
in Proposition~\ref{com:lift} is this pair and put $y=\Psi(x)$.
Suppose, uniformly in the choices along the sequence,
\[
 d_i(f^k y)\longrightarrow\infty,\qquad
 d_u(f^l y)=O(1)\quad
 \text{if } l\in\Z_{\ge0},\quad l+T_u\le k+T_i,\quad f^l x\notin D_u.
\]
In the second condition it suffices to test pairs with
$(l+T_u,u)<(k+T_i,i)$. Then $\Psi$ is eventually injective.
\end{lemma}
\begin{proof}
If two labels for the same output differ, order them by their
end times, breaking ties by the disk index. The earlier pair was
unavailable to the second input. At that pair the common output
must have both diverging and bounded depth. Thus the labels agree,
and Proposition~\ref{com:lift} recovers the input.
\end{proof}

The point of the time order is that $[l,l+T_u]\subset[0,k+T_i]$
even when $l>k$. Thus a branch known up to the selected end time
can be tested through the whole competing return.

\stage{The exponential and polynomial applications}
For the exponential family, Corollary~\ref{thm:4.3} supplies the
estimate for Theorem~\ref{com:repeat}. Proposition~\ref{thm:16.3}
gives the lift, and Lemma~\ref{thm:20.2} bounds the depth of
a competing entry. In Part~II, the corresponding estimates must
allow different time cutoffs at different critical points.

\clearpage
\topic{The exponential family and the energy estimate}

\section{The parameter reduction and recurrence of zero}\label{sec:1}
\running{RECURRENCE OF THE OMITTED VALUE}

Density of the hyperbolic parameters in $\C^*$ is the Density of
Hyperbolicity Conjecture for this family
\cite[Conjecture~1]{RempeSchleicherFibers}. In the dynamical
plane it is equivalent to the exponential case of the No Invariant
Line Fields Conjecture \cite[Conjectures~1 and~5, Theorem~6.2]{ref10}.\footnote{When both a journal article and an arXiv version
are listed, numbering in citations refers to the arXiv version.}

In the formulation of Rempe and Schleicher
\cite[Conjecture~1]{RempeSchleicherFibers}, Theorem~\ref{exp:density} says
that every component of the stability locus is hyperbolic. They
show that triviality of parameter fibers would imply this assertion
\cite[Conjecture~8 and Theorem~9]{RempeSchleicherFibers}. We use the
equivalence with the line field problem, recalled in Section~\ref{sub:1.1}.

The same density problem appears under the name of the Fatou
conjecture in Makienko and Sienra \cite[Section~1]{MakienkoSienra}.
To compare the normalizations, choose $c$ with $e^c=\lambda$.
Translation by $c$ conjugates $f_\lambda$ to $z\mapsto e^z+c$,
and $z\mapsto z/\lambda$ conjugates $f_\lambda$ to $z\mapsto e^{\lambda z}$.
Since $c\mapsto e^c$ is open and surjective, density in the $c$-plane
is equivalent to density in the $\lambda$-plane.

\stage{The recurrent case}
Fix $\lambda$ and abbreviate $f=f_\lambda$. Write
\[
 a_j=f^j(0),\qquad D_j=(f^j)'(0),\qquad
 b_n=\min_{1\le j\le n}|a_j|,\qquad b_0=+\infty .
\]
We call $0$ recurrent if $b_n\to0$. Since $f$ omits $0$, every $b_n$ is positive. If
$a_{n_j}\to0$, then
\[
 \Re a_{n_j-1}=\log|a_{n_j}/\lambda|\longrightarrow-\infty.
\]
In particular, recurrence forces the singular orbit to be unbounded.

When the postsingular set is bounded and uniformly expanding,
Dobbs \cite{ref12} proved that $\lambda$ is a Lebesgue density point
of the hyperbolic locus. Aspenberg and Cui \cite[Theorem~2]{ref11}
proved that if $0\in J(f)$ is nonrecurrent, then $\lambda$ is a limit
of hyperbolic parameters, even when the singular orbit is unbounded.
Together with the parameter argument below, their result reduces
the problem to the case of a recurrent singular value.

Several criteria for structural instability involve the summability
of the reciprocals of the derivatives $|D_j|$ along the singular
orbit. See Makienko and Sienra \cite[Theorem~1.6]{MakienkoSienra}
and Urba\'nski and Zdunik \cite{UrbanskiZdunikInstability}.
In the presence of an invariant line field we shall find returns
$a_j\to0$ for which $|D_j|$ stays bounded above and away from zero
(Proposition~\ref{thm:9.2}). In particular the series
$\sum_{j\ge0}|D_j|^{-1}$ would diverge.

\par\Needspace{4.5\baselineskip}
\subsection{Reduction to the absence of invariant line fields}\label{sub:1.1}

Attracting cycles persist, so the hyperbolic locus is open.
On an open disk of nonhyperbolic parameters every cycle is repelling
and the Julia set is the plane. Moving the periodic points gives a
quasiconformal conjugacy. Between distinct parameters its Beltrami
coefficient is nonzero, and normalization gives an invariant line
field. Appendix~\ref{app:287} proves these assertions, including continuation of the
periodic points along the disk.

\begin{lemma}[Deforming an invariant line field]\label{thm:1.2}
If $J(f_\lambda)$ supports an invariant line field, then $\lambda$ has an open neighborhood
consisting entirely of parameters without attracting cycles.
\end{lemma}

Solve the Beltrami equation for multiples of the field, fixing zero,
one period and infinity. The conjugate is again exponential.
If the parameter were constant, every periodic point would be
fixed, contradicting the deformation on the Julia set. See Appendix~\ref{app:344}.

If $J(f_\lambda)$ supports an invariant line field,
Lemma~\ref{thm:1.2} gives a neighborhood of $\lambda$ free of
hyperbolic parameters. Conversely, on any such disk the holomorphic
motion gives an invariant line field for each parameter, and all
periodic points are repelling. It therefore suffices to rule out
\begin{equation}\label{eq:1.1}
 J(f)=\C,\quad \text{all periodic points are repelling, and $f$ carries an invariant line field.}
\end{equation}

\par\Needspace{4.5\baselineskip}
\subsection{Puzzle pieces and conventions on limits}\label{sub:1.2}
Our estimates apply to a fixed nonempty closed set $\Gamma\subset\C$ such that
$f(\Gamma)\subset\Gamma$, $0\notin\Gamma$, and all components of $\C\setminus\Gamma$ are
simply connected. We require the singular orbit to avoid $\Gamma$
whenever we use the central pieces at all depths. This holds automatically if $0$ is
recurrent, since a point entering $\Gamma$ remains a positive distance from $0$ thereafter.

We use the forward invariant set constructed in Section~\ref{sec:7}.
For the construction using a landing ray, see
\cite[Section~4.1]{ref1} and \cite[Theorem~1]{ref5}.
Set
\[
 \Gamma_n=f^{-n}(\Gamma),\qquad
 P_n(z)=\text{the component of $\C\setminus\Gamma_n$ containing $z$},
 \qquad V_n=P_n(0)
\]
whenever the relevant pieces are defined.

Constants may depend on the map and $\Gamma$. Other dependencies will be specified.

\stage{Time and lag}
We number the points of an orbit segment of length $q$ by the
number of iterates needed to reach $y_0$. Thus $f(y_i)=y_{i-1}$.
\[
 \begin{array}{c@{\qquad}ccccc}
 \text{orbit}&x=y_q&\xrightarrow{\ f\ }&y_{q-1}&\longrightarrow\cdots\longrightarrow&y_0\\
 \text{elapsed time}&0&&1&&q\\
 \text{lag}&q&&q-1&&0 .
 \end{array}
\]
If the terminal piece has depth $m$, the piece at lag $i$ has depth $m+i$.

\stage{Limits and varying times}
We compare orbit segments at the same scales $r=r_n\to0$.

Use the ultrafilter and product convention of Section~\ref{com:limits}.
This fixes the limits of the rescaled singular orbit across different histories.

A time $i$ may be a sequence $(i_n)$ of nonnegative integers. Write
\[
 \mathcal I=\mathcal I_{\U}(r)
   =\{i:\text{there is a constant }\delta>0\text{ such that }
                  b_i\ge\delta r\text{ eventually}\}.
\]
For $i\in\mathcal I$ the points $a_j/r$, $1\le j\le i$, stay uniformly away from zero. The bound
may depend on $i$, and $i_n$ may tend to infinity. We include $0$ since
$b_0=+\infty$.

\par\Needspace{4.5\baselineskip}
\subsection{First entries and the two alternatives}\label{sub:1.3}
Under \eqref{eq:1.1} we have $b_n\to0$, since otherwise
the approximation theorem of Aspenberg and Cui
\cite[Theorem~2]{ref11} would contradict Lemma~\ref{thm:1.2}.

Choose a compact set $E$ of positive area in $\{|\mu|=1\}$ where
\eqref{base:diff} holds. We use \eqref{eq:6.12} to transfer this
differentiation estimate through changes of coordinate.

To compare the singular orbit with that of $x\in E$, put
\[
 S_*=\{0\}\cup\{w\in\C:a_i/r\to w\text{ for some }i\in\mathcal I,\ i>0\},
 \qquad B=\overline{S_*}.
\]
The set $S_*$ is at most countable by Theorem~\ref{thm:10.3}.
Its closure enters because the lower bound for $b_i/r$ may depend on $i$.

By Proposition~\ref{thm:7.1} and Theorem~\ref{thm:14.2} we can choose
$E$ so that for $x\in E$ the successive strict minima of $|f^j x|$
tend to zero with ratio tending to one. For $1<\alpha<2$ chosen as
in Section~\ref{sub:18.1}, let
\[
 Q(x)=\min\{k\ge1:|f^kx|\le\alpha r\},\qquad a(x)=f^{Q(x)}x/r .
\]
Then $|a(x)|\to\alpha$. Write $W$ for the support of the limiting
distribution of $a(x)$ with respect to normalized area on $E$.
Every neighborhood of $w\in W$ receives a positive proportion of
the entries.

\stage{A common disk of definition}
Follow a sequence of entries with $a(x)\to w\in W$. Write
$y_i=f^{Q(x)-i}x$ for the point $i$ steps before entry.
Fix a base depth $m$ and let $u_i=G_{P_{m+i}(y_i)}(0,y_i)$,
with value zero if the piece omits zero. In relative coordinates the
width $W_i=u_0\prod_{1\le j<i}u_j/\sinh u_j$ controls the radius
for the last $i$ inverse steps. Each factor at height zero is one.
Proposition~\ref{thm:14.1} gives the criterion
\[
 w\notin B\quad\Longleftrightarrow\quad
 \inf_{\substack{1\le i\le Q(x)\\ i\in\mathcal I}}
             \lim_{\U}W_i>0 .
\]
The infimum runs over sequences of lags. For fixed $\delta>0$ we
can restrict to $b_i\ge\delta r$. The question is whether a lower
bound persists as $\delta\downarrow0$.

If $w\notin B$, we obtain a return tending to the identity on a
fixed disk about $w$. The component of $\C\setminus B$ containing
$w$ then admits a nondiscrete abelian group of automorphisms
(Proposition~\ref{thm:13.1}). Section~\ref{sec:15} excludes the
elliptic and hyperbolic cases. In the parabolic case one annulus
suffices to show that the proportion of entries near $w$ tends
to zero (Proposition~\ref{thm:17.1}), contrary to $w\in W$.

\stage{Shrinking disks}
It follows that $W\subset B$. By the choice of $\alpha$, each
limit in the infimum is positive, although their infimum is zero.
Two successive closest returns now determine a smaller scale.
We show that their displacements are small compared with the
available inverse radius. On the scale of the first displacement,
the two iterates used in the annulus construction converge to
translations in opposite directions (Sections~\ref{sec:18}
and~\ref{sec:19}). We need finitely many such annuli to account for the entries near $W$.
Ordering by the end of the return gives the area contradiction
without comparing the sizes of the annuli or their return times.

In both cases we use the return coordinates recalled in
Section~\ref{com:cylinder} and the Jacobian estimate of
Section~\ref{sec:16}.

\stage{How the two scales enter the proof}
Sections~\ref{sec:2}--\ref{sec:5} compare branches in the metric of
the pieces. To use those comparisons near zero we need a Euclidean
unit of length. Proposition~\ref{thm:9.1} supplies it. At time $n$
the conformal radius $R_n=\rad(V_n,0)$ and the radius of univalence
of $f^n$ at zero are both comparable to $b_n$. The proof uses three
marked orbits at separated scales. Once this comparison is available,
we can count limiting returns in the rescaled plane and decide which
of the two constructions above applies.

\section{Inverse disks for the exponential covering}\label{sec:2}
\running{THE EXPONENTIAL INVERSE BRANCHES}
When we pull back a disk along an orbit, the steps at which the
target piece contains zero require special care. The least periods
of the central pieces determine the spacing of these steps. At each
such step the Green function determines the hyperbolic derivative.
The product of the derivatives gives a lower bound for the radius
of definition of the inverse branch (Lemma~\ref{thm:2.3}).

\par\Needspace{4.5\baselineskip}
\subsection{Puzzle pieces and least periods}\label{sub:2.1}

We first describe how a puzzle piece pulls back in one step. The pieces of depth zero are
proper simply connected plane domains by our assumptions on $\Gamma$. Let $U$ be a proper
simply connected plane domain. Restricting the universal covering $f\colon\C\to\C^*$ gives
two cases. If $0\notin U$, each component of $f^{-1}U$ maps conformally onto $U$. If $0\in
U$, the inclusion $U\setminus\{0\}\hookrightarrow\C^*$ induces an isomorphism on fundamental
groups, since a small circle about zero generates both groups. Hence $f^{-1}U$ is connected
and covers $U\setminus\{0\}$ universally.

It follows by induction that every piece is a proper simply connected domain. Since
$\Gamma\subset f^{-1}\Gamma$, a deeper piece lies in every shallower piece it meets. The two
cases above apply to each step from a piece to the piece one level up. For $2\le k\le n$, $f^k$ on a depth-$n$ piece
omits several points of $\C$ but at most one in the corresponding depth-$(n-k)$ piece.

Write $R_n=\rad(V_n,0)$. Suppose $0\in J(f)$ and its orbit avoids
$\Gamma$. By nesting, $R_n$ decreases to a limit. A positive limit
would put a fixed disk about zero in every $V_n$ by the Koebe
quarter theorem. All positive iterates on this disk omit both zero
and a prescribed point of $\Gamma$. Montel's theorem would then
give normality at zero. Hence $R_n\downarrow0$.

We count backwards from a terminal point $y_0$. For an orbit segment of length $q$ and base
depth $m\ge0$, write
\[
 f(y_i)=y_{i-1}\quad(1\le i\le q),\qquad U_i=P_{m+i}(y_i).
\]
Call $i$ the \emph{lag} of $y_i$. The segment is \emph{admissible} if all the pieces $U_i$
are defined, equivalently if $y_0\notin\Gamma_m$. A lag $i$ is \emph{active} if $0\in U_i$,
in which case $U_i=V_{m+i}$. For such $i$ and $0<h\le i$, both $y_{i-h}$ and $a_h$ belong to
$U_{i-h}$, as they are the images of $y_i$ and zero under $f^h$. Thus $i-h$ is active exactly
when $a_h\in V_{m+i-h}$.
If $i<q$ is active, $f$ maps $U_{i+1}$ onto $U_i\setminus\{0\}$
as a universal covering. To find the next active lag towards the
endpoint, start at zero in $U_i$ and ask when its orbit first
enters the corresponding shallower central piece.

An integer $1\le s<n$ is a \emph{period at depth $n$} if $a_s\in V_{n-s}$. Put
\[
 p(n)=\min\bigl(\{1\le s<n:a_s\in V_{n-s}\}\cup\{n\}\bigr),\qquad n\ge1 .
\]
It follows that consecutive active lags $i-h,i$ satisfy $h=p(m+i)$. When $m=0$ and $h=i$, the
minimum is attained at the extra value $n=i$.

The next lemma explains why the active lags form an arithmetic progression on an interval
where the least periods are small compared with the depths.

\begin{lemma}[Least periods of nested puzzle pieces]\label{thm:2.1}
The function $p(n)$ is nondecreasing. For $n\ge2$,
\begin{equation}\label{eq:2.1}
 p(n-1)<p(n)\quad\Longrightarrow\quad p(n-1)+p(n)>n .
\end{equation}
If $s$ is a period at depth $n$ and $s+p(n)\le n+1$, then $p(n)$ divides $s$.
\end{lemma}

Following the first return through the nested pieces compares the
least periods at consecutive depths. Appendix~\ref{app:736} gives the index argument.

Write $r(m)=\min\{s\ge1:a_s\in V_m\}$, with $\min\varnothing=+\infty$. By nesting, $r(m)$ is
bounded exactly when some fixed $a_s$, $s\ge1$, belongs to every $V_m$. This is also
equivalent to boundedness of $p(n)$, since a bounded nondecreasing integer sequence is
eventually constant. Thus, for this choice of $\Gamma$, the first
return times $r(m)$ tend to infinity if and only if $p(n)\to\infty$.
We use Lemma~\ref{thm:2.1} whether or not these sequences are bounded.

\par\Needspace{4.5\baselineskip}
\subsection{Green functions and hyperbolic derivatives}\label{sub:2.2}

With $G_U$ as in Section~\ref{sec:intro} and $G_U(x,x)=+\infty$
for $x\in U$, put
\[
 u_i=G_{U_i}(0,y_i),\qquad \rho_i=\rad(U_i,y_i),\qquad
 B(t)=\frac{t}{\sinh t},\quad B(0)=1,\qquad H(t)=-\log B(t).
\]
We call $u_i$ the \emph{height} of $y_i$ in $U_i$. It is zero
when $0\notin U_i$. If $y_q=0$, we never use $B(u_q)$. On
each bounded subinterval of $[0,\infty)$ we have $H(t)\asymp t^2$, and the derivative of
$H(t)$ with respect to $\sinh^2(t/2)$ has a positive lower bound. Indeed, $H'(t)=\coth
t-1/t>0$ for $t>0$, and $H(t)=t^2/6+O(t^4)$ gives the limiting derivative $2/3$ at zero.

The growth theorem for univalent functions and the quarter theorem give
\begin{align}
 u_i&\le \sqrt{R_{m+i}/|y_i|} &&\text{if } y_i\ne0,\label{eq:2.2}\\
 \rho_i&\le C_M|y_i| &&\text{if } u_i\le M.\label{eq:2.3}
\end{align}
Indeed, at an active lag with $y_i\ne0$, centering the disk coordinates first at zero and
then at $y_i$ gives
\[
 \frac{|y_i|}{R_{m+i}}\le\frac{e^{-u_i}}{(1-e^{-u_i})^2}
 =\frac{1}{4\sinh^2(u_i/2)},\qquad
 \frac{|y_i|}{\rho_i}\ge\frac{e^{-u_i}}{(1+e^{-u_i})^2}.
\]
Use $2\sinh(u_i/2)\ge u_i$ in the first inequality. At an inactive
lag $u_i=0$ and $\rho_i\le4|y_i|$ since $U_i$ omits zero.

Choose a conformal isomorphism $\chi_i\colon\D\to U_i$ with $\chi_i(0)=y_i$ and set
\[
 \Psi_{j,i}=\chi_i^{-1}f^{j-i}\chi_j\qquad(j\ge i).
\]
We use the hyperbolic density of curvature $-1$, so $\rho_U(z)=2/\rad(U,z)$. Here $\rho_U$ is a density, whereas $\rho_i$ is a conformal radius. The superscript
$\#$ denotes the modulus of the hyperbolic derivative. For $i<q$ we have
\begin{equation}\label{eq:2.4}
 \Psi_{i+1,i}^{\#}(0)=\frac{|f'(y_{i+1})|\rho_{i+1}}{\rho_i}=B(u_i).
\end{equation}
At an inactive lag the map is a conformal isomorphism.
At an active lag take a separate target coordinate centered at
the omitted value. In this coordinate the covering is equivalent
to the exponential from a half-plane onto the punctured disk.
Lemma~\ref{com:loss} gives $B(u_i)$, with loss $H(u_i)$.

The calculation also applies when the marked point moves. For $z$ in the $j$th source disk
replace $u_i$ by
\[
 u_i(z)=G_{U_i}(0,f^{j-i}\chi_j(z))\qquad(i<j).
\]
This function is nonnegative and harmonic, since positive iterates omit zero.

We need two comparisons. One measures the change in height when a piece shrinks. The other
measures how much of the Green function remains after we single out one lift under a
punctured covering.

\begin{lemma}[Inclusion and lifting]\label{thm:2.2}
Let $V\subset U$ be proper simply connected domains, and take $z\in V\setminus\{0\}$. Put
$u=G_V(0,z)$, $v=G_U(0,z)$ and $s=\rad(V,z)/\rad(U,z)$. Then
\begin{equation}\label{eq:2.5}
 \sinh^2(u/2)\le s\sinh^2(v/2).
\end{equation}
For two nested systems of pieces along the same orbit, let $u_i,v_i,s_i$ be these quantities
at $y_i$, with the inner domain first. For $i<q$,
\begin{equation}\label{eq:2.6}
 \log(s_{i+1}/s_i)=H(v_i)-H(u_i),\qquad
 s_{i+1}-s_i\ge c_M(1-s_i)u_i^2\quad(v_i\le M).
\end{equation}

Next let $F\colon V\to U\setminus\{0\}$ be a universal covering, where $0\in U$ and $V,U$ are
proper simply connected domains, without any nesting assumption. For $x,y\in V$ put
$u=G_U(0,Fx)$ and $v=G_U(0,Fy)$. If $u\le M$, then
\begin{equation}\label{eq:2.7}
 G_U(Fx,Fy)=\sum_{Fy'=Fy}G_V(x,y')
 \ge G_V(x,y)+c_Mu\min(v,1),
\end{equation}
where only $y'\in V$ are counted. We interpret the Green function identity and inequality in
the extended nonnegative reals.
\end{lemma}

In disk coordinates the inclusion fixes zero. For the covering,
the Green function downstairs sums over lifts, and omitting all
but one lift leaves a positive remainder. See Appendix~\ref{app:867}.
\stage{Accumulating the gain in conformal radius}
We record how \eqref{eq:2.6} will be used. In comparing nested
pieces it is convenient to follow the deficit $1-s_i$ in the
ratio of the radii. When $v_j\le M$ for $a\le j<b$, we have
\[
 1-s_b\le (1-s_a)
          \exp\left(-c_M\sum_{j=a}^{b-1}u_j^2\right).
\]
Indeed, \eqref{eq:2.6} bounds each new deficit by the previous
one times $1-c_Mu_j^2\le e^{-c_Mu_j^2}$, with $c_M$ decreased
if needed. Thus positive energy bounded away from zero gives a
positive lower bound for the ratio of radii. Divergent energy
makes the ratio tend to one. We use these two consequences in
Sections~\ref{sec:4}, \ref{sec:10} and~\ref{sec:11}.
\par\Needspace{4.5\baselineskip}
\subsection{Two terminal coordinates and their widths}\label{sub:2.3}

The product of the one-step hyperbolic derivatives controls the
size of a disk about $y_0$ on which the inverse branch taking $y_0$
to $y_i$ is defined. We distinguish two cases according to the
behavior of $u_0$. In the first case we estimate the last exponential
step separately. We call the corresponding quantities $W_i$ the
\emph{widths} of the inverse branches.

Suppose first that $y_0\in V_m$, $y_0\ne0$ and $T=u_0\to\infty$.
We use the relative increment $v=(z-y_0)/y_0$, so that
$z=\tau(v)=y_0(1+v)$. Put
\[
 W_i=T\prod_{0<j<i}B(u_j)\quad(1\le i\le q),\qquad
 L_i=f^{i-1}\chi_i-y_1,\qquad f^i\chi_i=y_0e^{L_i}.
\]
When $u_0$ is uniformly bounded, we use the increment $v=z-y_0$
and put
\[
 W_i=\rho_0\prod_{0\le j<i}B(u_j)\quad(0\le i\le q),\qquad
 L_i=f^i\chi_i-y_0,\qquad \tau(v)=y_0+v .
\]
For $v=(z-y_0)/y_0$ a disk centered at zero of radius greater than $1$
contains $-1$, where $y_0(1+v)=0$. We therefore cap the relative
inverse radius at one and use the full width for the logarithmic lift.
In both cases the widths are nonincreasing and $W_{i+1}/W_i=B(u_i)$ for consecutive positive lags.

\begin{lemma}[Inverse disks at a prescribed lag]\label{thm:2.3}
Assume $u_j\le M$ for $1\le j<i$. In the case of bounded $u_0$
assume also $u_0\le M$. When $u_0\to\infty$, let
$\phi\colon\D\to V_m$ be a conformal isomorphism with $\phi(0)=0$, and put
$p=\phi^{-1}(y_0)$. Then
\begin{equation}\label{eq:2.8}
 |L_i'(0)|=2\left|\frac{p\phi'(p)}{\phi(p)}\right|W_i=(2+O(e^{-T}))W_i.
\end{equation}
If $u_0\le M$, then $|L_i'(0)|=W_i$. On each compact set $K\Subset\D$, the maps $L_i$ have a
uniform radius of local univalence, $|L_i'|\asymp_{K,M}W_i$ and $|L_i|\lesssim_{K,M}W_i$. For
some $c=c(M)>0$ there are univalent inverse branches $h_i$ such that
\begin{equation}\label{eq:2.9}
 h_i(0)=y_i,\quad h_i(\D_{c\min(1,W_i)})\subset U_i,\quad
 f^ih_i(v)=\tau(v),\quad |h_i'(0)|\asymp_M\rho_i/W_i .
\end{equation}
When $u_0\le M$, we may take radius $cW_i$. When $u_0\to\infty$, using $\tau(v)=y_0e^v$
gives a univalent lift $h_i$ for $i\ge1$ on a disk of radius $cW_i$ with the same derivative
estimate. Set $h_0=\tau$. On the common disks of definition we have $f^{i-j}h_i=h_j$ for
$0\le j\le i$.
\end{lemma}

The derivative product normalizes the map on the source disk.
Distortion on a smaller disk then gives both the inverse radius
and the derivative estimate (Appendix~\ref{app:962}).

In the two affine coordinates we shall write
\[
 H_i=\tau^{-1}h_i,\qquad A_i=\tau^{-1}f^i\tau .
\]
Thus $H_0=\id$ and $A_iH_i=\id$. The subscript distinguishes $H_i$ from the real function $H(u)$.

Only the positive lags enter the following identity. In either coordinate,
for $1\le a\le\ell<q$,
\[
 \log(W_a/W_{\ell+1})=\sum_{i=a}^{\ell} H(u_i)
              \asymp_M\sum_{i=a}^{\ell}u_i^2
              \qquad(0\le u_i\le M).
\]
In particular, if the largest height tends to zero, a decrease in
width by a factor of two corresponds to a sum of squared heights
of $6\log 2+o(1)$.

\headingroom
\section{Weighted area and the cost of changing the domain}\label{sec:3}
\running{VARIATION OF THE GREEN FUNCTION}
To estimate the sum in Section~\ref{sec:2} we first consider
intervals on which returns at distinct times are separated in the
hyperbolic metric. A weighted area estimate suffices in this case.
When the separation condition fails, we compare the orbit with
a translate of itself in time. The two points then lie in nested
domains. Sections~\ref{sub:3.2} and~\ref{sub:3.3} estimate the change
in the Green function as the domain varies with the point fixed.

Throughout, the hyperbolic metric has curvature $-1$ and the Green function is positive.
Denote hyperbolic distance in a proper simply connected plane domain $U$ by $d_U$. For $x\ne
z$ we have
\[
 d_U(x,z)=\ell(G_U(x,z)),\qquad \ell(h)=\log\coth(h/2)\quad(h>0).
\]
The function $\ell$ is strictly decreasing and is its own inverse. These formulas follow by
sending $x$ to the disk center.

\par\Needspace{4.5\baselineskip}
\subsection{A weighted area estimate for punctured coverings}\label{sub:3.1}

Ye \cite[Sections~2--4]{YeHyperbolicArea} uses hyperbolic area in
punctured domains to exclude wandering domains under hypotheses on
the singular set. Related estimates enter the proofs of the absence
of bounded-orbit wandering domains in
\cite{DrachPardoSimonUcakar,ProchorovRempeWaterman}.
Drach \cite[Theorem~1]{DrachCovering} uses hyperbolic area to extend
the Kahn--Lyubich covering lemma \cite{KahnLyubichQA} to maps of
possibly infinite degree, assuming proper restrictions to two nested
disks and a bound on the local degree. Here the multiplicity to be
estimated counts visits of an orbit to a disk at comparable
conformal radii (Definition~\ref{thm:4.1}).

The error in transporting area through a covering must tend to zero with the height of the
marked point. We weight hyperbolic area by a power of the Green function with pole at that
point. The power must exceed one to give finite mass. Taking it smaller than two will allow
us to estimate the sum of the squared heights.

\begin{lemma}[Separated returns]\label{thm:3.1}
Fix $1<p<2$. There are constants $\eps_p>0$ and $C_p<\infty$ with the following property for
every base depth $m$, every admissible orbit segment and every integer interval
$[a,b]\subset[0,q]$. Suppose $y_i\ne0$ on this interval and, for each pair of active lags
$a\le i<j\le b$,
\begin{equation}\label{eq:3.1}
 G_{U_i}(0,a_{j-i})\le\eps_p .
\end{equation}
Then
\begin{equation}\label{eq:3.2}
 \sum_{i=a}^b\min(u_i^p,1)\le C_p .
\end{equation}
If also $u_i\le M$, then $\sum_{i=a}^b u_i^p\le C_p\max(1,M^p)$. In particular, if
$\delta=\max_{a\le i\le b}u_i\le1$, then $\sum_{i=a}^b u_i^2\le C_p\delta^{2-p}$.
\end{lemma}

Give the hyperbolic area element a weight peaked at the mark.
Under the covering we compare that weight with the sum over the
logarithmic lifts. The error at height $u$ is $O(u^p)$ for
$1<p<2$. Summing the transport inequalities and using disjoint
balls at separated visits gives the bound in Appendix~\ref{app:1065}.

\par\Needspace{4.5\baselineskip}
\subsection{Variation of the Green function along a Loewner chain}\label{sub:3.2}

To compare heights in different domains, we use the decrease in the logarithm of the conformal radius
as the time variable in a decreasing Loewner chain.

The two-point identity below is the Loewner--Kufarev form of Hadamard's variation
formula. See Viklund and Wang \cite[Lemma~3.1]{ViklundWang} and, for the relation between the
two variations, Roth and Schippers \cite[Theorem~4]{RothSchippers}. Its regular part on the
diagonal gives the formula for the conformal radius. The normalization
allows one exceptional null set of times for all marked points. We use the
Poisson kernel
\[
 P_z(\xi)=\frac{1-|z|^2}{|\xi-z|^2},\qquad z\in\D,\quad \xi\in\T .
\]
\begin{lemma}[Variation of Green functions and conformal radii]\label{thm:3.2}
Let $\Omega^{(0)}\supseteq\Omega^{(1)}\supseteq\cdots\supseteq\Omega^{(n)}\ni0$ be a finite
chain of proper simply connected plane domains. Put $R=\rad(\Omega^{(0)},0)$,
$K_i=\log(R/\rad(\Omega^{(i)},0))$ and $J=K_n$. There exists a decreasing family of proper
simply connected domains $\Omega_K$, $0\le K\le J$, with
\[
 \Omega_{K_i}=\Omega^{(i)},\qquad \rad(\Omega_K,0)=Re^{-K}.
\]
Let $\phi_K\colon\Omega_K\to\D$ be the Riemann map fixing zero with positive derivative
there. Then $\phi_K^{-1}$ is Lipschitz in $K$ uniformly on compact subsets of the disk. There
is a weakly measurable family of probability measures $\nu_K$ on the circle with the
following property. For $0\le A<B\le J$ and distinct $x,y\in\Omega_B$, put $z_K=\phi_K(x)$
and $w_K=\phi_K(y)$. The functions differentiated below are Lipschitz on $[A,B]$, and almost
everywhere there
\begin{align}
 -\frac{\mathrm d}{\mathrm dK}G_{\Omega_K}(x,y)
 &=\int_{\T}P_{z_K}(\xi)P_{w_K}(\xi)\dd\nu_K(\xi),\label{eq:3.5}\\
 -\frac{\mathrm d}{\mathrm dK}\log\rad(\Omega_K,x)
 &=\int_{\T}P_{z_K}(\xi)^2\dd\nu_K(\xi).\label{eq:3.6}
\end{align}
One may choose the exceptional null set of parameters independently of the marked points. In
particular, for $x=0$ only $P_{w_K}$ occurs in the integrand of \eqref{eq:3.5}.
\end{lemma}

A disk map normalized at zero turns the change of domain into
a change of boundary data. Differentiating the Green function
pairs two Poisson kernels against the same measure. The diagonal
gives the variation of the conformal radius (Appendix~\ref{app:1221}).

\par\Needspace{4.5\baselineskip}
\subsection{Exterior truncation and an area bound in each direction}\label{sub:3.3}

Cut each domain off at the circle of radius $r_*/2$ and retain the component containing zero,
denoted by $\operatorname{cc}_0$. We compare the loss of conformal radius under this
truncation with the area removed in disk coordinates. The comparison must hold in individual
directions, since the driving measure $\nu_K$ may have atoms.

In disk coordinates let $\xi$ be a boundary direction.
The fractional Green function loss $A_K(\xi)$ introduced below
has a small average. In directions where this loss is small it
also bounds the weighted area needed to count the marked points.
\begin{lemma}[Directional loss under truncation]\label{thm:3.3}
Use the nested domains and measures of Lemma~\ref{thm:3.2}. For $r_*>0$ put
\[
 C_K=\operatorname{cc}_0\bigl(\Omega_K\cap D(0,r_*/2)\bigr),\qquad
 D_K=\phi_K(C_K),\qquad L(K)=\log\frac{\rad(\Omega_K,0)}{\rad(C_K,0)} .
\]
The chosen components of the intersections are simply connected. The function $L$ is
nonnegative, nonincreasing and $1$-Lipschitz, and $L(0)\le CR/r_*$, where
$R=\rad(\Omega_0,0)$ and $C$ is absolute. There is a jointly Borel measurable function
$A_K(\xi)\in[0,1]$ such that for almost every $K$,
\begin{equation}\label{eq:3.7}
 \int_{\T}A_K(\xi)\dd\nu_K(\xi)\le-L'(K).
\end{equation}
For every $K,\xi$ with $A_K(\xi)\le1/2$ we have
\begin{equation}\label{eq:3.8}
 \int_{\D\setminus D_K}\frac{\dd A(z)}{|z-\xi|^2}
 \le \pi\log\frac{1}{1-A_K(\xi)}
 \le 2\pi(\log 2)\,A_K(\xi).
\end{equation}

Given $M>0$, there exist $\rho_0(M)>0$ and $C(M)<\infty$ with the following property. Take
finitely many points $x_i\in\Omega_K$ with $|x_i|\ge r_*$ and $g_i=G_{\Omega_K}(0,x_i)\le M$.
Suppose their hyperbolic balls of radius $\rho$ have multiplicity at most $N$, where
$0<\rho\le\rho_0(M)$. Write $z_i=\phi_K(x_i)$. If $A_K(\xi)\le1/2$, then
\begin{equation}\label{eq:3.9}
 \sum_i g_iP_{z_i}(\xi)\le C(M)N\rho^{-2}A_K(\xi).
\end{equation}
Integrating \eqref{eq:3.7} gives $\int A_K(\xi)\dd\omega(K,\xi)\le L(0)$ and
$\omega\{(K,\xi):A_K(\xi)>1/2\}\le2L(0)$.
\end{lemma}

Truncation measures the part of the Green function contributed by
paths reaching the outer region. Its total cost telescopes as the
piece shrinks. We need the estimate in each direction because the
driving measure can charge one direction. Appendix~\ref{app:1359} proves the pointwise
bound before integration.


\headingroom
\section{The exponential energy estimate on long orbit segments}\label{sec:4}
\running{EXPONENTIAL ENERGY}
The main estimate of this section is Corollary~\ref{thm:4.3}.
If the orbit stays outside $D(0,r_*)$ and the central conformal
radius is small compared with $r_*$, a bound on the number of visits
at comparable scales gives a bound on the sum of the squared heights.
The latter bound is independent of the length of the orbit segment.

Fix an admissible orbit segment $f(y_{t+1})=y_t$ with base depth $m$. Consider only the lags
in $[a,\ell]$, where $1\le a\le\ell\le q$. As before, $U_t=P_{m+t}(y_t)$,
$u_t=G_{U_t}(0,y_t)$ and $\rho_t=\rad(U_t,y_t)$. Suppose $|y_t|\ge r_*>0$ throughout the
interval. Write
\[
 E=\sum_{t=a}^{\ell}u_t^2,\qquad \delta=\max_{a\le t\le\ell}u_t,\qquad
 J=\log\frac{R_{m+a}}{R_{m+\ell}},\qquad
 \sigma=\delta+\min\left\{J,\frac{R_{m+a}}{r_*}\right\}.
\]
We call $E$ the energy of the interval $[a,\ell]$.
\begin{definition}\label{thm:4.1}
Given $\eta>0$ and $M\ge1$, we say that $[a,\ell]$ satisfies the \emph{multiplicity bound on
short intervals} if, for every integer subinterval $[a',\ell']\subset[a,\ell]$ with
$\ell'\le(1+\eta)a'$, every $z\in\C$ and every $\rho>0$,
\begin{equation}\label{eq:4.1}
 \#\{t\in[a',\ell']:0\in U_t,\ |y_t-z|\le10\rho,\ \rho\le\rho_t\le2\rho\}\le M .
\end{equation}
We count lags, including distinct lags with the same marked point.
\end{definition}

For instance, if the disks $D(y_t,c\rho_t)$ at active lags are pairwise disjoint for some
fixed $c>0$, area comparison gives \eqref{eq:4.1}. Replacing the $\rho_t$ by comparable
scales or $10$ by another positive constant affects only the multiplicity constant. Indeed,
the resulting range of $\rho_t$ lies in a bounded number of dyadic intervals. At each scale a
bounded number of disks of the corresponding size covers the possible centers.

\begin{theorem}[Energy for small variation of the conformal radius]\label{thm:4.2}
There is an absolute $j_0>0$ such that the following holds for every $E_0\ge1$, $\eta>0$ and
$M\ge1$. If $[a,\ell]$ satisfies Definition~\ref{thm:4.1} and $J\le j_0$, $E\le E_0$, then
\begin{equation}\label{eq:4.2}
 E\le C\sigma^{1/200}.
\end{equation}
The constant $C$ depends only on $E_0,\eta,M$ and the constants in the preceding estimates.
In particular it is independent of $r_*$, the orbit, the depth and the interval length.
\end{theorem}

\begin{corollary}[Energy on an arbitrary interval]\label{thm:4.3}
Fix $\eta>0$ and $M\ge1$. Under the same multiplicity bound, if $R_{m+a}/r_*$ is sufficiently
small, then
\begin{equation}\label{eq:4.3}
 \sum_{t=a}^{\ell}u_t^2\le C\left(\frac{R_{m+a}}{r_*}\right)^{1/400}.
\end{equation}
This holds for arbitrary $J$ without an a priori bound on $E$. The threshold and the constant
depend only on $\eta,M$ and the constants in the preceding estimates.
\end{corollary}

We shall use the corollary mostly by contraposition. When the
energy stays positive as $R_{m+a}/r_*\to0$, we can find as many
visits as we wish at comparable scales in a short interval.
The exponent in \eqref{eq:4.3} also lets us sum over successive
ranges of conformal radii.

\stage{Why a return bounds the energy}
Suppose the energy is large. Section~\ref{sub:4.1} gives a
return of zero at time $T$. Starting from a single visit we
compare the visits $T,2T,\ldots$ steps earlier. We want to put a
disk about each of them in the \emph{same} puzzle piece.
The energy after the starting visit keeps the shifted centers
away from the boundary. The energy before that visit bounds the
loss in the conformal radii when we measure them in the common piece.

A single shift moves a mark and changes its domain. To estimate
the second effect, keep the mark fixed and integrate the variation
of the Green function. For the first, compare the angular positions
and sum by parts. The resulting error is small enough to repeat the
shift more often than the available area permits.

\par\Needspace{4.5\baselineskip}
\subsection{A return time and the spacing of active lags}\label{sub:4.1}

We will use the following observation twice. Here the energy of a
short block will be small. In Section~\ref{sec:10} it will suffice
that this energy be bounded.

\begin{lemma}[Spacing of visits to the central pieces]\label{thm:4.4}
Let $\eps$ be the threshold in Lemma~\ref{thm:3.1} for the exponent
$3/2$. Put
\[
 T=\min\{t\ge1:G_{V_{m+a}}(0,a_t)\ge\eps\},\qquad \min\varnothing=\infty .
\]
Suppose $J\le j_0$ for a sufficiently small absolute $j_0>0$.
If $\delta\le M_0$, then for every nonempty interval $I_0\subset[a,\ell]$
of at most $T$ consecutive lags,
\begin{equation}\label{eq:4.4}
 \sum_{i\in I_0}u_i^2\le C(M_0)\left(\max_{i\in I_0}u_i\right)^{1/2}.
\end{equation}
If $T<\infty$, then $G_{V_{m+\ell}}(0,a_T)\ge\eps/2$. In particular
an active lag $s\in[a+T,\ell]$ has $s-T$ active and $U_s\subset U_{s-T}$.
\end{lemma}

\begin{proof}
For active $i<j$ in $I_0$, domain monotonicity gives
$G_{U_i}(0,a_{j-i})\le G_{V_{m+a}}(0,a_{j-i})<\eps$.
Lemma~\ref{thm:3.1} bounds $\sum_{I_0}u_i^{3/2}$, proving
\eqref{eq:4.4}. In disk coordinates normalized at zero with
positive derivative, the inclusion $V_{m+\ell}\hookrightarrow V_{m+a}$
fixes zero and has derivative $e^{-J}$. As $J\to0$ it tends to the
identity by Schwarz's lemma. Its image of $\D_{e^{-\eps/2}}$ therefore
contains $\overline{\D}_{e^{-\eps}}$ for $J\le j_0$. This gives the
claimed height of $a_T$. For active $s$ we have $a_T\in U_{s-T}$ by
projection, and $a_T\in V_{m+\ell}\subset V_{m+s-T}$. The two pieces
of depth $m+s-T$ thus agree.
\end{proof}

Take the middle third of the interval in cumulative squared height.
Each admissible shift removes a negligible fraction of this third.
After summation the original and shifted heights still have a large
scalar product. This places all the shifted marks in one disk with
enough area around each to contradict the short-interval bound.
The estimates in Appendix~\ref{app:1641} quantify the number of shifts.

\begin{proof}[Proof of Corollary~\ref{thm:4.3}]
Write $s=R_{m+a}/r_*$. By \eqref{eq:2.2} we have
$u_t^2\le R_{m+t}/r_*$ at every lag under consideration.
First suppose $E\le2$ and $s\le1$. Group the lags according to
\[
 nj_0\le\log(R_{m+a}/R_{m+t})<(n+1)j_0,\qquad n=0,1,\ldots,
\]
omitting empty groups. Since $R_{m+t}$ is nonincreasing, each group is an interval on which
the logarithmic radius drops by at most $j_0$, even if one step skips several groups. In
group $n$ the maximum height is at most $\sqrt{s e^{-nj_0}}$, and the initial conformal
radius divided by $r_*$ is at most $s e^{-nj_0}$. Thus $\sigma$ for this interval is at most
$2\sqrt{s e^{-nj_0}}$. The multiplicity bound passes to subintervals.
Write $\gamma$ for the exponent in \eqref{eq:4.2}.
Applying Theorem~\ref{thm:4.2} to each group with $E_0=2$ gives
\[
 E\le C\sum_{n\ge0}(s e^{-nj_0})^{\gamma/2}\le C's^{\gamma/2}.
\]
Passing from radius to height halves the exponent. The stated
$\gamma=1/200$ gives $1/400$. Appendix~C proves the stronger
bound with $\gamma=1/32$, which gives $1/64$ here.

To remove the energy bound, suppose $E\ge1$ and take the shortest
initial interval starting at $a$ with energy at least one.
Each step adds at most $s$, so its energy is at most $1+s\le2$.
The preceding estimate would give $1\le C's^{\gamma/2}$, impossible
for sufficiently small $s$. Thus the estimate applies to the whole interval.
\end{proof}


\headingroom
\section{Energy loss forces two visits on the same inverse branch}\label{sec:5}
\running{ENERGY LOSS AND RETURNS}

We apply Corollary~\ref{thm:4.3} by contraposition. Consider a
range $c_1e\le W_i\le c_2e$ of widths, with $c_1,c_2$ fixed.
If $R_{m+a}/r_*\to0$ and the sum of the squared heights stays
bounded away from zero, the multiplicities in \eqref{eq:4.1}
cannot remain bounded. This gives many marked points in the same
disk with comparable conformal radii. Compactness then gives two
inverse branches that are close after normalization. Their time
difference yields an exact identity for all intervening pullbacks.

We use either of the affine terminal coordinates of Section~\ref{sub:2.3}.
Consider a sequence of admissible finite orbit segments. On each segment suppose that
$u_j\le M$ for $1\le j<q$. We assume either $u_0\le M$ or $u_0\to\infty$. The results below hold both for ordinary limits and for limits
along a fixed ultrafilter.

\begin{lemma}[A short shift and an exact identity]\label{thm:5.1}
Let $[a,\ell]\subset[1,q]$ be an integer interval, and take $r_*>0$ and
$0<e\le C_0$. All these data may vary with the segment. Suppose that
\begin{equation}\label{eq:5.1}
 |y_i|\ge r_*,\qquad c_1e\le W_i\le c_2e\quad(a\le i\le\ell),\qquad
 \frac{R_{m+a}}{r_*}\longrightarrow0,\qquad
 \sum_{i=a}^{\ell}u_i^2\ge c_3>0
\end{equation}
for fixed positive $c_1,c_2,c_3$. There are two active lags $I,I+D$ in
this interval with $0<D=o(I)$, and a constant $c>0$ depending only on the
uniform bounds, such that
\begin{align}
 H_D(ez)/e&\longrightarrow z &&\text{locally uniformly on }\D_c,
    \label{eq:5.2}\\
 h_{k+D}(v)&=h_k(H_D(v)) &&(0\le k\le I,\ |v|<ce).
    \label{eq:5.3}
\end{align}
In particular $p(m+I+D)\le D$, and $A_D(ez)/e\to z$ on a fixed small disk
about zero.
\end{lemma}

\begin{proof}
Apply Theorem~\ref{com:repeat} with origin $A=0$ and let $S$ be the set of active lags in $[a,\ell]$. For each fixed $\eta>0$ the maximum
count in \eqref{eq:4.1} tends to infinity. Otherwise
Corollary~\ref{thm:4.3} would contradict \eqref{eq:5.1} along
a subsequence. Lemma~\ref{thm:2.3} supplies coherent branches
$h_0=\tau$, $f^{j-k}h_j=h_k$ for $0\le k\le j\le\ell$ on a disk
of radius $r\asymp e$ since $W_k\ge W_\ell$ for
$1\le k\le\ell$. In the case $u_0\to\infty$ use
$\min(1,W_\ell)/e\ge\min(1/C_0,c_1)$ in \eqref{eq:2.9}.
For $i\in S$, $e|h_i'(0)|\asymp e\rho_i/W_i\asymp\rho_i$.
Theorem~\ref{com:repeat} gives \eqref{eq:5.2}, \eqref{eq:5.3}
and the assertion about $A_D$. Since both lags are active,
$f^D y_{I+D}=y_I\in V_{m+I}$ gives $p(m+I+D)\le D$.
\end{proof}

There are two uses of the shift identity. To commute two returns in
Lemma~\ref{thm:18.3} we already know the inverse at a shorter lag $d$.
To compare two orbit segments in Lemma~\ref{thm:18.5} we know the short
return for just one of them. The forward iterate is common to both.
Part \textup{(ii)} below lets us identify its inverse on the other
orbit segment. The restriction $d\le D$ is used precisely in this step.

\begin{lemma}[Recognizing a shorter inverse branch]\label{thm:5.2}
With the conclusions of Lemma~\ref{thm:5.1}, take $1\le d<I$. Suppose that
one of the following holds on a fixed disk about zero, with locally uniform
convergence.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H_d(ez)/e\to z$.
\item $d\le D$ and $A_d(ez)/e\to z$.
\end{enumerate}
In either case $H_d(ez)/e\to z$ on a possibly smaller fixed disk,
and eventually $p(m+I)\le d$. More precisely, for some fixed $c'>0$,
\[
 h_{k+d}(v)=h_k(H_d(v))
 \qquad(0\le k\le I-d,\ |v|<c'e).
\]
\end{lemma}

Project the equality at the longer lag to the shorter one.
Local uniqueness of the inverse then identifies the germ. Appendix~\ref{app:2364}
keeps track of the disks on which the projection is valid.

\stage{Crossing an interval of widths}
Suppose the widths decrease from above $c_2e$ to below $c_1e$,
where $0<c_1<c_2$. Assume $|y_i|\ge r_*$ and $R_{m+i}/r_*\to0$
from the step preceding entry through the crossing. By \eqref{eq:2.2}
the heights there are uniformly $o(1)$, so successive widths have ratio
$1+o(1)$. In particular some widths belong to $[c_1e,c_2e]$.
Let $[a,\ell]$ consist of the lags $i<q$ with $W_i\in[c_1e,c_2e]$.
Then $W_a=(c_2+o(1))e$ and $W_{\ell+1}=(c_1+o(1))e$. Since
$H(u)=u^2/6+O(u^4)$,
\[
 \left(\tfrac16+o(1)\right)\sum_{i=a}^{\ell}u_i^2
 =\sum_{i=a}^{\ell}H(u_i)=\log\frac{W_a}{W_{\ell+1}}
 =\log(c_2/c_1)+o(1).
\]
Thus the sum is $6\log(c_2/c_1)+o(1)$, as required in \eqref{eq:5.1}.
To check the radius bound one step before entry, it often suffices to
observe that $W_{a-1}\le W_a/B(M)=O(e)$.
If the crossing takes place beyond a depth from which the heights already
tend uniformly to zero, the estimate applies directly.


\headingroom
\topic{The omitted value and the scale of return}
\section{Return annuli and exclusion of the omitted value}\label{sec:6}
\running{RETURN ANNULI AND THE OMITTED VALUE}
We apply Section~\ref{com:cylinder} to $f=f_\lambda$ on $S=\C$
or $S=(0,B)+i\R$, $0<B\le\infty$. The charts $\Pi_n$ of
Definition~\ref{thm:6.1} must omit $0$ on every prescribed
compact rectangle eventually. All positive iterates omit it as
well. The extra condition lets us take a logarithm on each slice.

The overlap test of Lemma~\ref{thm:6.2} applies to consecutive
closest returns in Sections~\ref{sec:7} and~\ref{sec:19}.
Section~\ref{sec:15} obtains the same condition from a group of
automorphisms. We retain the notation $p,q,a,b,T,g,L,H,\Xi_j$,
$\Gamma(x)$ and $D(x)$ of Section~\ref{com:cylinder}. Here $H$
is the circumference, while $H(t)$ denotes the loss at height $t$.

\subsection{Where the inner disk lies}
Univalence on the inner disk follows from Lemma~\ref{thm:6.3}.
To take logarithms we must also exclude zero from its closure.
We use the displacement of the boundary under a positive iterate.
\begin{lemma}[Exclusion of the omitted value]\label{thm:6.4}
If a positive integer $d$, possibly varying with the index, satisfies $M_d\to\id$ locally
uniformly on $S$, or if $S=\C$, then $0\notin\overline{D(x)}$. Under the first condition,
$f^d(z)/z\to1$ uniformly on $\overline{D(x)}$.
\end{lemma}

\begin{proof}
Take $u=d$ under the first condition and $u=p$ under the second. On every slice of the curve,
\[
 \frac{f^u(\Xi_j(Z))}{\Xi_j(Z)}
 =\frac{\Xi_j(M_u(Z))}{\Xi_j(Z)}\longrightarrow1 .
\]
Indeed, in the first case $M_d(Z)-Z\to0$, and the logarithmic derivatives $\Xi_j'/\Xi_j$ are
uniformly bounded on compact sets by the Koebe quarter theorem. In the second case we can apply
the same theorem on disks of arbitrarily large fixed radius. The logarithmic derivatives now
tend uniformly to zero on compact sets, while $M_p(Z)-Z$ stays bounded. In both cases
integration along the segment from $Z$ to $M_u(Z)$ gives the stated convergence uniformly in
$j$.

It follows that $\Gamma(x)$ and $f^u\Gamma(x)$ have the same winding number about zero. The
latter is zero by the argument principle, since $f^u$ has no zeros. As $\Gamma(x)$ itself
avoids zero, we obtain $0\notin\overline{D(x)}$. In the first case the maximum principle
applied to $f^d(z)/z-1$ gives the uniform estimate on the closed inner disk.
\end{proof}


\headingroom

\section{Why orbits carrying the field approach zero}\label{sec:7}
\running{ACCUMULATION AT ZERO}

We say that an orbit accumulates at zero if the lower limit of its modulus
is zero. In view of \eqref{eq:1.1} and the reduction in the nonrecurrent
case, we work under the assumptions that $J(f)=\C$, that $0$ is recurrent,
that all periodic points are repelling, and that $\mu$ is a nonzero
invariant line field.

\begin{proposition}[Accumulation at the omitted value]\label{thm:7.1}
The orbit of almost every point of $\{|\mu|=1\}$ accumulates at zero.
For any fixed closed forward invariant set $\Gamma$ with $0\notin\Gamma$,
these orbits avoid $\Gamma$ and all its pullbacks.
\end{proposition}

An orbit that enters $\Gamma$ stays a positive distance from zero, so it
suffices to prove the first assertion. Suppose it fails. From segments
staying away from zero we construct a compact set $K$ of positive
area with connected complement on which $f$ is bijective. At a
density point of $K$ we rescale two consecutive closest returns.
Their limiting translations are collinear, so the construction in
Section~\ref{com:cylinder} gives an annulus. In the enclosed disk $D$
we choose a point $z$ by maximizing
$\dist(z,\partial D)-|z-x|/2$, where $x$ is the density point.
After rescaling about $z$, the line field forces a half-plane
limit. The maximizing property gives an upper bound for the
distance to the boundary that is impossible in a half-plane.

\par\Needspace{4.5\baselineskip}
\subsection{Inverse radii and returns at small scales}\label{sub:7.1}

By \cite[Corollary~7.1 and Theorem~7.2]{ref6} we may discard the radial
Julia set and the escaping set from the nonzero set of the field, up to
sets of area zero. For related rescaling and escaping-set results see
\cite[Lemma~5.5]{MayerRempe} and \cite[Theorem~1.2]{RempeEscaping}.
We also discard the countably many eventually periodic
points. We use only a sufficient criterion for radiality. Suppose that
for arbitrarily large $j$ the points $f^jx$ lie in a fixed compact set,
and that $f^j$ has an inverse branch taking $f^jx$ to $x$ on a disk of
fixed positive radius centered at $f^jx$. Then $x$ is radial. Indeed,
the disks contain disks about the same centers of a common positive
spherical radius. The branch maps each such spherical disk onto a component
of its preimage. Indeed, its image is open, and continuity of the branch
makes it relatively closed in the component containing $x$.

We record two preliminary facts. First, every open disk contains a point
different from a given nonzero fixed point $p$ that eventually maps to
$p$. Such a fixed point exists by Picard's theorem applied to $ze^{-z}$,
which has an essential singularity at infinity and omits zero near
infinity. Take two distinct preimages of $p$ different from $p$.
If all iterates of the disk missed both points, Montel's theorem would
give normality there, contrary to $J(f)=\C$. In particular, no sequence
of positive iterates can tend locally uniformly to the identity on
any open disk, since at such a preperiodic point the positive iterates
take only finitely many values, all different from that point.

Second, we can choose a closed forward invariant set $\Gamma'$
as in Section~\ref{sub:1.2} in a horizontal strip of fixed width
above any given compact set. For a sufficiently large integer $k>0$ put
\[
 Q=\{z:\Re z\ge1,\ |\Im z-2\pi k|\le2\pi\},\qquad
 L(z)=\log z-\log|\lambda|-i\arg\lambda+2\pi ik ,
\]
using the principal logarithm in the right half-plane and
$|\arg\lambda|\le\pi$. Then $L(Q)\subset Q$ and $|L'|<1/2$ on $Q$, so
$L$ has a fixed point in $Q$. Setting $L(\infty)=\infty$ gives a
continuous extension to $Q\cup\{\infty\}$. Thus
$\Gamma'=\bigcap_{j\ge0}L^j(Q)$ is nonempty and closed, and
$f(\Gamma')\subset\Gamma'$. The set $\Gamma'\cup\{\infty\}$ is connected
as a decreasing intersection of compact connected sets. Each complementary
component is simply connected. By recurrence the orbit of $0$ avoids
$\Gamma'$. At each application of Sections~\ref{sec:2}--\ref{sec:5}
we first fix such a set $\Gamma'$ with the required location.

Write $x_j=f^jx$. Let $s_j(x)$ be the supremum of the radii of open
disks centered at $x_j$ on which $f^j$ has a univalent inverse branch
taking $x_j$ to $x$, truncated above at $1$. Uniqueness glues these
branches on the open disk of radius $s_j(x)$. For each fixed $M<\infty$,
\begin{equation}\label{eq:7.1}
 s_{j+1}(x)\le C_Ms_j(x)\qquad (|x_j|\le M).
\end{equation}
Indeed, for $C_M$ sufficiently large, $f$ maps
$D(x_j,C_M^{-1}s_{j+1})$ univalently into $D(x_{j+1},s_{j+1})$.
Follow this step by the inverse branch on the latter disk.

Suppose that every point of a segment $z,\ldots,\xi=f^nz$ has modulus
at least $\delta>0$, and that the terminal point misses the chosen
set $\Gamma'$. Use the coordinate $\tau(v)=y_0+v$ at base depth $m=0$
and put $y_i=f^{n-i}z$. Since $R_i\le R_0$, the growth theorem bounds
the heights of all active marked points uniformly. Moreover $R_i\to0$
and \eqref{eq:2.2} show that the heights tend uniformly to zero at large
depths. Lemma~\ref{thm:2.3} gives
\begin{equation}\label{eq:7.2}
 s_n(z)\ge\min(1,c_0W_n),\qquad W_0=\rad(P_0(\xi),\xi),\qquad
 W_{i+1}=W_iB(u_i),
\end{equation}
where $c_0>0$ depends only on $\delta$ and $\Gamma'$.

In particular, along any sequence of such segments with
\[
 0<e\le C,\qquad W_0/e\longrightarrow\infty,\qquad W_n\le Ce,
\]
there is a time $1\le d=o(n)$ such that
\begin{equation}\label{eq:7.3}
 \frac{f^d(\xi+ev)-\xi}{e}\longrightarrow v,\qquad
 \frac{h_d(ev)-\xi}{e}\longrightarrow v
\end{equation}
locally uniformly on a fixed disk about zero, with $h_d(0)=f^{n-d}z$.
Indeed, the width ratios are bounded below, so $W_i/e\to\infty$ for
each fixed $i$. Thus the lag just before the crossing of $[2Ce,4Ce]$
tends to infinity, and the heights from that lag on are uniformly
$o(1)$. By the endpoint estimate of Section~\ref{sec:5} the sum of
squared heights over this range of widths tends to $6\log2$. Lemma~\ref{thm:5.1}
with $r_*=\delta$ gives \eqref{eq:7.3} and $d=o(I)$ with $I\le n$.
If instead we know $s_n(z)\to0$ and $s_n(z)=O(e)$, then \eqref{eq:7.2}
gives the required $W_n=O(e)$.

\par\Needspace{4.5\baselineskip}
\subsection{Limits of endpoints of orbit segments}\label{sub:7.2}

We first allow the initial point to vary. This gives a closed set
on which we can prove injectivity before choosing a recurrent orbit.
Fix $0<c<1/4$. Let $\mathcal L_c$ be the set of all $w\in\C$ for
which there exist points $z$ and times $n$ satisfying
\begin{equation}\label{eq:7.4}
 n\longrightarrow\infty,\qquad
 \liminf\min_{0\le j\le n}|f^jz|\ge c,\qquad
 s_n(z)\longrightarrow0,\qquad f^nz\longrightarrow w.
\end{equation}
The starting point $z$ may vary. The set $\mathcal L_c$ is closed.
Indeed, for a sequence $w_j\to w$ in $\mathcal L_c$, take a segment of
length at least $j$ ending within $1/j$ of $w_j$, with minimum modulus
at least $c-1/j$ and inverse radius at most $1/j$. These segments realize
$w$. Also $\mathcal L_c\subset\{|w|\ge c\}$. For each sequence in \eqref{eq:7.4}
we can eventually take $\delta=c/2$.

Take $w\in\mathcal L_c$ and fix a set $\Gamma'$ as above disjoint from a neighborhood
of $w$. Given any $e\downarrow0$, select segments in \eqref{eq:7.4}
with $|\xi-w|=o(e)$ and $s_n(z)=o(e)$. Now $W_0$ is bounded below by a
positive constant, so \eqref{eq:7.3} applies. Recenter the first limit
at $w$ and use Cauchy's formula and the second limit to obtain
\begin{equation}\label{eq:7.5}
 f^dw=w+o(e),\qquad (f^d)'(w)\longrightarrow1,\qquad
 f^{n-d}z\longrightarrow w .
\end{equation}
As $d\ge1$, we have $f^{n-d+1}z\to f(w)$ with $n-d+1\le n$, so
$|f(w)|\ge c$. Appending one step preserves the bound on the minimum
in \eqref{eq:7.4}, and the new inverse radii still tend to zero by
\eqref{eq:7.1}. Thus $f(\mathcal L_c)\subset\mathcal L_c$.
No $w\in\mathcal L_c$ is periodic. Otherwise \eqref{eq:7.5} would
force $d$ to be a multiple of its period, whereas the multiplier of
a repelling cycle has modulus greater than one. Thus $d\to\infty$
in \eqref{eq:7.5} and every $w\in\mathcal L_c$ is recurrent.

\stage{Boundedness}
We transfer the return in \eqref{eq:7.3} from a point of large modulus
to a fixed disk in a bounded part of the plane.
Every $w\in\mathcal L_c$ has a forward iterate of modulus at most $2$,
by \eqref{eq:7.5} and $|(f^d)'(w)|=\prod_{j=1}^d|f^jw|$.
If $\mathcal L_c$ were unbounded, start with points in it of modulus
tending to infinity. Stop each orbit when its modulus is first at most
$2$, and take a point $p$ of maximal modulus on the resulting segment.
By forward invariance $p\in\mathcal L_c$. Write $\ell>0$ for the
remaining time and $\zeta=f^\ell p$. Then
\[
 |p|\to\infty,\qquad |f(p)|\le |p|,\qquad
 |f^jp|>2\quad(0\le j<\ell),\qquad c\le|\zeta|\le2.
\]
As $\log(c/|\lambda|)\le\Re p\le\log(|p|/|\lambda|)$, it follows that
$|\Im p|\to\infty$. Pass to a subsequence with $\zeta\to\zeta_*\in J(f)$.

There is a univalent inverse branch $g$ of $f^\ell$ on a disk
of fixed radius about $\zeta$, with $g(\zeta)=p$. Indeed,
$|\zeta|\ge c$ allows us to take the first logarithm on a disk
so small that its image has radius less than one about the next
center. Each remaining center has modulus greater than two.
On its unit disk the derivative of a logarithm has modulus less
than one, so the same radius works at every remaining step. Set
\[
 e=|g'(\zeta)|\le1/c,\qquad B(v)=\frac{g(\zeta+v)-p}{e}.
\]
Then $B$ is univalent on a fixed disk with $B(0)=0$ and $|B'(0)|=1$.

Fix one such $\Gamma'$ for the whole sequence. Since $p\in\mathcal L_c$, we can choose an
approximating segment in \eqref{eq:7.4} for each $p$ so that its terminal
point $\xi$ satisfies $|\xi-p|=o(e)$, while $s_n(z)=o(e)$ and $n\to\infty$.
Require also that the modulus along the segment be at least $c/2$.
Since $|\Im\xi|\to\infty$ and the imaginary part on $\Gamma'$ is bounded,
$W_0\to\infty$. By \eqref{eq:7.3} there is a positive time $D$ such that
$A(v)=(f^D(p+ev)-p)/e\to v$ on a fixed small disk. On a smaller fixed
disk commutation of $f^D$ and $f^\ell$ gives
\[
 f^D(\zeta+v)=f^\ell\bigl(p+eA(B(v))\bigr)
             =\zeta+B^{-1}A(B(v))=\zeta+v+o(1).
\]
Indeed, the quarter and growth theorems allow us to choose the smaller
disk so that its image under $B$ lies in the disk of convergence for $A$
and in the concentric half of a fixed disk covered by all the maps $B$.
On a slightly larger disk than this half-disk the derivatives of $B^{-1}$
are uniformly bounded. We thus have positive iterates converging to the
identity on a fixed neighborhood of $\zeta_*$, a contradiction.
This proves that $\mathcal L_c$ is bounded and hence compact.
Recurrence now gives $f(\mathcal L_c)=\mathcal L_c$ by taking a convergent
subsequence of $f^{d-1}w$ in \eqref{eq:7.5}.

\stage{Injectivity}
Here we need both limits in \eqref{eq:7.3} to identify the last
inverse step of two segments with the same terminal limit.
Suppose $u,u'\in\mathcal L_c$ and $f(u)=f(u')=w$. Appending one step
as above to sequences approximating $u,u'$ gives two sequences in
\eqref{eq:7.4} with terminal limit $w$ and penultimate points tending to
$u,u'$ respectively. Fix a set $\Gamma'$ disjoint from a neighborhood of $w$. At the
same scale $e\downarrow0$ select the two segments so that their terminal
points are within $o(e)$ of $w$ and their inverse radii are $o(e)$.
Apply \eqref{eq:7.3} to both and, after passage to a subsequence and
interchanging the segments if necessary, write the times as $d\le D$.
Denote the inverse branches in the dynamical plane by $J_d,J_D$,
where $J_s(z')=h_s(z'-\xi)$ for the segment with terminal point $\xi$
and time $s$. In the common coordinate centered at $w$ with scale $e$,
both forward maps and both inverse branches tend to the identity on a
fixed small disk.

By the local inversion argument in Lemma~\ref{thm:5.2}, commutation
of the forward maps gives $J_dJ_D=J_DJ_d$ on a smaller common disk. Hence
\[
 f^d J_DJ_d=f^dJ_dJ_D=J_D,\qquad J_d=f^{D-d}J_D ,
\]
where the second identity follows by applying $f^{D-d}$ to the first.
Applying $f^{d-1}$ now gives
\[
 f^{d-1}J_d=f^{D-1}J_D .
\]
Both sides are one-step inverse branches of $f$. Their values at the
respective terminal points tend to $u,u'$. Their common derivative
$1/z'$ is uniformly bounded near $w$, so evaluation at $w$ gives
$u=u'$. It follows that $f$ is injective on $\mathcal L_c$, and hence on
some bounded open neighborhood $U$ of this set. Otherwise there would
be pairs of distinct points with equal images approaching the compact
set. Their subsequential limits would coincide, contradicting local
univalence.

\par\Needspace{4.5\baselineskip}
\subsection{Recurrence in both directions on a set of positive area}\label{sub:7.3}

We need returns in both directions. We first show that almost
every orbit under consideration eventually stays in a bounded
open set on which $f$ is injective. A hyperbolic area estimate
then gives forward recurrence. To go backwards we shall pass to
a compact invariant set on which $f$ is bijective.

Suppose the first assertion of Proposition~\ref{thm:7.1} fails. Discarding
zero and the exceptional sets above, we can choose $0<c<1/4$ such that
a positive-area set of points $x$ with $|\mu(x)|=1$ satisfies
$\inf_{j\ge0}|x_j|>4c$ and consists of nonescaping, nonradial points
that are not eventually periodic. Every finite accumulation point of
each of these orbits lies in $\mathcal L_c$. Indeed, along any bounded
subsequence of the orbit we have $s_j(x)\to0$, since otherwise $x$ would
be radial. The orbit itself is bounded. Take a large disk $\D_R$ containing
$\mathcal L_c$. The orbit returns to this disk arbitrarily late. If it
left the disk infinitely often, the first points outside it would lie
in $f(\overline \D_R)\setminus \D_R$ and would have a finite accumulation
point outside $\mathcal L_c$. Thus $\dist(x_j,\mathcal L_c)\to0$.

\stage{A forward invariant set of positive area}
Take a bounded open neighborhood $O$ of $\mathcal L_c$ on which $f$ is
univalent and $|z|>c/2$. These orbits eventually stay in $O$. Group the
points according to the time from which they stay there, choose a group
of positive area and map it forward to that time. It follows that
\[
 B_0=\{z\in O:f^jz\in O\text{ for all }j\ge0\}
\]
meets the nonzero set of the field in positive area. We take the nonzero set completely
invariant after deleting the grand orbits of the null exceptional sets, since
$f$ preserves null sets in both directions.

\stage{Recurrence on an injective set}
We give the short proof of the case of Lim's conservativity theorem
\cite[Theorem~A(1)--(2)]{LimConservativity} needed here. The argument
uses Ye's hyperbolic area comparison \cite[Section~2]{YeHyperbolicArea}.
Let $Y\subset\C=J(f)$ be Borel, with $f(Y)\subset Y$ and $f$ injective
on $Y$. We first show that $\area(Y\setminus f(Y))=0$.

Choose increasing finite unions $\mathcal Z_n$ of repelling cycles, each with
at least two points, whose union is dense in the plane. This is
possible by \cite[Theorem~4]{ref2}. Denote the hyperbolic densities of
$\C\setminus \mathcal Z_n$ and $\C\setminus(\mathcal Z_n\cup\{0\})$ by $\rho_n$ and
$\sigma_n$, respectively. By Gauss--Bonnet the two
areas for curvature $-1$ are $2\pi(|\mathcal Z_n|-1)$ and $2\pi|\mathcal Z_n|$.
The preimage of the second domain lies in the first because
$f(\mathcal Z_n)=\mathcal Z_n$. Since $f$ covers the second domain
from its full preimage, Schwarz--Pick applied to the inclusion gives
$\rho_n\le(\sigma_n\circ f)|f'|$ off the punctures and their preimages.
Injectivity on $Y$ gives
\[
 \int_Y\rho_n^2\dd A\le\int_{f(Y)}\sigma_n^2\dd A
 \le\int_{f(Y)}\rho_n^2\dd A+2\pi .
\]
Both integrals of $\rho_n^2$ are finite. Subtracting gives
$\int_{Y\setminus f(Y)}\rho_n^2\dd A\le2\pi$ for every $n$.
At each $z\notin\bigcup_n\mathcal Z_n$ the densities tend to infinity.
Indeed, for every $\epsilon>0$ choose punctures within $\epsilon/4$
of $z+\epsilon$ and $z-\epsilon$. Comparison with the plane punctured
at these two points gives $\rho_n(z)\ge c/\epsilon$ once both occur,
by translation and rescaling. Fatou's lemma proves the assertion.

For a Borel set $X\subset Y$, apply this assertion to
$\bigcup_{j\ge0}f^j X$. This set is Borel since each iterate is
locally a homeomorphism. We obtain
\[
 \area\Bigl(X\setminus\bigcup_{j\ge1} f^j X\Bigr)=0 .
\]
The points of $X$ that never return to $X$ in positive time also
form a null set. Indeed, apply the same formula to that subset,
which is disjoint from all its positive images. Taking $X=Y\cap V$
for $V$ in a countable base gives forward recurrence almost everywhere
on $Y$. If $f(Y)=Y$, the displayed formula gives backward recurrence
as well. For a nonperiodic point the return times become arbitrarily
large as the neighborhoods shrink.

\stage{The compact invariant set}
Apply forward recurrence to $Y=B_0$. Almost every point of $B_0$
with nonzero field is nonradial, so its inverse radii tend to zero
along its bounded orbit. A returning subsequence in \eqref{eq:7.4}
now places each such point in
\[
 K=\mathcal L_{c/2}.
\]
Thus $K$ meets the nonzero set of the field in positive area.
We know that $f(K)=K$, that $K$
has no periodic points and that $f$ is univalent on a bounded open
neighborhood $U$ of $K$. Also $\C\setminus K$ is connected and $K$ has empty interior,
since boundedness of the iterates on any open subset of $K$ or, by
the maximum principle, on a bounded complementary component would
contradict $J(f)=\C$.

Let $g=(f|_U)^{-1}$. Applying the preceding argument with $Y=K$
gives recurrence in both directions almost everywhere. Fix such a
point $x$ that is also a density point of $K$ and a Lebesgue point
of $\mu$ with $|\mu(x)|=1$. We derive a contradiction by comparing
returns of $x$ on two different scales.

\par\Needspace{4.5\baselineskip}
\subsection{Affine limits of rescaled iterates}\label{sub:7.4}

Take scales $e\downarrow0$ and $\eta\in\C$ with $|\eta|=e$, and set
$\tau(z)=x+\eta z$. We use one free ultrafilter for the rest of this section.
We set $g^{-j}=f^j$ for $j>0$. In the following
compositions the intermediate points are confined to $U\cap f(U)$,
so opposite steps can indeed be canceled. Write
\[
 \Phi_j=g^j\tau,\qquad F_j=\tau^{-1}\Phi_j .
\]
Let $\mathcal T_x$ be the set of integer sequences $j$ with the
following properties. On each closed disk about zero, $\Phi_j$
and all intermediate maps are eventually defined. The distance
of their values from $K$ is $o(1)$, uniformly over the disk and
the intermediate times. Finally, $F_j$ converges locally uniformly
on $\C$ to an affine map with nonzero derivative.

The set $\mathcal T_x$ is an additive group, and passage to the
limit defines a homomorphism into the affine group.
Indeed, for inversion choose a disk whose image under the limiting
affine map contains the prescribed compact set in its interior. Local
inversion on this set reverses the intermediate steps. For composition,
the first normalized map sends each compact set into a fixed disk, so
one can apply the second map there and cancel opposite steps.

The slopes of the limiting affine maps are $1$ or $-1$. Indeed, since
$x$ is a Lebesgue point, $\tau^*\mu$ converges in $L^1$ on each fixed
disk to the nonzero constant $\mu(x)\lim(\bar\eta/\eta)$. By $F_j^*(\tau^*\mu)=\tau^*\mu$ and
local change of variables, the limiting affine map preserves this field,
so its slope is real. If its modulus differs from one, choose the map
or its inverse with slope of modulus less than one. It maps a sufficiently
large closed disk about zero strictly into its interior. The maps $F_j$
eventually do the same, and convergence of the derivatives gives a strict
contraction. Iterating such a map makes orbit points of $x$ in $K$ converge
to a periodic point in $K$, a contradiction. As soon as one limit is a
nonzero translation, all the limits are translations by commutation.

\begin{lemma}[Translation limits at separated returns]\label{thm:7.2}
Suppose that a sequence of positive integers $n$ satisfies
\[
 |g^nx-x|=O(e),\qquad |g^jx-x|\ge c_1e\quad(1\le j<n)
\]
for some fixed $c_1>0$. Then $n\in\mathcal T_x$ and the limit of $F_n$ is a translation.
\end{lemma}

\begin{proof}
Choose $\Gamma'$ as in Section~\ref{sub:7.1}, disjoint from $K$. For $y_j=g^jx$, $0\le j\le n$,
use the coordinate $\tau(v)=y_0+v$ at base depth zero. Here $W_0$ is a
fixed positive number and all heights are uniformly bounded. We must
have $W_n/e\to\infty$, since otherwise the second limit in \eqref{eq:7.3}
would give $1\le d<n$ with $|g^dx-x|=o(e)$. Lemma~\ref{thm:2.3}
gives univalent maps $h_j$ on disks of radii $c_0W_j$, with
\[
 |h_j'(0)|W_j=\rho_j\lesssim1\qquad(1\le j\le n)
\]
by \eqref{eq:2.3} and compactness of $K$. Since $W_j\ge W_n$, the growth
theorem gives $h_j(\eta z)-g^jx=o(1)$ uniformly in $j$ on each fixed
closed disk. By the projection identities and injectivity of $f|_U$,
$\Phi_j(z)=h_j(\eta z)$. After normalization
by their own values and derivatives at zero, all these maps tend to the
identity uniformly on each compact subset of the plane. This follows
directly from distortion on expanding disks.

The values $F_n(0)$ are bounded. If $|F_n'(0)|\to0$, then $F_n$ tends to
a constant on every fixed disk and again gives a strict contraction on
a sufficiently large fixed disk. If $|F_n'(0)|\to\infty$, the quarter
and distortion theorems show that the inverse branch tends to zero on
every fixed disk, with the same contradiction. Thus $F_n$ has a
nonconstant affine limit whose slope can only be $1$ or $-1$.

\stage{The sign of the slope}
It remains to exclude slope $-1$. Write $y=g^nx=x+O(e)$.
We have $W_n=\rho_n/|F_n'(0)|\to0$. Indeed $n\to\infty$ by
nonperiodicity, and otherwise the quarter theorem at centers in
$K$ would give a fixed open disk disjoint from $(\Gamma')_j=f^{-j}(\Gamma')$
for arbitrarily large $j$. By nesting all its positive iterates would omit both zero and
a point of $\Gamma'$, contrary to $J(f)=\C$.

At the larger scale $W_n$, \eqref{eq:7.3} gives $1\le d=o(n)$ with
$f^d$ and the inverse branch along the orbit tending to the identity in that scale.
Put $\Delta=f^d-\id$. On a fixed small multiple of the $W_n$-disk
about $x$, $\Delta'=o(1)$, so $\Delta(y)=\Delta(x)+o(e)$.
The branch $h_n$ is univalent on $D(0,c_0W_n)$ and $h_n'(0)\to-1$.
Thus $f^n$ is univalent on a disk about $y$ of radius comparable to
$W_n$, and $(f^n)'=-1+o(1)$ within $o(W_n)$ of $y$. Since
$\Delta(y)=o(W_n)$, commutation gives
\[
 \Delta(x)=f^n(y+\Delta(y))-f^n(y)=(-1+o(1))\Delta(y).
\]
Consequently $\Delta(x)=o(e)$. This inverse branch has derivative
$1+o(1)$ on the same small scale about $x$, and takes $f^dx$ to $x$.
Thus $g^dx=x+o(e)$, contradicting the separation before $n$.
\end{proof}

\par\Needspace{4.5\baselineskip}
\subsection{Collinearity of translation vectors}\label{sub:7.5}

\begin{lemma}[Collinearity]\label{thm:7.3}
Fix $x$, $\tau$ and the ultrafilter as above. The vectors $b\in\C$ for
which $F_j(z)\to z+b$ locally uniformly on $\C$ for some
$j\in\mathcal T_x$ are collinear.
\end{lemma}

Two independent limiting vectors would give two directions
of recurrence on the same rescaled plane. Commutation with a
third return imposes a linear relation on the displacements.
The argument in Appendix~\ref{app:3522} uses the order of return times to rule out
independence.

\par\Needspace{4.5\baselineskip}
\subsection{Consecutive closest returns and the enclosed disk}\label{sub:7.6}
We call $p>0$ a \emph{strict record} for the backward orbit if
$|g^px-x|<|g^jx-x|$ for $1\le j<p$. Backward recurrence and
nonperiodicity give infinitely many strict records. Take two
consecutive ones $p<T$ with $p\to\infty$ and put
\[
 \eta=g^px-x,\qquad e=|\eta|\to0 .
\]
In the coordinate $\tau(z)=x+\eta z$, both times satisfy the
hypotheses of Lemma~\ref{thm:7.2}. Their translation vectors are
$1$ and $-\beta$ with $0\le\beta\le1$. Indeed the second vector $b$
is real by Lemma~\ref{thm:7.3} and $|b|\le1$. The vector for $T-p$
is $b-1$, whose modulus is at least one by the record property.

To use forward iterates, take $\Pi_n(Z)=\tau(iZ)$ and
$M_t=\Pi_n^{-1}f^t\Pi_n$. Inversion gives
\[
 M_p(Z)\to Z+i,\qquad M_T(Z)\to Z-i\beta .
\]
For $0<t<T$, if $Z$ and $M_t(Z)$ stay bounded, the overlap argument
in Lemma~\ref{thm:7.3} with $P=T$ gives $-t\in\mathcal T_x$.
Its vector in the $\tau$ coordinate is real, and the opposite
time has displacement of modulus at least one in the limit. Hence
\eqref{eq:6.3} holds. Since $x\ne0$, Lemma~\ref{thm:6.2}
applies, with $q=T-p$.

Write $D=D(0)$ for the inner disk of Lemma~\ref{thm:6.3}.
The boundary contains $x=\Pi_n(0)$ and lies uniformly within $o(1)$
of $K$, since its slices use times $0\le t_j<T$ and bounded
parameters. By fullness the same holds throughout $D$, as in
Lemma~\ref{thm:7.3}. In the chart $\Pi_n$, $D$ tends locally to the
half-plane $\sigma\Re Z>0$. We shall now look on a larger scale.

\stage{Choosing the scale}
We seek $z_n\in D$ such that $R=\dist(z_n,\partial D)$ satisfies
$e=o(R)$ and $|z_n-x|=O(R)$. The first condition separates the
two scales. The second will let us use the Lebesgue point estimate
at $x$. The coefficient $1/2$ below is chosen because distance to
the boundary of a half-plane grows at rate one on an inward normal.
Let $z_n$ maximize
\[
 \dist(z,\partial D)-\tfrac12|z-x|\qquad(z\in\overline D)
\]
and put $R=\dist(z_n,\partial D)$. The maximum divided by $e$ tends
to infinity. Indeed for every fixed $A>0$ the disk of radius $3Ae/4$
about $\Pi_n(\sigma A)$ lies in $D$ eventually, by
Lemma~\ref{thm:6.3}(ii). Thus
\[
 e=o(R),\qquad |z_n-x|\le2R,\qquad R\to0 .
\]
The last assertion follows from the empty interior of $K$.

The depth $d_0(z_n)$ tends to infinity. Otherwise, by
\eqref{eq:6.7} and the minimum principle on a sufficiently far
inner cross section, $z_n$ lies in a fixed band of the annulus.
Write $z_n=\Xi_j(Z)$ with $Z$ bounded. The point $\Xi_j(0)$ lies
on $\partial D$, so $R\le|\Xi_j(Z)-\Xi_j(0)|=O(|\Xi_j'(0)|)$
by distortion. Since $\Xi_j$ is univalent on disks exhausting the
plane, the quarter theorem at $Z$ and $|x-z_n|\le2R$ give
$x=\Xi_j(W)$ for bounded $W$. This overlap with slice zero makes
$-t_j$ an element of $\mathcal T_x$, whence
$|\Xi_j'(0)|/e\to1$. This contradicts $e=o(R)$.

\stage{Two consequences of the normalization}
Let $\psi_n:\D\to D$ be the normalized map of
Section~\ref{sub:6.6} at $z_n$. The maps
\[
 Q_n=(\psi_n-z_n)/R
\]
have a univalent limit $Q$ by $1\le |Q_n'(0)|\le4$. Since $x$ is
a Lebesgue point and $|z_n-x|\le2R$, we have
$\mu(z_n+R\,\cdot)\to\mu(x)$ in $L^1$ on bounded sets. By
\eqref{eq:6.12}, $\psi_n^*\mu\to\mu(x)\overline{Q'}/Q'$ locally
in $L^1$. Proposition~\ref{thm:6.9} makes $Q(\D)$ a half-plane.

On the other hand, maximality at $z_n$ and the triangle inequality
give
\[
 \dist(Y,\partial Q_n(\D))\le1+\tfrac12|Y|,\qquad Y\in Q_n(\D).
\]
Every compact subset of $Q(\D)$ eventually lies in $Q_n(\D)$ by
local inversion. Thus the same upper bound holds in $Q(\D)$, by
testing closed disks centered at $Y$. Along the inward normal ray
from zero in a half-plane, distance to the boundary grows with slope
one. This contradiction proves Proposition~\ref{thm:7.1}.\hfill$\square$

We may henceforth fix a closed forward invariant set $\Gamma$ avoiding
zero and having simply connected complementary components.


\headingroom
\section{Horizontal stretching bounds the gaps between record scales}\label{sec:8}
\running{COMPARING RECORD SCALES}

The relation $|f(w)|=|\lambda|e^{\Re w}$ identifies first entry
into $D(0,r)$ with first entry one step earlier into the half-plane
$\Re w<\log(r/|\lambda|)$, for an orbit starting outside $D(0,r)$.
We stretch horizontally about a vertical line and lift the stretch
back along the orbit. Section~\ref{sec:16} uses the same construction
in a logarithmic coordinate on an inner disk.

The same area estimate, Lemma~\ref{thm:8.2}, is used twice.
For the first large gap between successive minima, the stretched
point determines the time and leaves at most two possible levels
of the stretch (Proposition~\ref{thm:8.5}). With the three marked
orbits of Proposition~\ref{thm:8.6} we can choose one common level
and recover the source uniquely.
We use sequential limits in this section. The normalization lemma
also applies to the limits in Section~\ref{sub:1.2}.

\par\Needspace{4.5\baselineskip}
\subsection{Horizontal stretching in a left half-plane}\label{sub:8.1}
Write $\mathcal L=\{\zeta\in\C:\Re\zeta<0\}$ and denote hyperbolic balls by
$B_{\mathcal L}(z,S)$. For $h\in\R$ and $N>1$ put
\[
 S_{h,N}(w)=h+N(\Re w-h)+i\Im w .
\]
Thus $S_{h,N}$ fixes the line $\Re w=h$ pointwise and stretches
horizontal segments by a factor of $N$.

Several times we shall pull a field back by a univalent map whose image
shrinks to a Lebesgue point. The point itself may vary. We state the
argument once, including the two ways of proving shrinkage.

\begin{lemma}[Pullback at a Lebesgue point]\label{thm:8.1}
Let $J_n$ be univalent on a fixed plane domain $V$, or on domains
exhausting it, and let $v_n\to v\in V$. Suppose $x_n=J_n(v_n)$ stays
in a bounded subset of $J(f)$, $|\mu(x_n)|=1$ and the Lebesgue point
estimates are uniform, in the sense that
\[
 \sup_n\frac1{\pi t^2}\int_{D(x_n,t)}|\mu(z)-\mu(x_n)|\dd A(z)
 \longrightarrow0\qquad(t\downarrow0).
\]
Suppose on a fixed neighborhood of $v$ that either
$f^{m_n}J_n\to0$ locally uniformly, or $m_n\to\infty$ and $f^{m_n}J_n$
is univalent there. Then $\gamma_n=J_n'(v_n)\to0$. Along any convergent
choice of the normalized maps and the phases,
\[
 Q=\lim\frac{J_n-x_n}{\gamma_n},\qquad
 \omega=\lim\mu(x_n)\frac{\overline{\gamma_n}}{\gamma_n},
 \qquad J_n^*\mu\longrightarrow\omega\frac{\overline{Q'}}{Q'}
 \quad\text{in }L^1_{\rm loc}(V).
\]
Here $Q$ is univalent, $Q(v)=0$, $Q'(v)=1$. Such limits always exist
after extraction or along a fixed ultrafilter.
\end{lemma}

\begin{proof}
If $|\gamma_n|$ stays bounded below, pass to a limit of $x_n$.
Koebe's quarter theorem gives a fixed disk about this limit inside the
image of the prescribed neighborhood. In the first case a repelling
periodic point there contradicts convergence to zero. In the second,
every positive iterate is univalent on the disk and omits zero.
The quarter theorem bounds its logarithmic derivative locally uniformly
and hence also its spherical derivative, contradicting nonnormality.

Koebe distortion gives compactness of the normalized maps and on each
$K\Subset V$ gives $|J_n-x_n|\le C_K|\gamma_n|$ and
$|J_n'|\ge c_K|\gamma_n|$. Consequently
\[
 \int_K|\mu(J_n)-\mu(x_n)|\dd A
 \le \frac{1}{c_K^2|\gamma_n|^2}
 \int_{D(x_n,C_K|\gamma_n|)}|\mu(z)-\mu(x_n)|\dd A(z)=o(1).
\]
The pullback formula now gives the assertion.
\end{proof}

\begin{lemma}[Area estimate for horizontal stretching]\label{thm:8.2}
Let $\mu$ be an invariant line field and $E\subset J(f)\cap\D_R$ a measurable
set of Lebesgue points of $\mu$ at which $|\mu|=1$. Suppose that for each
$x\in E$, along a sequence $\nu\to\infty$, we are given an integer $k\ge0$,
a real number $h$ and a univalent map $P:B_{\mathcal L}(-1,S)\to\C$,
all of which may depend on $\nu$ and $x$. Assume that
\[
\begin{gathered}
 w=f^k x,\qquad B=h-\Re w\longrightarrow\infty,\qquad P(-1)=x,\\
 f^k P(\zeta)=h+B\zeta+i\Im w,\qquad h\longrightarrow-\infty,\qquad
 S\longrightarrow\infty ,
\end{gathered}
\]
with pointwise limits. For each fixed $N>1$,
\begin{equation}\label{eq:8.1}
 P(-N)\longrightarrow x,\qquad P'(-N)/P'(-1)\longrightarrow1 .
\end{equation}

Suppose further that, for each $\nu$, the pair $(k,h)$ is chosen measurably
from an at most countable set of values. Let $E_{\nu,N}\subset E$ be
measurable sets on which $S>\log N$, with $\mathbf 1_{E_{\nu,N}}\to1$
almost everywhere on $E$. If $x\mapsto P(-N)$ has multiplicity at most $K$
on $E_{\nu,N}$, then
\begin{equation}\label{eq:8.2}
 N  |E|\le K\pi(R+1)^2 .
\end{equation}
If such choices are possible for arbitrarily large fixed $N$, with $E,R,K$
independent of $N$, then $|E|=0$. No recurrence assumption on zero is needed.
\end{lemma}

Normalize the lift at the source. The line field controls
the ratio of derivatives at the ends of the stretch, so the
horizontal expansion survives the pullback. Appendix~\ref{app:3856} gives the area
calculation.

\par\Needspace{4.5\baselineskip}
\subsection{Inverse branches for first entry into a small disk}\label{sub:8.2}
We next construct the maps $P$ of Lemma~\ref{thm:8.2} when the
distance to zero at a return is much smaller than at all previous times.
Throughout this subsection we assume only that $f$ has no attracting cycle. If $g$ is
univalent and omits zero on a
proper simply connected domain $U$, the Koebe quarter theorem gives
\begin{equation}\label{eq:8.3}
 \left|\frac{g'(z)}{g(z)}\right|\le \frac{4}{\rad(U,z)}=2\rho_U(z).
\end{equation}
For $x\ne0$ put $t_j(x)=-\log|f^j x|$ and write
\[
 M_n(x)=\max\{0,t_0(x),\ldots,t_{n-1}(x)\},\qquad
 L_n(x)=t_n(x)-M_n(x)\quad(n\ge1).
\]
Thus $L_n(x)$ is the logarithm of the ratio of
$\min\{1,|x|,\ldots,|f^{n-1}x|\}$ to $|f^n x|$. In particular,
$L_n(x)>0$ exactly when $|f^n x|$ is a new strict minimum below one.

\begin{lemma}[Pullback to the first entry]\label{thm:8.3}
Given $x\ne0$ and $n\ge1$, suppose
\[
 \begin{gathered}
 a=M_n(x)<\kappa<T=t_n(x),\qquad d=\kappa-a,\qquad B=T-\kappa,\\
 h=-\kappa-\log|\lambda|,\qquad w=f^{n-1}x.
 \end{gathered}
\]
There is a univalent map $P$ satisfying
\[
 P(-1)=x,\qquad f^{n-1}P(\zeta)=h+B\zeta+i\Im w .
\]
If $d\ge d_0>0$, its domain can be taken to be $B_{\mathcal L}(-1,S)$,
where $S$ has a positive lower bound depending only on $d_0$ and tends
uniformly to infinity as $d\to\infty$. The maps $f^jP$, $0\le j<n$, are univalent. Their
images are pairwise
disjoint and lie outside $\overline{\D}_{e^{-\kappa}}$.
\end{lemma}

A first entry separates the earlier visits. This lets us add
the hyperbolic losses over all intermediate pieces and continue
the branch along the prescribed path (Appendix~\ref{app:3940}).

\begin{corollary}[Disjoint inverse branches for a fixed decrease in modulus]\label{thm:8.4}
Suppose $f(y_i)=y_{i-1}$ for $1\le i\le q$, $r=|y_0|>0$ is sufficiently
small and $|y_i|\ge e^b r$ for $1\le i\le q$, where $b>0$ is fixed.
There is a $c>0$ depending only on $b$ such that on $\D_c$ there are
univalent maps $h_i$ satisfying
\[
 h_i(0)=y_i,\qquad f^i h_i(v)=y_0(1+v),\qquad 1\le i\le q .
\]
Their images are pairwise disjoint. For fixed base depth $m$ with $0\notin\Gamma_m$ and an
admissible chain of puzzle pieces, $h_i(\D_c)\subset U_i$ and $W_i\gtrsim_b1$ in the relative coordinate.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{thm:8.3} with $x=y_q$, $n=q$ and $\kappa=T-b/2$.
For small $r$ we have $d\ge b/2$ and $B=b/2$. We may therefore set
\[
 h_i(v)=f^{q-i}P\bigl(-1+B^{-1}\log(1+v)\bigr),
\]
where the logarithm vanishes at $v=0$ and $c$ is chosen small enough
to keep the argument of $P$ in the hyperbolic ball. Disjointness follows
from the lemma. For fixed $m$ and sufficiently small $r$,
$y_0(1+\D_c)\subset V_m$, so the images lie in the corresponding pullback
components. By Schwarz's lemma
$|(\chi_i^{-1}h_i)'(0)|\le1/c$. Differentiating $f^ih_i=\tau$ for
$\tau(v)=y_0(1+v)$ and using the identity at zero in \eqref{eq:2.8}
gives $1\le (2+o(1))W_i/c$. The identity at zero uses no bound on
intermediate heights.
\end{proof}

\par\Needspace{4.5\baselineskip}
\subsection{Ratios of successive minima along an orbit}\label{sub:8.3}
\begin{proposition}[A bound on the ratios of successive minima]\label{thm:8.5}
Suppose $f$ has no attracting cycle. For Lebesgue almost every
$x\ne0$ with $|\mu(x)|=1$, where $\mu$ is an invariant line field on $J(f)$,
\[
 \sup_{n\ge1}L_n(x)<\infty .
\]
\end{proposition}

\begin{proof}
Suppose the assertion fails. Then there is a bounded set $E$ of
positive area consisting of Lebesgue points of $\mu$ with $|\mu|=1$
and $\sup_n L_n(x)=\infty$. We want to recover both the time and
the level of a stretch from its endpoint. At the earlier times
stretching changes the logarithms of the moduli by a bounded
amount. Choose a grid with spacing large compared with this
error and small compared with the gap we want to detect.

For an integer $M\to\infty$ let $n$ be the first time
$L_n(x)>M^2$. Take $\kappa$ to be the smallest multiple of $M$
at least $M_n(x)+M$. In Lemma~\ref{thm:8.3} we then have
\[
 M\le d=\kappa-M_n(x)<2M,\qquad B=L_n(x)-d>M^2-2M .
\]
Thus $h\to-\infty$ and the domains of $P$ exhaust $\mathcal L$
uniformly. The choice $(k,h)=(n-1,-\kappa-\log|\lambda|)$
is measurable and countably valued.

Fix $N>2$ and put $x'=P(-N)$. The hyperbolic length of $[-N,-1]$
in the domain of $P$ is bounded in terms of $N$ alone for large $M$.
Indeed a fixed larger ball about $-1$ already contains this segment.
Integration of \eqref{eq:8.3} for $f^jP$ gives
$t_j(x')=t_j(x)+O_N(1)$ uniformly for $0\le j<n$. In particular
$M_n(x')=M_n(x)+O_N(1)$. At time $n$ we have
$t_n(x')=\kappa+NB$, so
\[
 L_j(x')\le M^2+O_N(1)\quad(1\le j<n),\qquad
 L_n(x')=d+NB+O_N(1)>2M^2
\]
for all sufficiently large $M$. This identifies $n$ as the first
time the gap for $x'$ exceeds $2M^2$. The possible levels
$\kappa$ lie in an interval of length $M+O_N(1)$, which contains
at most two grid points. For each of
the at most two choices, invert $S_{h,N}$ at $f^{n-1}x'$ and lift
the reversed segment from $x'$. This recovers $x$ uniquely.
The multiplicity is at most two, so \eqref{eq:8.2} for arbitrarily
large $N$ contradicts the positive area of $E$.
\end{proof}

For the rest of this section suppose that the field is nonzero on a
set of positive area in $J(f)$ whose orbits accumulate at zero, as in
Proposition~\ref{thm:7.1}. By Proposition~\ref{thm:8.5} and
a countable exhaustion we may fix a bounded set $E$ of positive area
consisting of such Lebesgue points with nonzero field, with $\inf_{x\in E}|x|>0$,
and a constant $C<\infty$ such that $L_n(x)\le C$ for all $x\in E$ and
$n\ge1$. For all sufficiently small $s>0$, if $j$ is the first time the
orbit of $x\in E$ enters $\D_s$, then
\begin{equation}\label{eq:8.5}
 e^{-C}s\le |f^j x|<s .
\end{equation}
Indeed, $M_j(x)\le-\log s$.

\par\Needspace{4.5\baselineskip}
\subsection{Three marked orbits}\label{sub:8.4}
To recover a first entry time after stretching, we will keep every
earlier lift away from a small circle and a vertical line. Two
points control the circle. The logarithms of the third control the
line. We choose the distance to this line large on the scale of the
period $2\pi i$, yet small compared with the available logarithmic
gap. Thus even a long stretch has vanishing hyperbolic length in
the punctured target.

\begin{proposition}[Three marked orbits]\label{thm:8.6}
Let $E$ be as above, of positive area and satisfying \eqref{eq:8.5}.
Suppose $b\to0$ and $0<a=o(b)$. Put
\[
 Q=\sqrt{ab},\qquad d=\sqrt{aQ}.
\]
It is impossible to have three points $z_i$ with durations $n_i\ge2$
such that
\begin{equation}\label{eq:8.6}
 |z_1|,|z_2|,|z_1-z_2|\asymp d,\quad |z_3|\asymp Q,\quad
 |f^jz_i|\ge b\ (1\le j<n_i),\quad |f^{n_i}z_i|\le a
 \quad(1\le i\le3).
\end{equation}
The durations may differ and all data except $E$ may vary with the scale.
\end{proposition}
The two geometric means simply bisect intervals in the logarithm
of the radius. All we shall use is the separation
$a=o(d)$, $d=o(Q)$ and $Q=o(b)$.

Remove the intermediate orbit points and use the covering over
the remaining plane. The two marks at scale $d$ and the mark at
scale $Q$ constrain the metric in the intervening annuli. The
resulting lifts contradict the area estimate for a horizontal
stretch. Appendix~\ref{app:4134} carries out the metric comparison.


\headingroom
\section{Closest returns of zero determine the radius of univalence}\label{sec:9}
\running{THE SCALE OF THE SINGULAR ORBIT}

We return to the assumptions of Section~\ref{sec:7}. In particular,
Proposition~\ref{thm:7.1} and Proposition~\ref{thm:8.5} give a set $E$
of positive area as in Proposition~\ref{thm:8.6}. We use this set to
control the singular orbit. If a point and one of its first $N$
positive iterates were both arbitrarily close to zero compared with
$b_N$, we could construct the three marked points excluded by
Proposition~\ref{thm:8.6}. The resulting estimates apply to every orbit
segment satisfying the stated hypotheses, including segments starting
at zero.

Write $\operatorname{rad}_{\mathrm{uni}}(g,0)$ for the supremum of the
radii of disks centered at zero on which $g$ is univalent. We call $p\ge1$
a \emph{strict record} if $|a_p|<b_{p-1}$.

\begin{proposition}[The scale of a singular orbit segment]\label{thm:9.1}
There exist $c>0$, $C<\infty$ and $\beta>0$ such that for every $N\ge1$,
\begin{align}
 f^j(\D_{cb_N})\cap\D_{cb_N}&=\varnothing
     &&(1\le j\le N),\label{eq:9.1}\\
 \sup_{z\in\D_{cb_N}}|f^j(z)-a_j|&\le \log 2
     &&(0\le j<N),\label{eq:9.2}\\
 \operatorname{rad}_{\mathrm{uni}}(f^N,0)&\asymp b_N,
     & b_N\max_{0\le j<N}|D_j|&\le C,\label{eq:9.3}\\
 R_N&\asymp b_N\asymp b_{2N}, & b_N&\ge c N^{-\beta}.\label{eq:9.4}
\end{align}
Let $K\ge1$. For any admissible orbit segment $y_q,\ldots,y_0$ and any
base depth $m$, if $1\le i\le q$ and $|y_0|\le K|y_i|$, then
\begin{equation}\label{eq:9.5}
 |y_i|\gtrsim_K b_i,\qquad u_i\le C(K).
\end{equation}
We allow $y_q=0$, in which case the estimate is applied only at indices
$i<q$ satisfying the stated condition.
\end{proposition}

We record two consequences. If $i_1,\ldots,i_k\in\mathcal I$ for a
fixed $k$, then $i_1+\cdots+i_k\in\mathcal I$. Indeed, choose $m$
with $2^m\ge k$ and apply \eqref{eq:9.4} successively to
$\max_j i_j$ and its doubles. Also, if $|y_0|\le|y_i|$ for
$1\le i\le q$, then \eqref{eq:9.5} with $K=1$ bounds all the
heights $u_i$ except possibly $u_0$.
A further consequence concerns the Euclidean Lyapunov exponent at zero.
Since zero does not belong to an attracting basin, Levin, Przytycki
and Shen \cite[Theorem~1.2]{LevinPrzytyckiShen} give
$\liminf_{n\to\infty}n^{-1}\log|D_n|\ge0$. Under our assumption on the
line field, \eqref{eq:9.3} and \eqref{eq:9.4} with $N=n+1$ give
$|D_n|\le (C/c)(n+1)^\beta$. Thus
\[
 \lim_{n\to\infty}\frac{1}{n}\log|D_n|=0.
\]
In the proof below it is the control of whole disks in
\eqref{eq:9.1}--\eqref{eq:9.3} that allows us to compare successive
returns.

\par\Needspace{4.5\baselineskip}
\subsection{Avoidance of a disk about zero}\label{sub:9.1}
We prove Proposition~\ref{thm:9.1} in Sections~\ref{sub:9.1}--\ref{sub:9.3}.
For $M>0$ put
\[
 \mathcal H(M)=\{w\in\C:\Re w<\log(M/|\lambda|)\}.
\]
For $k\ge1$ with $b_{k-1}\ge M$, every local inverse branch of
$f^{k-1}$ based in $\mathcal H(M)$ extends univalently to this half-plane.
Indeed, we can take $k-1$ successive logarithms. If after $l<k-1$ inverse steps the value at
$w$ were zero,
then $w=a_l$ and hence $|a_{l+1}|<M$, a contradiction. If also $b_k\ge M$,
the final inverse branch itself omits zero. For a univalent map $g$
omitting zero on a proper simply connected domain $U$, recall from
\eqref{eq:8.3} that
\begin{equation}\label{eq:9.6}
 |g'(w)/g(w)|\le\frac4{\rad(U,w)}=2\rho_U(w).
\end{equation}
In particular a path of hyperbolic length $o(1)$ changes the
modulus of every such branch by a factor $1+o(1)$, uniformly
in the number of inverse steps.

Suppose \eqref{eq:9.1} fails. Then we can choose a sequence of integers
$1\le j\le N$ and points $z$ such that
\[
 M=b_N,\qquad a=\max\{|z|,|f^jz|\}=o(M).
\]
Since $a_j\ne0$ for every $j\ge1$, continuity forces $N\to\infty$.
Recurrence of zero gives $M\to0$, and eventually $z\ne0$ since
$|a_j|\ge M$. Choose any intermediate radius $s$ with
$a=o(s)$ and $s=o(M)$. Let $n$ be the first positive time
with $|f^n z|\le s$. We have $2\le n\le j$ since
$f(z)\to\lambda\ne0$.

Two requirements must be met at once. We want to separate
the starting points and at the same time force a much closer
return to zero. A vertical motion before the last exponential
changes only its argument. A subsequent horizontal motion controls
its modulus. We make the second motion at the first return of
each new starting point to retain a lower bound at intermediate
times.

\stage{Choosing the starting radius}
We first vary the modulus of the initial point while keeping that of the
$n$th image fixed. Take the inverse branch $g$ of $f^{n-1}$ on
$\mathcal H(M)$ sending $f^{n-1}z$ to $z$. Along the ray $f^{n-1}z+it$,
$t\ge0$, the modulus of $g$ tends to infinity. Otherwise its values
would have a finite accumulation point, whereas their images under
$f^{n-1}$ tend to infinity. Since the last exponential has constant
modulus along this ray, for any $|z|<\tau<s$ we obtain a point $v$ with
$|v|=\tau$ and $|f^n v|\le s$.

\stage{Reducing the final modulus}
For each such $v$ let $k\le n$ be the first positive time with
$|f^k v|\le s$. Since $|v|<s\to0$, we have $k\ge2$ uniformly.
Move left from $f^{k-1}v$ by a distance $L$ with
\[
 L\to\infty,\qquad L=o(\log(M/s)).
\]
The starting distance to the boundary of $\mathcal H(M)$ is at
least $\log(M/s)$. Thus the motion has hyperbolic length $o(1)$,
although it reduces the modulus of the last image by $e^{-L}$.
Lift through $v$ and call the new starting point $v'$. Since
$b_k\ge M$, every intermediate inverse branch omits zero.
By \eqref{eq:9.6} we have uniformly
\[
 |v'|=(1+o(1))\tau,\qquad
 |f^l v'|\ge(1-o(1))s\quad(1\le l<k),\qquad
 |f^k v'|\le s e^{-L}.
\]

Now set $a'=\max\{a,se^{-L}\}=o(s)$ and $b=s/2$.
Take the intermediate radii $d,Q$ of Proposition~\ref{thm:8.6}
for $a',b$. Since $|z|\le a'=o(d)$, $d=o(Q)$ and $Q=o(b)$,
we may apply the construction at $\tau=d,2d,Q$.
The first two resulting moduli differ by $(1+o(1))d$, so
the two points are separated on the scale $d$. This gives
\eqref{eq:8.6} with $a'$ in place of $a$, a contradiction.

We next bound the ratio between two successive record moduli. We claim
that for some $C_0<\infty$,
\begin{equation}\label{eq:9.7}
 b_{n-1}\le C_0 b_n\qquad(n\ge2).
\end{equation}
Otherwise there are $n\to\infty$ with $|a_n|=o(b_{n-1})$. On
$\mathcal H(b_{n-1})$ take the inverse branch of $f^{n-1}$ sending
$a_{n-1}$ to zero. Lift the vertical ray going upwards from this point
until the modulus of the initial point first reaches $b=cb_{n-1}$, with
$c$ from \eqref{eq:9.1}. Along this path all intermediate images have
modulus at least $b$ by \eqref{eq:9.1}, also at the endpoint by continuity.
The $n$th image has constant modulus $a=|a_n|=o(b)$. With
$d,Q$ as in Proposition~\ref{thm:8.6}, points on the path at
radii $d,2d,Q$ again give the excluded triple.

\par\Needspace{4.5\baselineskip}
\subsection{Heights at the marked points of a record segment}\label{sub:9.2}
To compare $R_N$ with $b_N$ we need a bound independent of the base
depth. Consider any admissible segment with $0<|y_0|\le |y_i|$ whenever
$y_i\ne0$. We claim that $u_i$ is uniformly bounded at all positive lags
with $y_i\ne0$. In particular, when $y_q=0$ we impose no height bound
at that point.

Suppose the claim fails. On each segment choose a point $y=y_n$
of maximal height among the nonzero marked points of positive lag. We may assume that
\[
 U=V_{m+n},\qquad s=\rad(U,0),\qquad u=G_U(0,y)\longrightarrow\infty .
\]
Put $a=|y|$ so that $a/s=O(e^{-u})$ by Koebe growth.
Since $s\le R_1$ and $|y_0|\le a$, we have $a\to0$ and eventually
$n\ge2$. By \eqref{eq:9.1} and \eqref{eq:9.7},
\[
 b_{n-1}\le C_0 b_n\le (C_0/c)\max(|y|,|f^ny|)= (C_0/c)a .
\]
Take $1\le j<n$ with $|a_j|=b_{n-1}$. The domain
$V=V_{m+n-j}$ contains $U$ and hence $\D_{s/4}$. Thus $a_j\in V$
and $f^j(U)\subset V$. The positive harmonic function
$h=G_V(0,f^j(\,\cdot\,))$ on $U$ satisfies $h(y)=u_{n-j}\le u$
by maximality. Harnack's inequality in $\D_{s/4}$ gives
\[
 h(z)=h(0)+O(ua/s)=h(0)+o(1)
 \qquad(|z|\le2|a_j|).
\]
Here $h(0)\to\infty$ since $|a_j|/\rad(V,0)\to0$. In a disk
coordinate of $V$ centered at zero the moduli of $f^j(z)$ and $a_j$
are therefore asymptotic and tend to zero. By Koebe growth,
$|f^j(z)|=(1+o(1))|a_j|$ on this disk in the source. Hence $f^j$
maps $\overline{\D}_{2|a_j|}$ strictly inside itself, contradicting
the absence of attracting cycles.

\par\Needspace{4.5\baselineskip}
\subsection{Univalence at the origin and doubling}\label{sub:9.3}
For a strict record $p$, put $s=|a_p|=b_p$ and fix $0<c<1$
as in \eqref{eq:9.1}. To keep each successive image inside a disk
on which the exponential is injective, it suffices to control
the logarithms of
\[
 g_j(z)=f^j(csz)/a_j,\qquad z\in\D,\qquad 1\le j\le p .
\]
We show that these maps form a normal family near zero as both $p$
and $j$ vary. Along any sequence we can pass to one of two cases.

If $|a_j|/s$ stays bounded, \eqref{eq:9.1} bounds $1/g_j$ on $\D$.
Since $g_j(0)=1$, a convergent subsequence of the reciprocals gives
local convergence of the maps near zero.

Suppose $|a_j|/s\to\infty$, so that $j<p$. Then $g_j$ must
eventually omit a point of $|w|=2$. Otherwise, along a subsequence,
$f^j(\D_{cs})$ contains the circle of radius $2|a_j|$. By
\eqref{eq:9.1}, $|f^{p-j}|\ge cs$ on that circle and hence throughout
the disk, since $f^{p-j}$ omits zero. The nonnegative harmonic
function $\log(|f^{p-j}|/(cs))$ takes the value $\log(1/c)$ at $a_j$.
Harnack's inequality gives $|f^{p-j}|=O(s)=o(|a_j|)$ on
$\overline{\D}_{|a_j|}$. This would give an attracting cycle.
Now divide $g_j$ by the omitted point and apply Montel's theorem
to maps omitting $0$ and $1$. Passing to a subsequence on which the
omitted points also converge gives convergence near zero, again
because $g_j(0)=1$.

It follows that $|g_j-1|<1/2$ on a common disk $\D_\eta$.
Indeed, a sequence violating the bound at points tending to zero
would contradict the local convergence just proved. Thus
\[
 |f^{j-1}(csz)-a_{j-1}|=|\log g_j(z)|\le\log2
 \qquad(|z|<\eta,\ 1\le j\le p),
\]
where the logarithm vanishes at zero and the bound follows by summing
its power series at $1$. The exponential is univalent on
each disk of radius $\log2$, so composition step by step gives univalence
of $f^p$ on $\D_{\eta cs}$.

For a general $N$ take the first strict record $p\ge N$. By
\eqref{eq:9.7}, $b_p\ge b_N/C_0$. This proves \eqref{eq:9.2}, the lower
bound for the radius of univalence in \eqref{eq:9.3} and, by Cauchy's
estimate, the derivative bound there, after reducing $c$ if necessary.
For the reverse inequality suppose that $f^N$ is univalent on
$\D_R$ along a sequence with $b_N/R\to0$. Choose $1\le j\le N$
with $|a_j|=b_N$. Since $f^j$ is univalent there and omits zero,
integration of \eqref{eq:9.6} along radii gives
\[
 \left|\log\frac{|f^j(z)|}{b_N}\right|=O(b_N/R)=o(1)
 \qquad(|z|\le 2b_N).
\]
Thus $f^j$ maps $\overline{\D}_{2b_N}$ strictly inside itself.
This contradiction proves \eqref{eq:9.3}.

We now compare the conformal and Euclidean scales. Fix a base depth
$m_*$. For all sufficiently large strict records
$p$, the estimate for $g_p$ gives
$f^p(\D_{\eta cb_p})\subset\D_{2b_p}\subset V_{m_*}$.
By connectedness of the pullback containing zero,
$R_p\ge R_{p+m_*}\ge\eta cb_p$. For a general $N$, use the first
strict record at or after $N$ and \eqref{eq:9.7} again to get
$R_N\gtrsim b_N$. If the reverse comparison fails, take $b_N=o(R_N)$.
Let $p\le N$ be the last strict record and $l<p$ the preceding one.
By recurrence $l\to\infty$, so eventually $m_*+p-l\le N$ and
\[
 |a_l|=b_{p-1}\le C_0b_N=o(R_{m_*+p-l}).
\]
Hence $a_l\in V_{m_*+p-l}$ and $G_{V_{m_*+p-l}}(0,a_l)\to\infty$
by the one-quarter theorem and the lower growth estimate. Yet $a_l$ is
a nonzero marked point of positive lag in the record segment starting at
zero and ending at $a_p\in V_{m_*}$. This contradicts the height bound
of Section~\ref{sub:9.2}.

To prove the doubling estimate, first let $p$ and $l$ be consecutive
strict records with $l<p$. We claim that
$b_{\lceil p/2\rceil}\lesssim b_p$. If $l\le\lceil p/2\rceil$, this
follows from \eqref{eq:9.7}. Otherwise $d=p-l<\lceil p/2\rceil$, and
\eqref{eq:9.1} applied at $a_l$ gives directly
\[
 c b_{\lceil p/2\rceil}\le c b_d\le\max(|a_l|,|f^da_l|)
 =|a_l|=b_{p-1}\le C_0 b_p .
\]
For any $N$ take the last strict record $p\le2N$.
Then $b_N\le b_{\lceil p/2\rceil}\lesssim b_p=b_{2N}$. Enlarging the
constants accommodates the finitely many initial times. Iteration on
powers of two gives the power lower bound in \eqref{eq:9.4}.

Finally, if $|y_0|\le K|y_i|$, apply \eqref{eq:9.1} to get
$K|y_i|\ge\max\{|y_i|,|f^iy_i|\}\ge cb_i$. If $i$ is active,
$R_{m+i}\le R_i\lesssim b_i$ and
$|y_i|\le R_{m+i}e^{-u_i}/(1-e^{-u_i})^2$. Hence $u_i\le C(K)$,
which proves \eqref{eq:9.5} and completes the proof of
Proposition~\ref{thm:9.1}.

\par\Needspace{4.5\baselineskip}
\subsection{Returns with two-sided derivative bounds}\label{sub:9.4}
At every sufficiently small scale we can find a return of zero for
which the derivative is bounded above and away from zero. We also need
an inverse branch defined on an entire half-plane in logarithmic coordinates.
\begin{proposition}[A return and an inverse branch on a half-plane]\label{thm:9.2}
There are constants $c,C>0$ and a compact subset $K_*$ of the left
half-plane $\mathcal L=\{\Re w<0\}$, all independent of scale, with the
following property. For every sufficiently small $s>0$ we can choose a
strict record $p_0$ with $r=|a_{p_0}|\asymp s$, and $1\le d\le p_0$, such that
\begin{equation}\label{eq:9.8}
 r\le b_d\le|a_d|\le Cr,\qquad c\le|D_d|\le C,\qquad
 f^d\ \text{is univalent on }\D_{cr}.
\end{equation}
We can also choose a univalent map $\Psi:\mathcal L\to\C\setminus\{0\}$
and $w_*\in K_*$ such that
\begin{equation}\label{eq:9.9}
 f^d(r\Psi(w))=re^w,\qquad |\Psi(w_*)|\le C,\qquad c\le|\Psi'(w_*)|\le C .
\end{equation}
\end{proposition}

Continue the inverse from the last step of a record return.
An obstruction gives an earlier visit, and distortion on two
overlapping disks compares the derivatives at the two visits.
This gives the two-sided bound in Appendix~\ref{app:4560}.

The return times in \eqref{eq:9.8} tend to infinity as $r\to0$, since
$|a_d|\le Cr$ and no positive iterate takes zero to zero. Thus the terms
$1/|D_d|$ are bounded below by $1/C$ along a sequence tending to infinity.
In particular,
\[
 \sum_{n=1}^{\infty}\frac{1}{|D_n|}=\infty .
\]
Hence the absolute summability hypothesis in the instability criterion
of Urba\'nski and Zdunik \cite{UrbanskiZdunikInstability} fails under
our assumptions.

\par\Needspace{4.5\baselineskip}
\subsection{Limits of rescaled line fields at zero}\label{sub:9.5}
Write $\mu_s(z)=\mu(sz)$ for $s>0$. On any disk in $\C^*$ a
branch of $\log z$ pulls the constant field $\omega\in\T$ back
to $\omega z/\bar z$. For $\omega=1$ the lines are radial, and
for $\omega=-1$ they are tangent to the circles about zero.
We use \eqref{eq:9.8} to exclude all fields of this form as
limits of $\mu_s$ and \eqref{eq:9.9} to exclude constant fields.
\begin{proposition}[Two excluded limits]\label{thm:9.3}
Let $s_n>0$ tend to zero and let $\omega\in\T$. Neither of the limits
\[
 \mu_{s_n}(z)\longrightarrow\omega z/\bar z\quad(z\in\C^*),\qquad
 \mu_{s_n}(z)\longrightarrow\omega\quad(z\in\C)
\]
can hold in $L^1_{\mathrm{loc}}$. More generally,
$\mu_{s_n}$ cannot converge in $L^1_{\mathrm{loc}}$ on a neighborhood
of zero to a function continuous and nonzero at zero.
The same conclusions hold for complex scales and the corresponding pullbacks.
\end{proposition}

\begin{proof}
If the first convergence holds, take $d=d_n$ from Proposition~\ref{thm:9.2}
for $s_n$. Since $r\asymp s_n$, \eqref{eq:9.8} shows that
\[
 G_n(z)=f^{d_n}(s_nz)/s_n
\]
is univalent on a fixed disk centered at zero, with
$|G_n(0)|\asymp1$ and $|G_n'(0)|\asymp1$. Koebe compactness gives a univalent
subsequential limit $G$, which omits zero by Hurwitz's theorem.
Using $\mu_{s_n}=G_n^*\mu_{s_n}$ and \eqref{eq:6.12} on the punctured disk,
we obtain by continuity of both sides in the limit
\[
 \frac{z}{\bar z}=\frac{G(z)}{\overline{G(z)}}\frac{\overline{G'(z)}}{G'(z)}.
\]
Thus $zG'(z)/G(z)$ is real-valued and hence constant. This function is
holomorphic at zero and vanishes there, contradicting univalence of $G$.

If the second convergence holds, pass to the strict record scales $r=r_n$
of \eqref{eq:9.9}. The ratios of the scales are bounded above and away
from zero, so the constant limit in $L^1_{\mathrm{loc}}$ is unchanged.
Since $w_*$ remains in a fixed compact set, the normalization and Koebe
compactness give a univalent subsequential limit $\Psi$ of
the maps $\Psi_n$ on $\mathcal L$. Pull back the field on both sides of
$f^{d_n}(r_n\Psi_n(w))=r_ne^w$ and use \eqref{eq:6.12} to get
\[
 \omega\frac{\overline{\Psi'(w)}}{\Psi'(w)}=
 \omega e^{\bar w-w}\qquad(w\in\mathcal L).
\]
Hence $\Psi'(w)/e^w$ is a nonzero real constant, making $\Psi$ periodic
with period $2\pi i$, contrary to its univalence on the entire half-plane.

If a local $L^1$ limit $\nu$ in a neighborhood of zero is continuous at
zero with $\nu(0)\ne0$, then $|\nu(0)|=1$ since $|\nu|\in\{0,1\}$ almost
everywhere. Fix a closed disk centered at zero in this neighborhood.
If the $L^1$ error there is $\epsilon_n$, take $\eta_n\downarrow0$
slowly enough that $\epsilon_n=o(\eta_n^2)$. On every fixed disk,
the change of variables $z\mapsto\eta_n z$ gives
\[
 \|\mu_{\eta_n s_n}-\nu(0)\|_1
 \le\epsilon_n/\eta_n^2+\|\nu(\eta_n\,\cdot)-\nu(0)\|_1\to0 .
\]
This is the excluded constant limit on the plane.
For complex scales $s_ne^{i\theta_n}$, pass to a subsequence for which
$e^{i\theta_n}$ converges. The pullback is
$e^{-2i\theta_n}\mu_{s_n}(e^{i\theta_n}z)$, so rotation reduces the
assertions to the preceding cases. For a free ultrafilter limit, an ordinary subsequence
can be chosen to approximate the limit simultaneously on a countable
exhaustion by compact sets, so the conclusions are unchanged.
\end{proof}

\par\Needspace{4.5\baselineskip}
\subsection{Width estimates at Lebesgue points}\label{sub:9.6}
We now return to an orbit starting at a Lebesgue point of the line
field. If its width were unbounded along a sequence of returns, the
inverse branches in logarithmic coordinates would be defined on disks
exhausting the plane. We show that this would give the first
limit excluded by Proposition~\ref{thm:9.3}.
\begin{proposition}[Width at the source]\label{thm:9.4}
Let $x$ be a Lebesgue point of $\mu$ with $|\mu(x)|=1$.
It may vary in a compact set away from zero provided the Lebesgue
point estimates are uniform as in Lemma~\ref{thm:8.1}.
Along admissible orbit segments $y_i=f^{q-i}x$, suppose that
\[
 r=|y_0|\to0,\qquad |y_i|\ge r/K\quad(1\le i\le q),\qquad
 y_0\in V_m,\qquad u_0\to\infty ,
\]
where $K\ge1$ is fixed. In particular, one may take new records of the
orbit and a fixed base depth. Then
\begin{equation}\label{eq:9.14}
 W_q=O(1),\qquad \rad(U_q,x)\longrightarrow0 .
\end{equation}
Normalize $\chi_q$ by $\widetilde\chi_q=(\chi_q-x)/\chi_q'(0)$.
If along a subsequence $\widetilde\chi_q\to\chi$ locally uniformly and
$\overline{\chi_q'(0)}/\chi_q'(0)\to\alpha$ and $\mu(x)\to\beta$, then
\begin{equation}\label{eq:9.15}
 \chi_q^*\mu\longrightarrow \beta\alpha\frac{\overline{\chi'}}{\chi'}
 \quad\text{in } L^1_{\mathrm{loc}}(\D).
\end{equation}
If also $W_q\ge w>0$, all limits of $f^q\chi_q/r$ are locally univalent
and omit zero. The inverse branch $h_q$ for
$\tau(v)=y_0(1+v)$ is univalent on a fixed disk $\D_{c(w,K)}$ and $|h_q'(0)|\to0$.
For fixed $x$, any measurable set $E$ of density one there and any point $v_*$ of
this disk, we can choose $v\to v_*$ with $h_q(v)\in E$.
\end{proposition}

Shrinking at the source converts density of the field into
density on each compact subdisk by bounded distortion (Appendix~\ref{app:4828}).


\headingroom
\section{Parabolic limits and countability of the rescaled singular orbit}\label{sec:10}
\running{RESCALING THE SINGULAR ORBIT}

We now study limits of iterates near zero under the assumptions of
Section~\ref{sec:7}. Fix a free ultrafilter and a sequence of scales $r>0$
tending to zero. We allow the times to vary with the index and write
\[
 F_i(z)=\frac{f^i(rz)}{r},\qquad
 N(\delta)=\max\{i\ge0:b_i\ge\delta r\}\qquad(\delta>0).
\]
Recurrence of zero makes $N(\delta)$ finite for each $r$. In the
notation of Section~\ref{sub:1.2},
\[
 i\in\mathcal I \quad\Longleftrightarrow\quad
 i\le N(\delta)\ \text{eventually for some fixed }\delta>0.
\]
We use the same ultrafilter for limits and eventual inequalities
unless we specify otherwise.

Suppose an orbit segment ends at distance comparable to $r$ from
zero and all its intermediate points stay at distance at least
$c_1r$ from zero. Suppose the source width tends to zero.
Section~\ref{sec:5} produced near-identity returns when the
central radii were small compared with $r$. Here the length
$q$ belongs to $\mathcal I$. At small widths the central radii
are comparable to $r$.
We first find a shorter return whose limit fixes the rescaled
endpoint with multiplier one. We then use continuation around
zero to show that the limit differs from the identity.

\begin{theorem}[A parabolic germ at vanishing width]\label{thm:10.1}
Fix a base depth $m$. Let $y_q,\ldots,y_0$ be orbit segments of lengths
$q\ge1$ with $f(y_i)=y_{i-1}$. Suppose that for some $\zeta\in\C\setminus\{0\}$
and constants $c_1,c_2>0$,
\begin{equation}\label{eq:10.1}
 y_0/r\longrightarrow\zeta,\qquad |y_i|\ge c_1r\quad(1\le i<q),\qquad
 b_q\ge c_2r,\qquad W_q\longrightarrow0 .
\end{equation}
No lower bound is imposed on $|y_q|$. There exist a time $1\le T<q$ and
a constant $\eta>0$ such that $F_T$ is eventually univalent on $D(\zeta,\eta)$
and converges there locally uniformly to a univalent map $G$ satisfying
\[
 G(\zeta)=\zeta,\qquad G'(\zeta)=1,\qquad G\ne\id .
\]
We may moreover choose $T$ so that $W_T$ is bounded away from zero and
$y_T/r\to\zeta$. For the given scales and ultrafilter, at most countably
many points are fixed with multiplier one by a nonidentity germ obtained
as a limit of $F_i$ with $i\in\mathcal I$. In particular, there
are at most countably many possible values of $\zeta$ in \eqref{eq:10.1},
even when the orbit segments, their lengths and the constants $c_1,c_2$
vary with $\zeta$.
\end{theorem}

We divide the proof into two parts. In
Sections~\ref{sub:10.1}--\ref{sub:10.4} we construct $T$ and $G$, leaving
open the possibility that $G=\id$. We then study the set of limits of
$a_j/r$ for $1\le j\le n\le N(\delta)$. We first exclude identity limits
on disks meeting the component of its complement containing zero. This
local assertion suffices to count the points of the boundary of that
component. We deduce that the entire set is countable and hence that the
local assertion applies to every open disk.

\par\Needspace{4.5\baselineskip}
\subsection{Scales and local inverse branches at small widths}\label{sub:10.1}
Fix a segment as in \eqref{eq:10.1}. Since $m$ is fixed and $y_0\to0$,
we eventually have $y_0\in V_m$. Thus the segment is admissible.
We use the coordinate $\tau(v)=y_0(1+v)$ of Section~\ref{sub:2.3},
with $U_i=P_{m+i}(y_i)$ and $\rho_i=\rad(U_i,y_i)$. We first claim that
\begin{equation}\label{eq:10.2}
 |y_i|\gtrsim b_i\gtrsim R_{m+i},\qquad 0\le u_i\le C\quad(1\le i<q).
\end{equation}
This follows from \eqref{eq:9.4} and \eqref{eq:9.5}, since
$|y_0|/|y_i|$ is bounded on this range and $R_{m+i}\le R_i$.
In particular $H(u_i)\asymp u_i^2$ in this range. Since $W_1=u_0\to\infty$
and each ratio $W_{i+1}/W_i=B(u_i)$ is bounded away from zero, the
assumption $W_q\to0$ implies $q\to\infty$. The comparison constants may
depend on $m,c_1,c_2$ and $|\zeta|$.

By \eqref{eq:2.8}, uniformly for $1\le i\le q$,
\begin{equation}\label{eq:10.3}
 \frac{\rho_i|(f^i)'(y_i)|}{2|y_0|}=\tfrac12|L_i'(0)|=(1+o(1))W_i .
\end{equation}
This holds even if $y_q=0$, since only heights at lags strictly less than
$i$ occur. It does not require $W_q\to0$. By Lemma~\ref{thm:2.3},
$L_i=f^{i-1}\chi_i-y_1$ is univalent on a fixed disk about zero, and
the inverse branch through $y_i$ over $y_0e^v$ is defined for $|v|<cW_i$.
If $W_i\le1$, Koebe growth puts the image of a smaller fixed disk
under $L_i$ in $\D$. Thus $f^i\chi_i=y_0e^{L_i}$ is univalent there.

We shall use the implication
\begin{equation}\label{eq:10.4}
 W_i\le1,\qquad 1\le i\le q\qquad\Longrightarrow\qquad R_{m+i}\asymp r .
\end{equation}
For the lower bound, eventually $q\ge m$, so \eqref{eq:9.4} gives
$R_{m+i}\ge R_{m+q}\gtrsim b_{2q}\gtrsim b_q\gtrsim r$. For the upper
bound it suffices to bound $b_i/r$. Otherwise we could choose $i$ with
$W_i\le1$ and $b_i/r\to\infty$. For every fixed $A>0$, all points
$y_0e^v$, $|v|<A$, would then belong to $V_m$ and have modulus less
than $b_i$. Thus $D(y_1,A)$ avoids $a_0,\ldots,a_{i-2}$. Successive
logarithms extend the inverse of $f^{i-1}$ through $y_i$ to this disk,
with image in $U_i$ by connectedness. Schwarz--Pick at $y_1$ would give
$A\le\rho_i|(f^{i-1})'(y_i)|=(2+o(1))W_i$, which is impossible.

\par\Needspace{4.5\baselineskip}
\subsection{Finding a common shift from the sum of squared heights}\label{sub:10.2}
Let $i_0$ be the first positive lag with $W_{i_0}\le1$. Since the ratios
$W_{j+1}/W_j$ are bounded away from zero and $W_q\to0$, we have
$i_0<q$ and $W_{i_0}\asymp1$. Hence
\[
 \sum_{j=i_0}^{q-1}u_j^2\asymp
 \sum_{j=i_0}^{q-1}H(u_j)=\log(W_{i_0}/W_q)\longrightarrow\infty .
\]
By \eqref{eq:10.4}, $\log(R_{m+i}/r)$ is bounded and nonincreasing
on $[i_0,q-1]$. Divide this interval into a bounded number of consecutive
intervals on each of which the oscillation is at most $j_0$ of
Lemma~\ref{thm:4.4}. Let $[a,b]$ be the first on which the sum
of $u_j^2$ tends to infinity. The sum over the preceding intervals is
bounded, so $W_a\gtrsim1$.

Take $\eps,T$ from Lemma~\ref{thm:4.4} on $[a,b]$.
By \eqref{eq:10.2} and \eqref{eq:4.4}, any block of at most $T$
terms has bounded square sum. Hence $T\le b-a$ and
\begin{equation}\label{eq:10.5}
 W_T\ge W_{a+T}=W_a\exp\left(-\sum_{j=a}^{a+T-1}H(u_j)\right)\gtrsim1 .
\end{equation}
The same lemma gives $G_{V_{m+b}}(0,a_T)\ge\eps/2$ and the shift
property $U_s\subset U_{s-T}$ whenever $s\in[a+T,b]$ is active.

We again use the two comparisons behind Theorem~\ref{thm:4.2}.
Here the energy diverges. The same inequalities
will now force the hyperbolic distance between the two points
to tend to zero and the ratio of radii to tend to one. Divide $[a,b]$ into thirds by cumulative
square sum, writing $[c,e]$ for the middle interval. Since each
summand is bounded,
\begin{equation}\label{eq:10.6}
 \min\left\{\sum_{j=a}^{c-1}u_j^2,\ \sum_{j=c}^e u_j^2,\
                    \sum_{j=e+1}^b u_j^2\right\}\longrightarrow\infty .
\end{equation}
All three sums still diverge after
deleting $T$ terms at either end. The last third will bring the two
marked points together, the first will compare the two conformal radii,
and the middle will supply a pair of lags where both estimates hold.

\par\Needspace{4.5\baselineskip}
\subsection{Proximity of shifted marked points and local conformal radii}\label{sub:10.3}
We first compare the marked points at lags differing by $T$. Let $s_*$
be the last active index in $[a+T,b]$. By \eqref{eq:10.6} and the bound
for blocks of length $T$, we have $s_*>e+T$ eventually. Projecting
$y_{s_*}\in U_{s_*-T}$ forward gives $y_{j+T}\in U_j$ for
$0\le j\le s_*-T$. Write
\[
 g_j=G_{U_j}(y_j,y_{j+T}),\qquad 0\le j\le s_*-T .
\]
By Schwarz--Pick, $g_j\ge g_{j+1}$. We set $g_j=+\infty$ when the
two marked points coincide. If $a+T\le s<s_*$ is active, put $j=s-T$.
Whenever $g_j<\infty$,
\begin{equation}\label{eq:10.7}
 g_j-g_{j+1}\gtrsim u_j G_{U_j}(0,y_s)\ge u_ju_s\gtrsim u_s^2 .
\end{equation}
Indeed, apply \eqref{eq:2.7} to the covering
$f\colon U_{j+1}\to U_j\setminus\{0\}$ with lifts $y_{j+1},y_{s+1}$.
Both heights downstairs are bounded by Koebe growth since
$R_{m+j}\lesssim r$ and $|y_j|,|y_s|\ge c_1r$. Inclusion gives the
middle inequality. For the last bound apply Schwarz--Pick
to $f^T:U_s\to U_j$ to get $u_s\le G_{U_j}(a_T,y_j)$.
By Lemma~\ref{thm:4.4}, the coordinate of $a_T$ in the disk model of $U_j$
centered at zero has modulus at most $e^{-\eps/2}$. When $u_j$ is
sufficiently small, the disk Green function formula gives
$G_{U_j}(a_T,y_j)\lesssim u_j$. Otherwise use boundedness of $u_s$.

\stage{Using the last third}
In the last sum in \eqref{eq:10.6} discard the first $T$ terms and
the last active term. This costs a bounded amount by \eqref{eq:4.4}
and \eqref{eq:10.2}. The terms after $s_*$ vanish, so the sum of $u_s^2$
over the active indices $e+T+1\le s<s_*$ still tends to infinity. If $g_e$ is finite, we can
sum \eqref{eq:10.7}
at the corresponding $j\ge e$, using monotonicity at the other indices.
If $g_e$ is infinite then all preceding terms are infinite. Thus
\begin{equation}\label{eq:10.8}
 \inf_{c\le j\le e} g_j\longrightarrow\infty .
\end{equation}

\stage{Using the first third}
Next compare the two pieces at $y_j$ whose depths differ by $T$.
For $a+T\le j\le b$ put
\[
 U_j^-=P_{m+j-T}(y_j),\qquad v_j=G_{U_j^-}(0,y_j),\qquad
 d_j=\frac{\rho_j}{\rad(U_j^-,y_j)}.
\]
Again $v_j=0$ if zero is absent. The $v_j$ are bounded by
\eqref{eq:10.4} and \eqref{eq:2.2}, since $j-T\ge a$ and
$|y_j|\ge c_1r$. By the estimate after Lemma~\ref{thm:2.2},
\[
 \sup_{c\le j\le e}(1-d_j)
 \le\exp\left(-c'\sum_{a+T\le j<c}u_j^2\right)\to0 .
\]
The discarded block of length $T$ has bounded energy.

\stage{Choosing two lags in the middle third}
The comparisons above hold throughout the middle third.
To determine the multiplier we also need the height at the
shallower lag to be at most a constant times the height at the
deeper lag. Shifting the sum by $T$ changes only two end blocks,
each of bounded energy. Thus
\[
 \frac{\sum_{s=c+T}^e u_{s-T}^2}{\sum_{s=c+T}^e u_s^2}
 \longrightarrow1 .
\]
Averaging over the terms with $u_s>0$ gives an active $s$ with
$u_t\le(1+o(1))u_s$, where $t=s-T$. Indeed the weighted mean of
$u_{s-T}^2/u_s^2$ with weights $u_s^2$ is at most the displayed
quotient. The shift property gives $U_s^-=U_t$ and $t$ is active.
By \eqref{eq:10.8} the hyperbolic distance between $y_s$ and $y_t$
in $U_t$ tends to zero.

\par\Needspace{4.5\baselineskip}
\subsection{The multiplier and the limiting germ}\label{sub:10.4}
There are two issues in computing the multiplier. The conformal
radii determine its modulus. To determine its argument we must
also keep a direction. The images of zero in the two disk coordinates determine this direction.
For $j=s,t$ choose $\psi_j\colon U_j\to\D$ conformal with
$\psi_j(y_j)=0$ and $\psi_j(0)=\alpha_j=e^{-u_j}$. Compare the inclusion
and the iterate in the same coordinates,
\[
 I=\psi_t\psi_s^{-1},\qquad P=\psi_t f^T\psi_s^{-1}.
\]
The two disk maps act on the marked points as follows.
\[
 \begin{array}{c|cc}
        & 0=\psi_s(y_s)&\alpha_s=\psi_s(0)\\
 \hline
 I      & \psi_t(y_s)&\alpha_t\\
 P      & 0&\psi_t(a_T)
 \end{array}
\]
We first use the column at zero. By \eqref{eq:10.8},
$I(0)=\psi_t(y_s)\to0$. Since $U_s^-=U_t$, conformal invariance
of the hyperbolic metric gives
\[
 \frac{|I'(0)|}{1-|I(0)|^2}
 =\frac{\rad(U_s,y_s)}{\rad(U_t,y_s)}
 =d_s\longrightarrow1 .
\]
Thus $|I'(0)|\to1$, and Schwarz's lemma makes the limit of $I$
a rotation. The limit of $P$ is also a rotation. Indeed $P(0)=0$, so otherwise
the strict form of Schwarz's lemma implies that for each fixed
$0<\rho<1$ we eventually have
\[
 P(\overline{\D}_\rho)\subset I(\D_\rho).
\]
Here we use strict contraction on the circle for the limit and local
inversion of $I$. This would make $f^T$ map the closure of
$\psi_s^{-1}(\D_\rho)$ into its interior, giving an attracting cycle.

\stage{Fixing the boundary direction}
We determine the two rotations from the images of zero in the disk coordinates.
Since $P$ omits $\alpha_t$, Hurwitz's theorem gives $\alpha_t\to1$.
Then $I(\alpha_s)=\alpha_t$ gives $\alpha_s\to1$. Also
$P(\alpha_s)=\psi_t(a_T)$ stays within bounded hyperbolic distance of
$\alpha_t$ by Lemma~\ref{thm:4.4}. Thus for $M=I,P$,
\[
 M(\alpha_s)\to1,\qquad
 1-|M(\alpha_s)|^2\lesssim u_t\lesssim u_s\asymp 1-\alpha_s^2 .
\]
Schwarz--Pick at $z$ and $\alpha_s$ now gives
\[
 \frac{|1-\overline{M(\alpha_s)}M(z)|^2}{1-|M(z)|^2}
 \le C\,\frac{|1-\alpha_s z|^2}{1-|z|^2}.
\]
For either limiting rotation $M_\infty(z)=\omega z$, cancellation
of $1-|z|^2$ after taking the limit gives
\[
                  |1-\omega z|^2\le C|1-z|^2,\qquad z\in\D .
\]
Letting $z\uparrow1$ yields $\omega=1$. We have used Schwarz--Pick
at the moving point before passing to the limit, since convergence on
compact subsets alone gives no control there. By distortion of
$\psi_t^{-1}$ at $0$ and $I(0)$,
\[
 (f^T)'(y_s)=
 \frac{(\psi_t^{-1})'(0)\,P'(0)}
      {(\psi_t^{-1})'(I(0))\,I'(0)}
 \longrightarrow1 .
\]

\stage{Transferring the multiplier to the terminal point}
It remains to transfer this derivative estimate to the return from
$y_T$ to $y_0$. We have $W_t\le1$ and, by \eqref{eq:10.8},
$\chi_t^{-1}(y_s)\to0$. On the common
small disk obtained after \eqref{eq:10.3}, $L_t$ has bounded oscillation and
$f^t\chi_t$ is univalent. Hence
\[
 \frac{y_T}{y_0}=\frac{f^t(y_s)}{f^t(y_t)}\longrightarrow1,\qquad
 \frac{(f^t)'(y_s)}{(f^t)'(y_t)}\longrightarrow1.
\]
For the second limit, apply distortion to $f^t\chi_t$ and $\chi_t$ separately
after affine normalization at the center. Differentiating
$f^Tf^t=f^tf^T$ at $y_s$ gives
\begin{equation}\label{eq:10.9}
 (f^T)'(y_T)=(f^T)'(y_s)\frac{(f^t)'(y_t)}{(f^t)'(y_s)}
 \longrightarrow1 .
\end{equation}

\stage{Construction of the germ, allowing the identity}
By \eqref{eq:10.5}, the logarithmic inverse branch through $y_T$ is univalent
on a disk of fixed positive radius. Since $y_0/r\to\zeta\ne0$, the change
of variables $v=\log(rz/y_0)$ gives a univalent inverse branch $J_T$ of
$F_T$ on $D(y_0/r,\rho_*)$, with $\rho_*>0$ fixed, satisfying
\[
 J_T(y_0/r)=y_T/r\longrightarrow\zeta,\qquad J_T'(y_0/r)\longrightarrow1 .
\]
The one-quarter theorem puts a fixed small disk about $\zeta$ in its image.
There $F_T$ is the inverse of $J_T$, so it is univalent and uniformly
bounded. Its limit $G$ satisfies $G(\zeta)=\zeta$ and $G'(\zeta)=1$ by
the two limits above. In particular $G$ is nonconstant, hence univalent. All choices so far
have been made along the original
ultrafilter. We shall exclude $G=\id$ after proving Theorem~\ref{thm:10.3}.

\par\Needspace{4.5\baselineskip}
\subsection{Continuation of inverse branches around zero}\label{sub:10.5}
Suppose that some $F_l$ tends to the identity on a disk. On a
smaller disk we then have an inverse branch close to the identity.
If we can continue it once around zero and keep its final value
in the disk of univalence, that value must equal its initial value.
Yet continuation of the first logarithm changes its value by
$2\pi i$. To construct the loop we must locate the singular values
of the rescaled iterates.

For $\delta>0$ and $0\le n\le N(\delta)$ define $S$ by the following
Hausdorff limit on the sphere
\[
 S\cup\{\infty\}=
 \lim\bigl(\{\infty\}\cup\{a_j/r:1\le j\le n\}\bigr).
\]
Here $S\subset\C$ is closed and disjoint from $D(0,\delta)$. Denote by
$\Omega$ the component of $\C\setminus S$ containing zero. For $n=N(\delta)$
write $S=S_\delta$.

\begin{lemma}[Continuation about zero]\label{thm:10.2}
If an open disk $D_0$ meets $\Omega$, there is no $1\le l\le n$ for which
$F_l$ converges locally uniformly to the identity on $D_0$.
\end{lemma}

\begin{proof}
Suppose $F_l\to\id$ on $D_0$ and take $z_*\in D_0\cap\Omega$,
$z_*\ne0$. On a small disk about $z_*$ the maps $F_l$ are eventually
univalent, since their derivatives tend uniformly to one. On a smaller
disk their inverse branches $J$ with values in the first disk tend to
the identity by Rouch\'e's theorem.

Follow a fixed loop based at $z_*$ in $\Omega\setminus\{0\}$ of winding
number one about zero. We may go to a small circle about zero, follow
it once and return along the same path. Cover the loop in order by a
finite chain of overlapping disks compactly contained in
$\Omega\setminus\{0\}$. Eventually these disks avoid every $a_j/r$,
$1\le j\le n$. Hence $J$ continues along the chain by successive
logarithms, univalently on each disk. When the continuation reaches a new disk, choose a point of
overlap with the preceding one. There the value and derivative tend to
those of the identity. Koebe
distortion gives normality there, and the identity theorem propagates
convergence to the identity throughout the disk.

The final preimage of $z_*$ thus also tends to $z_*$, so it equals
the initial one by univalence on the first disk. But along the loop
$f^{l-1}(rJ(z))$ is a logarithm of $rz/\lambda$ and changes by $2\pi i$.
This is a contradiction.
\end{proof}

\par\Needspace{4.5\baselineskip}
\subsection{Countability of the limit set and of the fixed points}\label{sub:10.6}
\par\noindent\textit{Fixed points of nonidentity germs.}\enspace
For fixed scales and ultrafilter the fixed points of all nonidentity
holomorphic limits of the $F_l$ on disks form an at most countable set.
For each such point choose a limit germ $G$ and rational disks
$D'\Subset D$ containing the point, with $G$ defined on $D$, no other
fixed point in $D$, and $G(\overline{D'})\subset D$. Here rational
means that the center has rational coordinates and the radius is rational.
If two germs $G,H$ use the same pair, then $GH=HG$ on $D'$, by passing
to the limit in the commuting iterates. For the chosen fixed point $z$
of $G$, the point $H(z)\in D$ is fixed by $G$. Hence $H(z)=z$ and the
two chosen points coincide. This proves the assertion without a
restriction on the multiplier.

It remains to make sure that the germs we count differ from the
identity. Lemma~\ref{thm:10.2} does this on disks meeting $\Omega$.
We can therefore count the points of $\partial\Omega$ before we
know whether $\C\setminus S$ is connected. At a boundary point
we distinguish two possibilities for the derivative $D_j$ at
a time representing that point.

If one representative has derivative bounded away from zero,
an accumulation of such returns would produce an identity limit.
When all derivatives vanish in the limit, a nonidentity germ
isolates the point. These two counts give countability of
$\partial\Omega$. Once $S=\partial\Omega$, the loop argument
applies on arbitrary disks.
\begin{theorem}[Countability and exclusion of identity limits]\label{thm:10.3}
For every $\delta>0$ and $0\le n\le N(\delta)$, the set $S$ above is
at most countable. In particular, $S_\delta$ is at most countable.
If $l\in\mathcal I$ is positive, then $F_l$ cannot converge locally
uniformly to the identity on any fixed nonempty open disk.
\end{theorem}

\begin{proof}
Fix $\delta$ and $n$. We first count $\partial\Omega$, since
Lemma~\ref{thm:10.2} applies on a neighborhood of every point of this
boundary. For each
$\zeta\in\partial\Omega\subset S$, the Hausdorff limit gives a time
$1\le j\le n$ with $a_j/r\to\zeta$, which we call a representative of
$\zeta$. For example, at each index take a time minimizing
the spherical distance to $\zeta$. By Proposition~\ref{thm:9.1}, $F_j$
is univalent and omits zero on a common $D(0,c\delta)$. The one-quarter
theorem gives $|D_j|\le4|a_j/r|/(c\delta)$. All representative times
are chosen along the same ultrafilter.

\stage{Representatives with nonzero limiting derivative}
First consider the points admitting a representative with $\lim|D_j|>0$.
Group them by $|\zeta|\le M$ and $\lim|D_j|\ge1/K$, with $M,K$ positive
integers. Each group is finite. Otherwise take distinct points $\zeta_\nu$
and representatives $j_\nu$ in a single group. By the bounds on the values
and derivatives at the center and the growth theorem, each $F_{j_\nu}$
has a univalent ultrafilter limit $Q_\nu$ on the common small disk, with
$Q_\nu(0)=\zeta_\nu$. Now take an ordinary subsequence in $\nu$ so that
$Q_\nu$ converges locally uniformly to a univalent map $Q$. Indeed, $|Q_\nu(0)|\le M$ and
$1/K\le |Q_\nu'(0)|\le4M/(c\delta)$. The limit satisfies
$Q(0)\in\partial\Omega$ since the boundary is closed.

We choose two distinct times along the original ultrafilter whose
limits both equal $Q$. For each positive integer $k$, require that $F_{j_k}$ and $F_{j_{k+1}}$
each differ from their respective limits by less than $1/k$ on
$\overline D(0,c\delta/2)$ and that each error at the center be less than
$|\zeta_k-\zeta_{k+1}|/3$. For each fixed $k$ these conditions hold on
a set in the ultrafilter. Let $k$ tend to infinity sufficiently slowly
along the original ultrafilter, retaining also the bounds on the two times.
The two images of zero lie in disjoint disks by the center estimates,
so the times are distinct.
Order them as $i<j\le n$. Both maps tend to the same $Q$. On a fixed
neighborhood of $Q(0)$ we can take the local inverse with values near
zero to obtain
\[
 F_{j-i}=F_j\circ F_i^{-1}\longrightarrow\id .
\]
Existence and convergence of this inverse branch follow by Rouch\'e's
theorem on a fixed small circle about zero. This neighborhood meets
$\Omega$, contrary to Lemma~\ref{thm:10.2}.

\stage{Representatives with vanishing derivative}
For each remaining boundary point $\zeta$, every representative satisfies
$|D_j|\to0$. Fix a base depth $m$ and set $q=j$, $y_i=a_{j-i}$ for
$0\le i\le j$. Then $y_q=0$, $y_0/r\to\zeta\ne0$ and
$|y_i|\ge b_j\ge\delta r$ for $1\le i<q$. Since $R_{m+j}\lesssim b_j\le|a_j|$, we get from
\eqref{eq:10.3}
\[
 W_j=(1+o(1))\frac{R_{m+j}|D_j|}{2|a_j|}
     \lesssim |D_j|\longrightarrow0 .
\]
The construction under \eqref{eq:10.1} through
Section~\ref{sub:10.4} now gives $1\le T<j$ and a fixed neighborhood
of $\zeta$ on which $F_T$ tends to a univalent map fixing $\zeta$ with
multiplier one. Only the construction up to this point is needed.
Its disk meets $\Omega$ since $\zeta\in\partial\Omega$, and $T\le n$.
Lemma~\ref{thm:10.2} therefore excludes the identity on this disk.
The rational disk argument counts the remaining boundary points.

\stage{The equality $S=\partial\Omega$}
We have shown that $\partial\Omega$ is at most countable. Hence
$\C\setminus\partial\Omega$ is path connected. Indeed, given any two
points in this complement, choose an intermediate vertex off the at most
countably many lines determined by either endpoint and a deleted point.
Both segments of the resulting polygonal path avoid all deleted points.
The set $\Omega$ is nonempty and both open and closed in
$\C\setminus\partial\Omega$. Thus
$\Omega=\C\setminus\partial\Omega$ and
$\partial\Omega\subset S\subset\C\setminus\Omega=\partial\Omega$.
In particular every open disk meets $\Omega$. Given $l\in\mathcal I$ with $l>0$,
take $\delta>0$ such that $l\le N(\delta)$. Applying Lemma~\ref{thm:10.2}
with $n=N(\delta)$ proves the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:10.1}]
It remains to exclude the identity for a general terminal point.
Since $T<q$ and $b_T\ge b_q\ge c_2r$, the germ constructed after
\eqref{eq:10.9} is a limit of $F_T$ with $T>0$ and $T\in\mathcal I$.
By Theorem~\ref{thm:10.3} it is nonidentity. The counting argument allows
the orbit segments and times to be chosen separately for each point,
provided the sequence of scales and the ultrafilter are the same.
This also proves the last assertion of the theorem.
\end{proof}


\headingroom
\topic{Continuing inverse branches and selecting returns}
\section{Continuing inverse branches to a common disk}\label{sec:11}
\running{CONTINUATION ON A COMMON DISK}
Suppose the inverse branches along an orbit segment are defined on
a common disk for all lags $i\in\mathcal I$ up to its length $q$.
How far can we continue them when $b_q/r\to0$? We compare the
width at lag $q$ with the width at the first lags for which $b_i$
is small compared with $r$. If the ratio stays below one by a
fixed amount, Section~\ref{sec:5} gives a return close to the
identity. Otherwise we can continue the inverse branch at lag
$q$ on every smaller hyperbolic disk.

We keep the notation $\mathcal I$, $F_i$, $N(\delta)$ and $S_\delta$
of Section~\ref{sec:10}. In particular,
\begin{equation}\label{eq:11.1}
 S_*=\{0\}\cup\bigcup_{\delta\in\mathbb Q_{>0}}S_\delta
 \quad\text{is at most countable},\qquad
 R_{m+N(\delta)}\lesssim b_{N(\delta)}\le C\delta r .
\end{equation}
The countability assertion follows from Theorem~\ref{thm:10.3}. The bounds hold eventually for each fixed $\delta>0$, with $C$ independent of $\delta$. Indeed,
for $N=N(\delta)\ge1$, \eqref{eq:9.4} gives
\[
 R_{m+N}\le R_N\lesssim b_N\lesssim b_{2N}\le b_{N+1}<\delta r .
\]
This estimate is uniform in the base depth $m$.
Write $B=\overline{S_*}$ for the closure in the plane. The distinction between
the countable set $S_*$ and its closure will matter at the boundary of the disk.

\par\Needspace{4.5\baselineskip}
\subsection{A return or continuation of the inverse}\label{sub:11.1}
Consider an admissible orbit segment of length $q\ge1$ in either terminal
coordinate of Section~\ref{sec:2}. The base depth may vary.
Assume the height bounds of Section~\ref{sec:5} and $|y_i|\ge cr$
for $1\le i<q$, with $c>0$ fixed. We allow $y_q=0$.
We ask whether the width changes by a factor tending to one after
the singular orbit comes within $o(r)$ of zero. More precisely,
consider the condition
\begin{equation}\label{eq:11.2}
 1\le t\le q,\quad b_t/r\longrightarrow0
 \quad\Longrightarrow\quad W_q/W_t\longrightarrow1.
\end{equation}

\begin{lemma}[A return when the width decreases at large lags]\label{thm:11.1}
Let $0<e\le C$ vary with the orbit segment. Assume that
\[
 W_q=O(e),\qquad
 \inf_{\substack{1\le i\le q\\ i\in\mathcal I}}
 \lim_{\U}(W_i/e)>0 .
\]
If $W_q/e\to0$ or \eqref{eq:11.2} fails, there exists $1\le D<q$ with
\begin{equation}\label{eq:11.3}
 \lim_{\U}(W_D/e)>\lim_{\U}(W_q/e),\qquad
 \tau^{-1}(y_D)=o(e),\qquad A_D(ez)/e\longrightarrow z
\end{equation}
locally uniformly near zero. For $\tau(v)=y_0(1+v)$ with $e=1$
and $y_0/r\to w\ne0$, this gives $y_D/r\to w$ and $F_D\to\id$ near $w$.
\end{lemma}
\begin{proof}
We find $1\le t<q$ with $b_t/r\to0$ and
$\lim_{\U}W_t/e>\lim_{\U}W_q/e$. If $W_q\asymp e$, this is precisely
the failure of \eqref{eq:11.2}. If $W_q/e\to0$, then $q$ exceeds
every $i\in\mathcal I$. Choose $t=N(\delta)<q$ with
$\delta\downarrow0$ so slowly that $b_t/r\to0$ by the estimate
in \eqref{eq:11.1} and $W_t/e$ retains a fixed positive lower bound.

Take $0<c_1<c_2$ strictly between the two limits. Since
$R_{m+t}\lesssim b_t=o(r)$, the heights from $t$ through $q-1$
are uniformly small by \eqref{eq:2.2}. The endpoint estimate in
Section~\ref{sec:5} and Lemma~\ref{thm:5.1} apply to the crossing
of $[c_1e,c_2e]$ with $r_*=cr$. They give a shift $D$ with
$W_D\ge W_{I+D}\ge c_1e$. Evaluating \eqref{eq:5.2} at zero gives
the marked point in \eqref{eq:11.3}. The forward limit is the last
assertion of Lemma~\ref{thm:5.1}. For $\tau(v)=y_0(1+v)$ use
$F_D(z)=(y_0/r)(1+A_D(rz/y_0-1))$.
\end{proof}

\begin{corollary}[Continuation on hyperbolic balls]\label{thm:11.2}
Let $V\subset U_0$ be simply connected, possibly varying, with $y_0\in V$.
If $u_0\to\infty$, take $e=1$ and assume $0\notin V$ and
$\rad(V,y_0)\asymp|y_0|$. If $u_0$ is bounded, take $e=\rad(V,y_0)\le C$.
Suppose that for every $i\in\mathcal I$ with $1\le i\le q$ the inverse of $f^i$
taking $y_0$ to $y_i$ is eventually defined on $V$.
If no return as in \eqref{eq:11.3} occurs, the inverse of $f^q$ taking $y_0$ to
$y_q$ is eventually defined and univalent on every ball of fixed
hyperbolic radius about $y_0$ in $V$.
\end{corollary}
\begin{proof}
Write $J_i$ for the given inverses. Their images lie in $U_i$ by
connectedness. Schwarz--Pick gives
$\rho_i|(f^i)'(y_i)|\ge\rad(V,y_0)$, so $W_i/e$ has a common
positive lower bound by Lemma~\ref{thm:2.3}.

If $W_q/e\to\infty$, the lifts in that lemma suffice. On a ball of
fixed radius in $V$ we have $|z-y_0|=O(e)$ by the Koebe growth theorem
when $u_0$ is bounded. If $u_0\to\infty$, the logarithm of $z/y_0$ vanishing
at $y_0$ is bounded there by integration of the logarithmic derivative
of a Riemann map omitting zero. Both bounds fit inside the lift disk
of radius comparable to $W_q$.

Otherwise $W_q=O(e)$, so \eqref{eq:11.2} holds by Lemma~\ref{thm:11.1}.
If $q\in\mathcal I$, the hypothesis applies directly. In the remaining case take
$i=N(\delta)<q$ with $\delta\downarrow0$ slowly enough that
$b_i/r\to0$ and $J_i$ still exists on $V$. The disk self-map
$\Psi_{q,i}=\chi_i^{-1}f^{q-i}\chi_q$ fixes zero and its derivative
there has modulus $W_q/W_i\to1$. It tends to a rotation, so the
inverse fixing zero exists on every fixed compact subdisk eventually.
By Schwarz--Pick, $\chi_i^{-1}J_i$ maps our ball into such a subdisk.
Thus $\chi_q\Psi_{q,i}^{-1}\chi_i^{-1}J_i$ is the required inverse.
\end{proof}

\par\Needspace{4.5\baselineskip}
\subsection{Images of the source disk}\label{sub:11.2}
Up to now we have varied the endpoint and pulled it back. We next
vary the source and follow it forward, keeping the same numbering
by lag. All maps $g_i$ below are defined on the one source disk
$\D$. This makes it possible to compare their boundary behavior
along a single radius.
From now on fix the base depth $m$ unless specified otherwise. Consider an admissible orbit segment $y_q,\ldots,y_0$ in the coordinate $\tau(v)=y_0(1+v)$,
with $q\ge 1$, $r\to0$ and $|y_0|\asymp r$. We keep $y_i$ for the original marked points.
Varying the mark in the source disk gives the maps and hyperbolic derivatives
\[
 g_i=(f^{q-i}\circ\chi_q)/r,\qquad
 g_0=F_i\circ g_i,\qquad \lambda_i(z)=\Psi_{q,i}^{\#}(z).
\]
Here $0\le i\le q$ for $g_i$ and $1\le i\le q$ for $\lambda_i$.
Assume $|y_i|\ge cr$ for $1\le i\le q$ and $W_q\asymp1$.
The heights at positive lags are bounded by \eqref{eq:9.5}. Thus
$g_0=(y_0/r)\exp L_q$ has a locally univalent limit $G_0$ omitting zero by
Lemma~\ref{thm:2.3}.

For each variable index $0\le i<q$, the maps $g_i$ have a locally uniform spherical limit
$G_i$. It is identically infinite, a nonzero constant, or a locally univalent map omitting
zero. Indeed, on a fixed small neighborhood of any compact subset of $\D$, the maps $g_0$
eventually have a uniform radius of local univalence. The same holds for all $g_i$ since
$g_0=F_i\circ g_i$. Since $g_i$ omits zero, the quarter theorem bounds $|g_i'/g_i|$ uniformly
on the compact set. Integration along chains of disks compares $|g_i(z)|$ with $|g_i(0)|$ up
to a factor depending only on the compact set. Thus either $g_i$ tends to infinity or it is
locally bounded, in which case Hurwitz's theorem applied to the derivatives gives the
classification above. The bound at the center and the comparison on compact sets give
\begin{equation}\label{eq:11.4}
 \inf_{\substack{z\in K\\0\le i<q}} |g_i(z)|\ge c_K>0
 \qquad(K\Subset\D).
\end{equation}
Thus every nonconstant $G_i$ is holomorphic and locally univalent
on $\D$. In particular, $G_0$ is one of these maps.

For the rest of this section suppose that $G_0(\D)\cap B=\varnothing$
and that \eqref{eq:11.2} holds.

\begin{lemma}[The covering defined by the terminal map]\label{thm:11.3}
Under the hypotheses above, $G_0$ universally covers the component of $\C\setminus B$ containing $G_0(0)$.
\end{lemma}

\begin{proof}
For $1\le i\le q$ choose the rotations of the $\chi_i$ so that $\Psi_{q,i}'(0)>0$, keeping
$\chi_q$ fixed. Take a compact path in $\C\setminus B$ starting at $G_0(0)$ and a
bounded open tube about it whose closure is still in this open set. Choose positive rationals
$\delta\to0$ so slowly that the tube eventually avoids $a_j/r$ for $1\le j\le N(\delta)$.
For each fixed $\delta=1/k$ the closure of the tube misses $S_\delta$.
The definition of $S_\delta$ by Hausdorff convergence gives the
required avoidance for that $k$, and a diagonal choice gives the claim. We
may also require $b_{N(\delta)}\le C\delta r$. Put $a=\min(q,N(\delta))$. If $a=q$, then
$\Psi_{q,a}=\id$. If $a<q$, then $\Psi_{q,a}'(0)=W_q/W_a\to1$ by \eqref{eq:11.2}. Thus
$\Psi_{q,a}\to\id$ locally uniformly on the disk. Since
\[
 g_0=(f^a\chi_a/r)\circ\Psi_{q,a},
\]
taking local inverses of the last factor close to the identity on each compact subset gives
$f^a\chi_a/r\to G_0$.

Take the inverse branch of $f^a\chi_a/r$ sending $g_0(0)$ to the disk center. It continues
successively over a finite chain of disks in the tube covering the path. Indeed, take
logarithms successively on the target disks multiplied by $r$, which avoid all relevant
singular values. These target disks lie in $V_m$ and the inverse branches take values in
$U_a$, so we may postcompose with $\chi_a^{-1}$.
The resulting maps take values in $\D$. The limit on the first disk takes the value zero at
$G_0(0)$ and hence still takes values in the open disk. The overlaps propagate this
conclusion along the chain. Composing with $f^a\chi_a/r$ and passing to the limit gives
continuation of the inverse branch of $G_0$ along the path.

To lift a path starting at the image of another point of $\D$, prepend the $G_0$-image of a
path in $\D$ from zero to that point. Thus inverse germs continue along arbitrary paths, and
monodromy on small disks gives a covering. The source disk is simply connected, proving the
claim.

\end{proof}

\par\Needspace{9\baselineskip}
\subsection{Radial limits and disjoint images}\label{sub:11.3}
\begin{proposition}[No common cap with disjoint images]\label{thm:11.4}
Under the hypotheses of Section~\ref{sub:11.2} consider all
nonconstant $G_i$ with $i\in\mathcal I$ and $0\le i<q$, including
$G_0$. There is no cap $E=\D\cap D(\xi_0,s)$, $\xi_0\in\T$,
$0<s<1$, on which these maps are univalent with pairwise disjoint
images. Indices are distinct if they are eventually unequal.
\end{proposition}

Disjoint images would bound the sum of the areas swept out by
the maps. Integration along radii then gives one direction
usable for all the nonconstant limits. On this radius the
derivative estimates force an overlap. Appendix~\ref{app:5568} makes this choice
before passing back to the finite maps.


\headingroom
\section{Matching the inverse at a prescribed endpoint}\label{sec:12}
\running{MATCHING INVERSE BRANCHES}
To find a return of the marked point we need two maps $g_i$
that nearly agree near zero. Proposition~\ref{thm:11.4}
concerns intersections of their limiting images near the
\emph{boundary} of the source disk. How do we get from one
to the other? The line field will make each nonconstant limit
under consideration a universal covering. Intersections then
give automorphisms of $\D$ relating pairs of maps. If these
automorphisms move the center a definite distance, a small
boundary cap has disjoint images, contrary to
Proposition~\ref{thm:11.4}. Otherwise compactness gives the two
maps we want.

\par\Needspace{4.5\baselineskip}
\subsection{The domain of convergence to a univalent line field}\label{sub:12.1}
Fix arbitrary scales $r\to0$ and a free ultrafilter.
Let $\mathcal R$ consist of the points having a neighborhood on
which $\mu_r(z)=\mu(rz)$ converges in $L^1_{\mathrm{loc}}$ to a
\emph{univalent line field} in the sense of
\cite[Definition~4.1]{ref6}. This means that in a local conformal
coordinate $\phi$ the limit is constant. In the original coordinate
it has the form
\[
  \omega\,\overline{\phi'}/\phi',\qquad |\omega|=1 .
\]
The continuous representatives agree on overlaps and define a
line field $\nu$ on the open set $\mathcal R$. Both $\mathcal R$
and $\nu$ depend on the scales and the ultrafilter.

For any variable time $i\ge0$, we have $F_i^*\mu_r=\mu_r$. If $F_i\to H$
locally uniformly on a connected open set and $H$ is nonconstant, then $H$ is locally
univalent since $F_i'$ never vanishes. By \eqref{eq:6.12} and its local inverse form, we have $z\in\mathcal R$ if and only if $H(z)\in\mathcal R$.
At all such points $H^*\nu=\nu$.

The closure $B$ introduced in Section~\ref{sec:11} satisfies
\begin{equation}\label{eq:12.1}
 \mathcal R\cap B=\varnothing,\qquad B\text{ is unbounded and has no isolated points}.
\end{equation}
By Proposition~\ref{thm:9.3}, $0\notin\mathcal R$. Indeed,
convergence on a disk about zero would give an ordinary convergent
subsequence on a smaller disk by the convention of Section~\ref{sub:1.2}. For each fixed $M>0$ let
$j$ be the first index with $b_j\le Mr$. By \eqref{eq:9.4},
$cMr\le b_j=|a_j|\le Mr$ with $c$ independent of $M$. The limit of
$a_j/r$ belongs to $S_\delta$ for any fixed positive rational $\delta<cM$.
Thus $S_*$ is unbounded and accumulates at zero.

Take any small closed disk avoiding zero with interior meeting $S_\delta$
and boundary missing it. Such disks can be chosen arbitrarily small by
countability. Take the first $j\le N(\delta)$ with $a_j/r$ in this disk.
Its limit $p$ is interior and $b_j\asymp r$. By \eqref{eq:9.3}, $F_j$
is univalent and omits zero on a fixed disk about zero. The quarter
theorem bounds $|F_j'(0)|$ from above. On a fixed smaller disk about $p$
inside the chosen disk the inverse through zero exists by avoidance of
earlier singular values. It takes values in $V_{m+j}/r$, whose conformal
radius at zero is bounded by \eqref{eq:9.4}. Schwarz--Pick bounds the
inverse derivative at $a_j/r$, giving a positive lower bound for
$|F_j'(0)|$. Thus $F_j$ has a univalent limit $H$ near zero with $H(0)=p$.
By invariance $p\notin\mathcal R$. Moreover $H$ maps the nearby points
of $S_*$ into $S_*$, since $F_j(a_i/r)=a_{i+j}/r$ and $\mathcal I$ is closed under addition by \eqref{eq:9.4}. Consequently $p$ is
an accumulation point of $S_*$. Such $p$ are dense in $B$ away from
zero. This proves \eqref{eq:12.1}.

\begin{lemma}[Continuation to a covering map]\label{thm:12.1}
Let $A$ be a component of $\mathcal R$, and let $i\in\mathcal I$. If $F_i$ converges
locally uniformly to a nonconstant holomorphic map on an open disk in $A$, then it converges
locally uniformly throughout $A$, and its limit is a covering of a component of $\mathcal R$ by $A$.
\end{lemma}

Straighten the limiting fields on overlapping charts. A
transition preserving the constant line is affine in those
coordinates. Appendix~\ref{app:5843} treats continuation at the boundary of the chart.

\par\Needspace{9\baselineskip}
\subsection{A return by matching inverse branches}\label{sub:12.2}
We now work with two disks. The maps $g_i$ all have the same source
$\D$, whereas the return we seek acts on a neighborhood of the
terminal point $w$ in the rescaled plane. We shall first compare
the limits on $\D$ and then recover the return at $w$ by local
inversion.
\begin{proposition}[Matching at the prescribed endpoint]\label{thm:12.2}
Take an orbit segment as in Proposition~\ref{thm:9.4} with fixed base depth
and $y_0/r\to w\ne0$, allowing $r\asymp|y_0|$. Suppose $W_q\asymp1$
and \eqref{eq:11.2} holds. Then for some $1\le D\le q$ we have
\[
 y_D/r\longrightarrow w,\qquad F_D\longrightarrow\id
 \quad\text{locally uniformly near }w.
\]
\end{proposition}

\begin{proof}
It will suffice to find two maps $g_a,g_b$ approaching the same
univalent germ on the source disk. Equality of their limiting
images alone would leave an ambiguity, since two lifts through
a covering may differ by a deck transformation.
Use the maps of Section~\ref{sec:11}. By \eqref{eq:9.15},
\begin{equation}\label{eq:12.2}
 \chi_q^*\mu\longrightarrow \omega\,\overline{\chi'}/\chi'
 \quad\text{in }L^1_{\mathrm{loc}}(\D),
\end{equation}
where $\chi$ is the univalent limit of $\widetilde\chi_q$ and $|\omega|=1$. Since
$g_i^*\mu_r=\chi_q^*\mu$, a change of variables by local inverses gives, for every nonconstant $G_i$,
\begin{equation}\label{eq:12.3}
 G_i(\D)\subset\mathcal R,\qquad
 G_i^*\nu=\omega\,\overline{\chi'}/\chi' .
\end{equation}
Write $\Omega_i$ for the component of $\mathcal R$ containing $G_i(\D)$.
In particular $G_0(\D)$ avoids $B$ by \eqref{eq:12.1}.
Lemma~\ref{thm:11.3} identifies $G_0(\D)$ with the component of
$\C\setminus B$ containing $w$. Since $\Omega_0$ is contained in
that component, $G_0$ universally covers $\Omega_0$.

Suppose $i\in\mathcal I$, $0<i<q$, and $G_i$ is nonconstant.
Local inversion in $F_i g_i=g_0$ gives a nonconstant limit of $F_i$
on a disk in $G_i(\D)$. By Lemma~\ref{thm:12.1},
\begin{equation}\label{eq:12.4}
 F_i\longrightarrow Q_i:\Omega_i\to\Omega_0,\qquad
 Q_iG_i=G_0,\qquad Q_i\ \text{is a covering}.
\end{equation}
Set $Q_0=\id$. Since $G_0$ is a universal covering, $G_i$ is also a universal covering of
$\Omega_i$. Indeed, project a path in $\Omega_i$ by $Q_i$, then lift by $G_0$. Uniqueness of
lifting by $Q_i$ gives the required lift. In particular, the deck group of $G_i$ is a
subgroup of the deck group $\Delta=\{T\in\Aut(\D):G_0T=G_0\}$ of $G_0$.

\stage{The deck group}
For $T\in\Delta$ we have $T^*(G_0^*\nu)=G_0^*\nu$. By \eqref{eq:12.3}, $\chi T\chi^{-1}$
therefore preserves the constant field $\omega$ on $\chi(\D)$. Its derivative is real, hence
constant, so the map is affine with nonzero real slope. This representation is faithful. The
group acts freely and discretely. There can be no element of slope $-1$, since such an
element has order two and a nonidentity disk automorphism of finite order has an interior
fixed point. If two elements fail to commute, their commutator is a nonzero translation and
one of the two slopes has modulus different from one. Conjugating the translation by positive
or negative powers of that element gives nontrivial deck transformations tending to the
identity, a contradiction. Thus $\Delta$ is abelian. Any nonidentity element is hyperbolic or
parabolic. In upper half-plane coordinates its centralizer consists respectively of positive
dilations or real translations. Discreteness makes $\Delta$ trivial or infinite cyclic.

A parabolic generator would make $\Omega_0$ conformally equivalent to a
punctured disk, by the exponential map in translation coordinates. A
conformal isomorphism $\D^*\to\Omega_0$ has no essential singularity
at zero by univalence and no pole since $B$ is unbounded. It extends
univalently, making the image of zero an isolated point of the complement
of $\Omega_0$, necessarily in $B$. This contradicts \eqref{eq:12.1}.
Thus $\Delta$ is trivial or hyperbolic cyclic.

\stage{A common cap under a separation hypothesis}
Let $\mathcal T$ consist of the disk automorphisms $T$ with
$G_k=G_0T$ for some $k\in\mathcal I$, $0\le k<q$, with
$\Omega_k=\Omega_0$. We first show that $T(0)=0$
implies $k=0$ and $T=\id$. For $k=0$ this follows from the free deck action. For $k>0$, the
field identity makes $\chi T\chi^{-1}$ affine of real slope. If $T(0)=0$, then $T'(0)=\pm1$
and $T^2=\id$. Taking the branch of $G_0^{-1}$ through the center, the identity $F_kg_k=g_0$
gives $F_k\to G_0T^{-1}G_0^{-1}$ near $w$. Thus $F_{2k}\to\id$ on a smaller disk,
contradicting Theorem~\ref{thm:10.3} since $2k\in\mathcal I$ by \eqref{eq:9.4}.

Suppose for a moment that
\begin{equation}\label{eq:12.5}
 \inf_{T\in\mathcal T\setminus\{\id\}} d_{\D}(T(0),0)>0 .
\end{equation}

If $\Delta$ is trivial, $G_0$ is conformal and $Q_k=G_0T^{-1}G_0^{-1}$ for these $T$. These
automorphisms of $\Omega_0$ commute because the maps $F_k$ commute and convergence in
\eqref{eq:12.4} is locally uniform on the whole component. Thus for any nonidentity
$T_0\in\mathcal T$, all of $\mathcal T$ lies in the centralizer of $T_0$. If $\Delta$ is
hyperbolic cyclic, $Q_kG_0T=G_0$ gives $T^{-1}\Delta T\subset\Delta$. Conjugation preserves
hyperbolic translation length, so the generator must go to itself or its inverse. Thus $T$
preserves the unordered pair of endpoints of the axis.

These restrictions on $\mathcal T$ give a cap common to all its nonidentity elements. More
precisely, with at most two exceptions, each $\xi\in\T$ has a cap $E=\D\cap D(\xi,s)$ with
\begin{equation}\label{eq:12.6}
 T(E)\cap E=\varnothing\qquad(T\in\mathcal T,\ T\ne\id).
\end{equation}
The assertion is immediate if $\mathcal T=\{\id\}$. Otherwise, in the elliptic case the
centralizer of $T_0$ is conjugate in the disk to the rotation group. For a nonelliptic
element the centralizer in upper half-plane coordinates consists of real translations or
positive dilations. The stabilizer of the endpoint pair also allows $z\mapsto-c/z$, $c>0$.
Remove the fixed point of the translations or the two endpoints of the dilations in these
coordinates. Suppose collisions occur for caps shrinking to a remaining $\xi$. If the
corresponding transformations have a convergent subsequence in $\Aut(\D)$, its limit is
nonidentity by \eqref{eq:12.5} and must fix $\xi$, contrary to the explicit forms above.
Otherwise the translation parameters diverge in modulus, or the positive factors tend along a
subsequence to zero or infinity. The images then approach one of the removed endpoints, again
impossible.

Since every nonconstant $G_i$ with $i\in\mathcal I$ is a universal covering with deck group
contained in $\Delta$, \eqref{eq:12.6} makes all these maps univalent on this same cap. If
two such images with $i<j$ meet, then $\Omega_i=\Omega_j$. Given $G_j(z'')=G_i(z')$ with
$z',z''\in E$, equivalence of universal coverings gives $T\in\Aut(\D)$ with $T(z'')=z'$ and
$G_j=G_iT$. The identity $F_i g_j=g_{j-i}$ and \eqref{eq:12.4} yield
\[
 G_{j-i}=Q_iG_j=Q_iG_iT=G_0T .
\]
Here $j-i>0$ and $j-i\in\mathcal I$, hence $T\in\mathcal T\setminus\{\id\}$, contrary
to \eqref{eq:12.6}. This gives exactly the cap excluded by
Proposition~\ref{thm:11.4}. Thus \eqref{eq:12.5} fails.

\stage{Matching the branches}
We may therefore take distinct $T_h\in\mathcal T$ with $T_h(0)\to0$ and pass to a subsequence
on which $T_h$ converges to a rotation $R$. For a given $k$ the transformations differ only
by left multiplication by deck transformations and form a closed discrete set. Only finitely
many terms of this convergent sequence can therefore correspond to the same $k$. Passing to a
further subsequence, we may assume that the corresponding times are pairwise eventually
distinct.

For each consecutive pair order the times as $0\le a<b<q$ along $\U$. The two limits
tend to $G_0R$, univalent near zero with value $w$ there. On a small
closed disk let $h$ grow slowly to keep this order and obtain $g_a,g_b\to G_0R$.
We need no uniform lower bound on $b_{b-a}/r$.

Put $D=b-a$. There are two inverse compositions, with different
domains. By local inversion on smaller disks,
\[
 \begin{aligned}
  g_a g_b^{-1}&\longrightarrow\id &&\text{near }w,\\
  g_a^{-1}g_b&\longrightarrow\id &&\text{near }0 .
 \end{aligned}
\]
Indeed, the two images contain a common neighborhood of $w$
by Rouch\'e's theorem, and on a smaller disk about zero both
maps take values there. The first composition equals $F_D$
because $F_Dg_b=g_a$. The second identifies the point on the
given orbit, since
\[
 g_D=F_a g_b=g_0(g_a^{-1}g_b)\longrightarrow G_0 .
\]
Evaluating at zero gives $y_D/r\to w$.
\end{proof}


\headingroom
\section{Return domains and their limiting automorphisms}\label{sec:13}
\running{DOMAINS OF IDENTITY CONVERGENCE}
We now start with a return close to the identity. We shall recover a
whole component of $\C\setminus B$ from that return, without assuming
that the marked point carries the line field. The same obstruction to
a common cap will imply nondiscreteness on this component.

\par\Needspace{4.5\baselineskip}
\subsection{A fixed sequence of return times}\label{sub:13.1}
For a positive time $s$, let $\mathcal O(s)$ be the union of the open disks on which $F_s$
tends locally uniformly to the identity. Each component of $\mathcal O(s)$ is simply connected. Indeed, applying the maximum principle to $F_s-\id$ on any
Jordan curve in a component puts the enclosed region in the same component. Each component
also omits zero by Hurwitz's theorem, since the positive iterates omit zero and their limit
on the component is nonconstant.

Let $A$ be such a component. On any $K\Subset A$, $F_s$ is eventually univalent. On a
slightly larger compact neighborhood the derivative tends uniformly to one, separating nearby
points, and convergence of the values separates points a fixed distance apart. It follows
that the initial iterates $F_j$, $0\le j\le s$, are all univalent on $K$ simultaneously.
Omission of zero and the quarter theorem give the eventual bound
\begin{equation}\label{eq:13.1}
 \sup_{0\le j\le s}\sup_K |F_j'/F_j|\le C_K .
\end{equation}
Every variable initial iterate $F_j$ has a locally uniform spherical limit on $A$. Indeed,
integrating \eqref{eq:13.1} along chains of disks compares the moduli on a compact set with
the modulus at a fixed point of $A$. If the latter tends to zero or infinity, the same holds
locally uniformly. Otherwise the maps are locally bounded and bounded away from zero.
Normality and eventual univalence on compact sets then give either a nonzero constant or a
univalent limit omitting zero.

Suppose the limit $H$ is univalent. We claim that $H$ maps $A$ conformally onto a component
$C$ of $\mathcal O(s)$. On small disks in $H(A)$ take inverse branches $J$ of $F_j$
converging to $H^{-1}$. The identities
\[
 F_s=F_j F_s J,\qquad F_{s-j}=F_sJ
\]
give $H(A)\subset\mathcal O(s)$ and $F_{s-j}\to H^{-1}$ on $H(A)$. Now $F_{s-j}$ is itself an
initial iterate, so it has a limit on the entire component $C$ containing $H(A)$. This limit
agrees with $H^{-1}$ on $H(A)$ and is therefore univalent. By the same argument its image
lies in $\mathcal O(s)$, hence in $A$. The identity theorem makes the two maps mutual
inverses.

\par\Needspace{4.5\baselineskip}
\subsection{The choice of a return time}\label{sub:13.2}
\begin{proposition}[A component of the complement of the limit set]\label{thm:13.1}
Let $D$ be a variable positive integer. Suppose $F_D\to\id$ on a fixed neighborhood of
$a\in\C^*$ and $\liminf_{\U}\min_{0\le j\le D}|F_j(a)|>0$. Then one can choose $1\le d\le D$
with $b_d/r\to0$ so that the component $A$ of $\mathcal O(d)$ containing $a$ is the entire
component of $\C\setminus B$ containing $a$. The domain $A$ is simply connected, $0\notin A$,
and for every $K\Subset A$,
\begin{equation}\label{eq:13.2}
 \liminf_{\U}\min_{0\le j\le d}\inf_{z\in K}|F_j(z)|>0.
\end{equation}
Consider all positive times $t\in\mathcal I$ such that $F_t$ converges locally uniformly on
$A$ to an automorphism $H_t$. The group $\mathcal G\subset\Aut(A)$ generated by these
automorphisms and their inverses is nondiscrete and abelian. Each nonidentity group element
or its inverse is realized by such a positive time, and no positive time in $\mathcal I$
realizes the identity.
\end{proposition}

\begin{proof}
There is a choice of time to make. An earlier return may converge
to the identity on a larger domain than the original one. We choose
the domain first by taking the largest available extension. We will
then recover its conformal radius from the width and use this to
verify \eqref{eq:11.2}.

\stage{Choosing the time}
Let $A(D)$ be the component of $\mathcal O(D)$ containing $a$.
Call $1\le s\le D$ a candidate if $F_s\to\id$ on $A(D)$, and
let $A(s)$ be the component of $\mathcal O(s)$ containing $A(D)$.
For candidates $s\le t$ we have $A(t)\subset A(s)$ by normality of the
initial iterates on $A(t)$ and the identity theorem on $A(D)$.

We can choose a candidate $d$ with $A=A(d)$ containing every $A(s)$.
Enumerate all closed disks with rational centers and radii compactly
contained in some $A(s)$. For each disk choose one such $s$. The
minimum of the first $k$ times eventually equals one of them along
the ultrafilter, so its iterates converge to the identity on the first
$k$ disks by nesting. Let $k\to\infty$ sufficiently slowly to keep the
uniform error below $1/k$ there. The resulting time $d$ works since
the interiors of these disks cover the union and all $A(s)$ contain
$A(D)$. In particular
\begin{equation}\label{eq:13.3}
 1\le s\le d,\quad F_s\to\id\text{ near }a
 \quad\Longrightarrow\quad A\text{ is a component of }\mathcal O(s).
\end{equation}
Indeed the convergence extends to $A$ by the initial iterate argument,
so $s$ is a candidate. Integrating \eqref{eq:13.1} from $a$ along chains
of disks in $A$ proves \eqref{eq:13.2}. Also $b_d/r\to0$ by
Theorem~\ref{thm:10.3}.

\stage{Avoiding the singular orbit}
We have $A\cap B=\varnothing$. Indeed, if $a_i/r\to v\in A$ for some positive time $i\in\mathcal I$, then $i<d$ and \eqref{eq:13.2} gives a common positive lower bound for
$|a_{i+j}|/r$ for $0\le j\le d-i$. Since $b_i/r$ has a positive lower bound as well, $b_d/r$
cannot tend to zero. Openness of $A$ gives the claimed avoidance of the closure.

\stage{Recovering the widths}
Take $y_i=f^{d-i}(ra)$, $0\le i\le d$. Then $y_0/r\to a$ and
$|y_i|\ge cr$ with $c>0$ fixed throughout the segment.
For any fixed base depth $m$ the segment is eventually admissible
because $y_0\in V_m$. By \eqref{eq:9.5} the heights at positive lags are bounded.
Normalize the maps $\chi_i$ by $\chi_i'(0)>0$. Consider the times $s$ satisfying
\begin{equation}\label{eq:13.4}
 1\le s\le d,\qquad y_s/r\to a,\qquad
 F_s\to\id\quad\text{on a fixed neighborhood of }a .
\end{equation}
These include $s=d$. By \eqref{eq:13.3}, the component of $\mathcal O(s)$ containing $a$ is $A$ for
every such $s$.

For any $s$ satisfying \eqref{eq:13.4} and $K\Subset A$, we eventually have $rK\subset U_s$.
Indeed, take a connected relatively compact neighborhood in $A$ containing $K,a$ and
eventually $y_s/r$. Its dilation by $r$ maps under $f^s$ into $V_m$ because $F_s\to\id$
uniformly on its closure. Taking $K$ to be a fixed closed disk centered at $a$ and using
$y_s/r\to a$ gives $\rho_s\gtrsim r$. The reverse bound follows from \eqref{eq:2.3}. From
$F_s'(y_s/r)\to1$ and \eqref{eq:2.8},
\[
 (2+o(1))W_s=\rho_s |(f^s)'(y_s)|/|y_0|\asymp1.
\]
Let $X_s=\lim_{\U}\chi_s/r$, a univalent map. By Lemma~\ref{thm:2.3},
$F_s(\chi_s/r)=(y_0/r)\exp L_s$ forms a normal family in the source disk. Its limit agrees
with $X_s$ near the center and therefore throughout the disk. Taking local inverses of
$\chi_s/r$ near each image point gives $F_s\to\id$ on $X_s(\D)$, so $X_s(\D)\subset A$.

Conversely, $\chi_s^{-1}(r\,\cdot)$ is eventually defined on each relatively compact
subdomain of $A$. Its limit $J$ satisfies $J(a)=0$ since $y_s/r\to a$ and we have
local Cauchy bounds. Thus $J(A)\subset\D$ and $X_s J=\id_A$. This proves
\[
 X_s(\D)=A,\qquad \rho_s/r\to\rad(A,a),\qquad W_s/W_d\to1 .
\]
Indeed, $X_s(0)=a$ and $X_s'(0)=\lim_{\U}\rho_s/r$. Since the terminal point $y_0$ is the
same for $s$ and $d$, the formula for $W_s$ above gives the last limit.

This also proves \eqref{eq:11.2} for $q=d$. Indeed $W_d\asymp1$,
so $W_i\ge W_d$ supplies the common lower bound in
Lemma~\ref{thm:11.1} with $e=1$. Failure of \eqref{eq:11.2}
would give a lag $s$ satisfying \eqref{eq:13.4} with
$\lim_{\U}W_s>\lim_{\U}W_d$, whereas $W_s/W_d\to1$.

We now know that $G_0=X_d$ maps $\D$ conformally onto $A$.
Since $A$ avoids $B$, Lemma~\ref{thm:11.3} identifies it with
the component of $\C\setminus B$ containing $a$.

\stage{Nondiscreteness}
By Theorem~\ref{thm:10.3}, $b_d/r\to0$, so $t<d$ for all $t\in\mathcal I$.
Let $\mathcal G\subset\Aut(A)$ be the group generated by limits of
$F_t$ that are automorphisms of $A$, where $t>0$ and $t\in\mathcal I$.
The set $\mathcal I$ is closed under addition by \eqref{eq:9.4}.
If two times give automorphisms, their sum gives the composition in
either order, since the iterates
commute. For $t_1<t_2$ with limiting automorphisms $H_1,H_2$, take local inverse branches of
$F_{t_1}$ converging to $H_1^{-1}$ and use $F_{t_2}=F_{t_2-t_1}F_{t_1}$. This gives
$F_{t_2-t_1}\to H_2H_1^{-1}$ on $A$. We have $t_2-t_1\in\mathcal I$ since
$b_{t_2-t_1}\ge b_{t_2}$. Thus $\mathcal G$ is abelian. Grouping the positive and negative
powers in any word shows that each nonidentity element or its inverse is realized by a
positive time in $\mathcal I$. Such a time cannot give the identity by Theorem~\ref{thm:10.3}.

Suppose $\mathcal G$ is discrete. Use $X=X_d:\D\to A$ to conjugate the group to the unit
disk. As in the proof of \eqref{eq:12.6}, apart from at most two exceptions, every boundary
point has a cap $E$ such that all nonidentity elements send $X(E)$ off itself. Indeed, a
nontrivial discrete abelian group of disk automorphisms lies in the centralizer of one of its
nonidentity elements. Thus it is a finite rotation group or, in half-plane coordinates, a
hyperbolic or parabolic cyclic group.

For each $i\in\mathcal I$ we have $G_i=Q_i X$ with
$Q_i=\lim_{\U} F_{d-i}|_A$, since $\chi_d/r\to X$ locally uniformly.
If $G_i$ is nonconstant, the initial iterate argument shows that $Q_i$ is a
conformal isomorphism of $A$ onto a component $C_i$ of $\mathcal O(d)$
and $F_i\to Q_i^{-1}$ on $C_i$. In particular $G_i$ is univalent.

If $G_i(E)$ and $G_j(E)$ meet for two such indices $i<j$, then $C_i=C_j$. Using
$F_j=F_{j-i}F_i$ on that component and taking local inverses of $F_i$ gives
\[
 F_{j-i}\longrightarrow Q_j^{-1}Q_i\qquad\text{on }A .
\]
The limit belongs to $\mathcal G$ and is nonidentity by Theorem~\ref{thm:10.3}. Yet $Q_i
X(z')=Q_j X(z'')$ for some $z',z''\in E$, so the limit sends $X(z')$ to $X(z'')$, a
contradiction. Thus the images of $E$ under the nonconstant limits are disjoint, giving
the common cap ruled out by
Proposition~\ref{thm:11.4}. Hence $\mathcal G$ is nondiscrete.
\end{proof}


\headingroom
\section{When a fixed inverse disk survives}\label{sec:14}
\running{THE COMMON RADIUS CRITERION}
Suppose the limiting widths at effective lags have a common
positive lower bound. We seek a time $D$ at which the marked
preimage returns to the rescaled endpoint $w$ and the return
map tends to the identity.

If $W_q\to0$ or \eqref{eq:11.2} fails, Lemma~\ref{thm:11.1}
finds a short shift. For $W_q\asymp1$ under \eqref{eq:11.2},
Proposition~\ref{thm:12.2} matches two inverse branches. Both give
$y_D/r\to w$ and $F_D\to\id$ near $w$.
It remains to bound the intermediate images away
from zero. This is the remaining hypothesis of
Proposition~\ref{thm:13.1}, which places $w$ outside $B$.
\begin{proposition}[A criterion for a common inverse radius]\label{thm:14.1}
Let $x$ be a Lebesgue point of $\mu$ with $|\mu(x)|=1$. We allow $x$ to vary with the index
in a bounded set separated from zero, in which case we require uniform Lebesgue point
estimates. Consider an orbit segment
\[
 q\ge1,\qquad y_i=f^{q-i}x,\qquad y_0/r\longrightarrow w\ne0,
 \qquad |y_i|\ge cr\quad(1\le i\le q)
\]
with $c>0$ fixed. In the coordinate $\tau(v)=y_0(1+v)$ at any fixed base
depth we have
\begin{equation}\label{eq:14.1}
 w\notin B\quad\Longleftrightarrow\quad
 \inf_{\substack{1\le i\le q\\ i\in\mathcal I}}\lim_{\U}W_i>0 .
\end{equation}
If these equivalent conditions hold, in particular if $W_q$ stays bounded
away from zero, there are $1\le D\le q$ and an open disk $D_0$ containing $w$ such that
\begin{equation}\label{eq:14.2}
 y_D/r\longrightarrow w,\qquad F_D\longrightarrow\id
 \quad\text{locally uniformly on }D_0,\qquad
 \liminf_{\U}\min_{0\le j\le D}|F_j(w)|>0 .
\end{equation}
In particular, $b_D/r\to0$.
\end{proposition}

\begin{proof}
Fix the base depth $m$. Eventually $y_0\in V_m$, so the orbit segment is
admissible. If $w\notin B$, fix a disk about $w$ with closure disjoint
from $B$. For every $i\in\mathcal I$ with $1\le i\le q$, the dilated disk
eventually avoids $0,a_1,\ldots,a_i$. The inverse taking $y_0$ to $y_i$
exists there with image in $U_i$. Schwarz's lemma gives
$\rho_i|(f^i)'(y_i)|\gtrsim r$ with a constant independent of $i$.
By \eqref{eq:2.8} this proves the forward implication of \eqref{eq:14.1}.

\stage{From a uniform lower bound to a return}
Now assume just the width bound on the right. It suffices to prove
\eqref{eq:14.2}, for then Proposition~\ref{thm:13.1} puts $w$ in a
component of $\C\setminus B$. Proposition~\ref{thm:9.4} at scale
$|y_0|\asymp r$ gives $W_q=O(1)$, and \eqref{eq:9.5} bounds the heights
at positive lags.
If $W_q\to0$ or \eqref{eq:11.2} fails, Lemma~\ref{thm:11.1}
with $e=1$ gives the first two conclusions in \eqref{eq:14.2}.
Otherwise $W_q\asymp1$ and \eqref{eq:11.2} holds. In this case
Proposition~\ref{thm:12.2} gives the same two conclusions.

In either case $F_D$ is eventually univalent on a smaller fixed disk. Every initial iterate is
univalent there and every positive iterate omits zero. The logarithmic derivative bound
\eqref{eq:13.1} on a still smaller disk gives
\[
 |F_j(w)|=(1+o(1))|F_j(y_D/r)|=(1+o(1))|y_{D-j}|/r
 \qquad(0\le j\le D)
\]
uniformly in $j$. This gives the final bound of \eqref{eq:14.2}. Theorem~\ref{thm:10.3} gives
$b_D/r\to0$.
\end{proof}

A lower bound for $W_q$ alone suffices for the criterion, by
monotonicity. We apply this observation at successive strict minima
of the distance to zero.

\begin{theorem}[Ratios of successive minima tend to one]\label{thm:14.2}
Let $x\in J(f)\setminus\{0\}$ be a Lebesgue point of $\mu$ with $\mu(x)\ne0$. Suppose its
orbit avoids $\Gamma$ and accumulates at zero. As $q$ tends to infinity through the times when $|f^q x|$ attains a new strict minimum,
\[
 \log\frac{\min_{0\le j<q}|f^j x|}{|f^q x|}\longrightarrow0 .
\]
\end{theorem}

\begin{proof}
Suppose to the contrary that for some fixed $b>0$ and a sequence of such records we have
\begin{equation}\label{eq:14.3}
 y_i=f^{q-i}x,\qquad r=|y_0|\to0,\qquad
 |y_i|\ge e^b r\quad(1\le i\le q).
\end{equation}
At any fixed base depth Corollary~\ref{thm:8.4} bounds $W_q$ away
from zero. Take an ultralimit $w$ of $y_0/r$ with $|w|=1$.
Proposition~\ref{thm:14.1} gives $1\le D\le q$ with $y_D/r\to w$,
contradicting \eqref{eq:14.3}.
\end{proof}


\headingroom
\section{The return group on a fixed disk}\label{sec:15}
\running{THE RETURN GROUP}
We now follow the first alternative of Section~\ref{sub:1.3}.
Suppose that the rescaled point of entry tends to a point outside $B$.
Proposition~\ref{thm:13.1} gives a domain $A$ and a return time
$d$ for which $F_d\to\id$ on $A$. The action of the limiting
automorphisms on $A$ will determine the choice of annulus.
We retain the notation $\mathcal G,H_t$ of Proposition~\ref{thm:13.1}.
Thus $A$ is a component of both $\mathcal O(d)$ and $\C\setminus B$,
the group $\mathcal G\subset\Aut(A)$ is nondiscrete and abelian, and
$b_d/r\to0$.
We will use first entry to rule out rotations. In the two
remaining cases we record both the time of an iterate and its
translation in a strip or a half-plane. A basis for the resulting
lattice will supply the two times required by
Definition~\ref{thm:6.1}. A bound on the hyperbolic displacement
in the inner disks will rule out the strip and determine the
inward direction in the half-plane.

The following observation will identify the limits of intermediate
iterates. Suppose $j\in\mathcal I$, $z\to z_*\in A$ and
$F_j(z)\to z^*\in A$. Then
\begin{equation}\label{eq:15.1}
 F_j\longrightarrow H\in \mathcal G\quad\text{locally uniformly on }A .
\end{equation}
Indeed $0\le j\le d$ eventually. If the limit were constant, its
value would be $z^*$, where $F_{d-j}$ has a normal limit. Thus
$F_{d-j}F_j$ would have a constant limit, contradicting $F_d\to\id$.
The nonconstant limit maps $A$ onto the component of $\mathcal O(d)$ containing
$z^*$, which is $A$ itself. This includes $j=0$.

\par\Needspace{4.5\baselineskip}
\subsection{Return times and the lattice of translations}\label{sub:15.1}

We identify two sequences of integers if they are eventually equal along the ultrafilter.
Eventual comparison gives a total order on the resulting times. Let $\mathcal T_+$ consist of
the positive times $t\in\mathcal I$ for which $F_t\to H_t\in\Aut(A)$ locally uniformly on $A$.
Put
\[
 \mathcal T=(-\mathcal T_+)\cup\{0\}\cup\mathcal T_+,\qquad
 H_{-t}=H_t^{-1},\qquad H_0=\id .
\]
The sum and difference laws proved in Proposition~\ref{thm:13.1}
make $\mathcal T$ an additive group and $t\mapsto H_t$ a homomorphism
onto $\mathcal G$. Its kernel is trivial by Theorem~\ref{thm:10.3}.
We use negative times only in this group.

Since $A$ is simply connected and omits zero, it is conformally equivalent to the disk. Fix a
nonidentity element of $\mathcal G$. Every element of $\mathcal G$ commutes with it. If it has an interior fixed
point, take a conformal isomorphism $P\colon\D\to A$ sending zero to that point. The whole
group then acts by rotations in this coordinate. We call this the elliptic case.

Otherwise the chosen automorphism has one boundary fixed point
in the parabolic case and two in the hyperbolic case. In the
parabolic case put the fixed point at infinity in the right
half-plane. The centralizer consists of
vertical translations. In the hyperbolic case put the fixed points at $0,\infty$ in the upper
half-plane. The centralizer consists of positive dilations, since interchanging the two points
conjugates the given element to its inverse. Using $Z=-i\log z$ in the latter case, we can
write both nonelliptic cases in the form
\begin{equation}\label{eq:15.2}
 P\colon S\longrightarrow A,\qquad
 S=\{Z=X+iY:0<X<B_0\},\qquad
 P^{-1}H_tP(Z)=Z+i\beta_t ,
\end{equation}
where $P$ is a conformal isomorphism, $B_0=\pi$ in the hyperbolic case and $B_0=\infty$ in the
parabolic case. The map $\beta\colon\mathcal T\to\R$ is an injective homomorphism. Its image is
nondiscrete. As in Section~\ref{com:cylinder}, we use $a,b$ for the lengths of two translations and
$T$ for the sum of their times. We reserve $u_0$ for the height in the coordinate $\tau(v)=y_0(1+v)$.

Density of the displacements provides small translations, but says
little about their times. To verify the overlap condition we need
bounded integer coefficients for both time and displacement in
\eqref{eq:6.2}. We therefore retain the time as an extra real
coordinate. In the resulting plane the group will be discrete.
\begin{lemma}[A basis for the return times]\label{thm:15.1}
In the nonelliptic case the group $\mathcal T$ has a $\Z$-basis $p,q\in\mathcal T_+$ such that
\begin{equation}\label{eq:15.3}
 \beta_p=a>0,\qquad \beta_q=-b<0,\qquad a/b\notin\mathbb Q,\qquad p\asymp q .
\end{equation}
Put $T=p+q$, $g=\gcd(p,q)$ and $L=T/g$. Then $L\to\infty$.
For every nonnegative time $j$,
\[
  j\in\mathcal I \quad\Longleftrightarrow\quad j=O(T).
\]
In particular $T=o(d)$.
\end{lemma}

Recording time as well as displacement separates nearby
translations on bounded time intervals. A lattice basis can
then be chosen with positive times and opposite displacements
(Appendix~\ref{app:6476}).

We will use that the translations realized at positive times are dense.
In fact $ma-nb$ with $m,n$ positive integers range over a dense subset
of $\R$, by irrationality of $a/b$. They are realized at times $mp+nq$.

\par\Needspace{4.5\baselineskip}
\subsection{First entry rules out rotations}\label{sub:15.2}

\begin{proposition}[Exclusion of rotations]\label{thm:15.2}
Suppose that $x$ varies in a bounded set of Lebesgue points with
$|\mu(x)|=1$ and uniform Lebesgue point estimates. If for some $k\ge0$
\begin{equation}\label{eq:15.4}
 f^kx/r\longrightarrow w\in A,\qquad
 \min_{0\le i\le k}|f^ix|/r\ge |w|-o(1),
\end{equation}
then $\mathcal G$ is not elliptic.
\end{proposition}

\begin{proof}
Suppose it is elliptic and take $P:\D\to A$ as above. Choose
$h\in\mathcal T_+$. The rotation $P^{-1}H_hP$ is irrational, since
a fixed positive multiple of $h$ cannot realize the identity.
Choose $|P^{-1}(w)|<\rho<1$ and put $V=rP(\D_\rho)$.

No point $f^ix$, $0\le i\le k$, can approach the boundary in the
sense that $f^ix/r\to P(Z)$ with $|Z|=\rho$. Indeed, if $k-i=O(h)$
then $k-i\in\mathcal I$ by \eqref{eq:9.4}. By \eqref{eq:15.1} a
rotation carries $Z$ to $P^{-1}(w)$, which is impossible. Otherwise
$(k-i)/h\to\infty$. The maximum principle for $1/P$ gives
$\min_{|\xi|=\rho}|P(\xi)|<|w|$. Some fixed positive power of the
irrational rotation therefore moves $Z$ to a point with smaller
image modulus than $|w|$. Advancing by the corresponding multiple
of $h$ stays within the orbit segment and contradicts \eqref{eq:15.4}.

At the first entry $z=f^sx\in V$, the point $z/r$ thus stays in a
compact subset of $P(\D_\rho)$. The inverse of $f^s$ through $x$
extends to every fixed hyperbolic ball about $z$ in $V$. For $s>0$
this follows from Corollary~\ref{thm:11.2} with $\tau(v)=y_0(1+v)$.
Indeed $V\subset V_m$ at any fixed base depth, $\rad(V,z)\asymp r$,
and \eqref{eq:9.5} bounds the heights at positive lags. For
$i\in\mathcal I$ with $1\le i\le s$, successive logarithms give
the required inverse branch on $V$, since
$P(\overline{\D}_\rho)$ misses $B$. A return in \eqref{eq:11.3}
would give an earlier point in $V$. For $s=0$ the assertion is immediate.

In particular we may lift $rP$ through $f^s$ on a smaller concentric
disk containing both zero and $P^{-1}(z/r)$ in a fixed compact
subset. Lemma~\ref{thm:8.1} gives a continuous nonvanishing limit
in $L^1_{\rm loc}$ for $(rP)^*\mu$ there. By \eqref{eq:6.12} and
invariance, the limiting rotation preserves this field near zero.
At zero this requires a real multiplier, a contradiction.
\end{proof}

\par\Needspace{4.5\baselineskip}
\subsection{Overlaps and the parabolic case}\label{sub:15.3}

\begin{lemma}[The overlap condition]\label{thm:15.3}
In the nonelliptic case the charts $\Pi_n=rP$ and times $p,q$ of
\eqref{eq:15.2} and \eqref{eq:15.3} satisfy Definition~\ref{thm:6.1}.
\end{lemma}

\begin{proof}
Only the overlap condition needs proof. Take $0\le u,v<T$ and
$Z,W$ in a fixed compact subset of $S$ with $f^u(rP(Z))=f^v(rP(W))$.
If $u=v$, eventual univalence of $F_d$ on fixed compact subsets of $A$ gives $Z=W$, since
$u<T<d$ eventually. Otherwise interchange the two sides if necessary so that $u<v$. Applying
$f^{T-u}$ to the common image and dividing by $r$ gives
\[
 F_T(P(Z))=F_{v-u}(F_T(P(W))).
\]
In the $P$ coordinate the limit of $F_T$ is translation by $i(a-b)$. Thus $F_T(P(W))$ and
$F_T(P(Z))$ both have limits in $A$. By \eqref{eq:15.1}
the time $v-u$ belongs to $\mathcal T_+$, so $v-u=mp+lq$ for fixed
integers $m,l$. The common displacement $i(a-b)$ cancels in the
limit, giving $Z-W\to i(ma-lb)$ as required. These coefficients are
uniformly bounded. The time is at most $T$ and the displacement
is bounded by the diameter of the compact set, so only finitely
many vectors of the lattice in Lemma~\ref{thm:15.1} are possible.
\end{proof}

\par\Needspace{4.5\baselineskip}
\subsection{The inward direction of the annulus}\label{sub:15.4}

\begin{lemma}[The kernel of the inner disks]\label{thm:15.4}
In the setting of Definition~\ref{thm:6.1}, take the inward sign
$\sigma$ of Lemma~\ref{thm:6.3}. Suppose $\Pi_n=rP$, where
$P\colon S=I+i\R\to A$ is a conformal isomorphism and $A$ is a maximal
connected open set on which $F_d(z)=f^d(rz)/r$ tends locally uniformly to the identity, with
$d>0$. Write
\[
 S_x=\{Z\in S:\sigma(\Re Z-x)>0\}.
\]
With any point of $P(S_x)$ as base point, the kernel of $D(x)/r$ is precisely $P(S_x)$.
Moreover, the inward end of $I$ is unbounded. In particular a strip of finite width is
impossible, and if $I=(0,\infty)$ then $\sigma=1$.
\end{lemma}

Follow a compact substrip on either side of the cross section.
Kernel convergence identifies the component seen from inside
the disk (Appendix~\ref{app:6630}).

\begin{proposition}[The limiting automorphisms in the nonelliptic case]\label{thm:15.5}
If the action is nonelliptic, every nonidentity element of $\mathcal G$ is parabolic. In \eqref{eq:15.2} one may take $S=\{\Re Z>0\}$,
and the inward direction of the annulus constructed in the dynamical plane from $\Pi_n=rP$ and
$p,q$ corresponds to increasing $\Re Z$. Thus under the record condition of
Proposition~\ref{thm:15.2} only this case can occur.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{thm:6.3} using Lemma~\ref{thm:15.3}. Since $A=P(S)$ is a component of $\mathcal O(d)$, Lemma~\ref{thm:15.4}
requires infinite width on the inward side. This excludes the hyperbolic case, in which both
ends are finite. In the parabolic case it forces the inward direction to be that of increasing
$\Re Z$.
\end{proof}


\headingroom
\topic{Area expansion at the two return scales}
\section{Lifting the stretch through one more return}\label{sec:16}
\running{LIFTING THROUGH AN EXTRA RETURN}
We prove a lifting result that applies to both choices of annuli.
Proposition~\ref{thm:16.3} estimates the change of area under the
lift $J$ and proves that $f^{k+T}J$ is univalent. Thus univalence
persists for a full return time $T$ after the first entry at time
$k$. We shall use this fact to compare entries into different disks.

Assume the hypotheses of
Definition~\ref{thm:6.1} with chart $\Pi_n$ and use the inward sign $\sigma$ of Lemma~\ref{thm:6.3}. We also assume that the coordinate interval is unbounded in the inward
direction and that the closure of the inner disk omits zero. In the half-plane case these
properties follow from Lemmas~\ref{thm:15.4} and~\ref{thm:6.4}, respectively. In the
whole-plane case the first is automatic and the second again follows from
Lemma~\ref{thm:6.4}.

Fix a cross section $X$ and write
\[
 D=D(X),\qquad \phi=\phi_X:D\longrightarrow\D,\qquad
 h_X=-\log|\phi|,\qquad \phi(c)=0.
\]
We use the normalization of Section~\ref{sub:6.6}, in particular
$d_X=Hh_X/(2\pi)$. To apply Proposition~\ref{thm:6.9} we will
pull the disk coordinate back to a Lebesgue point of the field.

\par\Needspace{4.5\baselineskip}
\subsection{Lower bounds for the initial iterates and the puzzle piece}\label{sub:16.1}
Let $r\to0$ and put $F_i(v)=f^i(rv)/r$ as before. We consider two cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On the right half-plane we take $\Pi_n=rP$, where $P$ maps the half-plane conformally
onto the domain $A$ of Proposition~\ref{thm:13.1} in the parabolic case of Proposition~\ref{thm:15.5}. We have $d/T\to\infty$, $b_d/r\to0$, and
\[
 \inf_{\substack{v\in K\\0\le j\le d}}|F_j(v)|\gtrsim_K 1
 \qquad(K\Subset A).
\]
\item On compact subsets of the $Z$-plane we use the rescaled affine maps
$\Pi_n(Z)=r(\zeta_n+s_n\xi_n Z)$, with $|\zeta_n|\asymp1$, $s_n\to0$, and $|\xi_n|=1$. Here
$b_T/r\to0$. At some bounded sequence of points $Z_n$ we have
\[
 \min_{0\le j\le T}|f^j \Pi_n(Z_n)|\gtrsim r.
\]
\end{enumerate}
In this section all hypotheses refer to the ultrafilter used to take
the limit. In particular, for a product ultrafilter the constant
$\delta>0$ in the definition of $\mathcal I$ is independent of both
indices.

\begin{lemma}[Location of the inner disk]\label{thm:16.1}
In either case $D$ lies in a puzzle piece of depth $T$, and $R_T\lesssim r$. For each time
$i\in\mathcal I$, $D$ eventually avoids $0,a_1,\ldots,a_i$.
\end{lemma}

\begin{proof}
Put $d_*=d$ in case \textup{(i)} and $d_*=T$ in case \textup{(ii)}. We first prove
\begin{equation}\label{eq:16.1}
 \inf_{\substack{z\in D\\0\le j\le d_*}} |f^j(z)|\gtrsim_X r.
\end{equation}
In case \textup{(ii)}, $\Pi_n^{-1}f^T \Pi_n$ converges locally uniformly to a translation. Hence
$f^T\Pi_n$ is eventually univalent on any prescribed closed disk, and so is every $f^j\Pi_n$ with
$0\le j\le T$. These maps omit zero there, by the form of $\Pi_n$ for $j=0$ and by omission of
zero under $f$ for $j>0$. Choose a disk containing both the compact set under consideration
and all $Z_n$. Applying the Koebe quarter theorem on a slightly larger disk bounds the
logarithmic derivatives uniformly on the chosen disk. Integration from $Z_n$ now gives a
uniform positive lower bound for $|f^j\Pi_n|/r$ on the compact set.

Thus in both cases we have this lower bound on each compact subset of the parameter domain
for $0\le j\le d_*$. At any fixed parameter point the translation limit for $M_T$ gives
$|\Pi_n|+|f^T\Pi_n|=O(r)$. Applying $\max(|u|,|f^Tu|)\gtrsim b_T$ from \eqref{eq:9.1} at
$u=\Pi_n(Z)$ and using \eqref{eq:9.4}, we obtain $R_T\lesssim b_T\lesssim r$.

We next transfer the lower bound to $\Gamma(X)$. Each point of this curve has the form
$v=f^{t_l}\Pi_n(Z)$, where $0\le t_l<T$ and $Z$ stays in a fixed compact set. For $j+t_l\le
d_*$ the bound applies directly. Otherwise write
\[
 f^jv=f^{j+t_l-T}\Pi_n(M_T(Z)).
\]
The displacement $M_T(Z)-Z$ is bounded and asymptotically vertical, so the new parameter
still lies in a fixed compact subset of the parameter domain. Since $0\le j+t_l-T\le d_*$,
this proves the bound on the whole boundary. The maximum principle applied to $1/f^j$ gives
\eqref{eq:16.1} in $D$, also for $j=0$ since $0\notin\overline D$.

Suppose $a_l\in D$ for some $1\le l\le i$ with $i\in\mathcal I$. Then $b_l\ge b_i\gtrsim r$,
so $l<d_*$ since $b_{d_*}/r\to0$. By \eqref{eq:16.1} at $a_l$, all $a_j$ with $l\le j\le d_*$
have modulus $\gtrsim r$. Together with the bound for $b_l$, this gives $b_{d_*}\gtrsim r$, a
contradiction.

Finally, $f^{2T-t_l}v=f^{2T}\Pi_n(Z)=O(r)$ uniformly on $\Gamma(X)$.
If $v\in\Gamma_T$, forward invariance gives
$f^{2T-t_l}v\in\Gamma$, whereas $\Gamma$ stays a positive distance
from zero. Thus the curve $\Gamma(X)$ misses $\Gamma_T$ and, by
connectedness, lies in one puzzle piece of depth $T$. The piece
is simply connected, so it also contains $D$.
\end{proof}

\par\Needspace{4.5\baselineskip}
\subsection{The inverse branch at first entry}\label{sub:16.2}
Let $x$ vary in a bounded set on which $|\mu|=1$ and the Lebesgue point estimates are
uniform. Suppose $k\ge0$ and $z=f^kx$ satisfy
\begin{equation}\label{eq:16.2}
 z\in D,\qquad
 f^jx\notin D,\quad |f^jx|\ge c_*r\quad(0\le j<k),
\end{equation}
where $c_*>0$ is fixed. Thus $k$ is the first entry time into $D$. No depth assumption is needed yet.

\begin{lemma}[Continuation at first entry]\label{thm:16.2}
For each fixed $K<\infty$, the inverse branch of $f^k$ that takes $z$ to $x$ is eventually
defined and univalent on the hyperbolic ball of radius $K$ about $z$ in $D$.
\end{lemma}

\begin{proof}
We use the coordinate $\tau(v)=y_0+v$ at base depth $T$. Although $T$ varies, the estimates
from Sections~\ref{sec:2} and~\ref{sec:5} used here are uniform in the base depth. Put
$y_i=f^{k-i}x$ and $U_i=P_{T+i}(y_i)$. Lemma~\ref{thm:16.1} gives $D\subset U_0$ and
$R_{T+i}\le R_T\lesssim r$. Since $|y_i|\gtrsim r$ by \eqref{eq:16.1} and \eqref{eq:16.2},
the heights $u_i$, including $u_0$, are uniformly bounded. Put $e=\rad(D,z)$. Univalence of
$f^T$ on $D$ excludes $z+2\pi i$ from $D$, so the quarter theorem gives $0<e\le8\pi$.

The case $k=0$ is immediate. For $k>0$ apply
Corollary~\ref{thm:11.2} with $V=D$. For each $i\in\mathcal I$ with $1\le i\le k$, Lemma~\ref{thm:16.1} gives the required inverse
on $D$ by successive logarithms. A return \eqref{eq:11.3} at lag
$l$ would give $y_l=z+o(e)\in D$, since $D(z,e/4)\subset D$ by
the quarter theorem. This contradicts first entry in \eqref{eq:16.2}.
\end{proof}

\stage{How the singular orbit bounds a lift}
Suppose we follow a lift forward by $m$ steps and divide by $r$.
A nonconstant limiting image must avoid $B$. We will use this
fact qualitatively in Section~\ref{sec:17} and as a derivative
bound in Sections~\ref{sec:18} and~\ref{sec:20}.

Use the scales and ultrafilter defining $B$ and $\mathcal R$.
Let $J$ be univalent on a fixed domain $V$ containing $1$, with
$J(1)=x$ as above. Let $m\ge1$ and suppose $B_n=f^mJ/r$ is
univalent there. If $B_n\to B_0$ locally uniformly with $B_0$
nonconstant, then
\begin{equation}\label{eq:16.3}
 B_0(V)\subset\mathcal R\subset\C\setminus B .
\end{equation}
Indeed $f^mJ\to0$, so $B_n^*\mu_r=J^*\mu$ converges to a univalent line field by
Lemma~\ref{thm:8.1}. Apply \eqref{eq:6.12} to local inverses, then
use \eqref{eq:12.1}. This also works on an exhaustion.

\stage{Estimating a derivative at a prescribed scale}
Take $v$ in a fixed compact subset of $V$, with $|B_n(v)|$
bounded and $D(v,\rho)\subset V$ for a fixed $\rho>0$.
Let $d_n>0$ have positive lower limit along $\U$. Then
\begin{equation}\label{eq:16.4}
 \rho\lim_{\U}\frac{|B_n'(v)|}{d_n}
 \le 4\lim_{\U}\frac{\dist(B_n(v),B)}{d_n}.
\end{equation}
Indeed $B_n$ omits zero, so $\rho|B_n'(v)|\le4|B_n(v)|$.
Distortion gives normality on $V$. If the limit is constant the
left side vanishes. Otherwise \eqref{eq:16.3} puts the limiting
image in $\C\setminus B$. Apply the quarter theorem on the disk
of radius $\rho$ about the limit of $v$. This proves the bound
for $d_n=1$ and hence for the indicated scales by division.
If $d_n\to\infty$ both sides vanish.

In the two applications of \eqref{eq:16.4}, take the inner limit
first. The number $\lim_{\U}d_n$ can depend on the outer index
and may tend to zero. The constant in the inequality is independent
of that index. For $w\in B$ the two consequences in the product
limit are
\[
 \begin{aligned}
 |B_n(v)-w|=o(d_n)&\quad\Longrightarrow\quad |B_n'(v)|=o(d_n),\\
 |B_n(v)-w|=O(d_n)&\quad\Longrightarrow\quad |B_n'(v)|=O(d_n).
 \end{aligned}
\]
Here $w$ may vary. It suffices that the hypotheses hold along
$\U$ on a set of rows belonging to $\V$. This order matters
because \eqref{eq:16.3} uses the set $B$ of the inner limit.

\par\Needspace{4.5\baselineskip}
\subsection{The radial stretch}\label{sub:16.3}
Write the disk coordinate as $u=\exp(i\theta-\delta V)$.
If $\phi(z)=e^{i\theta-\delta}$, the marked point $z$ corresponds
to $V=1$. Moving along $[1,N]$ holds the argument fixed and
multiplies the depth by $N$. In the $V$-plane this is the real
linear map $s+it\mapsto Ns+it$, with determinant $N$.
\begin{proposition}[The lifted stretch]\label{thm:16.3}
Assume \eqref{eq:16.2} and
\[
 \kappa_n=d_X(z)\longrightarrow\kappa\in(0,\infty].
\]
If $\kappa<\infty$, assume $a/b$ irrational. Then $\delta=h_X(z)\to0$.
Put $\theta=\arg\phi(z)$ and
\[
 \Lambda(V)=\phi^{-1}\bigl(\exp(i\theta-\delta V)\bigr),
 \qquad \Re V>0,\qquad \Lambda(1)=z .
\]
On any prescribed relatively compact rectangle containing $1$ there is eventually a univalent
lift $J$ satisfying
\[
 J(1)=x,\qquad f^kJ=\Lambda,\qquad f^{k+T}J\ \text{is univalent}.
\]
The lifts agree on smaller rectangles. For any fixed $N>1$, lift $\Lambda([1,N])$ and put
$x'=J(N)$. Then
\begin{align}
 x'-x&\longrightarrow0,\qquad
 d_X(f^kx')=N\kappa_n,\label{eq:16.5}\\
 \Jac(x\mapsto x')&=N\left|J'(N)/J'(1)\right|^2\longrightarrow N.\label{eq:16.6}
\end{align}
The real Jacobian is computed on the local branch with $D$ and $k$ fixed. For the same choices the path to $x'$ is uniquely recoverable
from $x'$ by lifting the reversed radial segment.
\end{proposition}

\begin{proof}
Let $\psi_n$ be the normalized Riemann map at $z$ from
Section~\ref{sub:6.6}. Lemma~\ref{thm:16.2} gives lifts $I_n$
on disks exhausting $\D$, with $f^kI_n=\psi_n$ and $I_n(0)=x$.
They agree on overlaps by uniqueness. Since $f^T$ is univalent on $D$,
$f^{k+T}I_n$ is univalent. Also $R_T\lesssim r\to0$ implies $T\to\infty$.
By Lemma~\ref{thm:8.1} we have $I_n'(0)\to0$ and
\[
 \psi_n^*\mu=I_n^*\mu\longrightarrow
 \omega\,\overline{Q'}/Q',\qquad Q=\lim(I_n-x)/I_n'(0)
\]
in the sense of Proposition~\ref{thm:6.9}. Thus $|\phi(z)|\to1$,
so eventually $z\ne c$, $\delta\to0$ and $Q\circ\mathcal C$ is affine.
Set $J=I_n\mathcal C_n$ using \eqref{eq:6.13}. On each fixed rectangle $\mathcal C_n$
converges there to the conformal map $\mathcal C$, and $\mathcal C_n(1)=0$. In particular
\[
 (J-x)/I_n'(0)\longrightarrow Q\circ\mathcal C
\]
locally uniformly, with first derivatives.

\stage{Area in the source plane}
Finally, $|J'(1)|\to0$ and Koebe distortion give $x'-x=J(N)-J(1)\to0$. Since
$h_X(\Lambda(V))=\delta\Re V$, this gives \eqref{eq:16.5}.
For the label $(k,D)$ apply Proposition~\ref{com:lift} to
$G=\phi f^k$ with $M=N$. The affine limit $Q\circ\mathcal C$
gives $J'(N)/J'(1)\to1$, although both derivatives tend to zero.
The Jacobian formula of that proposition gives \eqref{eq:16.6}, and reversal of the
radial path recovers $x$.
\end{proof}


\headingroom
\section{The area contradiction on a fixed disk}\label{sec:17}
\running{AREA ON A FIXED DISK}
Let $A,d,\mathcal G$ be as in Proposition~\ref{thm:13.1}. In particular,
$A\cap B=\varnothing$. Suppose that the nonidentity elements of
$\mathcal G$ are parabolic. Choose a conformal isomorphism $P:\mathbb H\to A$
as in \eqref{eq:15.2}, so that $\mathcal G$ acts by vertical translations.
Recall that for every $K\Subset A$,
\begin{equation}\label{eq:17.1}
 \inf_{\substack{z\in K\\0\le j\le d}}|F_j(z)|\gtrsim_K 1,
 \qquad F_j(z)=f^j(rz)/r.
\end{equation}
Retain the basis $p,q$
of the time lattice, $T=p+q$, $g=\gcd(p,q)$, $L=T/g$, and
\[
 \Pi_n=rP,\qquad P^{-1}F_pP(Z)\longrightarrow Z+ia,\qquad
 P^{-1}F_qP(Z)\longrightarrow Z-ib,\qquad a,b>0.
\]
The translations realized by positive times in $\mathcal I$ are dense in the group of vertical
translations. By Proposition~\ref{thm:15.5}, increasing the real part moves inward in the annulus. All limits in this section are taken along the fixed ultrafilter.

\begin{proposition}[Vanishing area of the sets of initial points]\label{thm:17.1}
Let $E\subset\D_R$ be a measurable set of Lebesgue points of $\mu$ with $|\mu|=1$, on which
the Lebesgue point estimates are uniform. For every $w\in A$ there are a neighborhood
$U\Subset A$ of $w$ and a constant $0<\eta<|w|$ such that $\area(E_n)\to0$, where
\begin{equation}\label{eq:17.2}
 E_n=\left\{x\in E:\ \exists k\ge0,\quad f^kx/r\in U,\quad
 \min_{0\le i\le k}|f^ix|/r\ge |w|-\eta\right\}.
\end{equation}
\end{proposition}

There are two times here. The time $k$ in \eqref{eq:17.2} records
a visit to $rU$. We will deform at a possibly earlier time $s$,
the first entry into a disk $D(X)$ containing $rU$. To recover
$x$ from the deformed point it is enough to recover $s$. This is
why we exclude a band of intermediate depths before lifting.

\par\Needspace{4.5\baselineskip}
\subsection{A band avoided before the given return}\label{sub:17.1}
\begin{proof}[Proof of Proposition~\ref{thm:17.1}]
Write $w=P(Z_0)$. The cross section at $X$ will be the boundary
of our disk. At a putative earlier crossing, Schwarz--Pick will
give an upper bound $X$ for a derivative. The stretch will give
the depth at entry as the value of the same derivative. We must
therefore force the entry depth to exceed $X$.

Choose $0<X_-<X<X_+<\Re Z_0$ with $X_+-X>X$.
We shall exclude the closed band from $X_-$ to $X_+$ up to
time $k$. Its outer edge gives a neighborhood of the crossing,
and its inner edge gives the required lower bound for the depth.

For each $u\in[X_-,X_+]$ there is a $Y$ with $|P(u+iY)|<|w|$.
Otherwise the harmonic function $\log|w/P(Z)|$ is nonpositive
on $\Re Z=u$. On $\Re Z\ge u$ it grows at most logarithmically,
by Koebe growth for the univalent function $1/P$ in the coordinate
$(Z-1)/(Z+1)$. Subtract $\epsilon\Re\sqrt{Z-u}$, using the
square root with positive real part. On a large semicircle about
$u$ this term dominates the logarithm uniformly in the angle.
The maximum principle followed by $\epsilon\downarrow0$ gives
$|P|\ge|w|$ throughout $\Re Z>u$, with equality at the interior
point $Z_0$, a contradiction.

By compactness we may therefore choose $0<\eta<|w|$ so that
\[
 \inf_{Y\in\R}|P(u+iY)|<|w|-2\eta\qquad(X_-\le u\le X_+).
\]
Choose $U\Subset A$ about $w$ with $\Re P^{-1}>X_+$ on
$\overline U$.

For every $x,k$ in \eqref{eq:17.2} we claim that
\begin{equation}\label{eq:17.3}
 f^ix\notin \overline{D(X_-)}\setminus D(X_+)\qquad(0\le i\le k).
\end{equation}
Otherwise choose a violating sequence and write
$f^ix=\Xi_j(Z)=f^{t_j}(rP(Z))$ by Lemma~\ref{thm:6.3}, where
$0\le t_j<T$, $Z$ is bounded and $\Re Z\to u\in[X_-,X_+]$.
If $k-i=O(T)$, then $k-i+t_j\in\mathcal I$. Its normalized
iterate sends $P(Z)$ into $U$, so \eqref{eq:15.1} gives a limiting
automorphism of $A$. Such a map preserves real parts in the
half-plane coordinate, a contradiction. If $(k-i)/T\to\infty$,
advance $T-t_j$ steps to reach $rP(M_T(Z))$, where
$M_T(Z)=Z+i(a-b)+o(1)$. By density we can then take a fixed
nonnegative combination of $p,q$ to bring the modulus below
$r(|w|-\eta)$. These $O(T)$ steps still end by time $k$, again
a contradiction.

\par\Needspace{4.5\baselineskip}
\subsection{One radial stretch and preservation of first entry}\label{sub:17.2}
Put $D=D(X)$ and
\[
 s=\min\{i\ge0:f^ix\in D\},\qquad z=f^sx.
\]
Since $rU\subset D(X_+)$, we have $s\le k$, and \eqref{eq:17.3}
puts $z$ in $D(X_+)$. By \eqref{eq:6.7} on its boundary and
the minimum principle inside,
\begin{equation}\label{eq:17.4}
 \kappa_n=d_X(z)\ge X_+-X-o(1),\qquad X_+-X>X.
\end{equation}
For fixed $N>1$ apply Proposition~\ref{thm:16.3} at time $s$ and
put $x'=J(N)$. Indeed \eqref{eq:17.2} bounds the moduli before
entry, and $a/b$ is irrational by Lemma~\ref{thm:15.1}. We allow
$x\in E_n$ to vary arbitrarily, writing $\kappa=\lim_{\U}\kappa_n$.
This proves uniform estimates without requiring a common value of
$\kappa$ for different choices of $x$.

\stage{A hypothetical earlier entry}
We show that $x'$ first enters $D$ at the same time $s$.
Its image at time $s$ lies in $D$ by construction. If it entered
earlier, for some $i<s$ the path $f^iJ([1,N])$ would meet
$\Gamma(X)$. Write
\[
 f^iJ(V_*)=\Xi_j(Z_*),\qquad
 V_*\to V_0\in[1,N],\qquad Z_*=X+iY_*+o(1),\qquad Y_*=O(1).
\]
Complete the remaining $T-t_j$ steps of the slice. The maps
\[
 B_n=f^{m}J/r,\qquad m=i+T-t_j,\qquad
 B_n(V_*)=P(M_T(Z_*))
\]
are univalent on compact subsets of $\mathbb H$ since
$0<m\le s+T$ and $f^{s+T}J$ is univalent there. They omit zero and
have values at $V_*$ in a compact subset of $A$. The quarter theorem
bounds their logarithmic derivatives on compact sets, so they have a
finite limit $B_0$, constant or univalent, with
$\Re P^{-1}(B_0(V_0))=X$.

\stage{The constant limit}
If the limit is constant, the formula
\[
 f^iJ=\Xi_j M_T^{-1}P^{-1}B_n
\]
holds on a neighborhood of the whole segment $[1,N]$. Indeed the
right side is defined there using the inverse near the limiting
translation, and both sides lift $rB_n$ through $f^{T-t_j}$ with
the same value at $V_*$. At $1$ the formula puts $f^ix$ in the
band forbidden by \eqref{eq:17.3}.

\stage{The derivative at a crossing}
If $B_0$ is univalent, \eqref{eq:16.3} and \eqref{eq:12.1} place
its image in $\C\setminus B$. The image meets $A$ and so lies in
$A$ by Proposition~\ref{thm:13.1}. The map $C=P^{-1}B_0$ is thus a
self-map of $\mathbb H$. Schwarz--Pick gives
\begin{equation}\label{eq:17.5}
 |C'(V_0)|\le\frac{\Re C(V_0)}{\Re V_0}
             =\frac{X}{V_0}\le X .
\end{equation}

\stage{The same derivative from translations}
We can also compute this derivative by following a small translation
in both coordinates. Fix $\tau=m_1p+m_2q$, $m_1,m_2\in\Z_{\ge0}$, $\beta=m_1a-m_2b$,
with $\beta$ nonzero and sufficiently small. By local inversion at
$V_0$ there are $U_n$ near $V_0$ with
\[
 B_n(U_n)=F_\tau B_n(V_0),\qquad
 U_n\longrightarrow C^{-1}(C(V_0)+i\beta).
\]
To identify $U_n$ exactly, iterate this equality in the dynamical
plane for $s+T-m$ more steps. By \eqref{eq:6.14} and $f^sJ=\Lambda$,
\[
 f^{s+T}J(U_n)=f^\tau f^{s+T}J(V_0)
              =f^{s+T}J(L_\tau(V_0)).
\]
Both parameters stay in a common compact rectangle. Univalence gives
$U_n=L_\tau(V_0)$, and hence
\[
 C(V_0+i\beta/\kappa)=C(V_0)+i\beta .
\]
This excludes $\kappa=\infty$. For finite $\kappa$, first take
the limit at fixed $\beta$, then let the indicated nonzero $\beta$
tend to zero. Thus $C'(V_0)=\kappa\ge X_+-X>X$, contradicting \eqref{eq:17.5}.
This proves preservation of first entry.

\stage{Injectivity and area}
The image $x'$ now determines $s$. By Proposition~\ref{thm:16.3}
it determines $x$ uniquely. The first entry times partition
$E_n$ measurably. The image eventually lies in $\D_{R+1}$
by \eqref{eq:16.5}, so Proposition~\ref{com:lift} and \eqref{eq:16.6} give
\[
 (N-o(1))\area(E_n)\le\pi(R+1)^2 .
\]
The sets $E_n$ are independent of $N$. Taking the limit first for
fixed $N$ and then letting $N$ grow proves the proposition.
\end{proof}


\headingroom
\section{Selecting two returns when the inverse radius degenerates}\label{sec:18}
\running{SELECTING TWO CLOSEST RETURNS}
We return to the distribution of first entries introduced in
Section~\ref{sub:1.3}. Proposition~\ref{thm:17.1} will put its
support inside $B$. What remains of the fixed disk argument at a
point of $B$? We shall still find returns that approach the identity,
but the disk on which we see them shrinks.

Two lengths occur in the plane rescaled by $1/r$. The width $e$
gives a lower bound, up to a constant, for the radius of a disk
on which the inverse branch is defined. The distance $s$ of a
closest return sets the scale of the annulus. We shall prove
$s/e\to0$, so the domain of the inverse contains any prescribed
bounded part of the annulus chart. The proof has three steps.
For a fixed cutoff $b_i\ge\delta r$, Section~\ref{sub:18.2}
gives a common inverse radius. In Section~\ref{sub:18.3} we
let the cutoff decrease and use the record condition to compare
$s$ with $e$. Section~\ref{sub:18.4} identifies the branch used
by a second orbit. This last step is needed because, in
Section~\ref{sec:20}, we select a disk using one orbit and test
entry into it along another.

\par\Needspace{4.5\baselineskip}
\subsection{The distribution of first entries}\label{sub:18.1}
By Proposition~\ref{thm:7.1} and the Lebesgue differentiation theorem,
we may choose a bounded Borel set $E$ of positive area whose closure
avoids zero. Every $x\in E$ is a Lebesgue point of $\mu$ with
$|\mu(x)|=1$, and its orbit accumulates at zero and avoids $\Gamma$.
By Theorem~\ref{thm:14.2} and Egorov's theorem, we may restrict $E$
to a Borel subset of positive area on which
\begin{align}
 \sup_{x\in E}\frac{1}{\pi u^2}\int_{D(x,u)}|\mu(z)-\mu(x)|\dd A(z)
 &\longrightarrow0\qquad(u\downarrow0),\label{eq:18.1}\\
 \sup_{x\in E}\max\left(0,\log
 \frac{\min_{0\le j<k}|f^j x|}{|f^k x|}\right)
 &\longrightarrow0\qquad(k\to\infty).\label{eq:18.2}
\end{align}
For the first estimate use dyadic radii and bound the average at an intermediate radius by
four times that at the larger radius. In the second, the positive part vanishes except at
strict records.

\stage{Choosing the circle}
Fix scales $r=r_n\to0$ and a free ultrafilter $\U$ on the inner
index $n$. They determine $\mathcal I_{\U}=\mathcal I_{\U}(r)$,
$S_*$ and $B=\overline{S_*}$. Put $F_i(z)=f^i(rz)/r$.
Let $\mathcal P$ be the set of fixed points of the univalent
germs obtained as limits of $F_i$ for positive $i\in\mathcal I_{\U}$.
Theorem~\ref{thm:10.3} excludes the identity. Thus $\mathcal P$ is at most countable by the
argument with rational disks in Section~\ref{sub:10.6}.

By \eqref{eq:11.1} we can choose $1<\alpha<2$ with
$\alpha\notin\{|v|:v\in\mathcal P\cup S_*\}$. Set
\[
 Q(x)=\min\{k\ge1:|f^k x|\le\alpha r\},\qquad
 a(x)=f^{Q(x)}x/r .
\]
Accumulation at zero gives $Q(x)<\infty$ for each $x\in E$.
Moreover $Q(x)\to\infty$ uniformly on $E$, since every fixed finite
initial segment stays away from zero on the compact set $\overline E$. The first entry is a
strict record for small
$r$. By \eqref{eq:18.2}, $\alpha e^{-o(1)}\le |a(x)|\le\alpha$ uniformly.
Let $\nu$ be the weak limit along $\U$ of the pushforwards under $a$
of normalized area on $E$, and set $W=\supp\nu$. Thus $W$ is a nonempty
compact subset of $|z|=\alpha$. For each $w\in W$, every open disk
about $w$ eventually contains some $a(x)$. A diagonal choice gives a sequence $x=x_n\in E$ with $a(x)\to w$.

\par\Needspace{6\baselineskip}
\begin{lemma}[Location of the support]\label{thm:18.1}
We have $W\subset B$.
\end{lemma}

\begin{proof}
Suppose $w\in W\setminus B$ and take a sequence with $a(x)\to w$.
The orbit segment of length $Q=Q(x)$ satisfies
\[
 \min_{0\le j\le Q}|f^j x|/r\ge |w|-o(1).
\]
Thus \eqref{eq:18.1} and the bounds on $E$ allow us to apply
Proposition~\ref{thm:14.1} to the varying sources $x$.
By Proposition~\ref{thm:13.1}, the component of $\C\setminus B$
containing $w$ is a component of $\mathcal O(d)$ for some $d$ with a nondiscrete group of
automorphisms and the lower bounds \eqref{eq:13.2} on compact sets.
The same orbit segment satisfies \eqref{eq:15.4}.
Proposition~\ref{thm:15.2} excludes the elliptic case and
Proposition~\ref{thm:15.5} leaves only the parabolic case.

Take the fixed neighborhood $U$ of $w$ from Proposition~\ref{thm:17.1}.
The open-set inequality for weak convergence and $w\in\supp\nu$ give
\[
 \liminf_{\U}\frac{\area\{x\in E:a(x)\in U\}}{\area(E)}
 \ge\nu(U)>0 .
\]
For every point counted here, $|a(x)|=\alpha+o(1)$ uniformly,
and all earlier moduli exceed $\alpha r$. Thus the set in the numerator
is eventually contained in the set of \eqref{eq:17.2}, whose area tends
to zero. This is a contradiction.
\end{proof}

We have proved $W\subset B\setminus S_*$. For every fixed
$\delta>0$ the closed set $S_\delta$ misses $W$. Thus, to approximate
a point of $W$ by points of $S_\delta$, we must let $\delta$ tend
to zero. We next examine the effect of this restriction on the
widths.

\par\Needspace{4.5\baselineskip}
\subsection{Widths and forward iterates at a point of the support}\label{sub:18.2}
Fix $w\in W$ and a sequence $x=x_n\in E$ with $a(x)\to w$. Write $Q=Q(x)$,
$y_i=f^{Q-i}x$ and $a=y_0/r\to w$. Use the coordinate $\tau(v)=y_0(1+v)$ with fixed base depth $m$.
For $0\le i\le Q$, let $\gamma_i$ be the inverse branch of $F_i$
selected by this orbit segment. In terms of the branches in
Lemma~\ref{thm:2.3} we have
\[
 \gamma_i(z)=h_i(z/a-1)/r,\qquad \gamma_i(a)=y_i/r,\qquad
 F_i \gamma_i=\id,\qquad \gamma_0=\id .
\]
Since $|y_i|\ge|y_0|$ for $1\le i\le Q$, \eqref{eq:9.5} gives a common
height bound at positive lags. For $1\le i\le Q$, Lemma~\ref{thm:2.3}
now gives univalence of $\gamma_i$ on $D(a,c_0\min(1,W_i))$, with
$r\gamma_i$ taking values in $U_i$. By \eqref{eq:2.3} and \eqref{eq:2.9},
$|\gamma_i'(a)|\lesssim|\gamma_i(a)|/W_i$.
Thus by the growth theorem we may decrease $c_0$ uniformly so that $|\gamma_i(z)-\gamma_i(a)|\le
|\gamma_i(a)|/2$. In particular these inverse branches also omit zero on the disks used here.
Subscripts distinguish the widths $W_i$ from the compact set $W$.

The condition $w\notin\mathcal P$ gives a lower bound for widths
that is uniform over orbit segments with endpoints close to $w$
after rescaling. For any fixed $c,\delta>0$ there exists
$\epsilon>0$ such that eventually along $\U$ every admissible
orbit segment $z_j,\ldots,z_0$ at depth $m$ with $j\ge1$ satisfies
\begin{equation}\label{eq:18.3}
 \left.
 \begin{gathered}
 |z_0/r-w|<\epsilon,\qquad |z_i|\ge cr\quad(1\le i<j),\\
 b_j\ge\delta r
 \end{gathered}
 \right\}\quad\Longrightarrow\quad W_j\ge\epsilon .
\end{equation}
Otherwise a diagonal choice with $\epsilon=1/k$ and $k\to\infty$
would give an orbit segment satisfying \eqref{eq:10.1} along
$\U$. Theorem~\ref{thm:10.1} would then give a limit germ of
$F_i$ fixing $w$ for some positive $i\in\mathcal I_{\U}$,
contrary to $w\notin\mathcal P$. For fixed $c,\delta$ the set
of inner indices on which \eqref{eq:18.3} holds for every segment
belongs to $\U$. We may therefore use the estimate even for
segments chosen as functions of both indices in a product limit.

\stage{A decrease in width by a factor of two}
Here is the argument we shall use each time a width tends to
zero. Consider any admissible segment $z_q,\ldots,z_0$ at the
fixed base depth with $z_0/r\to w$ and $|z_j|\ge cr$ for
$1\le j\le q$, where $c>0$ is fixed. Write $W_j,u_j$ for its
widths and heights. Suppose $v>0$ tends to zero and $W_q<v$.
These limits may be taken along the product ultrafilter.

Since $W_1=G_{V_m}(0,z_0)\to\infty$, the widths must fall from
above $2v$ to below $v$. The point is to show that the decrease
takes many steps. At any positive lag $j$ we have
\[
 W_j=O(v)\ \xrightarrow{\ \eqref{eq:18.3}\ }\ b_j/r\to0
 \ \xrightarrow{\ \eqref{eq:9.4}\ }\ R_{m+j}/r\to0
 \ \xrightarrow{\ \eqref{eq:2.2}\ }\ u_j\to0 .
\]
Indeed the first implication follows by testing every fixed
$\delta>0$ in \eqref{eq:18.3}. The heights at positive lags
are bounded by \eqref{eq:9.5}, so the successive width ratios
are bounded below. Even the last width above $2v$ is therefore
$O(v)$. From that lag on, the ratios are uniformly $1+o(1)$.
The calculation at the end of Section~\ref{sec:5} now gives
\[
 \sum_{j:\,v\le W_j\le2v}u_j^2=6\log2+o(1).
\]
Thus Lemma~\ref{thm:5.1} applies to this interval with $r_*=cr$.
Its shift gives a return approaching the identity on the scale
$v$. We may use any fixed multiple of $v$ as the unit of length,
by changing the radius of the normalized disk.

\begin{lemma}[Positive widths with zero infimum]\label{thm:18.2}
We have
\begin{equation}\label{eq:18.4}
 W_Q\to0,\qquad \lim_{\U}W_i>0\quad(1\le i\le Q,\ i\in\mathcal I_{\U}),\qquad
 \inf_{\substack{1\le i\le Q\\i\in\mathcal I_{\U}}}\lim_{\U} W_i=0 .
\end{equation}
Consequently $Q>i$ for every $i\in\mathcal I_{\U}$. For each such $i$, all
$F_j$, $0\le j\le i$, are eventually univalent on a fixed neighborhood of $w$, and
\begin{equation}\label{eq:18.5}
 \liminf_{\U}\min_{0\le j\le i}|F_j(a)|\ge\alpha,\qquad
 \liminf_{\U}\min_{0\le j\le i}|F_j(w)|\ge\alpha .
\end{equation}
\end{lemma}

\begin{proof}
\textit{The three width assertions.}\enspace
As $w\in B$ by Lemma~\ref{thm:18.1}, \eqref{eq:14.1} makes the
infimum in \eqref{eq:18.4} zero. Monotonicity gives $W_Q\to0$.
Each individual limit there is positive by \eqref{eq:18.3}, so
$Q>i$ for every $i\in\mathcal I_{\U}$.

\stage{The order of the two limits}
To prove \eqref{eq:18.5} we need to follow the orbit of $w$ forward
up to an arbitrary prescribed time $i\in\mathcal I_{\U}$. We will first
go farther back than $i$ along the orbit segment, to a point so close to
$w$ that we can compare all the intervening iterates.

Keep the original sequence of scales $r=r_n$ and the inner ultrafilter $\U$.
Introduce a second index $h$ and choose any $\eta_h\downarrow0$. A row consists
of all inner indices at one fixed $h$. We use the product of
Section~\ref{sub:1.2} in the order
\[
     \lim_{\V\otimes\U} = \lim_{h\to\V}\ \lim_{n\to\U}.
\]
For example, $a-w=o(\eta_h)$ on each row since $a\to w$ and
$\eta_h$ is constant there. A return time $D_h=D_h(n)$ may
satisfy $D_h\in\mathcal I_{\U}$ for every fixed $h$, while
$b_{D_h}/r\to0$ in the product limit. Indeed, a lower bound for
$b_{D_h}/r$ along $\U$ may depend on $h$.

For each sufficiently large fixed $h$, choose $i_h\in\mathcal I_{\U}$
by \eqref{eq:18.4} so that $W_{i_h}<\eta_h$ eventually along $\U$.
All positive lags up to $i_h$ satisfy $|y_j|\ge\alpha r/2$ by
first entry. Apply the preceding calculation to $[\,\eta_h,2\eta_h\,]$
in the product limit. Lemma~\ref{thm:5.1} gives
a positive time $D_h\le i_h$ on the rows used in this construction.
Set $D_h=1$ on the other rows. Then $D_h\in\mathcal I_{\U}$ for
each fixed $h$, and
\begin{equation}\label{eq:18.6}
 \frac{\gamma_{D_h}(a+\eta_h z)-a}{\eta_h}\longrightarrow z,\qquad
 \frac{F_{D_h}(a+\eta_h z)-a}{\eta_h}\longrightarrow z
\end{equation}
locally uniformly on a fixed small disk in the product limit. Indeed, in the terminal
coordinate of Section~\ref{sec:5} these expressions are $aH_{D_h}(\eta_h z/a)/\eta_h$ and $aA_{D_h}(\eta_h
z/a)/\eta_h$, and $|a|\to\alpha$.

\stage{Passing a prescribed time}
For each prescribed $i\in\mathcal I_{\U}$, we
claim that $D_h>i$ in the product ultrafilter. Otherwise $i>0$ and
$W_{D_h}\ge W_i$ gives a fixed disk on which $\gamma_{D_h}$ is univalent
and omits zero. Its value at $a$ tends to $w$ and its derivative
there tends to one by \eqref{eq:18.6}. A slow diagonal choice gives
a positive time $D'\le i$ retaining these two limits. This time
belongs to $\mathcal I_{\U}$ since $b_{D'}/r\ge b_i/r$. Koebe compactness and
local inversion give a univalent inner limit of $F_{D'}$ on a fixed
disk. This limit fixes $w$, contrary to $w\notin\mathcal P$.

\stage{Transferring the lower bound to the forward orbit}
For $h$ in a set belonging to $\V$, we now have $D_h>i$ and univalence of
$F_{D_h}$ on $D(w,c\eta_h)$ eventually along $\U$, by \eqref{eq:18.6}
and $a\to w$ in each row. This proves the asserted univalence of
$F_j$ for $0\le j\le i$. On this disk each $F_j$ omits zero and
has modulus at least $\alpha-o(1)$ at $y_{D_h}/r$. The quarter
theorem bounds $|F_j'/F_j|$ by $C/\eta_h$ on the concentric half-disk. By \eqref{eq:18.6} the
distances from $y_{D_h}/r$ to $a$ and to $w$, divided by $\eta_h$, tend to zero in the
product limit. Here $(a-w)/\eta_h\to0$ in each fixed row. Integration gives, for $v=a,w$,
\[
 \min_{0\le j\le i}|F_j(v)|\ge
 \left(\min_{0\le t\le Q}\frac{|y_t|}{r}\right)
 \exp\left(-C\frac{|v-y_{D_h}/r|}{\eta_h}\right).
\]
The left side is independent of $h$, so passage to the outer limit proves \eqref{eq:18.5}.
\end{proof}

By our choice of radius and Lemma~\ref{thm:18.1},
$W\subset\overline{S_*}\setminus S_*$. We record two consequences of Lemma~\ref{thm:18.2}.

First, for every positive time $j\in\mathcal I_{\U}$ we have $\lim_{\U}|y_j/r-a|>0$. Otherwise $y_j/r\to w$.
Both $F_j$ and $\gamma_j$ are univalent on fixed disks about $w$ by
Lemma~\ref{thm:18.2} and the positive limiting width. They omit zero
there and send $y_j/r$ to $a$ and $a$ to $y_j/r$, respectively.
The quarter theorem therefore bounds both $|F_j'(y_j/r)|$ and
$|\gamma_j'(a)|$ from above. Their product is one, so the limit of $F_j$
is univalent and fixes $w$, contrary to $w\notin\mathcal P$. In particular,
for each positive $i\in\mathcal I_{\U}$,
\begin{equation}\label{eq:18.7}
 \lim_{\U}\min_{1\le j\le i}|y_j/r-a|>0 ,
\end{equation}
since any sequence of minimizing indices also belongs to $\mathcal I_{\U}$.

Second, for each $i\in\mathcal I_{\U}$ and each $\eps>0$, there is a sufficiently
small $\delta>0$ such that eventually in the inner ultrafilter, for every $x\in E$,
\begin{equation}\label{eq:18.8}
 \min_{0\le k\le Q(x)+i}|f^k x|/r\ge\alpha-\eps
 \qquad\text{whenever }\dist(a(x),W)<\delta .
\end{equation}
Otherwise we may make a slow diagonal choice of violating points with $a(x)$ tending in the
inner limit to some $w\in W$. The first entry bound up to $Q(x)$ and \eqref{eq:18.5} at
$a(x)$ for the remaining iterates give a contradiction.

\par\Needspace{4.5\baselineskip}
\subsection{Rescaling a closest return by its width}\label{sub:18.3}

Along a sequence with $a(x)\to w$, consider the distances
$\Delta_j=|\gamma_j(a)-a|$ in order of increasing lag $j=1,2,\ldots,Q$.
A lag is a \emph{strict record} if its distance is strictly smaller than
at all earlier positive lags. We include the first lag. All these distances are positive. Indeed,
a coincidence would make the orbit of $x$ eventually periodic, whereas it
accumulates at the omitted value. The times at
which we evaluate the widths below may depend on both indices.

We shall compare a record distance with the width at the same lag.
The number $u$ below can be taken to be the distance of the
preceding record. Allowing every intermediate threshold lets us
apply the lemma at both ends of a pair of consecutive records.
\begin{lemma}[A closest return on the scale of its width]\label{thm:18.3}
Let $l=l(h,n)$ be a sequence of strict records with
$l(h,\cdot)\in\mathcal I_{\U}$ for each fixed $h$ and $\Delta_l\to0$
along the product ultrafilter. Suppose
$u>0$ satisfies $\Delta_l\le u$ and $\Delta_j\ge u$ for $1\le j<l$.
Then along the product ultrafilter
\[
 b_l/r\to0,\qquad e=W_l\to0,\qquad u/e\to0,\qquad
 \frac{\gamma_l(a+ez)-a}{e},\ \frac{F_l(a+ez)-a}{e}\longrightarrow z ,
\]
with locally uniform convergence of the two maps on a common fixed disk
about zero.
\end{lemma}

\begin{proof}
The proof uses the record condition twice. First it makes the
displacement negligible compared with the width. This gives a
limit fixing the center. If this limit were nontrivial, commutation
with an earlier return would force the earlier displacement to be
even smaller than the record.

\stage{The two limits of the width}
For any prescribed $i\in\mathcal I_{\U}$, $l>i$
eventually along the product ultrafilter. Indeed the positive lower
bound in \eqref{eq:18.7} is independent of the outer index, while
$\Delta_l\to0$. Taking $i=N(\delta)$
for each fixed $\delta>0$ and then letting $\delta\downarrow0$ gives
$b_l/r\to0$. The infimum in \eqref{eq:18.4} gives $e\to0$ by monotonicity
of the widths. For each fixed $h$, $l(h,\cdot)\in\mathcal I_{\U}$, so
$e_*(h)=\lim_{\U}e>0$ by \eqref{eq:18.4}. Since $e\to0$ in the product
limit, $e_*(h)$ is finite on a set of rows in $\V$. On each such row
$W_Q\to0$ gives $W_Q/e\to0$ along $\U$. The outer limit gives
the same conclusion even though $e_*(h)$ tends to zero.

\stage{The record distance is small compared with the width}
Given $\eps>0$, fix one of the returns in \eqref{eq:18.6} whose
inner limiting distance is smaller than $\eps$. Its time belongs to $\mathcal I_{\U}$, so it precedes $l$ in the product limit.
Thus $u\le\eps$ eventually, proving $u\to0$.

If $e=O(u)$, choose a fixed $C$ with $W_l=e<Cu$. The calculation
following \eqref{eq:18.3} applies up to lag $l$ with $v=Cu$
and $c=\alpha/2$. Thus a shift from the interval $[Cu,2Cu]$
gives an earlier positive lag with distance $o(u)$, contradicting
the definition of $u$. This proves $u/e\to0$.

\stage{Commutation of two returns}
Conjugate by $z\mapsto a+ez$, temporarily writing $g_j,A_j$ for the
conjugates of $\gamma_j,F_j$, respectively. Then $g_l$ is univalent on a
fixed disk and $g_l(0)\to0$. The derivatives $|g_l'(0)|$ are bounded.
Otherwise, by the quarter and distortion theorems the inverse $A_l$
would map a fixed small closed disk strictly into its interior, contrary
to repulsion of all periodic points. Thus $g_l$ has a locally uniform
limit, possibly constant at this stage.

To prove commutation we use two disjoint ranges of widths. Since
the widths decrease, their position relative to $l$ is prescribed.
\[
\begin{array}{@{}lll@{}}
\toprule
 \text{lags}&\text{widths}&\text{conclusion of Lemma~\ref{thm:5.1}}\\
\midrule
 \text{before }l &[2e,4e]&0<d<l,\quad g_d,A_d\to\id\\
 \text{after }l &[e/4,e/2]& I>l,\quad\text{shift }D\text{ valid up to }I\\
\bottomrule
\end{array}
\]
The first crossing occurs since $W_1\to\infty$ and $W_l=e$.
The second occurs since $W_Q/e\to0$. In both applications the
terminal argument is $ez/a$, with $a\to w\ne0$. The second
crossing gives enough room to use the return from the first one.
Indeed $d<l<I$, so Lemma~\ref{thm:5.2}\textup{(i)} applies with
$k=l-d\le I-d$. On a fixed small disk we obtain
\[
 g_l=g_{l-d}g_d,\qquad A_d g_l=g_{l-d}=g_l A_d .
\]
The equality $A_d g_l=g_{l-d}$ follows from the orbit segment. For the
other equality precompose the first identity by $A_d$ on a smaller disk
where $g_d A_d=\id$. We may shrink the disk once more to control the
compositions, since $g_l(0)\to0$ and the derivatives of $g_l$ are locally
bounded.

\stage{Using minimality of the return distance}
Suppose the limit $g$ of $g_l$ differs from the identity. Choose a small
circle about zero on whose closed interior $g-\id$ vanishes only at zero,
and on whose circumference its modulus is bounded below. The functions $g_l-\id$ have a fixed number of zeros inside by Rouch\'e's
theorem. All these zeros tend to zero. They are simple, since at each one
$g_l'$ is the reciprocal of a repelling multiplier. By commutation,
$A_d$ sends each zero to a zero. Its images still lie inside the
circle since $A_d\to\id$. By univalence it permutes the zeros.
In fact it must fix them individually. On a nontrivial cycle of bounded
length let $v_j$ be the successive increments. Integration on the segments
between successive points gives
\[
 |v_{j+1}-v_j|\le\sup|A_d'-1|\,|v_j|=o(1)|v_j|.
\]
All the increments divided by the first nonzero increment would tend
to one, so their sum could not vanish. Consequently
\[
 \frac{A_d(z)-z}{g_l(z)-z}
\]
is holomorphic inside the circle after removal of singularities and tends
uniformly to zero on the circle. The maximum principle gives the same
limit at the center. Using $g_d(A_d(0))=0$ and $g_d'\to1$ yields
\[
 \Delta_d/e=|g_d(0)|\le (1+o(1))|A_d(0)|=o(1)\Delta_l/e ,
\]
contrary to $d<l$ and the strict record at $l$. Hence $g_l\to\id$,
and local inversion gives $A_l\to\id$.
\end{proof}

\stage{Changing the unit of length}
On the scale of the width we just obtained the identity. On the
smaller scale of a record distance, the derivative still tends to
one, but a displacement that disappeared in the first normalization
can survive in the second. The elementary identity behind this
change, for a branch $\gamma$ defined on the segment, is
\[
  \frac{\gamma(a+sz)-a}{s}=\frac{\gamma(a)-a}{s}
          +z\int_0^1\gamma'(a+tsz)\dd t .
\]
For two consecutive records we choose $s$ using the earlier distance.
The first term then has limiting modulus one for the earlier record.
For the later record its limit can vanish.

\begin{lemma}[Translations at consecutive records]\label{thm:18.4}
For each $w\in W$ and each sequence $x=x_n\in E$ with $a(x)\to w$ there are two
consecutive strict records $p<T$ depending on $h,n$, with
$p(h,\cdot),T(h,\cdot)\in\mathcal I_{\U}$ for each fixed $h$.
The number
$s=\lim_{\U}\Delta_p$ is positive and tends to zero in the outer limit.
In the product limit $b_T/r\to0$, $e=W_T\to0$, and $s/e\to0$.
There are $\xi=\pm w/\alpha$ and $\beta\in[0,1]$ such that with
$\Pi_n(Z)=r(w+s\xi Z)$ we have
\begin{equation}\label{eq:18.9}
 \Pi_n^{-1}f^p\Pi_n\longrightarrow Z+i,\qquad
 \Pi_n^{-1}f^T\Pi_n\longrightarrow Z-i\beta,\qquad
 \Pi_n^{-1}(y_T)\longrightarrow i\beta .
\end{equation}
The maps converge locally uniformly on $\C$. Uniformly for $0<j<T$,
$\Delta_j\ge s-o(s)$.
\end{lemma}

\begin{proof}
For large $h$ let $T$ be the first positive lag with $\Delta_T\le1/h$.
For each sufficiently large fixed $h$, \eqref{eq:18.6} supplies a return
at a smaller scale, chosen depending on $h$, whose inner limiting distance
is less than $1/h$. Thus $T$ exists and belongs to $\mathcal I_{\U}$. Among $1\le j<T$ take $p$ to be the first lag attaining the
minimum distance. This range is nonempty, since $\Delta_1\to\infty$
by $f(y_1)=y_0\to0$. Taking the first minimizer makes $p$ a strict
record even in case of ties, and $T$ is the next strict record.
For the finitely many smaller values of $h$ we may repeat any one
of the pairs constructed for large $h$.

The inner limit $s=s(h)$ of $\Delta_p$ is at least $1/h$, is finite
for sufficiently large $h$, and tends to zero as $h\to\infty$. Indeed,
first prescribe a return at a positive time in $\mathcal I_{\U}$ whose inner limiting
distance is arbitrarily small. By \eqref{eq:18.7}, for $h$ sufficiently
large no positive lag up to and including that return has yet reached
the threshold $1/h$. Thus $\Delta_p$ is at most the distance of that
return. Apply Lemma~\ref{thm:18.3} first with $l=T$, $u=\Delta_p$
and then with $l=p$, $u=\Delta_p$. Since $\Delta_p/s\to1$ in each
inner limit, this proves the limits for $b_T/r$, $e$ and $s/e$, as well as
the uniform lower bound for $\Delta_j$.

\stage{The two translation vectors}
We have $W_p\ge W_T$ and $W_T/s\to\infty$. By Lemma~\ref{thm:18.3},
$\gamma_p'$ and $\gamma_T'$ converge uniformly to one on $D(a,Cs)$ for every
fixed $C$. Put
\[
 v=\lim\frac{\gamma_p(a)-a}{s},\qquad v'=\lim\frac{\gamma_T(a)-a}{s},
\]
where the limits are taken along the product ultrafilter. Then $|v|=1$
and $|v'|\le1$. Thus in the coordinate centered at $a$ with unit $s$,
$\gamma_p,\gamma_T$ converge locally uniformly on the plane to translations by
$v,v'$ respectively, and $F_p,F_T$ tend to the inverse translations.

\stage{Tangency to the entry circle}
For either displacement $v_*$ the past point has coordinate
$w+sv_*+o(s)$ in the rescaled plane, and the corresponding forward
image of $w$ has coordinate $w-sv_*+o(s)$. On each fixed row $p,T\in\mathcal I_{\U}$ and $s>0$ is constant. Thus the errors in the first
entry bound and in \eqref{eq:18.5} are $o(s)$, as is $a-w$. The two
lower bounds on the moduli give
\[
 \alpha^2\pm2s\Re(\overline w v_*)+o(s)
       =|w\pm sv_*+o(s)|^2\ge \alpha^2-o(s).
\]
Using both signs gives $\Re(\overline w v)=\Re(\overline w v')=0$.
Further, $0<T-p<T$ and $F_p\gamma_T(a)=\gamma_{T-p}(a)$ give
\[
 |v'-v|=\lim\Delta_{T-p}/s\ge1 .
\]
Both vectors lie on the same real line perpendicular to $w$.
These conditions give $v'=-\beta v$ with
$0\le\beta\le1$. Choosing $\xi$ so that $-v=i\xi$ proves
\eqref{eq:18.9}.
\end{proof}

\par\Needspace{4.5\baselineskip}
\subsection{When two orbit segments follow the same inverse branch}\label{sub:18.4}

The two panels of \figref{scales} describe different uses of the
same records. We first work in the plane rescaled by $1/r$. Since
$s=o(e)$ and $a-w=o(s)$, for each fixed $C$ we eventually have
\[
             D(w,Cs)\subset D(a,c_0 e).
\]
The first orbit segment supplies an inverse branch $\gamma_T$ on the
larger disk. At the endpoint $a'$ of a second rescaled segment
in the smaller disk we can therefore evaluate $\gamma_T(a')$. There
are two questions. Does the second segment go back at least $T$
steps? If so, which preimage of $a'$ did it visit?

\par\Needspace{12\baselineskip}
\begin{lemma}[A common inverse branch]\label{thm:18.5}
With the choices of Lemma~\ref{thm:18.4}, take any orbit segment
starting at $x'\in E$ and put $z_i=f^{Q'-i}x'$, $a'=z_0/r$. Suppose
that along the product ultrafilter
\[
 |a'-w|=o(e),\qquad |z_i|\ge cr\quad(0\le i\le Q')
\]
for a fixed $c>0$. Then eventually $Q'\ge T$ and
\[
 z_T/r=\gamma_T(a').
\]
In particular, for each fixed $C$ the conclusion holds uniformly for
all such segments with $|a'-w|\le Cs$.
\end{lemma}

Compare the two histories as their widths pass through the
same interval. A short shift identifies inverse germs there.
Continuation enlarges the equality to a common disk, and the
width comparison carries it to the prescribed lag. The proof in
Appendix~\ref{app:7726} keeps the second history free throughout.


\headingroom
\section{The annulus at the scale of consecutive records}\label{sec:19}
\running{ANNULI AT THE RECORD SCALE}
The two records of Lemma~\ref{thm:18.4} have times $p<T$, but
the two times for the annulus are $p$ and $T-p$. This distinction
matters when the displacement of the second record tends to zero.
In the chart of \eqref{eq:18.9}, write $M_j=\Pi_n^{-1}f^j\Pi_n$. Local inversion gives
\[
 M_{T-p}=M_T M_p^{-1}\ \longrightarrow\
                   \bigl(Z\mapsto Z-i(1+\beta)\bigr).
\]
As the right panel of \figref{scales} shows, this is the step
from $i$ to $-i\beta$. Even at $\beta=0$ the two steps have
displacements $i$ and $-i$.
We still have to check that no intermediate iterate introduces
an extra intersection, and to determine which side of a cross
section is the interior.

Fix $w\in W$, so $|w|=\alpha$. Let $p<T$ be the two return times of Lemma~\ref{thm:18.4}.
Retaining the orientation chosen there, write
\[
 \Pi_n(Z)=r(w+s\xi Z),\qquad \xi=\pm w/\alpha,\qquad
 M_u=\Pi_n^{-1}f^u\Pi_n,\qquad q=T-p .
\]
We keep $\beta$ for the size of the displacement at time $T$. We denote the length of the displacement at time $q$ by $b$. Recall that $s>0$ is
fixed in each inner limit and tends to zero in the outer limit. By Lemma~\ref{thm:18.4} and
\eqref{eq:18.5}, along the product ultrafilter we have
\begin{align}
 M_p(Z)&\longrightarrow Z+i,\qquad
 M_T(Z)\longrightarrow Z-i\beta,\qquad 0\le\beta\le1,\label{eq:19.1}\\
 \Pi_n^{-1}(y_T)&=i\beta+o(1),\qquad
 |y_j/r-w|\ge s-o(s)\quad(0<j<T),\label{eq:19.2}\\
 \min_{0\le j\le T}|y_j|/r&\ge\alpha-o(s),\qquad
 \min_{0\le j\le T}|F_j(w)|\ge\alpha-o(s).\label{eq:19.3}
\end{align}
To obtain the $o(s)$ errors in \eqref{eq:19.3}, fix $h$ first.
Then $T(h,\cdot)\in\mathcal I_{\U}$ and $s=s(h)>0$ is constant.
The errors in $y_0/r\to w$ and \eqref{eq:18.5} thus tend to zero
along $\U$ even after division by $s$.

\begin{lemma}[Overlap at the record scale]\label{thm:19.1}
These data satisfy Definition~\ref{thm:6.1} with $S=\C$, $a=1$ and $b=1+\beta$.
\end{lemma}

\begin{proof}
The affine charts eventually omit zero on every fixed disk.
Apply Lemma~\ref{com:intermediate} to \eqref{eq:19.1}.
A strictly trapped disk would give an attracting cycle, contrary
to \eqref{eq:1.1}. Set $Y_t=\Pi_n^{-1}(y_t)$.
By \eqref{eq:19.2}, $Y_T=i\beta+o(1)$ and $|Y_t|\ge1-o(1)$
for $0<t<T$. Moreover $Y_t=M_{T-t}(Y_T)$.
At a bounded intersection the translation limits of the lemma
give bounded $Y_t$ and $M_t(0)$. Expanding
$|w+s\xi Y_t|^2$ and $|w+s\xi M_t(0)|^2$ in \eqref{eq:19.3}
supplies both real-part tests with $\epsilon=\bar w\xi/\alpha$.
Writing $v$ for the translation vector of $M_t$, we obtain
\begin{equation}\label{eq:19.4}
 v=i\theta,\qquad \theta\in\R,\qquad |\theta|\ge1 .
\end{equation}
Lemma~\ref{thm:6.2} now gives the overlap condition.
\end{proof}

In Section~\ref{sec:15} we determined the inward direction by excluding the finite end of the
interval of real parts. The present chart has the whole plane as its limiting domain. We shall
instead examine a point of minimum modulus on a cross section. This point may belong to any
slice of the annulus.
\begin{proposition}[The inward direction]\label{thm:19.2}
In the central slice, the radial direction of increasing modulus points into the inner disk and
that of decreasing modulus points out. If necessary, replace $Z$ by $-Z$ and interchange $p,q$
before repeating the construction. We then have $\xi=w/\alpha$, $\sigma=1$ and
\[
 M_p(Z)\longrightarrow Z+ia,\qquad M_q(Z)\longrightarrow Z-ib,\qquad
 M_T(Z)\longrightarrow Z+i(a-b),\qquad a,b>0.
\]
The time $T=p+q$ is unchanged, and no restriction on the sign of $a-b$ is needed.
\end{proposition}

\begin{proof}
By Lemmas~\ref{thm:19.1} and~\ref{thm:6.3} the annulus is embedded, and by
Lemma~\ref{thm:6.4} its closed inner disk omits zero. Replacing $Z$ by $-Z$ and interchanging
$p,q$ exchanges the lengths $a,b$. The overlap condition \eqref{eq:6.2} is preserved by
interchanging the integer coefficients. The following argument applies in either orientation.

Put $\epsilon_0=\bar w\xi/\alpha\in\{1,-1\}$. In the central slice, moving along the real axis
in direction $\epsilon_0$ increases the modulus. Suppose that $\sigma=-\epsilon_0$. On
$\Gamma(\sigma)$ choose a point $\Xi_j(Z_*)$ of minimum modulus. By \eqref{eq:6.5},
$Z_*=\sigma+iY+o(1)$ with $Y$ bounded. The same curve contains
$\Pi_n(\sigma)$, of modulus $r(\alpha-s)$. Hence
\begin{equation}\label{eq:19.5}
 |\Xi_j(Z_*)|\le r(\alpha-s)
 \quad\text{whereas}\quad
 |\Xi_j(0)|\ge r(\alpha-o(s))
\end{equation}
by \eqref{eq:19.3}.

Take $X=\sigma$ and $c_*=0$ in Lemma~\ref{com:side}.
Then $\sigma X=1$, so the closest point has strictly larger
modulus than $\Xi_j(0)$ for large indices. This contradicts
\eqref{eq:19.5} and proves $\sigma=\epsilon_0$.
\end{proof}


\headingroom
\section{Competing return disks and the proof for exponential maps}\label{sec:20}
\running{COMPLETING THE EXPONENTIAL PROOF}
Recall the last step of the one-disk argument in Section~\ref{sec:17}.
We recovered the source by showing that a stretched point first
entered the same disk at the same time. There are now many disks,
with no bound on the ratios of their return times or their sizes.
We can allow a stretched point to enter a competing disk, provided
we can distinguish that entry from a selected one.

We distinguish the entries by their depths. After stretching, the
depth in the selected disk tends to infinity. In a second disk
entered during the stretch the depth stays bounded, provided its
return ends no later than the selected return. Ordering by end
time ensures this inequality for one of the two sources whenever
their images coincide.
For each fixed $N>1$ this gives an injective stretch with Jacobian
$N+o(1)$ on a set of area at least $\tfrac12\area(E)$.

\par\Needspace{4.5\baselineskip}
\subsection{A finite cover and uniform estimates}\label{sub:20.1}
Keep the inner scales $r=r_n$, the ultrafilter $\U$ and the data
$E,\alpha,W$ of Section~\ref{sec:18}. The outer index $h$ now
specifies a desired accuracy for the entire cover. For a single
point $w$ it is convenient to denote the row index of Section~\ref{sec:18} by $j$. We make the choices in the following order.
\[
 \text{fix }h
 \ \longrightarrow\ \text{choose }j=j(w,h)\text{ for each }w
 \ \longrightarrow\ \text{take a finite subcover}
 \ \longrightarrow\ \text{vary }n .
\]
In particular, the radius of a covering disk is fixed before
we ask which entries at scale $r_n$ fall in it.

\stage{Estimates at one center}
Fix a sufficiently large $h$ and $w\in W$. By
Lemmas~\ref{thm:18.4} and~\ref{thm:18.5} and \eqref{eq:18.5}
we may choose one row of the return sequence at $w$ on which
the following statements hold eventually along $\U$. The numbers
$s=s(w,h)>0$, $\xi=\pm w/\alpha$ and $\beta\in[0,1]$ are fixed
as $n$ varies. The times $p<T$ may depend on $n$, and $T\in\mathcal I_{\U}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{The return chart.} Test the maps on $|Z|\le h$.
Require $hs<1/h$ and $b_T/r<1/h$. The first condition makes
even the full test disk shrink in the plane rescaled by $1/r$.
In \eqref{eq:19.1}--\eqref{eq:19.3} require each $o(1)$
error to be at most $1/h$ in modulus and each $o(s)$ error
to be at most $s/h$. For lower bounds these are bounds on
the deficit only.
\item \emph{The inverse branch followed by the orbit.} Suppose
a segment starts at $x'\in E$, remains in $|z|\ge\alpha r/2$
and ends at $z_0=\Pi_n(Z)$ with $|Z|\le h$. Then it has length
at least $T$. In chart coordinates its point $T$ steps before
the end is
\[
 \Pi_n^{-1}\bigl(r\gamma_T(z_0/r)\bigr)
        = Z+i\beta+\epsilon(Z),\qquad |\epsilon(Z)|\le1/h.
\]
Here $\gamma_T$ is the branch of the original segment at $w$.
The inverse estimate holds throughout $|Z|\le h$.
\end{enumerate}
For \textup{(ii)} we invoke Lemma~\ref{thm:18.5} with the fixed constants $C=h$ and $c=\alpha/2$. The lemma is uniform over all the indicated
segments. For the inverse estimate use the translation limit on
a slightly larger disk. The point $y_T$ in \eqref{eq:19.2}
specifies the branch. These requirements and those of \textup{(i)}
give only a finite list of conditions on the row index $j$. Their
intersection belongs to its outer ultrafilter, so we may fix a
single row for this $w,h$.

For each such choice, $T\to\infty$ along $\U$. Otherwise $T$ would be a fixed positive
integer on a set in $\U$, so $f^T(rw)\to a_T\ne0$. On the other hand, \textup{(i)} at $Z=0$
gives $f^T(rw)=O(r)$.

\stage{Two bounds for a finite cover}
In the final orientation the boundary in the central chart
will be at real part $-1+o(1)$. Thus the closed disk $|Z|\le1/2$
will lie strictly inside it. With this margin in mind, cover $W$
by finitely many disks $D(w,s(w,h)/2)$. Index them by
$1\le i\le M_h$ and write $w_i,s_i,T_i$ for their data. Put
\[
 T_*=\max_i T_i,\qquad s_*=\min_i s_i.
\]
For this fixed $h$, the number $s_*$ is positive and independent of $n$. Since the family is
finite, $b_{T_*}/r=\min_i b_{T_i}/r$ is bounded away from zero along $\U$. Thus $T_*\in\mathcal I_{\U}$. This lower bound may depend on $h$.

The longest return $T_*$ tells us how far beyond $Q(x)$ to control
the orbit. The smallest radius $s_*$ tells us the precision we need.
In particular the error $s_*/h$ will be at most $1/h$ after division
by \emph{any} of the selected radii.
Apply \eqref{eq:18.8} with $i=T_*$ and $\eps=s_*/h$ to obtain $\delta_h>0$. Intersect the
union of the covering disks with $\{z:\dist(z,W)<\delta_h\}$. This is an open set containing
$W$, so it has $\nu$-measure one. Let $E_{h,n}$ be its Borel preimage in $E$ under $a$. By
the open-set inequality for weak convergence and \eqref{eq:18.8}, eventually along $\U$ we
have
\begin{align}
 \area(E_{h,n})&\ge\tfrac12\area(E),\qquad
 a(x)\in\bigcup_{i=1}^{M_h}D(w_i,s_i/2),\label{eq:20.1}\\
 \min_{0\le k\le Q(x)+T_*}|f^kx|/r&\ge\alpha-s_*/h
 \qquad (x\in E_{h,n}).\label{eq:20.2}
\end{align}

\stage{Uniformity as the number of disks grows}
We now take limits along the product ultrafilter with outer index $h$ and inner index $n$. We
explain why the estimates below hold uniformly over the finite families, even though $M_h$
may grow. If uniformity fails, choose an index $i=i(h,n)$ witnessing the failure. For each
fixed $h$, one part of the finite partition by $i$ belongs to $\U$.
On that part $w_i\in W\subset B$ and $s_i\ge s_*(h)>0$ are fixed.
This gives the positive inner scale needed for the derivative bound.
Along the product ultrafilter, $\beta_i$ and the unit directions have limits by
compactness. Condition \textup{(i)} then gives the estimates used in the proofs of
Lemma~\ref{thm:19.1} and Proposition~\ref{thm:19.2} for this arbitrary choice of $i$.

First apply \eqref{eq:19.4} in the original orientation of \textup{(i)}. Then take
$\xi_i=w_i/\alpha$, interchanging $p_i$ and $T_i-p_i$ if necessary. In every annulus the
inward direction now corresponds to increasing $X$. We make the same change of coordinates in
the inverse of $M_{T_i}$ in \textup{(ii)}.

\stage{An inner disk at each center}
Build the annuli on $[-3,3]$, extending the interval as needed.
Definition~\ref{thm:6.1} uses fixed translation lengths. For any
choice of indices as above, apply it with the limits of the two
lengths $1,1+\beta_i$ in the chosen order. In \eqref{eq:6.5}
only $v/\ell_j$ occurs, so using the actual lengths instead
merely reparametrizes the segments. Neither the cross sections
nor their inner disks change. The ratio of each length to its
limit tends to one uniformly in the slices. The same holds for
the ratio of the two sums of lengths, however many slices there
are. Thus this change multiplies depths by $1+o(1)$ and preserves
both boundedness and divergence. With $H_i$ the sum of the actual
lengths, write
\[
 D_i=D_i(-1),\qquad \Gamma_i=\Gamma_i(-1),\qquad
 d_i(z)=-\frac{H_i}{2\pi}\log|\phi_i(z)|\quad(z\in D_i),
\]
where $\phi_i:D_i\to\D$ sends the periodic center of
Proposition~\ref{thm:6.5} to zero. By Lemma~\ref{thm:6.3} applied to slice zero, the inner
disk contains $rD(w_i,s_i/2)$. By \eqref{eq:19.3} at $Z=0$
and the convergence $b_{T_i}/r\to0$ along the product ultrafilter, we are in case
\textup{(ii)} of Section~\ref{sub:16.1}.

\par\Needspace{4.5\baselineskip}
\subsection{Ordering first entries}\label{sub:20.2}
For $x\in E_{h,n}$, consider all pairs $(k,i)$ with $k\ge0$ and $f^kx\in D_i$. Choose the one
that minimizes
\begin{equation}\label{eq:20.3}
 (k+T_i,i)
\end{equation}
in lexicographic order. By \eqref{eq:20.1} and the inclusion $rD(w_i,s_i/2)\subset D_i$, at
least one pair with $k=Q(x)$ is available. Thus the minimum exists and $k+T_i\le Q(x)+T_*$.
For this $i$, minimality also implies that $k$ is the first entry time into $D_i$.

The end time determines how far the lift can be followed.
For the selected pair $(k,i)$ it stays univalent through time
$k+T_i$. For any competing pair $(l,u)$ with $l+T_u\le k+T_i$,
this interval includes the whole return starting at $l$. Ordering
by entry time alone gives no such inclusion. In particular the
two orderings can disagree, as in \figref{times}.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[paper,x=.79cm,y=1cm]
 \draw[black!75,->] (0,1.52)--(13.4,1.52) node[right] {time};
 \foreach \x/\t in {0/0,3/k,6/l,9/{l+T_u},12/{k+T_i}}{
   \draw (\x,1.45)--(\x,1.59)node[above=2pt] {$\t$};
 }
 \foreach \x/\bottom in {0/0,3/.85,6/0,9/0,12/.85}
  \draw[black!45,densely dashed] (\x,1.42)--(\x,\bottom);
 \node[left,ink] at (-.2,.85) {longer lift};
 \node[left] at (-.2,0) {competing};
 \draw[thin] (0,.85)--(3,.85) (0,0)--(6,0);
 \draw[draw=ink,very thick,->] (3,.85)--node[pos=.43,above=1pt,fill=white,inner sep=1pt] {$T_i$} (12,.85);
 \draw[draw=orange!65!black,very thick,->] (6,0)--node[midway,above=1pt,fill=white,inner sep=1pt] {$T_u$} (9,0);
 \fill (3,.85) circle(1.8pt) (6,0) circle(1.8pt);
 \draw[thin,|-|] (0,-.52)--(12,-.52);
 \node[below=1pt] at (6,-.52) {univalence of the selected lift through time $k+T_i$};
\end{tikzpicture}
\caption{A later entry on another orbit can finish its return first.}
\label{fig:times}
\end{figure}

The next lemma supplies the depth required in
Proposition~\ref{thm:16.3}. The displacements in Section~\ref{sec:19}
can have rational ratio, so a fixed positive depth would be insufficient.
\begin{lemma}[Depth at a selected entry]\label{thm:20.1}
For the chosen entry, $d_i(f^kx)\to\infty$ along the product ultrafilter, uniformly for
$x\in E_{h,n}$.
\end{lemma}
\begin{proof}
A point of bounded depth would be in a bounded part of a slice.
From there we could advance to the central chart and use the common
inverse branch to go back one full return. This would put the orbit
in the same disk before the selected entry.
Suppose otherwise. Choose $x\in E_{h,n}$ varying with both indices so that $d_i(f^kx)$
stays bounded. Write $D=D_i$, $w=w_i$, $T=T_i$ and $s=s_i$. Choose $X_0$ so large that
$X_0+1$ exceeds this bound. By \eqref{eq:6.7}, $d_i\to X_0+1$ uniformly on
$\Gamma_i(X_0)$. The minimum principle inside this curve gives $f^kx\notin D_i(X_0)$. Hence
$f^kx$ lies in the glued annulus and we may write
\[
 f^kx=\Xi_j(Z)=f^{t_j}\Pi_n(Z),\qquad
 \Pi_n(Z)=r\bigl(w+s(w/\alpha)Z\bigr),\qquad 0\le t_j<T.
\]
Here $Z$ is bounded and $-1-o(1)\le\Re Z\le X_0+o(1)$.

We move to the central chart at the first available time, using
\[
 (k',Z')=
 \begin{cases}
 (k,Z),& t_j=0,\\
 (k+T-t_j,M_T(Z)),&0<t_j<T .
 \end{cases}
\]
In both cases $f^{k'}x=\Pi_n(Z')$, $Z'$ stays bounded and
$\Re Z'=\Re Z+o(1)$. For $t_j=0$ we stay where we are. This
gives the \emph{strict} inequality $k'<k+T$ even in slice zero.
Since $k+T\le Q(x)+T_*$, \eqref{eq:20.2} and $s_*\le s$ give
\[
 \alpha+s\Re Z'+O(s^2)=|\Pi_n(Z')|/r
       \ge\alpha-s_*/h\ge\alpha-s/h .
\]
Thus $\Re Z'\ge-o(1)$. This is where we use the precision
chosen for the smallest disk of the cover. The segment through
time $k'$ stays in $|z|\ge\alpha r/2$, and $|Z'|\le h$ eventually.
By \textup{(ii)} of Section~\ref{sub:20.1}, in the final orientation,
\[
 k'\ge T,\qquad f^{k'-T}x=\Pi_n(Z''),\qquad
 \Re Z''=\Re Z'+o(1),\qquad |Z''|=O(1).
\]
The last two bounds put $Z''$ strictly to the right of $-1$ with
a uniform margin. By Lemma~\ref{thm:6.3} in slice zero we have
$f^{k'-T}x\in D$. But $0\le k'-T<k$, contradicting first entry.
\end{proof}

\stage{Stretching at the selected entry}
Fix $N>1$. For the chosen pair $(k,i)$, \eqref{eq:20.2} bounds the moduli before entry from
below and Lemma~\ref{thm:20.1} gives the required depth. We apply Proposition~\ref{thm:16.3}
in $D_i$ and put $x'=J(N)$, where $J(1)=x$. Uniformly for $x\in E_{h,n}$ along the product
ultrafilter,
\begin{equation}\label{eq:20.4}
 x'-x=o(1),\qquad \Jac(x\mapsto x')=N+o(1),\qquad
 d_i(f^kx')\longrightarrow\infty.
\end{equation}
In particular, we can prescribe a fixed open rectangle containing $[1,N]$, relatively compact
in the right half-plane, on which both $J$ and $f^{k+T_i}J$ are eventually univalent.

\par\Needspace{4.5\baselineskip}
\subsection{Entries into a second disk during the stretch}\label{sub:20.3}
Let $J$ be the lift for the selected pair $(k,i)$.
We want to bound the depth in a second disk $D_u$ when the path
$f^lJ([1,N])$ enters it from outside. We can follow this path
for a further $T_u$ iterates provided $l+T_u\le k+T_i$.

A crossing may occur in any slice of the second annulus. Write
$t_j$ for the time of that slice. To use $w_u\in B$ we need the central chart.
We therefore complete the remaining
$T_u-t_j$ steps of the return. We shall estimate the derivative
there and then lift back to the same slice. Only the scale $s_u$
of the second annulus enters the estimate.

\stage{Two uses of the derivative bound}
The table compares the applications of \eqref{eq:16.4} at the
second source in Lemma~\ref{thm:18.5} and at a boundary crossing
below. The centers $w$ and $w_u$ belong to $B$. In both cases
the scale in the last column has a positive lower bound in the
inner limit for a set of outer indices belonging to $\V$.
\[
\begin{array}{@{}llll@{}}
 \toprule
 &\text{map} &\text{value at the marked point}&\text{scale}\\
 \midrule
 \text{Lemma~\ref{thm:18.5}} & f^{Q'}J/r & a'=w+o(e) &e\\[2pt]
 \text{Lemma~\ref{thm:20.2}} & f^{l+T_u-t_j}J/r
              & w_u+O(s_u) &s_u\\
 \bottomrule
\end{array}
\]
In Lemma~\ref{thm:18.5} the derivative divided by the indicated
scale tends to zero. Here it suffices that the quotient stay
bounded. Since the stretch factor $N$ is fixed, distortion will
then keep the whole path in a bounded part of the slice chart.

\par\Needspace{33\baselineskip}
\begin{lemma}[A bound for the depth after a boundary crossing]\label{thm:20.2}
Suppose $l\ge0$ and $u$ is an index such that $l+T_u\le k+T_i$ and
\[
 f^lx\notin D_u,\qquad f^lx'\in D_u.
\]
Then $d_u(f^lx')$ is uniformly bounded. The times $l,k$, the indices $u,i$, and the
source point $x$ may all vary with both indices of the product.
\end{lemma}

At the crossing, the bound on the end time leaves the whole
return of the second annulus available. Compute the derivative
first along the lift and then in the second chart. Returning to
the same slice bounds the depth independently of the two
annuli (Appendix~\ref{app:8294}).

\par\Needspace{18\baselineskip}
\subsection{Injectivity of the lifted stretch}\label{sub:20.4}
Use Lemma~\ref{com:order} for the labels in \eqref{eq:20.3},
extending each depth by zero outside its disk. The selected depth
tends uniformly to infinity by \eqref{eq:20.4}. At an earlier pair
$(l,u)$ the starting orbit misses $D_u$ at time $l$. If the output
enters that disk, Lemma~\ref{thm:20.2} gives bounded depth there
since $l+T_u\le k+T_i$. This proves injectivity on $E_{h,n}$.

\stage{The area contradiction}
For fixed $(h,n)$ the rule \eqref{eq:20.3} partitions $E_{h,n}$
into Borel sets, one for each selected pair. Indeed, for a given
pair we require entry into its disk and exclude entry for each
preceding pair. Choose $R$ with $E\subset\D_R$. For fixed
$N>1$ the image eventually lies in $\D_{R+1}$. We have just
proved recovery of the pair. Proposition~\ref{com:lift},
\eqref{eq:20.1} and \eqref{eq:20.4} now give
\[
  \tfrac12(N-o(1))\area(E)\le\pi(R+1)^2.
\]
Take the product limit for fixed $N$. Since $R$ and $E$ were fixed
before $N$, choosing $N>2\pi(R+1)^2/\area(E)$ contradicts this
bound. This excludes \eqref{eq:1.1} and proves
Theorems~\ref{thm:1.1} and~\ref{exp:density}.\hfill$\square$

\clearpage
\appendix
\topic{Appendices}
\running{SUPPLEMENTARY PROOFS}

\section{Overlap, seams and flux in the annulus}
\running{SEAMS AND FLUX IN THE ANNULUS}
We use the notation of Section~\ref{com:cylinder}. The proof works
for any entire map satisfying the stated return hypotheses.

\subsection{The overlap test}\label{app:2562}
\begin{proof}[Proof of Lemma~\ref{thm:6.2}]
Using the local inverse of $M_p$ gives
$M_q=M_T M_p^{-1}\to (Z\mapsto Z-i(1+\beta))$.
Thus both steps are nonzero even for $\beta=0$. For $u\le T$ all
$M_u$ are eventually univalent on compact disks, since $M_T$ is.

Suppose $0\le u<v<T$ and $f^u\Pi_n(Z)=f^v\Pi_n(W')$ with both
parameters bounded. Advancing both points by $T-u$ steps gives $M_T(Z)=M_{v-u}(M_T(W'))$. Thus
the hypothesis applies to $t=v-u$, and $Z-W'\to i\theta$ for some $\theta$ as in
\eqref{eq:6.3}. In particular $|\theta|$ is bounded in terms of the prescribed compact set. It
remains to express $t$ and $\theta$ simultaneously as $t=mp+lq$ and $\theta=m-l(1+\beta)$ with
bounded integers $m,l$.

Consider the operation of adding $p$ modulo $T$ on $[0,T)$. It changes the time by $+p$ or
$-q$, so the displacement parameter increases by $1$ or $1+\beta$, respectively. The inverse
operation subtracts the corresponding amount. These rules follow from identities between the
iterates. For example, when $t\ge q$ we have $M_{t-q}=M_tM_q^{-1}$ on the prescribed compact
sets, using the branch converging to translation by $i(1+\beta)$. The same argument applies
when subtracting $p$. In particular all the maps reached in a bounded number of steps have
translation limits.

As long as $|\theta|>1$, take a step that moves $\theta$ toward zero. If the step does not
cross zero, $|\theta|$ decreases by at least one. If it crosses zero, the new absolute value is
at most $2-|\theta|<1$, including when $\beta=1$. By \eqref{eq:6.3} a displacement of absolute
value less than one is possible only at time zero. Hence after a bounded number of steps we
reach either time zero or a displacement of absolute value one.

Displacement $1$ forces $t=p$, since otherwise the positive time $|t-p|<T$ would give zero
displacement by local inversion of the shorter iterate. If the displacement is $-1$, the complementary time $T-t$ has displacement
$1-\beta$. As $0<T-t<T$, \eqref{eq:6.3} forces $1-\beta=1$. Thus $\beta=0$ and $T-t=p$, so
$t=q$. Reversing the steps gives the required two representations with the same coefficients.
Their sizes are bounded in terms of the initial bound on $|\theta|$. For $u=v$ we have
injectivity on prescribed compact sets, and for $u>v$ we interchange the points. This completes
the proof of \eqref{eq:6.2}.
\end{proof}

\subsection{Seams and coverage}\label{app:2691}
\begin{proof}[Proof of Lemma~\ref{thm:6.3}]
\textit{Intersections of slices.}\enspace
The time relation in \eqref{eq:6.2} tells us how many edges separate
two slices. The spatial relation will force that number to be at
most one. Suppose slices $j$ and $k$ meet after the same iterate
$f^u$, with $0\le u\le CT$. At times $u+t_j,u+t_k\le(C+1)T$ we get
\[
 t_k-t_j=mp+lq,\qquad
 Z_j(x,v_1)-Z_k(x',v_2)=i(ma-lb)+o(1).
\]
Reducing the first equality modulo $T$ gives $k-j\equiv m-l\pmod L$, since $p/g$ is coprime to
$L$. If the slices are distinct modulo $L$, interchange them if necessary so that $h=m-l>0$. By
periodicity we may take $k=j+h$. Of the $h$ steps from $j$ to $k$, exactly $m$ add $p$ and $-l$
subtract $q$. Indeed, these counts are uniquely determined by their sum $h$ and the time
difference $t_k-t_j$. It follows that
\[
 ma-lb=\sum_{\nu=j}^{k-1}\ell_\nu.
\]
By \eqref{eq:6.1} and \eqref{eq:6.5}, $Z_j(x,v)=x+iv+o(1)$ in the $C^1$ norm on each slice,
uniformly in $j$. Comparing imaginary parts gives $v_1-v_2=\sum_{\nu=j}^{k-1}\ell_\nu+o(1)$.
Since $0\le v_1\le\ell_j$, $v_2\ge0$ and $\ell_\nu\ge\min(a,b)>0$, we must have $h=1$. Both
points then approach the common edge.

\stage{Injectivity at a common edge}
To obtain exact injectivity near this edge, use the chart $f^u\Xi_j$ for both slices. The
parameter map is $Z_j$ on the first slice and $C_j\circ Z_{j+1}$ on the next, with $v=y-B_j$
and $v=y-B_{j+1}$, respectively. In the variables $(x,y)$ the map is continuous across the edge
and its real derivative on either side is $I_2+o(1)$, where $I_2$ is the identity matrix.
Integrating along straight segments, in two pieces if necessary, gives injectivity on the
combined rectangle. Since $f^u\Xi_j$ is univalent there in chart coordinates, adjacent slices
meet only along the prescribed edge. This also gives injectivity on each individual slice.

Invariance of domain implies that the image of the open cylinder is open. By compactness of the closed
cylinder, the image of the open cylinder is also relatively closed in the complement of the two
boundary curves. It is bounded and has both curves in its boundary, so it fills the region
between them. In particular the cross sections are strictly nested. Since $f^u$ maps each
$\Gamma(x)$ injectively onto a Jordan curve, the argument principle shows that it maps $D(x)$
univalently onto the bounded complementary component of that curve. No interior point can map
to the boundary, by openness. This proves (i). We fix the inward sign $\sigma$ along the
ultrafilter. Enlarging $[\alpha,\gamma]$ does not change the construction on the original
interval and hence preserves $\sigma$.

\stage{Coverage in a slice chart}
For (ii), express a fixed number of slices on either side of $j$ in the chart $f^u\Xi_j$. Each
change of coordinates is given by some $C_k$ or $C_k^{-1}$. For any fixed number of changes,
the resulting map from $(x,y-B_j)$ to $(X,Y)$ tends to the identity in the piecewise $C^1$
norm, uniformly in $j$. Since $\ell_j\ge\min(a,b)>0$, we can take enough slices to leave a
fixed margin on all sides of the prescribed rectangle. The positively oriented boundary of the
resulting parameter rectangle has winding number one about each point of the prescribed
rectangle, and the same holds for its image in the chart. This gives the required coverage and
the estimate for the inverse coordinates. The derivative estimate gives the graph and slope
assertions. Injectivity excludes any additional arcs, and nesting determines the inner side.

\stage{Images of the inner disks}
For (iii), if $g\mid u$, write $u+t_j=t_k+lT$ with $0\le l\le C+1$.
Then $f^u\Xi_j=\Xi_k M_{lT}$. The last map changes the real part by
$o(1)$ and the imaginary part by a bounded amount. Part (ii) gives
the asserted coordinate. Thus $f^u\Gamma(x')\subset D(x)$, working
on a larger interval if necessary. By (i), $f^u D(x')$ is the
bounded component enclosed by $f^u\Gamma(x')$. Its closure is
contained in $D(x)$ because $D(x)$ is simply connected.
\end{proof}

\subsection{Slope and flux}\label{app:2839}
\begin{proof}[Proof of Proposition~\ref{thm:6.6}]
We normalize all slices together. The maximum principle first controls
the Green function up to the boundary and then shows that the slices
have the same asymptotic slope. One flux integral determines this slope.

\stage{A common normalization}
Use the inward distance $t=\sigma(X-x)$ in the chart. For every
fixed compact rectangle the images under all $\Xi_j$ eventually
avoid $c$. Otherwise $\Xi_j(M_p(Z))=f^pc=c=\Xi_j(Z)$ would force
$M_p(Z)=Z$ by univalence on a larger rectangle, contrary to
\eqref{eq:6.1}. Put
\[
 A=\max_{0\le j<L} h_x(\Xi_j(x+\sigma)),\qquad
 v_j(Z)=h_x(\Xi_j(Z))/A.
\]
By Lemma~\ref{thm:6.3}(ii) these functions are eventually positive
harmonic on each compact subset of $t>0$. For any varying $j$ they
have a nonnegative harmonic limit there by Harnack's theorem.

We claim that every such limit vanishes continuously on $t=0$.
Indeed the values of $h_x/A$ on $\Gamma(x+\sigma)$ are uniformly
bounded by Harnack's inequality in the individual charts, since
$v_j(x+\sigma)\le1$ and the slice lengths are bounded. The same
bound holds throughout the annulus between this curve and $\Gamma(x)$
by the maximum principle. The pole lies farther inside by
Proposition~\ref{thm:6.5} and the outer boundary values are zero.

Fix a point $Z_0$ of the line $t=0$ and a small disk about it of
radius $r_0<1/2$, using a wider chart interval if needed. Extend $v_j$
by zero across the boundary graph. This is a continuous subharmonic
extension, bounded by a common constant $C$ on the disk. On any slightly
larger disk the graph lies in $|t|\le\epsilon_n$, with
$\epsilon_n\to0$. In the part of the original disk with $t>-\epsilon_n$
compare $v_j$ with the harmonic function
\[
 2C\Re\sqrt{\frac{\sigma(Z-Z_0)+\epsilon_n}{r_0}} .
\]
On the straight boundary $v_j=0$ and on the circular boundary the
displayed function is at least $C$ eventually. Passing to the limit
proves the claim at $Z_0$. The Poisson representation in a half-plane
therefore gives a multiple of $t$, since the representing measure can
be supported only at infinity. With $a_j^*=v_j(x+\sigma)\in(0,1]$,
we have proved
\begin{equation}\label{eq:6.9}
 v_j(Z)=a_j^*t+o(1)
\end{equation}
on compact subsets, uniformly in $j$ and with first derivatives.

\stage{Comparing the slopes}
Fix $0<\eps<1$. On $\Gamma(x+\sigma\eps)$ both $h_x$ and
$h_x\circ f^{t_j}$ lie between zero and $(\eps+o(1))A$ by
Lemma~\ref{thm:6.3}(iii) and \eqref{eq:6.9}. Their difference is
harmonic inside that curve. Indeed \eqref{eq:6.6} puts the image
in $D(x)$, and $f^{t_j}$ is univalent and fixes $c$, so the two
logarithmic singularities cancel. Evaluate the maximum principle
bound at $\Xi_0(x+\sigma)$ to get
\[
 |a_j^*-a_0^*|\le\eps+o(1).
\]
Since $\max_j a_j^*=1$, letting $\eps\downarrow0$ gives
$a_j^*\to1$ uniformly.

\stage{Total flux}
The inward flux of $h_x$ across $\Gamma(x+\sigma)$ is $2\pi$, as
one sees by excising a small circle about its logarithmic pole $c$.
The product of normal derivative and arclength is conformally
invariant. In chart $j$ the inward normal tends to the direction
$\sigma$ and the arclength element is $(1+o(1))\dd v$ by
\eqref{eq:6.5}. By \eqref{eq:6.9} and the slope comparison, the
normal derivative in this chart is $A(1+o(1))$. Thus the flux
through slice $j$ is $A\ell_j(1+o(1))$. The relative error is
uniform in $j$, so summing gives
\begin{equation}\label{eq:6.10}
 2\pi=(1+o(1))A\sum_{j=0}^{L-1}\ell_j=(1+o(1))AH .
\end{equation}
This proves \eqref{eq:6.7}. Differentiating $\log|\phi_x|=-h_x$ gives
\eqref{eq:6.8}.

\end{proof}

\section{Parameter motions and inverse disks}
\running{PARAMETER MOTIONS AND INVERSE DISKS}
\subsection{Motion on a parameter disk}\label{app:287}
\noindent\emph{Proof of the reduction in Section~\ref{sub:1.1}.}\enspace
An attracting cycle persists under small perturbations, so the hyperbolic locus is open. Suppose
that an open disk $U\Subset\C^*$ contains no hyperbolic parameter. We first show that all
periodic points are repelling throughout $U$.

Suppose $f_\lambda^n(z)=z$ with multiplier $\zeta$ of modulus one. On every local analytic
branch of the periodic point equation through $(\lambda,z)$, the modulus of the multiplier
attains its minimum there. Indeed, the multiplier is nonzero and has modulus at least one. By
Weierstrass preparation and local parametrization of the branch, the minimum principle makes
the multiplier constant there. Projection to the parameter plane is nonconstant because each
fiber is discrete. Its image therefore contains a neighborhood of $\lambda$.

For fixed $n$ and a unit multiplier $\zeta$, the parameters admitting a fixed point of
$f_\lambda^n$ with multiplier $\zeta$ form an analytic set in $\C^*$. Indeed the multiplier
is the product of the $n$ orbit points, so at least one has modulus at most one.
Iterating at most $n$ times bounds the entire cycle uniformly for bounded parameters.
The projection of the analytic set defined by the periodic point and multiplier
equations is therefore proper, so Remmert's proper mapping theorem applies.
The parameter set would then be all of $\C^*$ by the identity theorem.
But as $\lambda\to0$ the bound just obtained forces every orbit point to tend to zero, contradicting $|\zeta|=1$.

It follows that $J(f_\lambda)=\C$ for $\lambda\in U$. Indeed, the theorems of
Eremenko and Lyubich \cite[Theorems~1, 3 and 4]{ref4} for entire functions of finite type exclude wandering domains and escaping
Fatou points. The classification of periodic Fatou components \cite[Theorem~6]{ref2} leaves
no possibility, since an entire function has no Herman rings and a Siegel disk would have an
indifferent periodic point.

Fix $\lambda_0\in U$. Each periodic point continues analytically along every path in $U$. To
see this, consider the first possible obstruction on a path. All roots are simple, so a
bounded subsequence of the continued root suffices for extension by the implicit function
theorem. If the root tends to infinity, so do all the other points of its cycle,
since a bounded point has bounded images for a fixed number of steps. Write the points as
$z_j$ with indices modulo $n$. The relation $\Re z_j=\log|z_{j+1}/\lambda|$ places all of
them eventually in the right half-plane. Taking a logarithm there and a single branch of
$\log\lambda$ on $U$ gives
\[
 z_j=\log z_{j+1}-\log\lambda+2\pi i k_j
\]
with each integer $k_j$ constant on a final segment of the path. Hence $\max_j
|z_j|\le\log\max_j |z_j|+O(1)$, a contradiction.

Monodromy now gives single-valued holomorphic motions. Two distinct points cannot collide, by
uniqueness of continuation for a common multiple of their periods. Include infinity as a
fixed point of the motion. Repelling periodic points are dense in the Julia set
\cite[Theorem~4]{ref2}, so the $\lambda$-lemma \cite[p.~193]{ref8} extends the motion to
quasiconformal self-maps of the sphere fixing infinity. Uniqueness of continuation gives the
conjugacy equation on periodic points, and continuity extends it to the plane.

A conformal conjugacy must be affine and preserve the omitted value. Substitution of
$z\mapsto az$ into the conjugacy equation gives $a=1$ and then $\lambda=\lambda_0$. Thus for
any distinct parameter in $U$ the conjugacy has a nonzero Beltrami differential. The chain
rule gives pullback invariance. Dividing by the modulus on its nonzero set and extending by
zero yields a line field as in Theorem~\ref{thm:1.1}.\hfill$\square$

\subsection{The normalized Beltrami motion}\label{app:344}
\begin{proof}[Proof of Lemma~\ref{thm:1.2}]
For $|t|<1$ let $L_t$ solve the Beltrami equation with coefficient $t\mu$, fixing $0,2\pi
i,\infty$. The solution depends holomorphically on $t$ \cite[Theorem~11]{ref7}. Invariance
and the quasiconformal chain rule make $L_t f L_t^{-1}$ a holomorphic universal covering of
$\C^*$ by $\C$. It has the form $\lambda(t)\exp(A(t)z)$. Conjugating the generator $z\mapsto
z+2\pi i$ of the deck group gives a generator taking $0$ to $2\pi i$. Hence $A(t)=\pm1$. The
conjugated maps depend continuously on $t$ locally uniformly in $z$, so the ratio of the
derivative at zero to the value there is continuous. This ratio is $A(t)$ and $A(0)=1$. Thus
$A(t)=1$ throughout the disk.

The holomorphic function $\lambda(t)=L_t(\lambda)$ takes the value $\lambda$ at $0$. If it
were constant, every periodic point would move continuously in a discrete set and so would be
fixed. Thus $L_t$ would agree with the identity on $J(f)$. At almost every density point of
$J(f)$ it is differentiable with derivative the identity. This follows by applying
differentiability to $L_t-\id$ on its set of zeros. For $t\ne0$ this contradicts the positive
area of $\{z\in J(f):|\mu(z)|=1\}$. Hence the parameter image is open.

An attracting cycle for the original map would put $0$ in the Fatou set and make the finite
part of its postsingular set bounded. The map has no critical points, pre-poles or wandering
domains, so \cite[Theorem~1.1]{ref6} would exclude the line field. The existence of an
attracting cycle is preserved by conjugacy, as is local uniform convergence of the
corresponding iterates on a neighborhood of the cycle. The open parameter image therefore has
the required property.
\end{proof}

\subsection{Comparison of least periods}\label{app:736}
\begin{proof}[Proof of Lemma~\ref{thm:2.1}]
If $s$ is a period at depth $n$, it remains a period at every depth strictly between $s$ and
$n$. This proves monotonicity. Moreover, $f^sV_n\subset V_{n-s}$. Repeating this inclusion at
the shallower depths gives $a_{js}\in V_{n-js}$ whenever $js<n$.

We prove \eqref{eq:2.1} by induction on $n$. Suppose $d=p(n-1)<s=p(n)$ and $d+s\le n$. Then
$d$ and $s$ are periods at their respective depths, and $n\ge3$. Write $s=kd+u$, $0\le u<d$.
If $u>0$, then
\[
 L=n-1-kd\ge d+u-1>u,\qquad a_{kd}\in V_L,\qquad a_s\in V_{L-u}.
\]
Since $f^uV_L$ contains both $a_u$ and $a_s$, it lies in $V_{L-u}$. Thus $p(L)\le
u<d=p(n-1)$. At the first jump $\ell\in[L+1,n-1]$ we have $p(\ell-1)+p(\ell)\le u+d\le\ell$,
contrary to induction.

It remains to rule out $s=kd$ with $k\ge2$. Set $L_j=n-1-jd\ge2d-1$ for $1\le j<k$. We have
$p(L_j)=d$ for every such $j$. Otherwise the first jump after $L_j$ up to $n-1$ would occur
at some $\ell\ge2d$, again contradicting induction. We shall lift the return at time $kd$ one
block of $d$ steps at a time. By minimality of $d$ and the inclusion $a_d\in V_{n-1-d}\subset
V_{L_j+1-d}$,
\[
 f^d\colon V_{L_j}\longrightarrow V_{L_j-d}\setminus\{0\}
\]
is a universal covering. Indeed, none of the first $d-1$ target pieces contains zero, so
these steps are conformal isomorphisms. The last target contains zero by the inclusion for
$a_d$, even when $L_j=d=1$.

The full preimage in $V_{L_j}$ of $V_{L_j+1-d}\setminus\{0\}$ is connected, since the
inclusion of this punctured domain into the target induces a surjection on fundamental
groups. The preimage contains zero, so it is exactly $V_{L_j+1}$ by the definition of the
pieces. Now $a_{kd}\in V_{n-kd}$ and $a_{jd}\in V_{L_j}$ for $1\le j<k$. Applying the
preimage identity successively for $j=k-1,\ldots,1$ gives $a_{jd}\in V_{L_j+1}$. In
particular $a_d\in V_{n-d}$, contradicting $p(n)>d$.

For divisibility take $d=p(n)$ and write $s=kd+u$, $0\le u<d$. If $u>0$, set $L=n-kd\ge
d+u-1>u$. As above $p(L)\le u$, so the first jump $\ell\in[L+1,n]$ satisfies
$p(\ell-1)+p(\ell)\le u+d\le\ell$, contradicting \eqref{eq:2.1}.
\end{proof}

\subsection{Loss at a puncture}\label{app:867}
\begin{proof}[Proof of Lemma~\ref{thm:2.2}]
Lemma~\ref{com:restrict} with pole $p=0$ gives \eqref{eq:2.5}.

Dividing the two identities \eqref{eq:2.4} for the nested pieces gives the equality in
\eqref{eq:2.6}. For $v_i\le M$, the derivative bound for $H$ and \eqref{eq:2.5} give
\[
 H(v_i)-H(u_i)
 \ge c_M\bigl(\sinh^2(v_i/2)-\sinh^2(u_i/2)\bigr)
 \ge c_M(1/s_i-1)\sinh^2(u_i/2).
\]
Multiply by $s_i$ and use $e^x-1\ge x$ to obtain the second assertion of \eqref{eq:2.6}.

For \eqref{eq:2.7} use the same half-plane model. If the imaginary parts of the chosen lifts
differ by $\theta$, the terms in the sum over the lifts are
\[
 \frac12\log\left(1+\frac{4uv}{(u-v)^2+(\theta+2\pi j)^2}\right),\qquad j\in\Z .
\]
The infinite product for the hyperbolic sine gives the sum in \eqref{eq:2.7}, as computed in
the proof of Lemma~\ref{thm:3.1}. Remove the term corresponding to $y$. If $v\le1$, at least
one remaining lift has imaginary separation at most $2\pi$ and contributes at least $c_Muv$.
If $v>1$, at least $cv$ remaining lifts have imaginary separation at most $10\pi v$, and each
contributes at least $c_Mu/v$. In particular, the Green function of any two nonzero target
points with heights $u\le M$ and $v$ is at least $c_Mu\min(v,1)$.
\end{proof}

\subsection{Uniform inverse charts}\label{app:962}
\begin{proof}[Proof of Lemma~\ref{thm:2.3}]
Multiplying \eqref{eq:2.4} gives the formula at zero for $u_0\le M$. When $u_0\to\infty$,
$f^i\chi_i=y_0e^{L_i}$, so the same product gives
\[
 |L_i'(0)|=\frac{\rho_0}{|y_0|}\prod_{0\le j<i}B(u_j)
 =\frac{\rho_0 W_i}{|y_0|\sinh T}.
\]
Now $\rho_0=(1-|p|^2)|\phi'(p)|$ and $|p|=e^{-T}$. Substitution and Koebe distortion give
\eqref{eq:2.8}.

To obtain a uniform disk of univalence for $L_i$, start with a hyperbolic ball centered at
$z\in K$. Schwarz--Pick keeps each successive image in a ball of the same radius centered at
the image of $z$. At each punctured covering with target $U_j$ used in $L_i$, the real part
of the half-plane lift is positive and harmonic on $\D$, with value $u_j$ at zero. Its value
$h$ at $z$ therefore satisfies $h\le M\exp(d_{\D}(0,z))$ by Harnack's inequality. When $u_0\to\infty$, the last exponential step is absent from $L_i$, so this bound involves only
$1\le j<i$. A half-plane ball of hyperbolic radius $s$ at real part $h$ has Euclidean
diameter $2h\sinh s$. We can choose $s$ so that this diameter is less than $2\pi$ at every
step, independently of $i$. Each step is then univalent on the corresponding image. Applying
Koebe distortion along finite chains of disks from zero to $K$ gives the claimed bounds on
$K$.

By the quarter theorem, the branch of $L_i^{-1}$ fixing zero is defined on $\D_{cW_i}$.
Composing on the left with $\chi_i$ gives the required branch when $u_0$ is bounded and the
logarithmic lift when $u_0\to\infty$. In the latter case precompose with $\log(1+v)$ to obtain the branch on
$\D_{c\min(1,W_i)}$, decreasing $c$ if needed. In both cases $|h_i'(0)|=\rho_i/|L_i'(0)|$.
The maps $f^{i-j}h_i$ and $h_j$ take zero to $y_j$ and agree locally by uniqueness of the
inverse of $f^j$ there. The identity theorem gives equality on the common disk.
\end{proof}

\section{Area, variation and the energy estimate}
\running{AREA, VARIATION AND THE ENERGY ESTIMATE}
\subsection{Transport through a puncture}\label{app:1065}
\begin{proof}[Proof of Lemma~\ref{thm:3.1}]
\textit{The loss in one step.}\enspace
For a proper simply connected plane domain $U$ and $x\in U$, define
\[
 \mathrm d\sigma_{U,x}(z)=G_U(x,z)^p\rho_U(z)^2\dd A(z).
\]
In disk coordinates centered at $x$, the radial variable $h=-\log|z|$ gives total mass
\[
 M_p=2\pi\int_0^\infty\frac{h^p}{\sinh^2h}\dd h<\infty .
\]
The mass is independent of $U$ and $x$. Below, $C_p$ may increase from line to line. If
$F\colon V\to U$ is biholomorphic with $F(y)=x$, then $F_*\sigma_{V,y}=\sigma_{U,x}$. If
$F\colon V\to U\setminus\{0\}$ is a universal covering with $0\in U$ and $F(y)=x$, then for
each Borel set $B\subset U$,
\begin{equation}\label{eq:3.3}
 \sigma_{U,x}(B)\le (F_*\sigma_{V,y})(B)+C_p\min(u^p,1),\qquad u=G_U(0,x).
\end{equation}

We first prove \eqref{eq:3.3}. The total mass bound suffices for $u\ge1$. If $0<u<1$, map $U$
conformally onto $\D$, taking zero to zero and $x$ to $e^{-u}$. By uniqueness of the
universal covering, we may choose right half-plane coordinates in which $y$ corresponds to
$u$ and $F(w)=e^{-w}$. For $t>0$ and $-\pi<\theta\le\pi$ write
\[
 \begin{aligned}
 g_j&=\frac12\log\left(1+\frac{4ut}{(t-u)^2+(\theta+2\pi j)^2}\right),\qquad j\in\Z,\\
 g&=G_{\D}(e^{-u},e^{-t-i\theta})
 =\frac12\log\frac{\cosh(t+u)-\cos\theta}{\cosh(t-u)-\cos\theta}
 =\sum_{j\in\Z}g_j .
 \end{aligned}
\]
The $g_j$ are half-plane Green function values. To obtain the last identity, apply
\[
 \sinh(s/2)=\frac{s}{2}\prod_{j\ge1}\left(1+\frac{s^2}{4\pi^2j^2}\right)
\]
at $s=t+u+i\theta$ and $s=t-u+i\theta$, take the ratio of the moduli and then take
logarithms. The series converges locally absolutely away from the pole. With respect to
$\mathrm dt\,\mathrm d\theta$ the two measures in \eqref{eq:3.3} have densities $g^p/\sinh^2
t$ and $\sum_j g_j^p/t^2$, respectively. The second follows by changing variables strip by
strip and summing nonnegative terms. The pole, the image of the strip boundaries on the
negative real axis, and the origin carry no mass.

For $t\ge2$, the derivative of $g$ with respect to $u$ is uniformly bounded on $[0,1]$ and
$g=0$ at $u=0$. The integral of the first density over this region is therefore at most
$C_pu^p$. For $0<t\le2$ and $j\ne0$ we have $|\theta+2\pi j|\ge\pi|j|$, whence
$\sum_{j\ne0}g_j\le Cut$. Also $g_0\le2ut/((t-u)^2+\theta^2)$, so $g\le
Cut/((t-u)^2+\theta^2)$ since the denominator is bounded above here. Using $\sinh t\ge t$ and
the mean value theorem for the power function gives
\[
 \left(\frac{g^p}{\sinh^2 t}-\sum_j\frac{g_j^p}{t^2}\right)_+
 \le\frac{g^p-g_0^p}{t^2}
 \le C_p\frac{u}{t}g^{p-1}
 \le C_pu^pt^{p-2}\bigl((t-u)^2+\theta^2\bigr)^{1-p}.
\]
A single estimate handles the pole even as it approaches the
boundary. In any disk of radius $s$ the mass of $t^{p-2}\dd t\dd\theta$
in $t>0$ is at most
\[
  2s\int_0^{2s} t^{p-2}\dd t\le C_p s^p ,
\]
since $t^{p-2}$ decreases and $p>1$. On the annulus of radii
$s/2,s$ about $(u,0)$ the remaining factor is $O_p(s^{2-2p})$.
Thus the integral on this annulus is at most $C_pu^ps^{2-p}$.
The dyadic sum from a fixed outer radius converges since $p<2$.
This proves \eqref{eq:3.3}.

\stage{Adding the losses}
Write $\sigma_i=\sigma_{U_i,y_i}$. Take Borel sets $E_i\subset U_i$ such that
$f^{j-i}(E_j)\cap E_i=\varnothing$ whenever $i<j$. Define $A_a=E_a$ and recursively
\[
 A_j=E_j\sqcup\bigl(U_j\cap f^{-1}(A_{j-1})\bigr),\qquad a<j\le b .
\]
The stated condition makes the union disjoint. Each step is either a conformal isomorphism or
a universal covering of $U_{j-1}\setminus\{0\}$. Thus \eqref{eq:3.3} gives
\[
 \sigma_j(A_j)\ge\sigma_j(E_j)+\sigma_{j-1}(A_{j-1})-C_p\min(u_{j-1}^p,1).
\]
Telescoping and using $\sigma_b(A_b)\le M_p$, we obtain
\begin{equation}\label{eq:3.4}
 \sum_{i=a}^b\sigma_i(E_i)\le M_p+C_p\sum_{i=a}^{b-1}\min(u_i^p,1).
\end{equation}

\stage{A disjoint family of balls}
Let $\tau$ be a small positive height, to be fixed below. The gap
$\ell(\tau)-\ell(2\tau)\to\log2$ leaves room for a hyperbolic
ball of fixed radius. Once $\tau$ is fixed, take the bound
$\eps_p$ in \eqref{eq:3.1} so small that $\ell(\eps_p)>2\ell(\tau)$.
At active
lags let $E_i=\{z\in U_i:G_{U_i}(0,z)>\tau\}$, and otherwise take $E_i=\varnothing$. If $z\in
E_j$ and $f^{j-i}(z)\in E_i$ for some $i<j$, the map $f^{j-i}\colon U_j\to U_i$ takes zero to
$a_{j-i}$. Schwarz--Pick and the triangle inequality give
\[
 d_{U_i}(0,a_{j-i})
 \le d_{U_i}(0,f^{j-i}(z))+d_{U_j}(z,0)<2\ell(\tau),
\]
contradicting \eqref{eq:3.1}. Hence \eqref{eq:3.4} applies, and at most one of the
marked points has $u_i>\tau$.

For $0<u_i\le\tau$, take $w$ on the hyperbolic geodesic from zero to $y_i$ such that
$G_{U_i}(0,w)=2\tau$. A hyperbolic ball about $w$ of fixed small radius $\rho>0$ lies in
$E_i$. For every $z$ in it,
\[
 \begin{aligned}
 d_{U_i}(y_i,z)&\le\ell(u_i)-\ell(2\tau)+\rho,\\
 G_{U_i}(y_i,z)&\ge2\exp\bigl(\ell(2\tau)-\ell(u_i)-\rho\bigr)\ge c\,u_i/\tau .
 \end{aligned}
\]
Here we used $\ell(d)=2\arctanh(e^{-d})\ge2e^{-d}$. The hyperbolic area of a ball depends
only on its radius, so $\sigma_i(E_i)\ge c_p(u_i/\tau)^p$. Put $S=\sum_{u_i\le\tau}u_i^p$. By
\eqref{eq:3.4},
\[
 c_p\tau^{-p}S\le M_p+C_p(1+S).
\]
Choose $\tau$ small enough that $c_p\tau^{-p}\ge2C_p$. Then
$S\le C_p'\tau^p$. Counting the possible remaining term by one
proves \eqref{eq:3.2}. The other assertions follow at once.
\end{proof}

\subsection{Variation along the chain}\label{app:1221}
\begin{proof}[Proof of Lemma~\ref{thm:3.2}]
\textit{Interpolation.}\enspace
Repeated domains correspond to the same time by Schwarz's lemma. For consecutive
distinct domains $V\subset U$ take normalized Riemann maps $u:\D\to U$,
$v:\D\to V$ fixing zero. Put $\Delta=\log(\rad(U,0)/\rad(V,0))>0$.
The map $\psi=u^{-1}v$ is a univalent disk self-map with $\psi(0)=0$ and
$\psi'(0)=e^{-\Delta}$. By the classical embedding theorem
\cite[Theorem~B]{GumenyukParametric}, it is the time-one map of an evolution
family $\varphi_{s,t}$ fixing zero with derivative $e^{-(t-s)\Delta}$ there.
For $0\le h\le\Delta$ use the domain
\[
 u\bigl(\varphi_{1-h/\Delta,1}(\D)\bigr).
\]
It decreases from $U$ to $V$ by the composition rule
$\varphi_{s,1}=\varphi_{t,1}\circ\varphi_{s,t}$ for $s\le t$, and its
conformal radius is $e^{-h}\rad(U,0)$. Concatenate these intervals.
If $J=0$ the chain is constant and the variation assertions are vacuous.

\stage{Variation of the disk coordinates}
Write
\[
 I_{K,L}=\phi_K\circ\phi_L^{-1}\quad(K\le L),\qquad H_K=I_{0,K}.
\]
The transition map $I_{K,L}$ fixes zero with derivative $e^{K-L}$. Take the holomorphic
branch $Q_{K,L}(z)=-\log(I_{K,L}(z)/z)$ with value $L-K$ at zero. Its real part is
nonnegative, and Schwarz's lemma applied after a half-plane to disk transformation gives
\[
 |Q_{K,L}(z)|\le(L-K)\frac{1+|z|}{1-|z|}.
\]
Thus $I_{K,L}(z)=z+O(L-K)$ uniformly on compact subsets of $\D$. Since $H_L=H_K\circ
I_{K,L}$, the interior derivative bound for holomorphic self-maps of the disk makes $H_K$
Lipschitz in $K$ uniformly on compact subsets. The same holds for
$\phi_K^{-1}=\phi_0^{-1}\circ H_K$.

Since $H_K$ is Lipschitz in $K$, it is differentiable in this real variable simultaneously at
a countable dense set of disk points for almost every $K$. The difference quotients are
locally bounded, so at every such parameter their limit $\dot H_K$ exists on the entire disk
and convergence is locally uniform. By $H_{K+h}=H_K\circ I_{K,K+h}$ and $H_K'\ne0$,
\[
 I_{K,K+h}(z)=z-hz p_K(z)+o(h),\qquad
 p_K(z)=-\frac{\dot H_K(z)}{zH_K'(z)},\qquad h\downarrow0 .
\]
The singularity at zero is removable, and $p_K(0)=1$ since $H_K'(0)=e^{-K}$. The bound
$|I_{K,K+h}(z)|\le|z|$ yields $\Re p_K\ge0$. Thus there is a unique probability measure
$\nu_K$ such that
\[
 p_K(z)=\int_{\T}\frac{\xi+z}{\xi-z}\dd\nu_K(\xi).
\]
Indeed, take any weak limit of $\Re p_K(t\xi)\,\mathrm d\theta/(2\pi)$ as $t\uparrow1$, where
$\xi=e^{i\theta}$. The Poisson formula gives the real part, the value at zero determines the
imaginary constant, and the Taylor coefficients determine all Fourier moments. On the
exceptional null set take $p_K=1$ and normalized arc length. The set of differentiability
parameters may be taken Borel and of full measure. Measurability of the difference quotients
and Cauchy's formula give measurable Taylor coefficients, and uniform density of the
trigonometric polynomials gives weak measurability of $\nu_K$. We write
\[
 \mathrm d\omega(K,\xi)=\mathrm d\nu_K(\xi)\,\mathrm dK
\]
for the measure on the product space specified by this kernel, integrating first in $\xi$ and
then in $K$.

\stage{The two-point and diagonal formulas}
If $x\in\Omega_B$ and $K\le L\le B$, then $z_K=I_{K,L}(z_L)$ and $|z_K|\le|z_B|<1$. Hence
$z_K$ is Lipschitz in $K$. At each interior differentiability parameter above, taking
difference quotients in $H_K(z_K)=\phi_0(x)$ gives
\[
 \dot z_K=z_Kp_K(z_K).
\]
Both the estimates and convergence of the difference quotients are uniform for $x$ on compact
subsets of $\Omega_B$, so Cauchy's formula gives the same differentiation rule for spatial
derivatives by differentiating this identity in $x$. The same applies to $w_K$. For distinct
$x,y$, the separation $|z_K-w_K|$ has a positive lower bound on the closed parameter
interval. Hence $G_{\Omega_K}(x,y)=\log|(1-\bar z_K w_K)/(z_K-w_K)|$ is Lipschitz. Its
negative derivative is real-linear in the vector field $v(z)=zp_K(z)$. Writing $z=z_K$,
$w=w_K$, it is
\[
 \Re\left(\frac{v(z)-v(w)}{z-w}
 +\frac{\overline{v(z)}w+\bar z v(w)}{1-\bar z w}\right).
\]
For the field $v(z)=z(1+z)/(1-z)$ corresponding to $\xi=1$, this equals
\[
 \Re\left(-1+\frac{2}{(1-z)(1-w)}
 +\frac{2\bar z w}{(1-\bar z)(1-w)}\right)=P_z(1)P_w(1).
\]
Rotating and integrating against $\nu_K$ proves \eqref{eq:3.5}.

To pass to the diagonal, add the $K$-independent term $\log|x-y|$ to the Green function.
Letting $y\to x$ gives $\log[(1-|z_K|^2)/|\phi_K'(x)|]$. Its Lipschitz bound and the
extension of the difference quotients to the diagonal follow from the spatial derivative
estimates above. Indeed, $(z_K-w_K)/(x-y)$ is the average of $\phi_K'$ on a short line
segment. This proves \eqref{eq:3.6}. Absolute continuity allows both formulas to be
integrated on the closed interval.
\end{proof}

\subsection{Directional estimates after truncation}\label{app:1359}
\begin{proof}[Proof of Lemma~\ref{thm:3.3}]
\textit{The boundary quantity.}\enspace
The Jordan curve criterion gives simple connectivity of the chosen components.
For a proper simply connected domain $O$ containing zero, extend
$g_O=G_O(0,\cdot)$ by zero off $O$. This is continuous away from zero,
since its positive superlevel sets have compact closure in $O$.
Write $g(z)=-\log|z|$ on $\D$ and define
\begin{equation}\label{eq:3.10}
 S_K(z)=1-\frac{g_{D_K}(z)}{g(z)},\qquad
 A_K(\xi)=\liminf_{\D\ni z\to\xi} S_K(z).
\end{equation}
Take $S_K(0)=0$ by continuity. The function takes values in $[0,1]$, equals one
off $D_K$ in the disk, and is lower semicontinuous on $\overline\D$ when we
use $A_K$ on the circle. Indeed its boundary value is the supremum of its
infima on interior neighborhoods. This choice will serve twice, first in
a lower bound under weak convergence and then to select a sequence approaching
any given direction.

These functions are jointly Borel. In fact $g_{C_K}(x)$ is monotone in $K$
and continuous in $x\ne0$, hence jointly Borel by approximation in $x$ on
a countable dense set. Use $g_{D_K}=g_{C_K}\circ\phi_K^{-1}$ and the joint
continuity in Lemma~\ref{thm:3.2}. In the boundary infima it suffices to
use rational disk points within $1/n$ of $\xi$ and take $n\to\infty$.

\stage{Initial loss under truncation}
Let $O=C_0$, $U=\Omega_0$ and let $\omega_O$ be harmonic measure at zero.
For $\eta$ smooth near $\overline O$ we use
\[
 L(0)=\int g_U\,d\omega_O,\qquad
 \int\eta\,d\omega_O=\eta(0)+\frac1{2\pi}\int_O g_O\Delta\eta\dd A.
\]
The first equality is the mean value formula for $g_U-g_O$, harmonic across
zero and continuous on $\overline O$. For the second, apply Green's formula
on the images of concentric subdisks under a Riemann map onto $O$ fixing
zero. The Green functions increase to $g_O$, which is integrable since $O$
is bounded. The boundary measures converge by radial limits of the bounded
Riemann map, or equivalently one may use their weak limit to define $\omega_O$.

Put $s=R/r_*$. For small $s$, Koebe's bound $|z|\le Rt/(1-t)^2$,
$t=|\phi_0(z)|$, gives $g_U(z)\le C\sqrt s$ for $|z|\ge r_*/4$.
Choose a smooth radial cutoff $0\le\eta\le1$, zero up to $r_*/4$ and one
from $r_*/2$ onwards, with $|\Delta\eta|\le C/r_*^2$. Since $g_O\le g_U$,
the second formula gives $\omega_O\{|z|=r_*/2\}\le C\sqrt s$.
Only that circle contributes to the first formula, so $L(0)\le Cs$.
For $s$ bounded below the quarter theorem gives the same conclusion from
$\rad(O,0)\ge\min(R/4,r_*/2)$.

\stage{Monotonicity and the driving measure}
At a fixed $K<J$ write $D=D_K$ and $W=I_{K,K+h}(\D)$ for $0<h\le J-K$.
Its conformal radius at zero is $e^{-h}$. Put $W_t=I_{K,K+h}(\D_t)$
for $0<t<1$, and let $\omega_t$ be harmonic measure at zero in $W_t$.
We work only with these analytic boundaries. Put $E_t=\operatorname{cc}_0(D\cap W_t)$.
Since $\operatorname{cc}_0(D\cap W)=\phi_K(C_{K+h})$, we have
\[
 0\le \log\frac{\rad(C_K,0)}{\rad(C_{K+h},0)}
 \le\log\frac{\rad(D,0)}{\rad(E_t,0)}\le\int g_D\,d\omega_t.
\]
For the last inequality take the harmonic extension of $g_D|_{\partial W_t}$
to $W_t$. It majorizes $g_D-g_{E_t}$ on $E_t$ by the maximum principle,
as the latter vanishes on the part of the boundary in $\partial D$.
Evaluate at zero. Since $\int g\,d\omega_t=h-\log t$, letting $t\uparrow1$
gives $0\le L(K)-L(K+h)\le h$.

Now take $t=e^{-h^2}$ and put $d\pi_h=g\,d\omega_t/(h+h^2)$. This is a
probability measure. Subtract the preceding bound from $h$ to get
\begin{equation}\label{eq:3.11}
 \frac{L(K)-L(K+h)}h
 \ge (1+h)\int S_K\,d\pi_h-h .
\end{equation}
At each differentiability time of Lemma~\ref{thm:3.2}, $\pi_h$ tends
weakly to $\nu_K$. Indeed $I_{K,K+h}\to\id$ locally uniformly, so
$W_t$ eventually contains each compact subset of $\D$. Every weak limit
is supported on $\T$. For fixed $z\in\D\setminus\{0\}$ the quotient
$G_{\D}(w,z)/g(w)$ extends continuously to a collar of the circle with
boundary values $P_z$. Its integral against $\pi_h$ equals
\[
 \frac{g(z)-g_{W_t}(z)}{h+h^2}
 =\frac{g(z)-g_W(z)+h^2}{h+h^2}
 \ \longrightarrow\ \int_{\T}P_z\,d\nu_K.
\]
For the first equality use the mean value property in $W_t$ for
$G_{\D}(\cdot,z)-G_{W_t}(\cdot,z)$, with the pole removed.
The second follows from $g_{W_t}=g_W+\log t$ on $W_t$.
The limit is \eqref{eq:3.5} at $0,\phi_K^{-1}(z)$, both in the interior
of the domains for all sufficiently small $h$. Poisson kernels determine
measures on the circle. Lower semicontinuity in \eqref{eq:3.11} now proves
\eqref{eq:3.7} whenever $L$ is also differentiable. Integration and
Markov's inequality give the two assertions about $\omega$.

\stage{Area in a given direction}
The weight $|u-\xi|^{-2}$ is singular on the circle. We first move
the pole outside the closed disk, to $1/\bar z$, and use the Dirichlet
integral to keep track of the constant as $z\to\xi$.
Fix $K$. Let $I:\D\to D_K$ be a conformal isomorphism fixing zero,
and take $z=I(w)\ne0$. Put $k_v(u)=-\log(1-\bar v u)$ for $v\in\D$,
with $k_v(0)=0$. For $F(u)=\sum_{j\ge1}c_ju^j$ of finite Dirichlet
integral, the coefficients of $k_w$ give
\[
 \begin{aligned}
 \|F\|_{\rm Dir}^2&=\frac1\pi\int_\D |F'|^2\dd A=\sum_{j\ge1}j|c_j|^2,\\
 \|F-k_w\|_{\rm Dir}^2
 &=\sum_{j\ge1}j\left|c_j-\frac{\bar w^j}{j}\right|^2
  =\|F\|_{\rm Dir}^2-2\Re F(w)+k_w(w).
 \end{aligned}
\]
Take $F=k_z\circ I$. Then $F(w)=k_z(z)=\|k_z\|_{\rm Dir}^2$.
Changing variables by $I$ gives $\|F\|_{\rm Dir}^2$ as the
Dirichlet integral of $k_z$ over $D_K$. Subtract it from the
integral over the whole disk to obtain
\[
 \frac1\pi\int_{\D\setminus D_K}\frac{|z|^2}{|1-\bar z u|^2}\dd A(u)
  =\log\frac{1-|z|^2}{1-|w|^2}-\|k_z\circ I-k_w\|_{\rm Dir}^2 .
\]
Dropping the last square gives an upper bound valid at every
such interior point.
For any $\xi$ with $\alpha=A_K(\xi)\le1/2$, take $z_n\to\xi$ realizing
the lower limit in \eqref{eq:3.10}. Eventually $z_n\in D_K$ since
$S_K=1$ off $D_K$. With $w_n=I^{-1}(z_n)$ we have $|w_n|\to1$ and
\[
 \frac{1-|z_n|^2}{1-|w_n|^2}
 =(1+o(1))\frac{g(z_n)}{g_{D_K}(z_n)}
 \longrightarrow\frac1{1-\alpha}.
\]
The integrands tend pointwise to $|u-\xi|^{-2}$. Fatou's lemma,
with the factor $1/\pi$ on the left, gives the first inequality
in \eqref{eq:3.8}. For the second, convexity gives
\[
 -\log(1-\alpha)\le (1-2\alpha)\cdot0+2\alpha\log2,
 \qquad 0\le\alpha\le1/2 .
\]
Thus $2\pi\log2$ is the least coefficient in the linear bound
for the logarithmic expression on this interval, by equality at
$\alpha=1/2$. No angular exceptional set was removed in the
argument.

\stage{From area to marked points}
For $g_i\le M$ we have $|z_i|\ge e^{-M}$. In a normalized disk map onto $\Omega_K$ centered
at $x_i$, the preimage of zero also has modulus $|z_i|$. Koebe's lower growth bound gives
\[
 |x_i|\ge\rad(\Omega_K,x_i)\frac{|z_i|}{(1+|z_i|)^2}.
\]
By the upper growth bound the hyperbolic ball centered at $x_i$ of radius $\rho\le1$ is
contained in a Euclidean disk centered at $x_i$ of radius $C(M)\rho|x_i|$. Thus for
$\rho_0(M)>0$ small enough every such ball with $\rho\le\rho_0(M)$ lies outside the circle $|x|=r_*/2$. Denote these balls in disk coordinates by $B_i$. Then
$B_i\subset\D\setminus D_K$. By the disk automorphism formula, $B_i$ contains a Euclidean disk
centered at $z_i$ of radius $c\rho(1-|z_i|^2)$, and $|z-\xi|\le C|z_i-\xi|$ for $z\in B_i$.
Also $1-|z_i|^2=1-e^{-2g_i}\ge c(M)g_i$. Consequently
\[
 \int_{B_i}\frac{\mathrm dA(z)}{|z-\xi|^2}
 \ge c\rho^2\frac{(1-|z_i|^2)^2}{|z_i-\xi|^2}
 \ge c(M)\rho^2g_iP_{z_i}(\xi).
\]
The multiplicity bound is preserved by $\phi_K$. Summing over $i$ and using \eqref{eq:3.8} yields
\[
 c(M)\rho^2\sum_i g_iP_{z_i}(\xi)
 \le N\int_{\D\setminus D_K}\frac{\dd A(z)}{|z-\xi|^2}
 \le 2\pi(\log 2)\,N A_K(\xi).
\]
This is \eqref{eq:3.9}, with a constant depending only on $M$.
\end{proof}

\subsection{Repeated shifts in the middle third}\label{app:1641}
\begin{proof}[Proof of Theorem~\ref{thm:4.2}]
Fix $E_0,\eta,M$. The case $\sigma=0$ gives $E=0$. We prove the stronger
estimate $E\le C\sigma^{1/32}$. If this estimate failed,
there would be a sequence with $E/\sigma^{1/32}\to\infty$.
Since $E\le E_0$, this would imply
\begin{equation}\label{eq:4.5}
 0<\sigma\to0,\qquad \theta=E/E_0\in(0,1],\qquad
 \sigma^{1/8}=o(\theta^4).
\end{equation}
Here the last relation is just the fourth power of
$\sigma^{1/32}/\theta\to0$. All constants in the proof may
depend on $E_0,\eta,M$ and the preceding estimates.

\stage{How many shifts to compare}
A hyperbolic disk of radius comparable to $\theta$ has area
comparable to $\theta^2$. We shall place the disks in a region
of hyperbolic area $O(1/\theta)$, with multiplicity
$O(L)$, where $L=\log(C_0/\theta)$ and $C_0\ge e$ is a fixed
constant specified below. Thus the number of disks should be at
most a constant times $\theta^{-3}L$.

Fix an arbitrary $A\ge1$ and consider
$k_{\max}=\lceil A\theta^{-3}L\rceil$ shifts. We shall obtain
the area bound with a constant independent of $A$. The only
comparison of scales needed to repeat the shift is
\[
 \frac{k_{\max}\sigma^{1/8}}{\sqrt\theta}
 \le 2A\,\sqrt\theta\,L\,\frac{\sigma^{1/8}}{\theta^4}
 \longrightarrow0 ,
\]
by \eqref{eq:4.5} and boundedness of $\sqrt\theta\,L$.
How far we go along the sequence may depend on $A$.

\stage{The active lags}
Take $\eps,T$ from Lemma~\ref{thm:4.4}. If $T>\ell-a$, then
\eqref{eq:4.4} on the whole interval gives
$E\lesssim\sigma^{1/2}$, contradicting \eqref{eq:4.5}. Thus $T\le\ell-a$,
and for each block $I_0$ of at most $T$ consecutive lags,
\begin{equation}\label{eq:4.6}
 \sum_{t\in I_0}u_t^2\le C\sigma^{1/2}.
\end{equation}

For the period argument we need depths greater than $2T$.
Discarding the first $2T$ lags costs $O(\sigma^{1/2})=o(E)$
by \eqref{eq:4.6}. At every remaining depth $n=m+t$ we have
$a_T\in V_{m+\ell}\subset V_{n-T}$, so $T$ is a period there.
If the least period jumped, the periods on the two sides would
sum to at most $2T<n$, contrary to \eqref{eq:2.1}.
Call the common least period $d$. Since $T+d\le2T<n$, Lemma~\ref{thm:2.1} gives $d\mid T$.
The difference between consecutive active lags is $d$. Indeed, the iterate carrying the
deeper marked point to the shallower one sends zero into the shallower central piece, and a
smaller positive period would give an intervening active lag.

List the remaining active lags in increasing order. We distinguish the lag $t_i$ from its
index $i$ in the list and put
\[
 \begin{gathered}
 t_i=t_0+id\quad(0\le i\le N),\qquad b=T/d,\qquad \mathcal U_i=U_{t_i},\\
 x_i=y_{t_i},\qquad \beta_i=u_{t_i},\qquad s_i=\sum_{0\le h<i}\beta_h^2 .
 \end{gathered}
\]
An index shift by $b$ thus increases the lag by $T$. We have
$s_{N+1}=\sum_{i=0}^N\beta_i^2=E+O(\sigma^{1/2})$. From lag $t_{i+1}$ to lag $t_i$ the first
$d-1$ target pieces omit zero and the last contains zero. Consequently
\[
 F=f^d\colon\mathcal U_{i+1}\longrightarrow\mathcal U_i\setminus\{0\}
\]
is a universal covering, and $Fx_{i+1}=x_i$.

\stage{One interval for all the comparisons}
A block of $kb+1$ marked points spans $kT$ steps. For
$k\le k_{\max}+2$ its energy is at most
$C(k+1)\sigma^{1/2}=o(E)$ by \eqref{eq:4.6} and our choice of
$k_{\max}$. Hence shifting an index by up to $(k_{\max}+2)b$
changes $s_i/E$ by $o(1)$. We work throughout with the middle third
of the energy,
\[
 I=\{i:E/3\le s_i\le 2E/3\},\qquad j_*=\min I,\qquad j^*=\max I .
\]
Since each increment of $s_i$ is at most $\delta^2=o(E)$, this
interval carries energy $E/3+o(E)$. Every index in $I$ can be
shifted in either direction by the stated amount. Otherwise the
energy on one side of that index would be $o(E)$. In particular,
for $j_*-b\le i\le j^*+b$ both sides still carry at least $cE$.

Since $s_i\le C(1+t_i/T)\sigma^{1/2}$ by \eqref{eq:4.6}, for all
$i\ge j_*-b$ we have
\begin{equation}\label{eq:4.7}
 \frac{t_i}{T}\ge cE\sigma^{-1/2}-1,\qquad
 \frac{(k_{\max}+2)T}{t_i}\longrightarrow0 .
\end{equation}
Thus any group of these lags spanning at most $(k_{\max}+2)T$
steps lies in an interval to which \eqref{eq:4.1} applies.

\par\Needspace{4.5\baselineskip}
\subsubsection{Two-point Green functions and conformal radii after a shift}\label{sub:4.2}

We need to know how close the shifted point is to the original point and how its conformal
radius changes when measured in the original piece. For $Q=kb$, $1\le k\le k_{\max}$ and
$0\le i\le N-Q$, set
\[
 \begin{aligned}
 Y_i(Q)&=G_{\mathcal U_i}(x_i,x_{i+Q}),&
 v_i(Q)&=G_{\mathcal U_i}(0,x_{i+Q}),\\
 \Lambda_i(Q)&=\log\frac{\rad(\mathcal U_i,x_{i+Q})}{\rad(\mathcal U_{i+Q},x_{i+Q})},&
 e_i(Q)&=\exp(-\Lambda_i(Q)).
 \end{aligned}
\]
For $Q=b$ the comparison involves three values of the Green
function. We move the point in $\mathcal U_i$ and then restrict
the domain, as follows.
\[
 \underbrace{G_{\mathcal U_i}(0,x_i)}_{\beta_i}
 \quad\xrightarrow{\ \text{move the point}\ }\quad
 \underbrace{G_{\mathcal U_i}(0,x_{i+b})}_{v_i(b)}
 \quad\xrightarrow{\ \text{shrink the domain}\ }\quad
 \underbrace{G_{\mathcal U_{i+b}}(0,x_{i+b})}_{\beta_{i+b}} .
\]
The two bounds we need come from opposite sides of a given index. The later lags control the separation of the points and the earlier lags control the ratio of the two conformal radii at $x_{i+Q}$.
Since $\mathcal U_{i+Q}\subseteq\mathcal U_i$, we have $v_i(Q)\ge\beta_{i+Q}$ and
$0<e_i(Q)\le1$. Allow $Y_i(Q)=+\infty$ and set $Y_{N-Q+1}(Q)=0$. For an absolute $c>0$,
\begin{equation}\label{eq:4.8}
 Y_i(Q)\ge Y_{i+1}(Q)+c\beta_i\min\{v_i(Q),1\}
 \ge Y_{i+1}(Q)+c\beta_i\beta_{i+Q}.
\end{equation}
For $i<N-Q$ apply \eqref{eq:2.7} to the lifts $x_{i+1},x_{i+Q+1}$.
The heights in the target are $\beta_i\le1$ and $v_i(Q)$.
For $i=N-Q$ use just the lower bound for the target Green function
at the end of Lemma~\ref{thm:2.2}. Finally,
$\beta_{i+Q}\le\min\{v_i(Q),1\}$.

We use \eqref{eq:4.8} in the extended nonnegative reals, subtracting Green function values
only when both are finite. In particular, even for coincident points,
\[
 Y_i(Q)\ge c\sum_{j=i}^s\beta_j\beta_{j+Q}\qquad(i\le s\le N-Q).
\]

We first obtain a lower bound for this sum for a single shift $Q=b$. Suppress the argument
$b$. The map $f^T\colon\mathcal U_{i+b}\to\mathcal U_i$ takes zero to $a_T$ and $x_{i+b}$ to
$x_i$. Schwarz--Pick and the disk Green function formula give
\begin{equation}\label{eq:4.9}
 \beta_{i+b}\le G_{\mathcal U_i}(a_T,x_i)\le C\beta_i .
\end{equation}
For the upper bound, in coordinates centered at zero the modulus of $a_T$ is at most
$e^{-\eps/2}$, while that of $x_i$ is at least $e^{-\delta}$. These points are uniformly
separated as $\delta\to0$. For every $i\le j^*+b$ the energy after
$i$ is at least $cE$ even if we omit the next $b$ terms. Thus
\eqref{eq:4.8} and \eqref{eq:4.9}
yield
\[
 Y_i\ge c\sum_{j=i}^{N-b}\beta_j\beta_{j+b}
 \ge c'\sum_{j=i}^{N-b}\beta_{j+b}^2\ge c''E .
\]

Choose the rotations of $\varphi_i=\chi_{t_i}\colon\D\to\mathcal U_i$, $\varphi_i(0)=x_i$,
successively so that $\varphi_i^{-1}F\varphi_{i+1}$ has positive derivative at zero. Put
\[
 \alpha_i=\varphi_i^{-1}(0)=e^{-\beta_i}\zeta_i,\qquad
 \zeta_i\in\T,\qquad w_i=\varphi_i^{-1}(x_{i+b}),\qquad
 P_i=\frac{1-|w_i|^2}{|\zeta_i-w_i|^2}.
\]
For $i\le j^*+b$, the bound $|w_i|=e^{-Y_i}\le1-c\theta$ gives
\begin{equation}\label{eq:4.10}
 c\theta\le P_i\le C/\theta,\qquad
 \frac{v_i}{\beta_i}=P_i+O(\sigma\theta^{-2}),\qquad
 c\theta\beta_i\le v_i\le C\beta_i/\theta .
\end{equation}
Indeed, the disk Green function gives
\[
 2v_i=\log\left(1+\frac{(1-e^{-2\beta_i})(1-|w_i|^2)}{|\alpha_i-w_i|^2}\right).
\]
Here $|\zeta_i-w_i|\ge c\theta$ and $\beta_i/\theta\to0$ uniformly. Replacing $\alpha_i$ by
$\zeta_i$ in the denominator makes a relative error $O(\beta_i/\theta)$. Since $P_i\le
C/\theta$, expanding the logarithm gives $v_i=\beta_iP_i(1+O(\beta_i/\theta))$. For every $Q$
with $Y_i(Q)\ge cE$ the same calculation gives $v_i(Q)\le C\beta_i/\theta=o(1)$.

To compare radii, use the one-step calculation of \eqref{eq:2.6} at $x_{i+Q}$ with
$\mathcal U_{i+Q}\subseteq\mathcal U_i$. Indeed the two coverings
by $F$ at the next level have the same marked lift $x_{i+Q+1}$.
Thus for $i<N-Q$ and $v_i(Q)\le1$ we have
\begin{equation}\label{eq:4.11}
 e_{i+1}(Q)-e_i(Q)\ge c(1-e_i(Q))\beta_{i+Q}^2.
\end{equation}
Return to $Q=b$. For $j_*-b\le i\le j^*+b$ the energy before
$i$ gives $\sum_{0\le j<i}\beta_{j+b}^2\ge s_i-C\sigma^{1/2}\ge cE$.
For $j<i$ we have $v_j\le1$. Apply the deficit estimate after
Lemma~\ref{thm:2.2} to \eqref{eq:4.11} and use $E=E_0\theta$ to get
\begin{equation}\label{eq:4.12}
 1-e_i\le\exp\left(-c\sum_{0\le j<i}\beta_{j+b}^2\right),
 \qquad e_i\ge c\theta.
\end{equation}

\par\Needspace{4.5\baselineskip}
\subsubsection{An integral estimate for marked points in a common domain}\label{sub:4.3}

Write $z_i=x_{i+b}$. We compare the height of $z_i$ in
$\mathcal U_i$ with its height in $\mathcal U_{i+b}$. The
intermediate domains depend on $i$, but the multiplicity estimate
will hold in any domain shared by the points being compared.

\stage{Multiplicity in an intermediate domain}
For $j_*-b\le i\le j^*$ and any simply connected $V$ with
$\mathcal U_{i+b}\subseteq V\subseteq\mathcal U_i$, \eqref{eq:4.12} gives
\begin{equation}\label{eq:4.13}
 c\theta\rad(\mathcal U_i,z_i)\le\rho_{t_{i+b}}\le\rad(V,z_i)\le\rad(\mathcal U_i,z_i).
\end{equation}
The inclusions may be equalities.

Suppose several of these points share such a domain $V$ and their lags $t_{i+b}$ span at most
$T$ steps. We claim that the hyperbolic disks in $V$ about the points $z_i$ of radius
$\kappa\theta$ have multiplicity at most $CL$, for a sufficiently small fixed $\kappa>0$. For
all disks through a given point $w$, Koebe distortion gives
\[
 \rad(V,z_i)\asymp\rad(V,w),\qquad |z_i-w|\le C\kappa\theta\rad(V,w).
\]
By \eqref{eq:4.13}, the radii $\rho_{t_{i+b}}$ lie between $c\theta\rad(V,w)$ and
$C\rad(V,w)$. At most $CL$ dyadic intervals cover this range. Choose $\kappa$ small enough
that $|z_i-w|\le 5\rho_{t_{i+b}}$ and $\kappa\le\rho_0(1)$ in Lemma~\ref{thm:3.3}. On each
dyadic interval $[\rho,2\rho]$, the centers lie within $10\rho$ of $w$, and \eqref{eq:4.7}
controls the ratio of the lags. Thus \eqref{eq:4.1} counts at most $M$ centers per interval,
including repetitions. In particular the claim applies to $z_{j_*-k}$, $0\le k\le b$, in
$V=\mathcal U_{j_*}$.

Apply Lemma~\ref{thm:3.2} to the central pieces from $V_{m+a}$ to $V_{m+\ell}$. Denote the
interpolating domains by $\mathcal V_K$, $0\le K\le J$, with $K=\log(R_{m+a}/\rad(\mathcal
V_K,0))$. Write $K_i$ for the parameter at which $\mathcal V_{K_i}=\mathcal U_i$. Repeated
parameters cause no ambiguity, since nested domains of equal conformal radius at zero
coincide. Let $\phi_K\colon\mathcal V_K\to\D$ be normalized at zero and write
\[
 P_{K,z}(\xi)=\frac{1-|\phi_K(z)|^2}{|\xi-\phi_K(z)|^2},\qquad
 \mathrm d\omega(K,\xi)=\mathrm d\nu_K(\xi)\,\mathrm dK,\qquad \xi\in\T ,
\]
where $\nu_K$ is the driving probability measure. Here the disk coordinate is centered at the
origin of the dynamical plane, whereas $P_i$ in \eqref{eq:4.10} uses the center $x_i$. By \eqref{eq:3.5},
for distinct points $z,w$ we have almost everywhere
\[
 -\partial_K G_{\mathcal V_K}(z,w)=
 \int_{\T}P_{K,z}(\xi)P_{K,w}(\xi)\dd\nu_K(\xi).
\]
On the diagonal we differentiate $\log\rad(\mathcal V_K,z)$ instead, by \eqref{eq:3.6}. In
each application the marked points lie in the deepest domain of the closed parameter
interval, so the functions being differentiated are absolutely continuous. An integral over a
zero-length interval vanishes.

For $K\in[K_i,K_{i+b}]$ put $g_i(K)=G_{\mathcal V_K}(0,z_i)$ and define
\[
 A_i(K,\xi)=g_i(K)P_{K,z_i}(\xi)\quad(K_i\le K<K_{i+b}),\qquad
 \mathcal S=\sum_{i\in I}A_i,
\]
extending $A_i$ by zero elsewhere. The functions $A_i$ are nonnegative and their sum is
finite. Since $P_{K,0}=1$, we obtain
\begin{align}
 2\int\mathcal S\dd\omega &=\sum_{i\in I}(v_i^2-\beta_{i+b}^2),\label{eq:4.14}\\
 \sum_{i\in I}\int A_i^2\dd\omega &\le\sum_{i\in I}v_i^2\Lambda_i\le C\theta^{-1}L.\label{eq:4.15}
\end{align}
Indeed, integrating $-\partial_K(g_i^2)$ gives the difference of the endpoint values $v_i^2$
and $\beta_{i+b}^2$. For \eqref{eq:4.15} use $g_i\le v_i$ and integrate the diagonal formula
over $[K_i,K_{i+b}]$ to get $\int A_i^2\dd\omega\le v_i^2\Lambda_i$. Now \eqref{eq:4.12}
gives $\Lambda_i\le CL$, and \eqref{eq:4.10} gives $\sum_{i\in I}v_i^2\le
C\theta^{-2}E=CE_0\theta^{-1}$.

\stage{The second moment}
We need control of $\mathcal S$ on the set of directions where
$A_K(\xi)>1/2$. In the expansion of $\mathcal S^2$, two terms
with indices $i<j$ can contribute only if $k=j-i<b$, since the
parameter intervals are half open. For $j_*\le j\le j^*$ set
\[
 L_{j,k}=G_{\mathcal U_j}(z_j,z_{j-k})\qquad(1\le k\le b).
\]
Both points lie in $\mathcal U_j$ since $j-k\ge j_*-b$ and
$j-k+b\ge j$. The value $+\infty$ is allowed. We shall prove
\[
 \int\mathcal S^2\dd\omega\lesssim
 \theta^{-1}L^2+\sum_{k=1}^b\min\{L_{j_*,k},L\}^2 .
\]
The first term accounts for the diagonal and for pairs so close
that $L_{j,k}>L$. For the remaining pairs we fix $k$ and follow
the two points under $F$. The resulting sum telescopes, leaving
only the first row $j=j_*$.

\stage{Counting close pairs}
Fix either member $p$ of a pair of indices with $L_{j,k}>L$
and call the other $q$. The common domain is
$V=\mathcal U_{\max(p,q)}$ and $|p-q|<b$. Thus \eqref{eq:4.13}
applies at both points, even if they coincide. Their distance in
$V$ is $O(e^{-L})=O(\theta/C_0)$. Write
$R_p=\rad(\mathcal U_p,z_p)$ and $R=\rad(V,z_p)$. By
\eqref{eq:4.13} and distortion,
\[
 c\theta R_p\le R\le R_p,\qquad
 c\theta R\le\rho_{t_{q+b}}\le CR,\qquad
 |z_p-z_q|\le C\theta R/C_0 .
\]
Consequently $\rho_{t_{q+b}}$ ranges over $O(L)$ dyadic intervals
between $c'\theta^2R_p$ and $CR_p$. Fix $C_0$ large enough that
$|z_p-z_q|\le 5\rho_{t_{q+b}}$. The lags span at most $2T$ steps,
so \eqref{eq:4.7} and \eqref{eq:4.1} allow at most $M$ choices of
$q$ in each interval. In $2A_pA_q\le A_p^2+A_q^2$ each square
therefore occurs $O(L)$ times. By \eqref{eq:4.15} the total
contribution of these pairs is $O(\theta^{-1}L^2)$.

\stage{Summation at fixed separation}
If $L_{j,k}\le L$, the points are distinct. On the overlap $[K_j,K_{j-k+b})$, bound both
heights by their values at $K_j$. Integrating the two-point variation formula gives the drop
of the Green function over this interval. The final value is nonnegative, so the drop is at
most $L_{j,k}$. We obtain
\begin{equation}\label{eq:4.16}
 \int A_{j-k}A_j\dd\omega
 \le v_jG_{\mathcal U_j}(0,z_{j-k})L_{j,k}
 \le C(L_{j,k}^2-L_{j+1,k}^2).
\end{equation}
For the second inequality set $L_{j^*+1,k}=0$. When $j<j^*$ we have $Fz_{j+1}=z_j$ and
$Fz_{j+1-k}=z_{j-k}$. The two heights $v_j$ and $G_{\mathcal U_j}(0,z_{j-k})\le v_{j-k}$ are
less than one. The argument for \eqref{eq:4.8} gives
\[
 L_{j,k}\ge L_{j+1,k}+c v_jG_{\mathcal U_j}(0,z_{j-k}),
\]
with the last case $j=j^*$ given by the disk formula. If $L_{j,k}$ is finite, then so is
$L_{j+1,k}$. Subtracting and multiplying by $L_{j,k}\le L_{j,k}+L_{j+1,k}$ proves
\eqref{eq:4.16}.

For each $k$, start summing at the first $j$ with $L_{j,k}\le L$, if there is one. All
subsequent terms are finite and nonincreasing. Inserting the nonnegative differences of
squares even for missing pairs or disjoint parameter intervals, we get a telescoping sum
bounded by $C\min\{L_{j_*,k},L\}^2$.

\stage{The first row}
It remains to sum the truncated squares in the first row $j=j_*$. Work in $\mathcal U_{j_*}$.
For centers $z_{j_*-k}$ within hyperbolic distance $2\kappa\theta$ of $z_{j_*}$, the disks of
radius $\kappa\theta$ lie in the disk of radius $3\kappa\theta$ about $z_{j_*}$. The
hyperbolic areas of the large and small disks are comparable. By the multiplicity bound there
are at most $CL$ such centers, contributing at most $CL^3$.

At every remaining center the disk of radius $3\kappa\theta/2$ avoids the pole $z_{j_*}$.
Harnack's inequality there bounds the squared center value of $G_{\mathcal
U_{j_*}}(z_{j_*},\cdot)$ by a constant times the average of its square over the disk of
radius $\kappa\theta$. Each such disk has hyperbolic area at least $c\theta^2$. Using
multiplicity at most $CL$ and sending $z_{j_*}$ to the disk center gives
\[
 \begin{aligned}
 \sum_{k=1}^b\min\{L_{j_*,k},L\}^2
 &\le CL^3+C\theta^{-2}L\int_{\D}(-\log|z|)^2\frac{4\,\mathrm dA(z)}{(1-|z|^2)^2}\\
 &\le C(L^3+\theta^{-2}L).
 \end{aligned}
\]
The integral is finite since the logarithm squared is locally integrable at zero and
$-\log|z|\asymp1-|z|$ near the circle. Combining the estimates and using
$\theta^{-1}L^2+L^3+\theta^{-2}L\le C\theta^{-3}$ gives
\begin{equation}\label{eq:4.17}
 \int\mathcal S^2\dd\omega\le C\theta^{-3}.
\end{equation}

\par\Needspace{4.5\baselineskip}
\subsubsection{The loss of height under inclusion}\label{sub:4.4}

We want a first moment bound for $\mathcal S$. The second
moment in \eqref{eq:4.17} suffices on any set of small measure.
For the other directions, truncate each $\mathcal V_K$ at
radius $r_*/2$ as in Lemma~\ref{thm:3.3}. The directional loss
$A_K(\xi)$ takes values in $[0,1]$. Thus
\[
 \int A_K(\xi)\dd\omega(K,\xi)
 \le \min\{J,C R_{m+a}/r_*\}\lesssim\sigma .
\]
Indeed the total mass of $\omega$ is $J$, and \eqref{eq:3.7}
gives the other bound. We claim that
\begin{equation}\label{eq:4.18}
 \sum_{i\in I}(v_i^2-\beta_{i+b}^2)\le C\theta^{-3}\sigma^{1/2}.
\end{equation}
Fix $K$. If $i<j$ both contribute to $\mathcal S(K,\xi)$, then $K_j\le K<K_{i+b}$, so $j<i+b$
even when some parameters coincide. Thus the lags $t_{i+b}$ span fewer than $T$ steps. The
contributing points $z_i$ share the domain $\mathcal V_K$ in \eqref{eq:4.13}, so their disks
of radius $\kappa\theta$ have multiplicity at most $CL$. Moreover $|z_i|\ge r_*$ and
$g_i(K)\le v_i\le1$. We can therefore apply \eqref{eq:3.9} with height bound one and radius
$\kappa\theta\le\rho_0(1)$. For every direction with $A_K(\xi)\le1/2$,
\[
 \mathcal S(K,\xi)\le C L(\kappa\theta)^{-2}A_K(\xi)
 \le C'\theta^{-2}L A_K(\xi).
\]
This holds also at atoms of $\nu_K$, by \eqref{eq:3.8}.
The set where $A_K(\xi)>1/2$ has measure $O(\sigma)$. Integrate
the preceding bound on the first set and use Cauchy--Schwarz
on the second to obtain
\[
 \int\mathcal S\dd\omega
 \lesssim \theta^{-2}L\sigma+
      \sqrt{\sigma}\,\|\mathcal S\|_{L^2(\omega)}
 \lesssim \theta^{-3}\sigma^{1/2}.
\]
Here we used \eqref{eq:4.17} and $L\lesssim\theta^{-1}$.
Now \eqref{eq:4.14} gives \eqref{eq:4.18}.

\par\Needspace{4.5\baselineskip}
\subsubsection{Angles and heights after a shift}\label{sub:4.5}

After \eqref{eq:4.18} we need to understand the change of
height due to motion in a fixed domain. By \eqref{eq:4.10}
this motion multiplies $\beta_i$ approximately by the Poisson
kernel $P_i$. If $P_i$ stayed above one, the successive heights
would grow. If it stayed below one, they would decrease. We
make this observation quantitative by showing that a bounded
function of $P_i$ varies slowly, and then summing by parts.

\stage{One estimate at two points}
Put $\tau=\sigma^{1/4}$. For $i\in I$ let
\[
 B_i=\varphi_i^{-1}f^T\varphi_{i+b},\qquad
 C_i(z)=B_i(z)/z,\qquad C_i(0)=B_i'(0).
\]
The map $B_i$ fixes zero. By the choice of rotations and
\eqref{eq:2.4}, its derivative there is positive. The $b$
consecutive active lags span fewer than $T$ steps, so
\[
 -\log C_i(0)=\sum_{i\le j<i+b}H(\beta_j)
 \lesssim\sum_{i\le j<i+b}\beta_j^2\lesssim\tau^2
\]
by \eqref{eq:4.6}. Schwarz's lemma and Harnack's inequality give
\begin{equation}\label{eq:4.19}
 |1-C_i(z)|^2\lesssim
 \tau^2\,\frac{1-|C_i(z)|^2}{1-|z|}.
\end{equation}
Indeed, unless $C_i\equiv1$, the positive harmonic function
\[
 \Re\frac{1+C_i}{1-C_i}
       =\frac{1-|C_i|^2}{|1-C_i|^2}
\]
has value at least $c/\tau^2$ at zero. Its Harnack lower
bound gives \eqref{eq:4.19}.

At $z=w_{i+b}$ we have $B_i(z)=w_i$ and $1-|z|\ge c\theta$.
Using $1-|C_i|^2\le 2|1-C_i|$ gives
$|w_i-w_{i+b}|\lesssim\tau^2/\theta\lesssim\tau$.

At $u=\alpha_{i+b}$ the denominator in \eqref{eq:4.19} can be
much smaller. Here the numerator matters. In $\mathcal U_i$
the point $a_T$ is at bounded hyperbolic distance from zero,
so in disk coordinates
\[
 B_i(u)=\varphi_i^{-1}(a_T)=\zeta_i+O(\beta_i),\qquad
 1-|C_i(u)|^2\le 1-|B_i(u)|^2\lesssim\beta_i .
\]
The first estimate follows from the disk automorphism formula
at $\alpha_i=e^{-\beta_i}\zeta_i$. Since $1-|u|\asymp\beta_{i+b}$,
\eqref{eq:4.19} yields
\[
 |B_i(u)-u|\lesssim\tau\sqrt{\beta_i/\beta_{i+b}} .
\]
Multiply by $\beta_{i+b}$ before comparing directions. Using
$\beta_{i+b}\lesssim\beta_i$ from \eqref{eq:4.9} and
$\beta_i\le\sigma\le\tau$, we get
\begin{equation}\label{eq:4.20}
 \beta_{i+b}|\zeta_i-\zeta_{i+b}|\le C\tau\beta_i .
\end{equation}

\stage{A bounded test function}
Write $m_i=\beta_i^2$. By \eqref{eq:4.10},
$|v_i^2-m_iP_i^2|\lesssim m_i\sigma\theta^{-3}$.
Together with $v_i^2\ge m_{i+b}$ and \eqref{eq:4.18} this gives
\begin{equation}\label{eq:4.21}
 \sum_{i\in I}|m_iP_i^2-m_{i+b}|
       \lesssim\theta^{-3}\tau^2=o(\tau).
\end{equation}
Here $\tau=o(\theta^8)$ by \eqref{eq:4.5}.
To turn the signed difference of the masses into a square, take
\[
 Z_i=\frac{P_i-1}{P_i+1},\qquad
 |Z_i|\le1,\qquad (P_i^2-1)Z_i=(P_i-1)^2 .
\]
This choice also controls the variation of $Z_i$. As a function
of $\log P_i$ it has bounded derivative. For $|w|\le1-c\theta$
the first derivatives of
$\log P_w(\zeta)=\log(1-|w|^2)-2\log|\zeta-w|$
in $w$ and in the angle of $\zeta$ are $O(1/\theta)$. Integrating
along a segment and the shorter circular arc, whose length is
comparable to its chord, we obtain from \eqref{eq:4.20}
\[
 \beta_{i+b}|Z_i-Z_{i+b}|\lesssim\frac{\tau}{\theta}\beta_i,
 \qquad
 \sum_{i\in I}m_{i+b}|Z_i-Z_{i+b}|
     \lesssim\frac{\tau}{\theta} E\lesssim\tau .
\]

\stage{Summation by parts}
Multiply $m_i(P_i^2-1)$ by $Z_i$ and use \eqref{eq:4.21}.
Moving the difference from the masses to the test function gives
\[
 \begin{aligned}
 \sum_{i\in I}m_i(P_i-1)^2
 &=\sum_{i\in I}(m_{i+b}-m_i)Z_i+o(\tau)\\
 &=\sum_{i\in I}m_{i+b}(Z_i-Z_{i+b})+o(\tau)
 \ \lesssim\ \tau .
 \end{aligned}
\]
Indeed the end terms are the sum of $m_jZ_j$ over the $b$ indices
just after $I$ minus its sum over the first $b$ indices of $I$.
Each is $O(\tau^2)$ by \eqref{eq:4.6}. Also
$\sum_{i\in I}m_i(P_i+1)^2\lesssim E$ by \eqref{eq:4.21} and
$\tau=o(E)$. Factoring $P_i^2-1$ and using Cauchy--Schwarz now gives
\begin{equation}\label{eq:4.22}
 \sum_{i\in I}|m_i-m_{i+b}|
 \le \sum_{i\in I}m_i|P_i-1|(P_i+1)+o(\tau)
 \lesssim\sqrt{E\tau}=\sqrt E\,\sigma^{1/8}.
\end{equation}

\par\Needspace{4.5\baselineskip}
\subsubsection{An area bound for repeated shifts and summation over the tail}\label{sub:4.6}

Fix $1\le k\le k_{\max}$ and write $Q=kb$. All estimates below
are uniform in $k$. Let $I_k=\{j\in I:j+Q\in I\}$. Passing from
$I$ to $I_k$ removes at most $Q$ indices at the right end. Their
energy is $o(E)$ by \eqref{eq:4.6}. In particular $I_k$ carries
energy $E/3+o(E)$.

Telescoping \eqref{eq:4.22} over $k$ shifts, all within $I$, gives
\[
 \sum_{j\in I_k}|\beta_j^2-\beta_{j+Q}^2|
 \le C k_{\max}\sqrt E\,\sigma^{1/8}=o(E).
\]
The last step uses the comparison following
\eqref{eq:4.5}. It follows that
\[
 \sum_{j\in I_k}\beta_j\beta_{j+Q}
 \ge \sum_{j\in I_k}\min\{\beta_j^2,\beta_{j+Q}^2\}\ge cE .
\]

\stage{Placing the shifted points in one disk}
We use the index $j_*$ at the beginning of $I$ for every shift.
For each $i\le j_*$, summing \eqref{eq:4.8} through $I_k$ gives
$Y_i(Q)\ge cE$. The calculation after \eqref{eq:4.10} gives
$v_i(Q)\le C\beta_i/\theta\le1$. On the other side of $j_*$,
\[
 \sum_{0\le j<j_*}\beta_{j+Q}^2
 \ge s_{j_*}-\sum_{0\le j<Q}\beta_j^2\ge cE
\]
by \eqref{eq:4.6}. Thus \eqref{eq:4.11} gives $e_{j_*}(Q)\ge c\theta$
just as in \eqref{eq:4.12}.

Fix $i=j_*$. Take the hyperbolic disks in $\mathcal U_i$ of
radius $\kappa\theta$ centered at $x_{i+kb}$ for
$1\le k\le k_{\max}$. Since $e_i(kb)\ge c\theta$,
\[
 c\theta\rad(\mathcal U_i,x_{i+kb})
 \le\rho_{t_{i+kb}}\le\rad(\mathcal U_i,x_{i+kb}).
\]
These lags span at most $k_{\max}T$ steps. By \eqref{eq:4.7}
the dyadic argument following \eqref{eq:4.13} gives multiplicity
at most $CL$, decreasing $\kappa$ by a fixed factor if necessary.

In the $\varphi_i^{-1}$ coordinate the centers have modulus
$e^{-Y_i(kb)}\le1-c\theta$. All the disks therefore lie in
$|z|\le1-c'\theta$, by the hyperbolic triangle inequality.
A Euclidean disk of radius $r$ centered at zero in $\D$ has
hyperbolic area $4\pi r^2/(1-r^2)$. The containing disk thus
has area $O(1/\theta)$, while each disk of hyperbolic radius
$\kappa\theta$ has area at least $c''\theta^2$. Counting with
multiplicity gives
\[
 k_{\max}\theta^2\lesssim L/\theta,\qquad
 A\theta^{-3}L\le k_{\max}\lesssim\theta^{-3}L .
\]
The constants are independent of the arbitrary fixed $A$.
This contradiction proves the theorem.
\end{proof}

\section{Recognizing the exponential inverse branch}
\running{RECOGNIZING THE EXPONENTIAL INVERSE BRANCH}
\subsection{Recognition of an inverse branch}\label{app:2364}
\begin{proof}[Proof of Lemma~\ref{thm:5.2}]
Apply Lemma~\ref{ene:propagation} in the affine terminal coordinate, with $P=A_1$ and $I_j=H_j$, on a disk of radius
comparable to $e$. In case (ii) first use Corollary~\ref{com:forward}
to identify the inverse along the orbit. In either case
\eqref{eq:5.3} supplies the lag-$D$ identities and uniform
convergence gives the required displacement bounds on a smaller
disk. Returning to the original coordinates gives the asserted
identity through $k=I-d$. At this last lag we obtain
\[
 y_I=h_{I-d}(H_d(0))\in U_{I-d}.
\]
Since $I$ is active, $y_I\in V_{m+I}\subset V_{m+I-d}$. The two pieces
$U_{I-d}$ and $V_{m+I-d}$ have the same depth and meet at $y_I$, so they
coincide. Thus $I-d$ is active and $p(m+I)\le d$.
\end{proof}

\section{Estimates for orbit segments near zero}
\running{ESTIMATES FOR ORBIT SEGMENTS NEAR ZERO}
\subsection{Excluding independent translations}\label{app:3522}
\begin{proof}[Proof of Lemma~\ref{thm:7.3}]
If no nonzero translation occurs, there is nothing to prove. Otherwise
the limit of $F_j$ is a translation for every $j\in\mathcal T_x$, by commutation. Write $\beta_j$
for its vector. We first show that if two vectors were independent over
$\R$, the corresponding times, after rescaling, would determine a
linear functional on the plane. This functional will separate a Jordan
curve from two of its iterates, one of which must lie in its interior.

We need two facts about the charts $\Phi_t$. Take any positive
$P\in\mathcal T_x$. For each fixed $C$, all the maps $\Phi_t$ with
$|t|\le CP$ are defined on each fixed bounded coordinate disk, with all
intermediate images uniformly within $o(1)$ of $K$. Indeed, take bounded
positive and negative integer multiples of $P$ and then stop at intermediate
steps. By univalence on expanding disks, after normalization by their
own values and derivatives at zero, all these maps converge in $C^1$
to the identity uniformly on compact sets.

Suppose $t,u=O(P)$ and $\Phi_t(z)=\Phi_u(w)$ with $z,w$ bounded. Then
$F_{t-u}(z)=w$, and $t-u\in\mathcal T_x$. Indeed, the
maps for this time and its negative are univalent on expanding disks.
If the derivative at zero tends to zero, a bounded point with bounded
image forces $F_{t-u}$ to converge locally uniformly to a constant. If
the modulus of the derivative tends to infinity, inversion at $w$ gives
a constant limit for $F_{u-t}$, since $F_{u-t}(w)=z$. The contraction argument preceding Lemma~\ref{thm:7.2} excludes both cases.
The derivative at zero is therefore bounded above and away from zero
in modulus. The equality $F_{t-u}(z)=w$ also bounds $F_{t-u}(0)$.
Thus $F_{t-u}$ has a nonconstant affine limit, necessarily the
translation by $\lim(w-z)$. Convergence holds in $C^1$ on compact
sets. We may use these estimates uniformly at overlaps in bounded parts
of the charts, since failure of uniformity would give a sequence of
intersections violating the estimates.

\stage{A linear dependence for three returns}
Let $p_1,p_2,p_3\in\mathcal T_x$ satisfy $p_i=O(P)$, with
translation vectors $b_1,b_2,b_3$. We claim that the vectors
\begin{equation}\label{eq:7.6}
 \bigl(\lim p_i/P,b_i\bigr)\in\R\times\C,\qquad 1\le i\le3
\end{equation}
are linearly dependent over $\R$. Suppose they are independent. Then at each sufficiently large index
the three vectors $(p_i/P,-b_i)$ form a basis of $\R\times\C$,
with uniformly bounded inverse matrix. Rounding the three coefficients
of any vector leaves a remainder of norm at most a fixed $C$.

Take $M>C+1$ and consider the nonempty compact set
\[
 \mathcal K_n=\bigcup_{|t|\le MP}\Phi_t(\overline\D_M).
\]
Every point of this set lies in the interior of one of the
disks in the union. Indeed, given $\Phi_t(z)$, round the coefficients
of $(t/P,z)$ as above. The resulting integers $m_i$ are uniformly
bounded. With $s=\sum m_ip_i$ we have
\[
 |t-s|\le CP,\qquad \left|z+\sum m_i b_i\right|\le C .
\]
Since $F_s(z)=z+\sum m_i b_i+o(1)$ uniformly for these finitely
many choices, $\Phi_t(z)=\Phi_{t-s}(F_s(z))$ is in
$\Phi_{t-s}(\D_M)$. Here the equality follows by composition before taking limits
and cancellation on bounded sets. Thus $\mathcal K_n$ is open,
contradicting compactness. This proves the claim.

\stage{Excluding two directions}
Suppose there are two noncollinear translation vectors $a,b$. Reversing
times if necessary, we may take their times $p,q$ to be positive. Put
$P=\max(p,q)$ and define a real linear functional $L:\C\to\R$ by
\[
 L(a)=\lim p/P,\qquad L(b)=\lim q/P.
\]
It is nonzero. By \eqref{eq:7.6}, $L(\beta_t)=\lim t/P$ for every
$t\in\mathcal T_x$ with $t=O(P)$. Consequently, in charts $\Phi_t(z)$ with
$t=O(P)$ and $z=O(1)$, the quantity
\[
 X=L(z)+t/P
\]
differs by $o(1)$ between any two representations of the same point,
since $L(\beta_{t-u})=\lim((t-u)/P)$.

Let $T=p+q$, and let $t_j$ be the representative of $jp\bmod T$ in
$[0,T)$ for $0\le j\le T/\gcd(p,q)$. Set
\[
 z_j=-\frac{t_j}{T}(a+b),\qquad v=\lim\frac{qa-pb}{T}\ne0 .
\]
In the chart $\Phi_{t_j}$ join $z_j$ to $F_{t_{j+1}-t_j}(z_{j+1})$
by a straight segment. Its final point maps exactly to the image of
the starting point of the next segment. The time difference is $p$ or
$-q$, and in both cases the vector of the segment tends uniformly to
$v$, with $L(v)=0$. This gives a piecewise smooth closed curve on which
$X=o(1)$. At overlaps the changes of coordinates have derivative $1+o(1)$,
so all oriented tangents in any bounded overlapping chart have directions
uniformly close to that of $v$. The curve is locally injective, also at
the joins. For each index take a subarc of smallest positive
parameter length whose endpoints coincide. Local injectivity and compactness
ensure its existence. It gives an oriented Jordan curve $\gamma$.

Both $g^P\gamma$ and $g^{-P}\gamma$ are Jordan curves since all intermediate
images stay in the neighborhood of univalence. Their $X$ values are
$1+o(1)$ and $-1+o(1)$ respectively, so both are disjoint from $\gamma$.
Exactly one lies inside $\gamma$. To see this, start at a smooth point
of $\gamma$, say $\Phi_t(z)$, and in its chart draw the segments from
$z$ to $F_{\pm P}(z)$. Their endpoints represent the two image points.
The vectors tend to $\pm\beta_P$ and $L(\beta_P)=1$. Since
$L(v)=0$, the two segments start on opposite sides and are uniformly
transverse to the oriented tangents at every intersection with $\gamma$.
At a vertex both one-sided tangents give the same nonzero
crossing sign. Thus every intersection is isolated. For each index
the parameter set of intersections is compact, hence finite.
Extend the segment slightly backwards at its smooth initial point.
Counting this initial crossing, all crossings have the same sign.
The bounded side of an oriented Jordan curve is consistently on
one side, so entries and exits alternate. There can be no second
crossing on either segment.

At the midpoint of the inward segment, $X=\pm1/2+o(1)$. Thus on
a disk of fixed positive radius about this midpoint, $X$ stays away
from zero. Its image under $\Phi_t$ misses $\gamma$ and lies inside it.
The image meets $K$. Indeed, $\tau$ sends this disk to one of radius
comparable to $e$ with center at distance $O(e)$ from $x$, so the latter
meets $K$ by density. Applying $g^t$ preserves membership in $K$.

We shall use the following consequence of fullness here and below.
If the maximum distance of a Jordan curve from $K$ is $o(1)$, the
same holds throughout its interior. Otherwise a sequence of interior
points staying away from $K$ has a finite limit point after passage to a
subsequence, since all the curves and their interiors lie in a fixed
large disk. A path from the limit point to infinity in the complement
of $K$ would then contradict separation by the curves. Apply this
argument to an intermediate curve with the largest distance of its
closed interior from $K$ among the finitely many steps up to $P$ in
either direction. All the closed interiors therefore lie in
$U\cap f(U)$ eventually. At each step the map is univalent on a
neighborhood of the closed interior and carries the interior onto
the bounded side of the next curve. Induction gives the same
conclusion for the iterates.

Let $\Omega$ be the interior of $\gamma$. We have shown that $g^P$ or
$f^P$ maps $\Omega$ into a relatively compact subdomain of itself.
Iteration sends a point of $\Omega\cap K$ to a limit that is periodic
and belongs to $K$. Indeed, a holomorphic self-map with relatively compact
image contracts the hyperbolic metric by a factor strictly less than one,
as is seen in a disk coordinate by Schwarz--Pick. This contradicts the
absence of periodic points in $K$.
\end{proof}

\subsection{Area under horizontal stretching}\label{app:3856}
\begin{proof}[Proof of Lemma~\ref{thm:8.2}]
Fix $x\in E$ and put $u=P'(-1)$. Since
\[
 f^{k+1}P(\zeta)=\lambda e^{h+i\Im w}e^{B\zeta}\to0\qquad(\zeta\in\mathcal L),
\]
Lemma~\ref{thm:8.1} gives $u\to0$. From any subsequence extract one on
which $(P-x)/u\to\Phi_*$ locally uniformly and $\bar u/u\to\omega$.
Then $\Phi_*'(-1)=1$ and
\[
 (f^{k+1}P)^*\mu=P^*\mu\longrightarrow
 \mu(x)\omega\frac{\overline{\Phi_*'}}{\Phi_*'}
 \quad\text{in }L^1_{\mathrm{loc}}(\mathcal L).
\]
The left side has period $2\pi i/B$ wherever both points are in its
domain. Since $B\to\infty$, any vertical translation is a limit of
integer multiples of this period. By \eqref{eq:6.12} each preserves
the limiting field. Thus $\Phi_*'\equiv1$ by Lemma~\ref{thm:6.8}.
Together with $u\to0$ this gives \eqref{eq:8.1} along every such
subsequence, as required.

We now pass from the derivative estimate to area. Set
$T_{\nu,N}(x)=P(-N)$ for $x\in E_{\nu,N}$. For fixed $k,h$ this map is
obtained by applying
$f^k$, then $S_{h,N}$, and lifting the horizontal segment under $f^k$.
The segment and its lift from any given initial point are compact and
can be covered by a finite chain of compatible univalent inverse branches.
The same branches define a smooth map on a sufficiently small neighborhood
of the initial point. Uniqueness of lifting identifies it with $T_{\nu,N}$
at every point of that neighborhood with the same choice of $k,h$.
Since $(k,h)$ is measurable and takes only countably many values,
second countability gives a countable measurable partition of
$E_{\nu,N}$ on each piece of which $T_{\nu,N}$ agrees with a smooth
map. The real Jacobian of this map is
\[
 J T_{\nu,N}(x)=N\frac{|(f^k)'(x)|^2}{|(f^k)'(P(-N))|^2}
 =N\left|\frac{P'(-N)}{P'(-1)}\right|^2 .
\]
Fatou's lemma and the area formula on the pieces give
\[
 N |E|\le \liminf_{\nu\to\infty}
 \int_{E_{\nu,N}}\mathbf 1_{\D_{R+1}}(T_{\nu,N}(x))\,J T_{\nu,N}(x)\dd A(x)
 \le K\pi(R+1)^2 .
\]
Taking $N$ arbitrarily large proves the last assertion.
\end{proof}

\subsection{Summing losses before first entry}\label{app:3940}
\begin{proof}[Proof of Lemma~\ref{thm:8.3}]
Take a conformal isomorphism $\psi:\D\to\{\Re z<h\}$ with $\psi(0)=w$.
We pull back $\psi$ one step at a time, restricting the source disk
at each step to keep the image outside $\overline{\D}_{e^{-\kappa}}$.
Start with $s_n=1$ and $g_{n-1}=\psi$. Given
$g_j:\D_{s_{j+1}}\to\C$ univalent with $g_j(0)=f^j x$, take the largest
$s_j\le s_{j+1}$ such that $|g_j|>e^{-\kappa}$ on the open disk $\D_{s_j}$.
For $j>0$ take $g_{j-1}=\log(g_j/\lambda)$ on this disk, choosing the branch
by its value at zero. It is again univalent. The images before the restriction
at each step,
\[
 \Omega_j=g_j(\D_{s_{j+1}}),\qquad 0\le j<n,
\]
are already pairwise disjoint. For each point of $\Omega_j$ the first
\emph{positive} time of entry into $\D_{e^{-\kappa}}$ is $n-j$, since
the later intermediate images have already been restricted.

\stage{Estimating all the losses at once}
Write $q_j=s_j/s_{j+1}$ and $r=e^{-\kappa}$. We shall show that
\begin{equation}\label{eq:8.4}
 -\log s_0\le\sum_{j=0}^{n-1}\frac{1-q_j}{q_j}
          \le\frac{C(d_0)}{d}\qquad(d\ge d_0).
\end{equation}
The first inequality follows from $s_0=\prod_j q_j$. For the
second, use the function $v$ which is one on $\overline\D_r$,
zero outside $\D_{e^{-a}}$, and linear in $\log|z|$ in between.
Its Dirichlet integral is
\[
 \int_{\C}|\nabla v|^2\dd A
   =\frac1{d^2}\int_{r<|z|<e^{-a}}\frac{\dd A(z)}{|z|^2}
   =\frac{2\pi}{d}.
\]
Each restriction of the source disk uses part of this integral.
The images $\Omega_j$ are disjoint, so it suffices to show that
the part in $\Omega_j$ is at least $c(d_0)(1-q_j)/q_j$.

Fix $q=q_j<1$. Rescale and rotate the source disk of $g_j$
to obtain $g\colon\D\to\Omega_j$ with $|g(0)|\ge e^{-a}$ and
$|g(q)|=r$. Thus $u=v\circ g$ goes from zero to one on $[0,q]$.
The same change, up to a fixed factor, occurs on nearby parallel
segments. To see this, observe that $\Omega_j$ must omit some
point $p$ of $\overline\D_r$. Otherwise $f^{n-j}$ would map
this closed disk strictly inside itself, giving an attracting
cycle. Wherever $r\le |g|\le e^{-a}$ the quarter theorem gives
\[
 (1-|z|^2)|g'(z)|\le4|g(z)-p|\le8|g(z)|.
\]
Hence $u$ is Lipschitz in the hyperbolic metric with constant
at most $4/d_0$. Outside the indicated annulus $v$ is locally
constant, so this bound also works when $0\in\Omega_j$.

For $|y|\le\eta(1-q)$ the vertical segments joining $0,q$ to
$iy,q+iy$ have hyperbolic length $O(\eta)$ uniformly in $q$
as $\eta\downarrow0$. Indeed their Euclidean lengths are at most
$\eta(1-q)$ and their distances to the circle are at least
$(1-\eta)(1-q)$. Fix $\eta=\eta(d_0)>0$ small enough that
$u(q+iy)-u(iy)\ge1/2$. Cauchy--Schwarz on the horizontal
segments and conformal invariance now give
\[
 \int_{\Omega_j}|\nabla v|^2\dd A
 =\int_\D|\nabla u|^2\dd A
 \ge\int_{-\eta(1-q)}^{\eta(1-q)}
       \frac{|u(q+iy)-u(iy)|^2}{q}\dd y
 \ge\frac{\eta(1-q)}{2q}.
\]
Summing gives \eqref{eq:8.4}. In particular $s_0$ stays bounded
away from zero and tends to one as $d\to\infty$.
Composing $g_0$ on $\D_{s_0}$ with
$\psi^{-1}(h+B\zeta+i\Im w)$ gives $P$. Since $h-B=\Re w$, the resulting
hyperbolic ball has center $-1$ and radius $2\arctanh s_0$, possibly infinite.
The assertions about the images follow from the construction.
\end{proof}

\subsection{The three punctured orbits}\label{app:4134}
\begin{proof}[Proof of Proposition~\ref{thm:8.6}]
Assume such a sequence exists. Set
\[
 \mathcal Q=\{0,z_3\}\cup\bigcup_{i=1}^3\{f^jz_i:1\le j<n_i\},
 \quad X=\C\setminus\mathcal Q,\quad Y=f^{-1}X .
\]
Then $f:Y\to X$ is a covering. In logarithmic coordinates
the two gaps on either side of $|z_3|$ leave a strip about
the line containing its preimages. Put
\[
 h=\log(|z_3|/|\lambda|),\qquad
 J=\min\{\log(|z_3|/d),\,\log(b/|z_3|)\}\longrightarrow\infty .
\]
The penultimate points have real part at most $h-J$ since
their images have modulus at most $a<d$. Every other intermediate
point has real part at least $h+J$, since its image has modulus
at least $b$. The same bound holds for $0,z_3$ because
$h+J\le\log(b/|\lambda|)\to-\infty$. Thus $X$ contains the strip
$|\Re z-h|<J$.

Choose $A\to\infty$ with $A=o(J)$. A horizontal displacement of
order $A$ is large compared with the spacing of the logarithmic
preimages, yet small compared with the width of this strip.
Also $|z_3|e^{-A}/d\ge e^{J-A}\to\infty$.
The punctures of $Y$ include the three $z_i$, all intermediate
points except possibly the penultimate ones, and the vertical
array $f^{-1}\{z_3\}$ on $\Re z=h$.

\stage{Metric comparison}
For any hyperbolic plane domain omitting such an array, its density
is at least
\begin{equation}\label{eq:8.7}
 c/(1+|\Re z-h|)
\end{equation}
with an absolute $c>0$. At distance $t$ from the line, choose
array points whose imaginary parts are within $\pi$ of
$\Im z\pm2\pi(1+t)$, one for each sign. Their separation and their
distances from $z$ are comparable to $1+t$. After sending the two
points to $0$ and $1$ by a similarity, $z$ ranges over a compact
subset of the twice-punctured plane. The density there is bounded
below, which gives the claim by monotonicity.

We claim that for large $J$,
\begin{equation}\label{eq:8.8}
 \rho_X\le\rho_Y\quad\text{on }\quad
 Y\cap\{|z|\ge d,\ \Re z\ge h-2A\}.
\end{equation}
This region lies in $X$ since it excludes zero and the penultimate
points. The two parts of its boundary require different punctures.
For large $J$ the estimates are
\[
\begin{array}{@{}lll@{}}
 \toprule
 \text{boundary}&\text{upper bound in } X & \text{lower bound in } Y\\
 \midrule
 |z|=d & [d\log(|z_3|/d)]^{-1}=o(1/d) & c/d\\
 \Re z=h-2A & C/J & c/A\\
 \bottomrule
\end{array}
\]
On the circle use the punctured disk $0<|z|<|z_3|$ in $X$ and the
two points $z_1,z_2$ omitted by $Y$, rescaling to the twice-punctured
plane. On the line use the free strip in $X$ and the vertical array
in \eqref{eq:8.7}. Thus $\rho_X\le\rho_Y$ on both boundaries in $Y$.

For clarity, consider $u=\log(\rho_X/\rho_Y)$ at a fixed scale.
At infinity $u\to-\infty$ by \eqref{eq:8.7} and comparison of $X$
with the exterior of a large disk. At punctures of $Y$ alone
$u\to-\infty$, and at common punctures it is bounded above.
Indeed at an isolated puncture, in a translated coordinate $\zeta$,
the density is comparable to $1/(|\zeta|\log(1/|\zeta|))$. The
upper bound follows from a punctured disk and the lower by comparison
with a twice-punctured plane, pulling back under the exponential
and using \eqref{eq:8.7}. Since $\Delta u=\rho_X^2-\rho_Y^2$,
$\max(u,0)$ is subharmonic, with removable singularities at the
common punctures. Its boundary values are zero, proving \eqref{eq:8.8}.

\stage{Lifting short paths}
Remove the backward orbits of all punctures of $X$ at all scales
from $E$, a countable exception. For $x\in E$ let $\ell$ be the first
time $\Re f^\ell x<h-A$, and set $\sigma=f^\ell x$, $T=h-\Re\sigma$.
Then $\ell+1$ is the first entry time into $\D_{|z_3|e^{-A}}$.
By \eqref{eq:8.5},
\begin{equation}\label{eq:8.9}
 A<T\le A+C,\qquad
 \Re f^jx\ge h-A,\qquad |f^jx|\ge|z_3|e^{-A}\quad(0\le j<\ell).
\end{equation}
Every earlier point stays a fixed positive hyperbolic distance in
$Y$ from both barriers in \eqref{eq:8.8}. For the line, integrate
\eqref{eq:8.7} to get at least $c\log((1+2A)/(1+A))$. For the
circle, normalize $z_1,z_2$ to $0,1$. The earlier points tend
uniformly to infinity since $|z_3|e^{-A}/d\to\infty$, while the
circle stays bounded. Completeness of the twice-punctured metric
gives the assertion.

What makes the length comparison useful is its direction. A lift
through $f$ preserves length when we pass from $X$ to $Y$. To lift
once more we have to read the new path in $X$. Inequality
\eqref{eq:8.8} permits this change of metric at every step with no
accumulation of error.
Fix $S>0$. In the half-plane $\mathcal H=\{\Re z<h\}$ the ball
$B_{\mathcal H}(\sigma,S)$ is a Euclidean disk of radius $T\sinh S$.
It lies within $O_S(A)$ of the line $\Re z=h$. Throughout this ball
$\rho_X=O(1/J)$ by the strip inclusion. Thus every straight segment
from its center has $X$-length $O_S(A/J)=o(1)$. Lift the ball through
$f:Y\to X$ with the prescribed preimage of the center. Lengths in
$Y$ equal the original lengths in $X$, so no lifted segment can
reach either barrier. By \eqref{eq:8.8}, switching back to $X$
does not increase length. This proves the same assertion inductively
for all $\ell$ lifts. The ball is simply connected, so the resulting
inverse is univalent. We may let $S\to\infty$ slowly, uniformly in $x$.

Substituting $h+T\zeta+i\Im\sigma$ into this inverse gives $P$ in
Lemma~\ref{thm:8.2}, with $k=\ell$ and $B=T\to\infty$.
For fixed $N>2$, the point $x'=P(-N)$ satisfies
$\Re f^\ell x'=h-NT<h-2A$, whereas every earlier iterate stays
to the right of this line by the lifting argument. Thus $x'$
determines $\ell$. Reversing the stretch and lifting back recovers
$x$ uniquely. With multiplicity one, \eqref{eq:8.2} for arbitrarily
large $N$ contradicts positive area.
\end{proof}

\subsection{An obstruction to continuation}\label{app:4560}
\begin{proof}[Proof of Proposition~\ref{thm:9.2}]
Let $p_0$ be the first time with $b_{p_0}\le s$. By \eqref{eq:9.7},
$r=b_{p_0}\asymp s$. If $|D_{p_0}|$ is bounded below, the record
itself will do. For a small derivative we shall obtain a return
from two nearby visits $a_k,a_p$, taking $d=p-k$. The issue
is to make $|D_k|$ comparable from below to $|D_p|$. We first
describe the inverse branch at a visit, and then choose $p$ so
that its first obstruction to continuation gives the desired $k$.

\stage{The radius of the last inverse branch}
Consider any positive $p$ satisfying
\begin{equation}\label{eq:9.10}
 p\le p_0,\qquad r\le b_p\le|a_p|\le2r .
\end{equation}
In this range \eqref{eq:9.3} and \eqref{eq:9.6} give $|D_p|\le C$.
Put $y=a_{p-1}$ and let $g_0$ be the inverse branch of $f^{p-1}$ sending
$y$ to zero. The maximal radius $\delta$ of a disk centered at $y$ to
which $g_0$ extends univalently satisfies
\begin{equation}\label{eq:9.11}
 c|D_p|\le\delta,\qquad \min(\delta,1)\le C|D_p| .
\end{equation}
The first bound follows by the one-quarter theorem applied to $f^{p-1}$
on $\D_{cr}$, since $|D_{p-1}|=|D_p|/|a_p|$. For the second, if
$0<t<\min(\delta,1)$, then $f^p g_0(D(y,t))\subset\D_{2er}\subset V_{m_*}$,
so $g_0(D(y,t))\subset V_{p+m_*}$. It follows that
$t/|D_{p-1}|\le R_{p+m_*}\le R_p\lesssim r$.

\stage{Extension to the half-plane}
We isolate a sufficient condition for \eqref{eq:9.9} that works in
both cases. Suppose $b_d\ge r$ and
we have a point $\xi$ with $|\xi|\lesssim r$ and $|f^d(\xi)|/r$ in a fixed
compact subset of $(0,1)$. Suppose also that the inverse branch $g$ of
$f^{d-1}$ through $\xi$ satisfies $|g'(\zeta)|\asymp r$ at
$\zeta=f^{d-1}\xi$. Then $g$ extends univalently to $\mathcal H(r)$.
Choose $\ell$ with $\exp\ell=\lambda$ such that
$w_*=\zeta+\ell-\log r$ has imaginary part in $[-\pi,\pi]$, and put
$\Psi(w)=g(w+\log r-\ell)/r$. Then $w_*$ stays in a compact subset of $\mathcal L$, and
$\Psi(w_*)=\xi/r$, $\Psi'(w_*)=g'(\zeta)/r$. Exponentiating gives
the identity in \eqref{eq:9.9} throughout $\mathcal L$. Since $|a_d|\ge r$, $\Psi$
omits zero.

Fix a sufficiently small $\epsilon>0$. If $|D_{p_0}|\ge\epsilon$, take
$d=p_0$. Then $\Re y=\log(r/|\lambda|)$, $\delta\ge c\epsilon$ and
$|g_0'(y)|=r/|D_{p_0}|\asymp r$. Take $\zeta=y-t$ for a fixed
$0<t<c\epsilon/2$ and set $\xi=g_0(\zeta)$. The Koebe estimates give
$|\xi|\lesssim r$ and $|g_0'(\zeta)|\asymp r$. Also $|f^d(\xi)|/r=e^{-t}$,
so both assertions follow.

\stage{An earlier visit from the obstruction to continuation}
Now let $|D_{p_0}|<\epsilon$. We want a small derivative for
$f^p$ at zero and enough room for a second visit nearby. For
$1\le j\le p_0$ put $m_j=2r-|a_j|$ and choose $p$ maximizing
$m_j/|D_j|$. Comparison with the record gives
\[
 0<r/|D_{p_0}|\le m_p/|D_p|,\qquad m_p\le r.
\]
In particular \eqref{eq:9.10} holds and $|D_p|\le|D_{p_0}|$.
For sufficiently small fixed $\epsilon$, \eqref{eq:9.11}
gives $\delta\asymp|D_p|$ and $\delta<1$.
On $D(y,\delta)$ put $g_j=f^jg_0$ for $0\le j\le p-1$.
Starting with $g_{p-1}=\id$ and taking successive logarithms, we must
reach some $1\le d<p$ for which
$g_d$ extends holomorphically to a neighborhood of the closed disk and
vanishes at a point $v\in\partial D(y,\delta)$. Indeed, no $g_j$ with $j\ge1$
vanishes in the open disk. Whenever a map already extended to a neighborhood
of the closed disk also omits zero on the boundary, we can take a logarithm
on a slightly larger concentric disk to extend the next inverse branch.
If this procedure reached $g_0$, it would contradict maximality of $\delta$,
since the extension is still a right inverse of $f^{p-1}$ and hence univalent.
Let $k=p-d$. Then $f^{k-1}g_d=\id$ and $v=a_{k-1}$, so
\begin{equation}\label{eq:9.12}
 |a_k-a_p|=|a_p|\,|e^{v-y}-1|\le C_4 r|D_p| .
\end{equation}

Maximality and \eqref{eq:9.12} give
\[
 \frac{|D_k|}{|D_p|}\ge\frac{m_k}{m_p}
 \ge 1-\frac{C_4 r|D_p|}{m_p}\ge 1-C_4|D_{p_0}|.
\]
Choose $\epsilon$ small enough that the last expression is at
least $1/2$. This also gives $m_k>0$, so both visits satisfy
\eqref{eq:9.10}. The constant $C_4$ depends only on the bounds in
\eqref{eq:9.10} and \eqref{eq:9.11}.

\stage{Distortion up to the obstruction}
By \eqref{eq:9.3} the map $f^{k-1}$ is univalent on
$\D_{cr}$. By the one-quarter theorem its image contains
\[
 D(v,c'|D_k|)\supset D(v,c''\delta).
\]
Here $|D_{k-1}|=|D_k|/|a_k|$. The branch sending $v$ to zero
agrees with $g_d$ near $v$, hence throughout the intersection
of the two disks. Their union carries a single univalent right
inverse of $f^{k-1}$. In the coordinate $(z-y)/(v-y)$ this
union contains the fixed domain $\D\cup D(1,c'')$, so $[0,1]$
lies in its interior. Distortion on this compact segment compares
$|g_d'|$ all the way from $y$ to $v$. Thus
\begin{equation}\label{eq:9.13}
 r\le|a_d|=|g_d(y)-g_d(v)|\lesssim
 \delta|g_d'(y)|\asymp\delta|g_d'(v)|=\frac{\delta|a_k|}{|D_k|}\lesssim r .
\end{equation}
Since $g_d'(y)=D_d/D_{p-1}$ and
$|D_{p-1}|=|D_p|/|a_p|\asymp\delta/r$, \eqref{eq:9.13} gives
$|D_d|\asymp1$. Together with $d\le p_0$ and
\eqref{eq:9.3}, this gives \eqref{eq:9.8}.
\stage{A point common to both estimates}
On $[v,y]$ the modulus of $g_d$ goes from zero to $|a_d|\ge r$.
Choose $z$ on this segment with $|g_d(z)|=r/2$.
By \eqref{eq:9.13} and distortion on the segment,
$|g_d'|\asymp r/\delta$ there. In particular $|z-v|\gtrsim\delta$.
Thus $z$ stays in a fixed smaller concentric disk of $D(y,\delta)$,
where we can estimate $g_0$ as well. Since $g_0(y)=0$ and
$|g_0'(y)|=1/|D_{p-1}|\asymp r/\delta$, we have
\[
 |g_0(z)|\lesssim r,\qquad
 |g_0'(z)|\asymp |g_d'(z)|\asymp r/\delta .
\]
Put $\xi=g_0(z)$ and $\zeta=f^{d-1}\xi$. We have
$|f^d(\xi)|=r/2$. Differentiating $g_d=f^d g_0$ and using
$f'=f$ gives
\[
 \frac1{|(f^{d-1})'(\xi)|}
       = |g_d(z)|\frac{|g_0'(z)|}{|g_d'(z)|}\asymp r .
\]
These are the hypotheses for extension to the half-plane,
which proves \eqref{eq:9.9}.
\end{proof}

\subsection{The source at a density point}\label{app:4828}
\begin{proof}[Proof of Proposition~\ref{thm:9.4}]
By \eqref{eq:9.5} the heights at positive lags are bounded in terms of $K$.
If the asserted bound fails, pass to $W_q\to\infty$. The logarithmic lift $\widehat h_q$ given by Lemma~\ref{thm:2.3}
is univalent on disks exhausting $\C$ and satisfies
$f^q\widehat h_q(v)=y_0e^v$. Apply Lemma~\ref{thm:8.1} at $v=0$.
An entire univalent map is affine, so the normalized limit is the identity.
After extraction, invariance gives
\[
 \mu(y_0e^v)\frac{\overline{y_0e^v}}{y_0e^v}
 =\widehat h_q^*\mu(v)\longrightarrow\omega,\qquad |\omega|=1
\]
in $L^1_{\mathrm{loc}}(\C)$. On any compact subset of $\C^*$ take finitely
many local logarithms and set $v=\log z-i\arg y_0$ with $\arg y_0\in[-\pi,\pi]$.
These charts take values in a common compact set and the area factors
in the change of variables are bounded. Thus $\mu(rz)\to\omega z/\bar z$
in $L^1_{\mathrm{loc}}(\C^*)$, contradicting Proposition~\ref{thm:9.3}.
Thus $W_q=O(1)$.

By Lemma~\ref{thm:2.3}, $f^q\chi_q=y_0e^{L_q}=O(r)$ on each compact
subset of $\D$. Lemma~\ref{thm:8.1} at the disk center proves
\eqref{eq:9.14} and \eqref{eq:9.15}. If $W_q\ge w>0$, the estimates on
$L_q,L_q'$ in Lemma~\ref{thm:2.3} give local univalence of the limits
and \eqref{eq:2.9} gives the required inverse disk with $|h_q'(0)|\to0$.
Fix $x$ for the last assertion. If for some $v_*$ there were a
relatively compact open disk $B$ about $v_*$ with $h_q(B)$ missing $E$
along a subsequence, Koebe estimates would give
$h_q(B)\subset D(x,C_B|h_q'(0)|)$ and area at least $c_B|h_q'(0)|^2$.
This contradicts density one of $E$ at $x$. Thus $h_q(B)$ meets $E$ eventually for every such
disk $B$. Letting
the radius tend to zero sufficiently slowly gives the desired points.
\end{proof}

\section{Continuation, return times and comparison of entries}
\running{CONTINUATION, RETURN TIMES AND COMPARISON OF ENTRIES}
\subsection{A radius in the common cap}\label{app:5568}
\begin{proof}[Proof of Proposition~\ref{thm:11.4}]
Suppose there is such a cap. Two estimates on one radius will
contradict each other. For each $t\in\mathcal I$ with $1\le t\le q$
the limiting hyperbolic derivative tends to zero as we move
out along the radius. Yet disjointness will give a \emph{single}
time $a=N(\delta)$ for which the same derivative stays at least
$1/2$ along the tail of that radius. We first choose the radius,
then fix $\delta$. Only the auxiliary later time $\ell$ may
depend on the point of the tail.

\noindent\textit{Choosing the radius.}\enspace
The disjoint open images make the family in the statement at most countable.
Choose a closed arc $I$ of positive length inside $\T\cap D(\xi_0,s)$
and $\rho_0>0$ close enough to one that $\rho\xi\in E$ for $\xi\in I$
and $\rho_0\le\rho<1$. By \eqref{eq:11.4} there is a common lower bound
$c_1>0$ for $|G_i(\rho_0\xi)|$. For $L>0$ put
\[
 Z_i=\min\{L,\log^+(c_1/|G_i|)\}.
\]
Changing variables on the disjoint images and integrating on radii gives
\[
 \sum_i\int_E|\nabla Z_i|^2\dd A
 \le\int_{c_1e^{-L}<|z|<c_1}\frac{\dd A(z)}{|z|^2}=2\pi L,\qquad
 \int_I\sum_i\sup_{\rho_0\le\rho<1} Z_i(\rho\xi)^2\,|d\xi|\le C L .
\]
The second inequality follows by Cauchy--Schwarz since $Z_i(\rho_0\xi)=0$.
The directions where the infimum over $i,\rho$ of $|G_i(\rho\xi)|$
is zero therefore have length at most $C/L$ for every $L$. All finite
constant limits at positive indices have modulus at least $c$ by the
lower bound at the center.

Univalence on $E$ gives finite spherical area for $G_0$. By Fubini and
Cauchy--Schwarz almost every radial tail in this sector has finite spherical
image length and hence a limit. Applying the same truncation estimate to the
single function $1/G_0$, and then to $G_0-v$ for each $v\in S_*$, excludes
infinity and these countably many values almost everywhere. Fix one of the
remaining radii with the common lower bound, and write
$w=\lim_{\rho\uparrow1}G_0(\rho\xi)$. Then
\[
 (1-\rho)|G_0'(\rho\xi)|\longrightarrow0.
\]
Otherwise the quarter theorem on a disjoint subsequence of the disks
$D(\rho\xi,(1-\rho)/2)\subset E$ would give disjoint image disks of a
fixed positive radius with centers converging to $w$.

\stage{Radial decay}
For $t\in\mathcal I$ with $1\le t\le q$, take a rational
$\delta>0$ with $t\le N(\delta)$. Since $w\notin S_*$, we can choose a small disk $D_0$ about
$w$ whose closure misses $S_\delta\cup\{0\}$. By the definition of $S_\delta$, eventually
$rD_0\subset V_m$ and $rD_0$ misses $0,a_1,\ldots,a_t$. The disk may depend on $t$.

Fix $z_1=\rho_1\xi$ far enough along the radius that $G_0$ maps the remaining radial segment
into the concentric disk of half the radius of $D_0$. The branch of $f^{-t}$ taking
$rg_0(z_1)$ to $rg_t(z_1)$ extends to $rD_0$ by successive logarithms. Its image lies in
$U_t$ by connectedness. Precomposing with multiplication by $r$ and postcomposing with
$\chi_t^{-1}$ yields $P:D_0\to\D$. Its limit $P_*$ takes values in the open disk since
$|P(g_0(z_1))|=|\Psi_{q,t}(z_1)|\le |z_1|<1$. The limit $\Psi_t^*=\lim_{\U}\Psi_{q,t}$ is
also a disk self-map.
By uniqueness of the local inverse, $\Psi_{q,t}=P\circ g_0$ near $z_1$. We can take this
neighborhood independent of the index since $g_0$ converges locally uniformly. Passing to the
limit and applying the identity theorem gives $\Psi_t^*=P_*\circ G_0$ on the component of
$G_0^{-1}(D_0)$ containing the radial tail. It follows that
\begin{equation}\label{eq:11.5}
 \lim_{\rho\uparrow1}\lambda_t^*(\rho\xi)=0,\qquad
 \lambda_t^*(z):=\lim_{\U}\lambda_t(z)
 =\frac{(1-|z|^2)|(\Psi_t^*)'(z)|}{1-|\Psi_t^*(z)|^2}.
\end{equation}
Indeed $\Psi_t^*(\rho\xi)\to P_*(w)\in\D$ and the scaled derivative
tends to zero by the chain rule. In particular $\lambda_t^*(0)<1$,
since equality would make $\Psi_t^*$ a rotation.

Thus $q\notin\mathcal I$, since $\Psi_{q,q}=\id$ would contradict
\eqref{eq:11.5}. It follows that $b_q/r\to0$ and $N(\delta)<q$ eventually for each fixed positive
rational $\delta$. From \eqref{eq:11.2} and the doubling estimate used in \eqref{eq:11.1},
\[
 \lim_{\delta\downarrow0}\lim_{\U}\lambda_{N(\delta)}(0)
 =\lim_{\delta\downarrow0}\lim_{\U} W_q/W_{N(\delta)}=1 .
\]
Here and below we may restrict $\delta$ to rational values. If the displayed limit failed, a
sufficiently slow diagonal choice of $\delta\downarrow0$ preserving $N(\delta)<q$,
$b_{N(\delta)}\le C\delta r$ and a fixed deficit in the derivative would violate
\eqref{eq:11.2}. Normality and the equality case of Schwarz's lemma now give
\begin{equation}\label{eq:11.6}
 \lambda_{N(\delta)}^*(z)\to1\qquad(\delta\downarrow0)
 \quad\text{locally uniformly on }\D .
\end{equation}

\stage{Location of the constant limits}
Suppose $i\in\mathcal I$, $i>0$, and $G_i\equiv p\in\C$. Then $|p|\ge c$ and
\[
 |(f^i)'(y_i)|=|g_0'(0)/g_i'(0)|\longrightarrow\infty .
\]
We shall compare widths for two orbit segments ending at $y_0$ and $y_i$. For this we need a
loss of width bounded away from zero at some lag beyond $i$.
We have $i+1\in\mathcal I$ by \eqref{eq:9.4}. Since
$\lambda_{i+1}^*(0)<1$ and \eqref{eq:11.6} holds, choose
$\ell=N(\delta)$ with
$\lambda_\ell^*(0)>\lambda_{i+1}^*(0)$. Then $i+1<\ell<q$ and
\[
 W_\ell=W_q/\lambda_\ell(0)=O(1),\qquad
 \lim_{\U}\frac{W_\ell}{W_{i+1}}
 =\frac{\lambda_{i+1}^*(0)}{\lambda_\ell^*(0)}<1.
\]
Since
$\log(W_{i+1}/W_\ell)=\sum_{i<j<\ell} H(u_j)$ and the heights are bounded, $\sum_{i<j<\ell}
u_j^2$ is bounded away from zero.

Now take $y_i$ as the terminal point, keeping the same base depth $m$. Write $W_k',\rho_k'$
for the new widths and conformal radii. Since $y_i/r\to p\ne0$ and $|y_{i+k}|\ge cr$, we
again have $u_0\to\infty$ at the new endpoint, and \eqref{eq:9.5} bounds the heights in the new
pieces at all positive lags. At $y_{i+k}$ the piece of depth $m+i+k$ lies in that of depth
$m+k$. For $s_k=\rho_{i+k}/\rho_k'$, the comparison after
Lemma~\ref{thm:2.2} gives
\[
 1-s_{\ell-i}\le\exp\left(-c'\sum_{i<j<\ell}u_j^2\right).
\]
Thus $s_{\ell-i}$ has a positive lower bound. Applying
\eqref{eq:2.8} twice gives
\[
 \frac{W_\ell}{W_{\ell-i}'}
 =(1+o(1))s_{\ell-i}|(f^i)'(y_i)|\frac{|y_i|}{|y_0|}.
\]
The right side tends to infinity while $W_\ell$ stays bounded. Hence $W_{\ell-i}'\to0$.

If $p\notin B$, choose a fixed disk $D(p,\eta)$ whose closure misses $B$. Since $\ell-i\in\mathcal I$, the disk $rD(p,\eta)$ eventually avoids $0,a_1,\ldots,a_{\ell-i}$. Taking
logarithms successively gives the inverse branch of $f^{\ell-i}$ taking $y_i$ to $y_\ell$ on
the entire dilated disk, with image in the new source piece. The disk contains $D(y_i,\eta
r/2)$ eventually. Schwarz's lemma and \eqref{eq:2.8} now give
\[
 \eta r/2\le \rho_{\ell-i}'|(f^{\ell-i})'(y_\ell)|
 =(2+o(1))|y_i|W_{\ell-i}'=o(r),
\]
a contradiction. Thus $p\in B$.

Choose $c_*>0$ so that all $G_i$ with $i\in\mathcal I$ have modulus
at least $2c_*$ along our tail. After shortening it, choose $d>0$ so
that every hyperbolic ball of radius $2d$ centered on this tail lies in $E$.

\stage{Disjointness before passage to the limit}
Fix any point $z$ on this tail and any $\ell\in\mathcal I$. Eventually,
\begin{equation}\label{eq:11.7}
 |g_i(z)|\ge c_* \quad(0\le i\le\ell),\qquad
 g_i(B_{\D}(z,d))\quad(0\le i\le\ell)\quad\text{are pairwise disjoint}.
\end{equation}
If the first bound fails, a choice of violating indices gives an $i\in\mathcal I$ with
$|G_i(z)|\le c_*$, a contradiction. If disjointness fails, choose $i<j\le\ell$ and $z',z''$
in the ball with $g_i(z')=g_j(z'')$. Applying $F_i$ gives $g_0(z')=g_{j-i}(z'')$. The two
arguments have limits in the closed ball above,
so the right side has a finite limit in $G_0(E)\subset\C\setminus B$.
The preceding argument excludes a constant limit at $j-i$. Hence
$G_{j-i}(E)$ meets $G_0(E)$, contradicting disjointness.
Only $G_{j-i}$ and $G_0$ need to be nonconstant in this argument.

\stage{Disks of comparable radii}
We shall use disjointness only where the hyperbolic derivative
is bounded below. For $\lambda_i(z)\ge 1/2$ we have
\begin{equation}\label{eq:11.8}
 rg_i(B_{\D}(z,d))\supset
 D\bigl(rg_i(z),\kappa_d\rad(U_i,rg_i(z))\bigr)
\end{equation}
with $\kappa_d>0$ depending only on $d$. Move $z$ and $\Psi_{q,i}(z)$
to the respective disk centers. The resulting disk self-map fixes
zero and its derivative there has modulus at least $1/2$.
Cauchy's estimate on the quadratic remainder and Rouch\'e's theorem
give a disk of fixed positive radius in the image of the hyperbolic
ball of radius $d$. Now apply the quarter theorem in $U_i$.
\stage{Why the derivative cannot drop}
Fix a small positive rational $\delta$ and put $a=N(\delta)$.
Given $z$ on the tail, choose $\ell=N(\delta')$ with
$0<\delta'<\delta$ so that $\lambda_\ell^*(z)>1-\delta$,
using \eqref{eq:11.6}. Work first on the original orbit segments.
The points $rg_i(z)$ lie in the same pieces $U_i$. By
\eqref{eq:11.1}, \eqref{eq:11.7} and \eqref{eq:2.2},
\[
 u_i(z)^2\lesssim\delta/c_*\quad(a\le i\le\ell),\qquad
 \lambda_i(z)=\lambda_{i+1}(z)B(u_i(z)).
\]

Starting at $\ell$, go back as far as the derivative remains
at least $1/2$. More precisely, let $t$ be the smallest index in
$[a,\ell]$ with $\lambda_t(z)\ge1/2$. On $[t,\ell]$ all the
disks in \eqref{eq:11.8} exist and are disjoint by \eqref{eq:11.7}.
They give the multiplicity bound of Definition~\ref{thm:4.1}
by area comparison. Since $R_{m+t}/(c_*r)\lesssim\delta/c_*$,
Corollary~\ref{thm:4.3} gives
\[
 \log\frac{\lambda_\ell(z)}{\lambda_t(z)}
 =\sum_{i=t}^{\ell-1} H(u_i(z))
 \lesssim\sum_{i=t}^{\ell}u_i(z)^2
 \lesssim(\delta/c_*)^{1/400}.
\]
If $t>a$, the one additional step from $t$ to $t-1$ costs only
$H(u_{t-1}(z))=O(\delta/c_*)$. Thus for sufficiently small
$\delta$ even $\lambda_{t-1}(z)$ would exceed $1/2$, contrary to
minimality. Hence $t=a$.

All constants are independent of $z$ and $\delta'$. We can
therefore fix $\delta$ once and conclude that $\lambda_a^*(z)\ge1/2$
at every point of the tail. Only $\ell$ and the set of inner
indices on which the estimates hold may depend on $z$. This
contradicts \eqref{eq:11.5}.
\end{proof}

\subsection{Extension in a field coordinate}\label{app:5843}
\begin{proof}[Proof of Lemma~\ref{thm:12.1}]
The case $i=0$ is immediate. Suppose $i>0$.

\noindent\textit{Continuation away from $S_\delta\cup\{0\}$.}\enspace
Take a rational $\delta>0$ with $i\le N(\delta)$ and put $X=\C\setminus(S_\delta\cup\{0\})$.
The set $X$ is open and path connected since its complement is closed and countable. The
given limit is locally univalent and takes values in $\mathcal R\subset X$. Start with any
local inverse germ of this limit. It continues along every compact path in $X$ starting at
its center. Indeed, cover the path by a finite chain of small disks compactly contained in
$X$. A tube around the path eventually misses $0,a_1/r,\ldots,a_{i-1}/r$, so the
inverse branches extend successively over the disks by taking logarithms. On the first disk,
the inverse branches converge near the starting point by local inversion. The
distortion theorem gives a univalent limit on that disk. Repeating the argument
at an interior point of each successive overlap gives the continuation along the chain.

Let $W$ be the union of the images of all these limiting inverse branches. It is a connected
open set meeting $A$. On each sheet, local inversion by Rouch\'e's theorem shows that $F_i$
converges to the corresponding inverse of the sheet parametrization. Thus these inverses
agree and define a single-valued holomorphic map $H$ on $W$. Over any small disk compactly
contained in $X$, the inverse starting at any preimage point continues over the entire disk.
Two sheets that meet coincide by local uniqueness and the identity theorem, and the sheets
cover the full preimage of the disk. Thus $H:W\to X$ is a covering. In particular, $H(W\cap
A)\subset\mathcal R$.

\stage{Cluster values at the boundary of $W$}
We claim that $A\subset W$. The point $0$ belongs to $B$ and is
not isolated there by \eqref{eq:12.1}. Choose $v\in B$ with
$0<|v|<\delta/2$. Since $S_\delta\subset\{|z|\ge\delta\}$, we have
$v\in X$, while $v\notin\mathcal R$. We use this point to show that
$H$ has no cluster value in $X$ at any $p\in\partial W\cap A$.

Suppose to the contrary that $z_n\in W$, $z_n\to p$ and
$w_n=H(z_n)\to w\in X$. Choose $D(w,2d)\Subset X$. The inverse sheets $h_n$ over this disk
through $z_n$ are univalent, so eventually
\[
 |h_n'(w_n)|\le4\dist(z_n,\partial W)/d\longrightarrow0 .
\]
By distortion, $h_n\to p$ and $h_n'\to0$ locally uniformly. Continue the $h_n$ along a fixed
compact path in $X$ from $w$ to $v$, using one interior point of each overlap to pass the
limits of values and derivatives to the next disk. At the endpoint $h_n(v)\to p$, so
$h_n(v)\in W\cap A$ for large $n$. This gives $v\in\mathcal R$, contrary to \eqref{eq:12.1}.

\stage{Extension across a boundary point}
Suppose now that $p\in\partial W\cap A$. We shall find a circle about $p$ contained in $W$
and apply the maximum principle to the entire maps $F_i$. Take $D=D(p,\rho)\Subset A$ so
small that $H(W\cap D)$ stays a positive distance from $v$. Let $U$ be a component of $W\cap
D$ and let $\pi:\D\to U$ be a universal covering. Both $\pi$ and $1/(H\circ\pi-v)$ are
bounded nonconstant holomorphic functions and hence have radial limits almost everywhere. A
radial limit of $\pi$ cannot belong to $U$. Otherwise the image of the radial tail would
remain in an evenly covered disk, the tail itself would lie in a single inverse sheet, and
taking the limit in this sheet would give an interior point of $\D$. Also $\partial U\cap
D\subset\partial W\cap A$. Thus if the radial limit of $\pi$ is in $D$, the radial limit of
the second function, when it exists, must belong to the countable set
$\{0\}\cup\{1/(a-v):a\in\C\setminus X\}$.
Boundary uniqueness for bounded holomorphic functions \cite[Chapter~2]{ref3} makes this a null set of directions.
Consequently the radial limits of $\pi$ lie on $\partial D$ almost everywhere.

Suppose a compact set $C\subset D\setminus U$ has radial projection $J_C=\{|z-p|:z\in C\}$ of
positive length. Take a probability measure $\sigma$ on $C$ whose radial projection is
$|J_C|^{-1}\mathbf1_{J_C}(t)\dd t$. This can be done by approximating the latter measure by
finite atomic probabilities, choosing a preimage of each atom and taking a weak limit on $C$.
The potential
\[
 P(z)=\int_C G_D(z,w)\dd\sigma(w),\qquad z\in U,
\]
is strictly positive and harmonic and tends uniformly to zero at $\partial D$. Also
\[
 P(z)\le\frac{1}{|J_C|}\int_{J_C}\log\frac{2\rho}{\bigl||z-p|-t\bigr|}\dd t
 \le\frac{2\rho(1+\log2)}{|J_C|}.
\]
Then $P\circ\pi$ is bounded, strictly positive and harmonic in $\D$ with radial limit zero
almost everywhere, contrary to the mean value property and dominated convergence. In
particular the radial projection of $C=\overline{D(p,\rho/2)}\setminus U$ has length zero.
Choosing $s\in(0,\rho/2)$ outside this projection gives $\partial D(p,s)\subset U$.

On this circle $F_i\to H$ uniformly along $\U$. Cauchy's formula
gives locally uniform convergence inside the circle to the Cauchy
integral $\widetilde H$ of these boundary values. On the intersection
of the open disk with $W$ this limit equals $H$
and is therefore nonconstant. Since $F_i'$ has no zeros, Hurwitz's theorem gives $\widetilde
H'\ne0$. As $p\in A$, local inverse change of variables for the field gives $\widetilde
H(p)\in\mathcal R\subset X$, contradicting the exclusion of such cluster values. Thus
$A\cap\partial W=\varnothing$ and, by connectedness, $A\subset W$.

Finally let $A'$ be the component of $\mathcal R$ containing $H(A)$. Change of variables gives
$H^{-1}(A')\subset\mathcal R$, so the component of this preimage containing $A$ is exactly
$A$. Restricting the covering to this component gives the covering $A\to A'$.
\end{proof}

\subsection{A basis in the time and displacement plane}\label{app:6476}
\begin{proof}[Proof of Lemma~\ref{thm:15.1}]
Fix any positive time $u\in\mathcal I$.
The displacements $\beta_t$ for $t\in\mathcal T$, $|t|\le u$, are
uniformly separated. Otherwise, taking differences of pairs of times in increasing order, we
obtain $h_k\in\mathcal T_+$ with $0<h_k\le2u$ and $\beta_{h_k}\to0$. Thus $H_{h_k}\to\id$
uniformly on a fixed closed disk in $A$.
For each fixed $k$, $F_{h_k}\to H_{h_k}$ on this disk along the original ultrafilter. Let $k$
tend to infinity sufficiently slowly to retain $1\le h_k\le2u$ and make the uniform error at
most $1/k$. The resulting positive time belongs to $\mathcal I$ by \eqref{eq:9.4}, and the corresponding
iterates tend to the identity on the disk. This contradicts Theorem~\ref{thm:10.3}.

\stage{Adding the time coordinate}
Now fix $u\in\mathcal T_+$ and map the subgroup $\mathcal T(u)=\{t\in\mathcal T:|t|=O(u)\}$
into the plane by
\[
 t\longmapsto\bigl(\lim_{\U}t/u,\ \beta_t\bigr).
\]
This homomorphism is injective since $\beta$ is. Its image meets every bounded rectangle in a
finite set. Indeed, a bound $M$ on the absolute value of the first coordinate gives
$|t|\le(\lceil M\rceil+1)u$. The separation just proved then allows only finitely many second
coordinates in a bounded interval. Thus the image is a discrete subgroup of $\R^2$ of rank at
most two.

We next show that one choice of $u$ suffices for the whole group. Any three times satisfy a
nontrivial integer relation, since they belong to a common $\mathcal T(u)$ by taking $u$ to be
the largest of their absolute values whenever one is nonzero. If $\mathcal T$ had rational rank
one, each time would be a rational multiple of any given $u\in\mathcal T_+$. We would have
$\mathcal T=\mathcal T(u)$, whose discrete image in the plane would then be cyclic. This would
make $\beta(\mathcal T)$ discrete, a contradiction.

Choose two times independent over $\Z$ and let $u$ be the larger of their absolute values. In a
nontrivial integer relation between these times and a third time $t$, the coefficient of $t$
must be nonzero. Hence $|t|=O(u)$ for every $t\in\mathcal T$. We have proved that
$\mathcal T=\mathcal T(u)$ and that its image in the plane is a rank-two lattice.

\stage{Two forward iterates with opposite displacements}
We choose a basis whose two vectors lie on opposite sides of the positive horizontal ray. By
injectivity of $\beta$, the ray contains no lattice point other than the origin. In lattice
basis coordinates it therefore has irrational slope, and by changing the sign of a basis vector
we may assume that its first coordinate is positive. Take two sufficiently late consecutive
continued fraction convergents to the slope. The vectors with coordinates (denominator,
numerator) have determinant $\pm1$. In the original plane they lie on opposite sides of the
ray, both with strictly positive first coordinate. Label the corresponding times $p,q$ so that
$\beta_p>0>\beta_q$. Both $p/u$ and $q/u$ have positive finite limits. Moreover, a rational
ratio $a/b$ would give a nonzero element of the kernel of $\beta$. This proves \eqref{eq:15.3}.
If $L$ were bounded, the integers $p/g,q/g$ would eventually be fixed, contradicting
independence over $\Z$.

\stage{Comparison with the sum of the two return times}
Since $T\in\mathcal I$, every nonnegative $j=O(T)$ belongs
to $\mathcal I$ by \eqref{eq:9.4}. Conversely, suppose
$j\in\mathcal I$ and $j/T\to\infty$. Each
$t\in\mathcal T$ is a linear combination of $p,q$ with fixed integer coefficients, so
$|t|\le j$. Applying the separation estimate with $u=j$ would make all of $\beta(\mathcal T)$
discrete. This proves the equivalence. Finally $b_d/r\to0$, so $d\notin\mathcal I$ and
$d/T\to\infty$.
\end{proof}

\subsection{The side enclosed by the annuli}\label{app:6630}
\begin{proof}[Proof of Lemma~\ref{thm:15.4}]
Apply Lemma~\ref{thm:6.3}(ii) in the chart $\Xi_0=rP$, enlarging the horizontal interval as
needed. Every compact subset of $P(S_x)$ is eventually contained in $D(x)/r$, and every point
$P(x+iY)$ is a limit of points on $\Gamma(x)/r$. On the other hand, $M_d\to\id$ locally
uniformly on $S$, so Lemma~\ref{thm:6.4} gives $F_d\to\id$ locally uniformly on the kernel. By
maximality of $A$ the kernel lies in $A$. It is connected and cannot meet $P(x+i\R)$. It must
therefore equal $P(S_x)$.

We shall use the resulting convergence of hyperbolic distances between interior points. For
completeness, normalize the Riemann maps from $\D$ onto $D(x)/r$ at a fixed base point in
$P(S_x)$. The conformal radii there are bounded below by compact containment and bounded above
by the quarter theorem, since all the domains omit zero. Thus the normalized maps have a
nonconstant univalent limit. By local inversion its image lies in the kernel. The inverses have
a normal limit on the kernel taking the base point to zero, hence taking values in $\D$.
Passing to the limit in both compositions shows that the limiting maps are inverse to one
another. This proves the asserted convergence of distances.

We next bound the hyperbolic displacement under $f^p$ throughout a smaller disk. Fix $x_1$ with
$\sigma(x_1-x)>0$. For $z\in\Gamma(x_1)$ write $z=\Xi_j(Z)$. Both $Z$ and $M_p(Z)$ lie in a
compact subset of a fixed open rectangle whose closure lies in $S_x$. Lemma~\ref{thm:6.3}(ii)
puts the image of this rectangle under $\Xi_j$ in $D(x)$. Since $f^pz=\Xi_j(M_p(Z))$,
Schwarz--Pick gives
\[
 f^pz\in D(x),\qquad d_{D(x)}(z,f^pz)\le C .
\]
The argument principle gives $f^pD(x_1)\subset D(x)$. The distance bound extends to $D(x_1)$ by
the maximum principle. Indeed, for two holomorphic maps into a simply connected hyperbolic
domain, $\log\sinh(d/2)$ is subharmonic, where $d$ is the hyperbolic distance between their
values. In disk coordinates $u,v$ this function is
\[
 \log|u-v|-\tfrac12\log(1-|u|^2)-\tfrac12\log(1-|v|^2).
\]
For every fixed $Z\in S_{x_1}$, the point $z=rP(Z)$ eventually belongs to $D(x_1)$. Passing to
the limit in the distance bound at this point gives $d_{S_x}(Z,Z+ia)\le C$. If the inward end
of $I$ were finite, let $\delta$ be the distance from $Z$ to the vertical line through that
end. In the half-plane bounded by this line and containing $S_x$, the distance between $Z$ and
$Z+ia$ is $2\arsinh(a/(2\delta))$. This is a lower bound for $d_{S_x}(Z,Z+ia)$ and tends to
infinity as we approach the line within $S_{x_1}$, a contradiction.
\end{proof}

\subsection{Two histories at a common width}\label{app:7726}
\begin{proof}[Proof of Lemma~\ref{thm:18.5}]
Use the same fixed base depth for the second segment, writing its
widths as $\widetilde W_i$ and its inverse branches as
$\widetilde{\gamma}_i$ in the same rescaled plane as the $\gamma_i$.
The segment is admissible since $z_0\to0$ and the fixed central piece
is a neighborhood of zero. As $\overline E$ is compact and misses zero,
$Q'\to\infty$. Both orbit segments have uniform height bounds at all positive
lags by \eqref{eq:9.5}, since $|z_0|/|z_i|$ is bounded even
though the second endpoint need not be a first entry.

The two widths start large, and both will end at $o(e)$.
On each segment we shall find a pair of visits at widths between
$e/4$ and $e/2$. The smaller of the two time differences gives a common shift.
The smaller initial lag tells us how far back we can identify
the branches. Their agreement will then show that this lag
exceeds $T$.

\stage{The width at the second source}
We claim that
\begin{equation}\label{eq:18.10}
 \widetilde W_{Q'}/e\longrightarrow0 .
\end{equation}
Put $t=c_0\min(1,\widetilde W_{Q'})$, with $c_0>0$ small and fixed.
By Lemma~\ref{thm:2.3}, on $D(1,1)$ we can take
\[
 J(V)=r\widetilde{\gamma}_{Q'}(a'+t(V-1)),\qquad
 f^{Q'}J(V)/r=a'+t(V-1).
\]
We have $J(1)=x'\in E$ and $|a'|$ bounded. Fix a row on which
$e_*=\lim_{\U}e$ is positive and finite, as in
Lemma~\ref{thm:18.3}. Here the factor $4$ in \eqref{eq:16.4}
can be replaced by $1$. Write $a'_*=\lim_{\U}a'$ and $t_*=\lim_{\U}t$.
If $t_*>0$, the limiting affine map sends $D(1,1)$ onto
$D(a'_*,t_*)$, which misses $B$ by \eqref{eq:16.3}. Since $w\in B$,
$t_*\le |a'_*-w|$. This also holds for $t_*=0$. Divide by $e_*$
before taking the outer limit to obtain
\[
 0\le\lim_{h\to\V}\frac{t_*}{e_*}
   \le\lim_{h\to\V}\frac{|a'_*-w|}{e_*}=0 .
\]
Thus $t=o(e)$, so eventually $t=c_0\widetilde W_{Q'}$.
This proves \eqref{eq:18.10}.

\stage{The same interval of widths on both segments}
We have $W_Q=o(e)$ by \eqref{eq:18.4} on rows with
$0<e_*(h)<\infty$, and $\widetilde W_{Q'}=o(e)$ by \eqref{eq:18.10}.
Apply the calculation following \eqref{eq:18.3} to both
segments, with the same $v=e/4$ and $r_*=\min(c,\alpha/2)r$.
The first entry condition on the original segment and the
assumed lower bound on the second give the required avoidance of
$D(0,r_*)$. On each segment use Lemma~\ref{thm:5.1} at widths
in $[e/4,e/2]$. This gives two pairs of lags
\[
 I_1<I_1+D_1\le Q,\qquad I_2<I_2+D_2\le Q',\qquad D_j=o(I_j)
 \quad(j=1,2).
\]
Take $k=\min(I_1,I_2)$. By monotonicity,
\[
 W_k,\widetilde W_k\ge e/4,\qquad
 \min(W_k,\widetilde W_k)\le e/2 .
\]
The first bound gives common domains for the branches. The second
will locate $k$ once we know that their widths are asymptotic.

In the coordinate centered at
$w$ with unit $e$, the two inverse branches $\gamma_{D_1},\widetilde{\gamma}_{D_2}$
tend to the identity on a common fixed small disk, as do their forward
maps. Here both centers $a,a'$ are within $o(e)$ of $w$.

\stage{A common shift}
Put $d=\min(D_1,D_2)$. This choice and that of $k$ may come from
different segments. We have $d\le D_j$ for both $j$, and $d<k$
since $D_j<I_j$ for both $j$. At least one segment supplies the
return of length $d$. The forward map $F_d$
is independent of the orbit segment. It tends to the identity in the
coordinate centered at $w$ with unit $e$. In the two terminal
coordinates this assertion is unchanged, since the changes of
coordinates are affine with translations $o(1)$ and linear parts
tending to a nonzero constant.

Lemma~\ref{thm:5.2}\textup{(ii)} therefore applies to both orbit segments.
Both branches at $d$ invert the same univalent restriction of
$F_d$ near the identity. On a common disk we therefore have
\[
 \gamma_d=\widetilde{\gamma}_d,\qquad
 \gamma_j=F_{d-j}\gamma_d=F_{d-j}\widetilde{\gamma}_d=\widetilde{\gamma}_j
 \quad(0\le j\le d).
\]

\stage{Extending equality on a fixed disk}
The bound $k\le I_j$ for $j=1,2$ lets us use the identities
in Lemma~\ref{thm:5.2} up to and including lag $k$, giving
\[
 \gamma_{j+d}=\gamma_j\gamma_d,\qquad
 \widetilde{\gamma}_{j+d}=\widetilde{\gamma}_j\gamma_d,\qquad 0\le j\le k-d .
\]
Since both widths at $k$ are at least $e/4$, all branches through
lag $k$ are defined on a common disk $D(w,c'e)$ for some fixed
$c'>0$. Choose $c'$ small enough for both identities to hold there.
Write $U=D(w,c'e)$ and
$U'=D(w,c'e/2)$. We have $\gamma_d(U')\subset U$. At each step,
\[
 \gamma_j=\widetilde{\gamma}_j\ \text{on }U
 \ \Longrightarrow\
 \gamma_{j+d}=\widetilde{\gamma}_{j+d}\ \text{on }U'
 \ \Longrightarrow\
 \gamma_{j+d}=\widetilde{\gamma}_{j+d}\ \text{on }U .
\]
The first implication uses the compositions, the second uses the
identity theorem. Starting with $0\le j\le d$ and proceeding in each
residue class modulo $d$ gives equality through lag $k$. The disk
$U$ is the same at every step.

\stage{Comparison of widths}
The common branch $r\gamma_k$ maps $U$ into both puzzle pieces at lag
$k$. The pieces have the same depth and hence coincide. In this
piece $U_k$, the hyperbolic distance between $y_k$ and $z_k$ tends
to zero by Schwarz--Pick, since $|a-a'|=o(e)$. Thus the conformal
radii at these points have ratio tending to one. To see how this
controls the widths, differentiate $f^k\chi_k=y_0 e^{L_k}$ at zero
and use \eqref{eq:2.8}. We obtain
\[
 (2+o(1))W_k
 =\frac{\rad(U_k,y_k)}{r|a|\,|\gamma_k'(a)|}
\]
and the analogous formula for $\widetilde W_k$ at $a'$.
Koebe distortion on $U$ now gives
\[
 \frac{\widetilde W_k}{W_k}
  =(1+o(1))\,\frac{\rad(U_k,z_k)}{\rad(U_k,y_k)}
             \frac{|a|\,|\gamma_k'(a)|}{|a'|\,|\gamma_k'(a')|}
  \longrightarrow1 .
\]
At least one width at $k$ is at most $e/2$. Hence
$W_k\le(1+o(1))e/2<e=W_T$. Monotonicity gives $T<k\le Q'$.
Evaluating the common branch at lag $T$ gives
$z_T/r=\widetilde{\gamma}_T(a')=\gamma_T(a')$. Since $Cs=o(e)$
for fixed $C$, failure of uniformity would give a sequence of
counterexamples satisfying the hypotheses just used.
\end{proof}

\subsection{Depth after a crossing}\label{app:8294}
\begin{proof}[Proof of Lemma~\ref{thm:20.2}]
It suffices to exclude a sequence of choices with depths tending
to infinity in the product limit. Indeed, if no uniform bound holds,
then for every integer $m$ the set of indices admitting a depth
greater than $m$ belongs to the product ultrafilter. At each
$(h,n)$ take the largest such $m\le h$ if there is one and choose
a witness. These thresholds tend to infinity in the product limit.

\par\Needspace{13\baselineskip}
\stage{Completing the return at the crossing}
Put $A(V)=f^lJ(V)$. The bound $l+T_u\le k+T_i$ ensures that both $A$ and
$f^{T_u}A$ are univalent on the fixed rectangle above. Any
coincidence would persist up to $f^{k+T_i}J$. Since $A(1)\notin D_u$ and $A(N)\in D_u$, the
path $A([1,N])$ meets $\Gamma_u$. At a point of intersection write
\[
 A(V_*)=\Xi_j(Z_*),\qquad \Xi_j=f^{t_j}\Pi_n,\qquad
 \Pi_n(Z)=r\bigl(w_u+s_u(w_u/\alpha)Z\bigr),\qquad 0\le t_j<T_u.
\]
Here $V_*\in[1,N]$, $Z_*$ is bounded and $\Re Z_*=-1+o(1)$.
Complete the return, even if the crossing is in slice zero.
This time we need a \emph{positive} iterate, so that its image
omits zero. The order of the entries gives
\[
             1\le m:=l+T_u-t_j\le l+T_u\le k+T_i .
\]
Thus $B_n=f^mJ/r$ is univalent on the common rectangle and
\[
 B_n(V_*)=w_u+s_u(w_u/\alpha)M_{T_u}(Z_*)=w_u+O(s_u).
\]

\stage{The derivative in the chart of the second annulus}
Fix $\rho>0$ so that the $2\rho$-neighborhood of $[1,N]$ lies
in the rectangle. Here $s_u\ge s_*(h)>0$ on each fixed row and
$w_u\in W\subset B$. Apply \eqref{eq:16.4} with $v=V_*$ and
$d_n=s_u$ and then take the outer limit. We obtain
\[
  |B_n'(V_*)|=O(s_u).
\]
The implied constant is independent of the two annuli. In
particular no ratio of $s_i$ to $s_u$ occurs.

\stage{Returning to the same slice}
Distortion along $[1,N]$ now gives
$B_n(V)=w_u+O(s_u)$ on a fixed neighborhood of the segment.
Consequently
\[
 A(V)=\Xi_j M_{T_u}^{-1}
       \left(\frac{B_n(V)-w_u}{s_u(w_u/\alpha)}\right).
\]
Indeed the parameters are bounded, so the inverse close to the
inverse translation is defined there. Both sides lift $rB_n$ under
$f^{T_u-t_j}$ and agree at $V_*$. Local uniqueness and continuation
along the segment identify the lifts. In particular $A(N)$ is in a
bounded part of this same slice chart. Choose $X_2$ larger by a fixed
margin than the real parts of its parameters. By the coordinate
estimate and nesting in Lemma~\ref{thm:6.3}, $A(N)$ lies outside
$D_u(X_2)$. The upper bound outside that cross section gives
$d_u(A(N))\le X_2+1+o(1)$.
\end{proof}

\clearpage
\running{ACKNOWLEDGMENTS, FORMAL VERIFICATION AND USE OF AI}
\section*{Acknowledgments}

The authors are particularly grateful to Kostiantyn Drach, whose paper
\emph{A hyperbolic area proof of the Kahn--Lyubich Covering Lemma and
its generalization}~\cite{DrachCovering} was a fundamental source of
inspiration for the present work. His use of Dirichlet energy gave
concrete form to our initial intuition that more flexible analytic tools
might allow us to overcome certain limitations of classical approaches
to a priori bounds. This insight led us to pursue the development of a
more general theoretical framework, with the rigidity problem for the
exponential family as our guiding motivation.

\newcommand{\disclosureheading}[1]{%
  \let\disclosuretoc\addcontentsline
  \renewcommand{\addcontentsline}[3]{\disclosuretoc{toc}{section}{#1}}%
  \subsection*{#1}%
}
\begingroup
\disclosureheading{Formal verification}

Xuanxuan Zhao formalized Theorems~\ref{thm:1.1} and~\ref{exp:density} in Lean~4
with AI assistance. Both proofs were successfully verified
by the Lean kernel using only its standard axioms.
The formalization of Part~I underwent five separate
reviews for mathematical fidelity using GPT-6.3 Astra
with the reasoning effort set to Ultra.
All five reviews concluded that the formal statements
faithfully capture the hypotheses, quantifiers, and
conclusions of the corresponding mathematical theorems.
The complete formalizations are publicly available as part of the
\href{https://github.com/Xuanxuan-Zhao/MathGenome/releases/tag/v0.50.1}{MathGenome library}.
\par\endgroup

\begingroup
\disclosureheading{Use of AI}

Our original plan was to develop analogues of the tools of quadratic
renormalization theory for exponential maps with a recurrent singular
value. We intended to classify parameters by renormalization type
and address the no invariant line fields (NILF) conjecture one class
at a time, beginning with the non-renormalizable case. Even in this
case, the lack of a direct analogue of polynomial equipotentials made
it difficult to reproduce the full theory of puzzles and a priori
bounds. We therefore sought an approach based on energy estimates
that would allow greater flexibility in the choice of dynamical scales.\par\endgroup

We first used OpenAI's ChatGPT (6.2 Astra and 6.3 Astra) and Codex to
develop an argument for the non-renormalizable case. The AI then
proposed a strategy for applying the same framework directly to the
entire exponential family, dispensing with the need for a case-by-case
classification, and developed the corresponding arguments shortly
thereafter.

These tools played a crucial role in the mathematical research.
They helped develop the initial theory of local a priori bounds and
the energy estimates based on Green functions along orbits. At
successive stages of the research, they identified obstacles, proposed
new proof strategies, developed the technical framework and derived
key estimates. The vast majority of the detailed mathematical arguments
in this paper were produced by AI. We also used these tools to identify
potential gaps in the proofs and to draft and revise the manuscript.

Subsequent checks using generative AI did not identify any remaining
gaps in the revised argument. We do not yet claim a full understanding
of the new techniques introduced in the proof. We are continuing to
verify the arguments, improve the exposition and seek simplifications.
We assume full responsibility for the content and mathematical
correctness of this paper.

With the assistance of generative AI, we have further developed the
framework of this paper and applied it to obtain a proof of Fatou's
conjecture on the density of hyperbolicity for rational maps of every
degree $d\ge 2$. We give the proof in Part~II~\cite{Companion}.

\clearpage
\running{REFERENCES}

\end{document}